\documentclass[10pt,a4paper]{article}
\usepackage[left=18mm,right=18mm,top=18.7mm,bottom=17.7mm,
  headheight=14pt,headsep=7pt,footskip=23pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,amsthm,xcolor,microtype}
\usepackage{enumitem}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=true,
  bookmarksopenlevel=0,bookmarksdepth=3]{hyperref}
\definecolor{Ink}{HTML}{162D42}
\definecolor{Sea}{HTML}{00615D}

\title{The nef cone of a smooth projective fourfold\\
  with numerically trivial canonical class}
\author{Fulin Xu}
\date{December 2026}
\newcommand{\shorttitle}{The nef cone of a smooth fourfold}
\hypersetup{
  colorlinks=true,linkcolor=Sea,urlcolor=Sea,citecolor=Sea,filecolor=Sea,
  pdftitle={The nef cone of a smooth projective fourfold with numerically trivial canonical class},
  pdfauthor={Fulin Xu},
  pdfsubject={The Morrison-Kawamata cone conjecture for nef divisors},
  pdfkeywords={Morrison-Kawamata cone conjecture, nef cone, Calabi-Yau fourfolds, automorphism groups, nef reduction, numerical dimension},
  pdfinfo={LayoutCredit={Layout adapted from Xintong Jiang, Birational Geometry in Large Positive Characteristic, https://hexagonmath.org/2612.03454v1, CC BY 4.0, https://creativecommons.org/licenses/by/4.0/}}
}

\setlist[enumerate]{leftmargin=2.7em,itemsep=1pt,parsep=1pt}
\allowdisplaybreaks[2]
\newcommand{\proofspacing}{%
  \setlength{\abovedisplayskip}{4.8pt plus 1.7pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{4.8pt plus 2pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{1.5pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{3.6pt plus 1pt minus 1pt}%
  \setlength{\jot}{2.5pt}}
\newcommand{\partspacing}{%
  \fontsize{9}{10.73}\selectfont
  \setlength{\parskip}{1.5pt plus .5pt minus .4pt}%
  \setlength{\abovedisplayskip}{3.9pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayskip}{3.9pt plus 1pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{1.5pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{3.2pt plus 1pt minus 1pt}}
\newcommand{\headingroom}[1]{\par
  \ifdim\pagegoal>\pagetotal
    \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\newpage\fi
  \fi}

\newtheoremstyle{main}{5pt plus 1pt}{3pt plus 1pt}
  {\normalfont}{}{\bfseries\color{Ink}}{.}{.55em}{}
\newtheoremstyle{compact}{4.4pt plus 1.4pt minus .8pt}{1.4pt plus .5pt minus .5pt}
  {\itshape}{}{\bfseries\color{Ink}}{.}{.52em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\textup{(#3)}}}
\theoremstyle{compact}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{main}

\newtheorem{globaltheorem}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\reservehead}[1]{\AddToHook{env/#1/before}{\headingroom{3.5}}}
\reservehead{theorem}\reservehead{lemma}\reservehead{proposition}
\reservehead{corollary}\reservehead{globaltheorem}\reservehead{remark}
\makeatletter
\renewenvironment{proof}[1][\proofname]{%
  \par\pushQED{\qed}\normalfont\topsep2.2pt plus .7pt minus .5pt
  \trivlist\item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{\popQED\endtrivlist\@endpefalse}
\makeatother

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cC}{\mathcal C}
\newcommand{\cF}{\mathcal F}
\newcommand{\eps}{\varepsilon}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Nef}{\operatorname{Nef}}
\newcommand{\Eff}{\operatorname{Eff}}
\newcommand{\Amp}{\operatorname{Amp}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\ch}{\operatorname{ch}}

\newcommand{\wt}{\widetilde}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\seclink}[1]{\hyperref[#1]{\S\ref*{#1}}}

\makeatletter
\renewcommand{\maketitle}{%
  {\sffamily\small\bfseries\color{Sea}ALGEBRAIC GEOMETRY\hfill\MakeUppercase{\@date}\par}
  {\color{Sea}\rule{\linewidth}{1pt}}\par
  \vspace{4mm}
  {\sffamily\bfseries\color{Ink}\fontsize{23}{27}\selectfont\raggedright\@title\par}
  \vspace{2mm}
  {\sffamily\bfseries\large\color{Sea}\@author\par}
  \vspace{3mm}}
\renewenvironment{abstract}
  {{\sffamily\bfseries\large\color{Ink}\abstractname\par}\ignorespaces}
  {\par}
\renewcommand{\section}{\headingroom{7}\@startsection{section}{1}{\z@}%
  {-10pt plus -3pt minus -2pt}{5pt plus 1pt}%
  {\normalfont\sffamily\color{Ink}\Large\bfseries\raggedright}}
\renewcommand{\subsection}{\headingroom{6.2}\@startsection{subsection}{2}{\z@}%
  {-7pt plus -2pt minus -1pt}{1.7pt}%
  {\normalfont\sffamily\color{Sea}\normalsize\bfseries\raggedright}}
\renewcommand{\subsubsection}{\headingroom{5.6}\@startsection{subsubsection}{3}{\z@}%
  {-5.5pt plus -1.5pt minus -1pt}{1pt}%
  {\normalfont\small\bfseries\color{Ink}\raggedright}}
\def\toclevel@part{-1}
\newcommand{\frontlevels}{\def\toclevel@section{-1}%
  \def\toclevel@subsection{0}\def\toclevel@subsubsection{1}}
\newcommand{\partlevels}{\def\toclevel@section{0}%
  \def\toclevel@subsection{1}\def\toclevel@subsubsection{2}}
\frontlevels
\renewcommand{\l@part}[2]{%
  \par\addpenalty{-150}\addvspace{8pt}\noindent
  {\sffamily\bfseries\large\color{Sea}#1}\par\nobreak}
\renewcommand{\l@section}[2]{%
  \par\addpenalty{-90}\addvspace{3.7pt}\begingroup
  \sffamily\bfseries\color{Ink}\@dottedtocline{0}{0pt}{3.9em}{#1}{#2}\endgroup}
\renewcommand{\l@subsection}{\nobreak\@dottedtocline{1}{1.1em}{5em}}
\renewcommand{\l@subsubsection}{\nobreak\@dottedtocline{1}{2.2em}{6em}}
\renewcommand{\tableofcontents}{%
  \par\addvspace{4mm}\phantomsection\label{nav:contents}%
  \pdfbookmark[-1]{Contents}{nav.contents}\markright{Contents}%
  {\sffamily\bfseries\LARGE\color{Ink}Contents\par}
  \begingroup\small\fontsize{9}{9.94}\selectfont
  \setlength{\parskip}{0pt}\@starttoc{toc}\endgroup}
\newcommand{\partlink}{}
\def\ps@opening{%
  \let\@oddhead\@empty
  \let\@evenhead\@empty
  \def\@oddfoot{\vbox{\color{Sea}\hrule height .65pt\vskip 6pt
    \hbox to\textwidth{\small\sffamily\color{Ink}%
      \hyperref[nav:contents]{Contents}\hfill
      \hyperref[fin:main]{Theorem~\ref*{fin:main}}\hfill
      \hyperref[nav:sketch]{Proof sketch}\hfill
      \hyperref[nav:cases]{Table of cases}\hfill
      \hyperref[nav:references]{References}\hfill\pageref{nav:last} pages}}}%
  \let\@evenfoot\@oddfoot}
\def\ps@volume{%
  \def\@oddhead{\sffamily\small\color{Ink}\shorttitle\hfill\textcolor{Sea}{\rightmark}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\sffamily\small\color{Ink}\@author\quad
    \hyperref[nav:abstract]{Abstract}\quad\hyperref[nav:contents]{Contents}%
    \hfill\partlink\thepage}%
  \let\@evenfoot\@oddfoot}

\newcommand{\paperpart}[2]{%
  \clearpage\partlevels\partspacing
  \refstepcounter{part}\def\@currentlabelname{#1}%
  \label{nav:part:\thepart}\markright{#2}%
  \def\partlink{\hyperref[nav:part:\thepart]{Part \thepart}\quad}%
  \ifnum\value{part}=5\addtocontents{toc}{\protect\newpage}\fi
  \addcontentsline{toc}{part}{Part \thepart\space\textperiodcentered\space #1}%
  {\sffamily\color{Sea}\bfseries\large PART \thepart\qquad\color{Ink}#1\par}\nobreak
  \vspace{-3pt}{\color{Sea}\rule{\linewidth}{.8pt}}\par\nobreak}
\makeatother
\begin{document}
\thispagestyle{opening}
\phantomsection\label{nav:abstract}\pdfbookmark[-1]{Abstract}{nav.abstract}
\begingroup
\setlength{\parskip}{5pt plus 1pt}
\maketitle
\begin{abstract}
Using numerical semiampleness and the nef cone conjecture for
threefold pairs, we give an argument for the nef cone conjecture on smooth
projective fourfolds with numerically trivial canonical class.
In numerical dimension three a vanishing second Chern number leads
to a moving pencil or to an abelian quotient. In numerical dimension
two we contract divisors of smaller restriction rank while preserving
the nef class. We then use surface intersections, lattice estimates
and determinants of jets to exclude a boundary class of positive
minimum height outside the rational hull.
\end{abstract}
\endgroup

\tableofcontents
\par\vspace{3mm}
\begingroup
\phantomsection\label{nav:cases}
\pdfbookmark[0]{Cases in the proof of Theorem A}{nav.cases}
{\sffamily\bfseries\large\color{Ink}Cases in the proof of Theorem~\ref{fin:main}\par}
\newcommand{\caserow}[5]{$#1$ & $#2$ & \hyperref[#4]{#3} &
  \ref{#4} & \pageref{#4} & \seclink{#5}\\}
\fontsize{8.9}{11.1}\selectfont\setlength{\tabcolsep}{2.7pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{}c@{\extracolsep{\fill}}clrrl@{}}
\hline
$\nu(D)$ & $n(D)$ & Decisive step & Result & Page & Outline\\
\hline
\caserow{r}{r}{The class lies in the rational hull}{nb:equal}{nav:reduction}
\caserow{1}{2}{Splitting over a surface}{sq:split}{nav:one}
\caserow{1}{3}{An abelian threefold factor}{sq:flat}{nav:one}
\caserow{1}{4}{An abelian cover of the contracted fourfold}{sq:flat}{nav:one}
\caserow{2}{3}{Descent to a quotient of an abelian threefold}{nb:three}{nav:base}
\caserow{3}{4}{$c_2(X)D^2>0$ gives a covering family of surfaces}{defect}{nav:chern}
\caserow{3}{4}{$c_2(X)D^2=0$ gives a pencil or an abelian quotient}{ze:pencil}{nav:chern}
\caserow{2}{4}{Contraction preserving the nef ray}{ct:contraction}{nav:contraction}
\caserow{2}{4}{Strict positivity and the height contradiction}{fin:two}{nav:height}
\hline
\end{tabular*}\par
\endgroup
\small\proofspacing
\clearpage

\section{Introduction}\label{nav:intro}

Let $X$ be a smooth connected complex projective variety with
$K_X\equiv0$. In the real vector space of numerical Cartier divisor
classes put
\[
 C=\Nef(X),\quad C^+=\operatorname{cone}(C\cap N^1(X)_\Q),\quad
 \Gamma=\operatorname{im}(\Aut(X)\longrightarrow\mathrm{GL}(N^1(X)_\R)).
\]
Write $\Eff(X)$ for the cone of finite nonnegative real combinations
of prime divisor classes. The nef formulation of the Morrison--Kawamata
cone conjecture \cite{Morrison,Kawamata,SqTot} asks for a rational
polyhedral fundamental domain for $\Gamma$ on $C\cap\Eff(X)$.
The rational hull formulation uses $C^+$ instead. In either case the
translates must cover the specified cone, with disjoint interiors for
distinct elements of $\Gamma$.

Morrison's birational version concerns the movable cone
\cite{MorrisonBir}; see \cite[Theorem~1.4]{GLSW} for its relation
to the nef and effective cone conjectures.

The nef cone conjecture is known for K3 surfaces \cite{Sterk},
klt Calabi--Yau surface pairs \cite{SqTot}, abelian varieties
\cite{PS} and generalized hyperelliptic varieties
\cite[Theorem~A]{MQ}.
It also holds for Schoen pairs \cite[Theorem~1.6]{GLW} and for
strict Calabi--Yau manifolds of Picard number two with infinite
birational automorphism group \cite[Theorem~1.4(2)]{LP}.
For the holomorphic symplectic case, see \cite{MY,AV,AVorbits,LMP}
and Lemma~\ref{ds:symplectic}.
Gachet \cite[Theorem~1.4]{Gachet} proved the rational hull version
for finite \'etale quotients of products of abelian varieties
and K3 surfaces.

When $K_X$ is torsion, Serebrennikov's finiteness theorem for
$\Gamma$-orbits of ample Cartier classes of fixed volume
\cite[Theorem~A]{SerebAmp} extends to big and nef Cartier classes
\cite[Theorem~4.2]{Sereb}.
For a projective $\Q$-factorial klt Calabi--Yau pair $(V,\Delta)$,
the nef and movable cone conjectures hold if
$\kappa(V,-K_V)\ge\dim V-2$ \cite[Theorem~1.9]{XuSurf} or, under
a good minimal model hypothesis, if $V$ is rationally connected
\cite[Assumption~1.1 and Theorem~1.3]{XuRC}.

Lutz \cite[Theorem~1.1]{Lutz} proved deformation invariance of the
rational hull versions of both conjectures for smooth projective
threefolds with trivial canonical bundle and $h^1(\OO)=h^2(\OO)=0$.
Projective $\Q$-factorial klt Calabi--Yau threefold pairs admit
only finitely many fiber space structures up to automorphisms
\cite[Theorem~1.3]{XuFib}.
For these pairs, Jihao Liu \cite[Theorem~1.3]{Liu} and Xingying Li
\cite[Theorem~A]{Li} independently gave arguments for the existence
of rational polyhedral fundamental domains on the effective cone
and its nef and movable parts.
We use the threefold nef statement to pass to dimension four.

\begin{globaltheorem}\label{fin:main}\pdfbookmark[0]{Theorem A}{nav.theorem}
Suppose $\dim X=4$. Assume numerical semiampleness and the
nef cone conjecture for threefold pairs as stated below. Then
$C^+=C\cap\Eff(X)$ and there exists a rational polyhedral cone
$\Pi\subset C^+$ such that
\[
 C^+=\bigcup_{\gamma\in\Gamma}\gamma\Pi,\qquad
 \Pi^\circ\cap\gamma\Pi^\circ=\varnothing\quad(1\ne\gamma\in\Gamma).
\]
\end{globaltheorem}

\subsection{Inputs and context}\label{nav:inputs}
The first hypothesis of Theorem~\ref{fin:main} is the numerical
semiampleness statement of \cite[Corollary~1.2]{NSA}. On a projective
klt $\Q$-pair $(V,\Delta)$ over an algebraically closed field of
characteristic zero with $K_V+\Delta\equiv0$,
every nef $\Q$-Cartier class has a semiample rational Cartier
representative. This statement gives no guarantee of sections for
a prescribed line bundle in that class. On generic fibers we
therefore keep track of the connected Picard group. For related
arguments in the relative setting see Zhan Li \cite[Theorems~4.5 and~4.9]{ZLiII} and Zhan Li and
Ziyang Zheng \cite[Theorem~4.6]{LZIII}.

For the second hypothesis we use the nef assertion of
\cite[Theorem~A]{Li}. Let $(V,\Delta)$ be a complex projective
$\Q$-factorial klt threefold pair with effective real boundary and
$K_V+\Delta\equiv0$. The automorphisms preserving $\Delta$ with
its coefficients act on $\Nef(V)\cap\Eff(V)$ with a rational
polyhedral fundamental domain. We use this for zero boundary and
for a possibly nonzero discriminant on a threefold base.

Our arguments with small integral classes, asymptotic orders
and jets draw on both threefold papers \cite{Liu,Li}
and on the work of Kai Xu \cite{KXu}. For a related threefold
estimate linking Seshadri constants, degrees of prime divisors
and the second Chern class, see Fernandez-Caballero
\cite[Theorem~B]{FC}.

On a smooth fourfold with
$K_X\equiv0$, a rational curve on an extremal ray deforms
in its numerical class to sweep out at least a surface. We use
this fact to study a possible zero of a quartic intersection
form. Such a zero would force the surfaces from nearby walls to
have small normalized degree against certain auxiliary divisors.
A mixed intersection on the blowup of the diagonal then controls
their limiting self-intersection (Section~\ref{ranksec}).

When a second Chern number vanishes, we apply Jinnouchi's
criterion \cite[Definition~4.7 and Theorem~4.9(1)]{Jin} to a stable
vector bundle on a resolved hyperplane section
(Proposition~\ref{cp:abelian}). Its first Chern class vanishes,
as does the pairing of its second Chern class with the big and
nef polarization. The conclusion is projective flatness on the
ample locus of that polarization.

\subsection{Sketch of the proof}\label{nav:sketch}
A counterexample would yield $D\in C\setminus C^+$ whose orbit
attains a positive minimum height. We rule out $D$ by comparing
its numerical dimension $v=\nu(D)$ with the dimension $s=n(D)$
of the base of its nef reduction.

\hypersetup{bookmarksdepth=3}

\subsubsection{Reduction to a strict Calabi--Yau fourfold}
It suffices to treat simply connected fourfolds of holonomy $\SU(4)$.
Numerical semiampleness and \cite[Theorem~2.15]{LOP}
give $C^+=C\cap\Eff(X)$ (see also \cite[Remark~4.5]{Wang}).
Looijenga's criterion \cite{Loo} reduces the problem to covering
$\Amp(X)$ by translates of one rational polyhedral cone in $C^+$.
This \emph{covering property} passes to finite quotients. On a
Beauville--Bogomolov cover, the abelian and symplectic cases and
the threefold hypothesis leave only the stated case
(Corollary~\ref{ds:bb}). Here $K_X\sim0$, $h^1(\OO_X)=h^{2,0}(X)=0$
and, by \cite[Theorem~1.2]{NbLT}, $c_2(X)A_X^2>0$ for $A_X$ very ample.

\subsubsection{A class of minimum height outside the rational hull}
If the covering property fails, Proposition~\ref{height} gives
\[
 D\in C\setminus C^+,\qquad
 h(D)=\min_{\gamma\in\Gamma}h(\gamma D)=1,\qquad h(x)=A_X^3x.
\]
Every ample orbit has a height minimizer. For $0\ne B\in C^+$,
numerical semiampleness gives a contraction whose geometric
generic fiber has dimension at most three. The cone conjecture
on this fiber and finiteness of marked chambers give a covering
modulo the span of the minimal face of $B$ in $C^+$
(Corollary~\ref{cv:fourfold}).
Dickson's lemma then puts all minimizers near $B$ in one rational
polyhedral subcone of $C^+$. If all minimizers lay in $C^+$,
compactness on $h=1$ would give the covering property.
Writing $\mathcal F_P$ for the minimal nef face of $P$, we also obtain
\[
 \mathcal F_D\cap C^+=\{0\},\qquad
 D+tN\in C^+\quad(0\ne N\in C^+,\ t>0).
\]

\subsubsection{Numerical dimension and nef reduction}\label{nav:reduction}
Only the six pairs $1\le v<s\le4$ remain. Indeed,
$v=\max\{j:D^jA_X^{4-j}>0\}\le s$. If $v=s$, the class on the
base is big, so pullback and pushforward give $D\in C^+$
(Corollary~\ref{nb:equal}), a contradiction.

\smallskip
\noindent For $v<s$, we repeatedly use the following two criteria.

\emph{Descent.} Suppose $D=f^*\ell$ for a surjection $f:X\to Z$
with connected fibers. Assume $Z$ is projective klt with
$K_Z\sim_\Q0$ and the covering property. A finite-index subgroup
of $\Aut(Z)$ lifts to $X$, so height minimality gives $D\in C^+$
(Theorem~\ref{ds:lift} and Corollary~\ref{ds:height}).

\emph{Covering families.} For $P$ nef with $r=\nu(P)\in\{2,3\}$
and $n(P)>r$, a covering family of proper subvarieties with
general member $F$ satisfying $\dim F-\nu(P|_F)\ge4-r$ forces a
nonzero rational class in $\mathcal F_P$ (Theorem~\ref{fb:family}).
The proof turns a minimal such family into a fibration and applies
the cone conjecture on its generic fiber.

\subsubsection{Square-zero classes: \texorpdfstring{$(1,2)$, $(1,3)$ and $(1,4)$}{(1,2), (1,3) and (1,4)}}
\label{nav:one}
Theorem~\ref{sq:base} realizes $D$ as the pullback of a strictly
nef class on an $s$-dimensional base $U$ satisfying the descent
criterion. The construction works for any irrational nef ray of
numerical dimension one on $X$.

We first contract the $D$-trivial primes. For $s<4$, transverse
jet estimates and holonomy make the foliation of the nef reduction
parallel on the smooth locus of the new model. By Druel's theorem
\cite[Theorem~8.1]{DruFol}, on a quasi-\'etale product cover the
class comes from an $s$-dimensional factor (Lemma~\ref{sq:split}).
For $s=3$ the threefold argument below shows that this factor is
abelian. Galois descent gives $U$.

For $s=4$ a comparison of jet estimates with the lower Chern
bound forces the contracted model $U$ to admit a quasi-\'etale
abelian cover (Theorems~\ref{lower} and~\ref{sq:flat}).
The absence of trivial primes on the surface factor and translation
on the abelian covers give strict nefness in the respective cases.
Thus the map to $U$ is regular on $X$.

\subsubsection{The threefold base: \texorpdfstring{$(2,3)$}{(2,3)}}
\label{nav:base}
Here $D$ descends to a quasi-\'etale quotient of an abelian
threefold (Theorem~\ref{nb:three}). Write $p^*D=q^*L$ on a
resolved nef reduction. The canonical bundle formula, transverse
jets and an $L$-trivial minimal model program give a $\Q$-factorial
klt pair $(T,\Delta)$ with $K_T+\Delta\sim_\Q0$ and $L^2\Delta=0$.
Theorem~\ref{fb:family} excludes moving systems of zero
$D^2A_X$-degree on $X$. By projection and numerical semiampleness,
$L^2N>0$ for every nonzero rational nef class $N$ on $T$.

Using Li's theorem for $(T,\Delta)$, we move ample approximations
of $L$ into one rational polyhedral cone and construct a contraction
sending the boundary components to points. An invariant Chern
pairing vanishes on the pullback of an ample class, giving the
abelian cover and strict nefness (Proposition~\ref{sq:threefold}).

\subsubsection{The second Chern number: \texorpdfstring{$(3,4)$}{(3,4)}}
\label{nav:chern}
For $s=4$ we exclude every class $B$ of numerical dimension three
with $B-cD$ nef for some $c>0$ (Proposition~\ref{fin:three}).
Taking $B=D$ settles $(3,4)$; the stronger assertion will rule out
a perturbation in $(2,4)$. Such a $B$ would satisfy $n(B)=4$,
$\mathcal F_B\cap C^+=\{0\}$ (Lemma~\ref{fin:dominate}) and
$c_2(X)B^2\ge0$.

If $c_2(X)B^2>0$, Riemann--Roch, lattice estimates and jet
separation bound the Seshadri constants of $qB+q^{-1}A_X$ at
very general points as $q\to\infty$. Using \cite[Theorem~3.1]{EKL}
and chains of curves we obtain a covering family of surfaces
$W$ with $B^2W=0$ (Proposition~\ref{defect}).

If $c_2(X)B^2=0$, Theorem~\ref{ze:pencil} gives a pencil of zero
$B^3$-degree or a birational morphism $f:X\to Y$ with $B=f^*L$
and a quasi-\'etale abelian cover of $Y$. The proof contracts
primes of zero cubic degree and compares Chern estimates for
integral classes with a lattice bound obtained by rational
projection (Lemma~\ref{ze:lattice}).

Both the surfaces and the moving part of the pencil force a
nonzero rational class in $\mathcal F_B$ by Theorem~\ref{fb:family}.
In the quotient case every contracted curve is $D$-trivial since
$B-cD$ is nef. Thus $D$ also descends and
Corollary~\ref{ds:height} puts $D$ in $C^+$.

\headingroom{14}
\subsubsection{Preserving the nef class: \texorpdfstring{$(2,4)$}{(2,4)}}
\label{nav:contraction}
We first contract precisely the primes $E$ with $D^2A_XE=0$ by
$D$-trivial steps (Theorem~\ref{ct:contraction}). The absence of
moving systems of zero degree makes these primes finite in number.
We run a minimal model program for a small multiple of their sum.
If the program stopped prematurely, the intersection forms would
give an irrational square-zero ray in $\mathcal F_D$.
Theorem~\ref{sq:base} and numerical semiampleness would then
force either $n(D)<4$ or infinitely many primes of zero degree.

Thus we reach a model $Y$ with $p^*D=q^*L$ on a common resolution
$X\xleftarrow{p}W\xrightarrow{q}Y$ and $L^2AF>0$ for every prime
$F$ on $Y$, where $A$ is very ample. Leading symbols of jets and
comparison along the birational steps give
$c_2(X)D^2=\widehat c_2(Y)L^2=0$. The analysis of product covers
and nef faces in Proposition~\ref{pr:face} gives
\[
 \mathcal F_D=\R_{\ge0}D,\qquad
 \overline{\Eff}(Y)\cap\ker(L^2A)=\R_{\ge0}L.
\]

\subsubsection{The quartic and the height contradiction: \texorpdfstring{$(2,4)$}{(2,4)}}
\label{nav:height}
To force $\inf_{\gamma\in\Gamma}h(\gamma D)=0$ we seek ample
classes $H_i$ and big integral Cartier divisors $B_i$ on $X$ with
\[
 H_i^4=1,\qquad H_i-a_iD\ \text{nef},\qquad
 a_i\longrightarrow\infty,\qquad H_i^3B_i=O(1).
\]
Classes of bounded degree could all be supported on exceptional
divisors. We rule this out using the quartic on $Y$.
Put $R(x,y)=L^2xy$, $K=\ker R$, and let $S$ be the smallest real
subspace defined over $\Q$ containing $L$.

First, the image of $S$ modulo $K$ contains a plane of signature
$(1,1)$. Chern and lattice estimates leave a null line as the
only alternative (Proposition~\ref{lr:transverse}). In that case
Theorem~\ref{fc:direction} would give a nef perturbation of
numerical dimension three whose lift $B$ to $X$ has $B-D/2$ nef,
contrary to Proposition~\ref{fin:three}.

Second, $x^4>0$ for $x\in(K\cap S)\setminus\R L$
(Proposition~\ref{strict}). For $\rk R\ge3$ we study
surfaces swept out by rational curves on nearby contraction walls.
An intersection estimate on the blowup of the diagonal and the
middle Hodge index theorem exclude equality (Theorem~\ref{rank}).
In rank two, Schmidt's subspace theorem and a local calculation
with the quartic would turn a nontrivial zero into the same
forbidden perturbation.

Put $P_t=tL+t^{-1}A$. If the desired sequence did not exist,
strict positivity and a rescaling of the divisor lattice would
give scales $t_i\to\infty$ at which the integral pseudoeffective
classes of bounded $P_{t_i}$-degree lie in the cone generated by
primes $E_{i1},\ldots,E_{im}$ with $P_{t_i}^3E_{ij}\to0$
(Lemma~\ref{low}).

We vary $A$ along a lift of a suitable null direction in the
plane above and normalize the polarizations to volume one.
Contracting the $E_{ij}$ leads to a uniform Seshadri bound
(Corollary~\ref{uniform}). By \eqref{ag:threshold}, jet
determinants bound the pseudoeffective threshold of $E_{i1}$
away from zero independently of the parameter. Yet mixed
intersections and Hodge norms give a limiting upper bound that
tends to zero as the parameter grows, by \eqref{bound}.

This proves the existence of $H_i,B_i$ (Theorem~\ref{main}).
By compactness modulo automorphisms (Proposition~\ref{compact}),
we can choose $\gamma_i\in\Gamma$ with $\gamma_i H_i$ bounded.
Hence
\[
 1\le h(\gamma_iD)\le a_i^{-1}h(\gamma_iH_i)\longrightarrow0.
\]
This contradiction excludes $(2,4)$ (Proposition~\ref{fin:two}).
Section~\ref{fin:section} assembles the cases to prove
Theorem~\ref{fin:main}.
\hypersetup{bookmarksdepth=2}

\subsection{Disclosure of AI use}

This work is mostly done independently by AI. The main contribution of the author is to stop AI when it goes into extremely hard computation of examples.

After the first draft of the manuscript, AI did several rounds of independent checks, and then did some simplifications of the proof and added some suitable citations.
The proof has not been formally verified.


\subsection{Acknowledgements}

I am deeply grateful to my advisor, Caucher Birkar, for his constant support and guidance.

I thank Jihao Liu for sharing recent developments of AI-assisted results.

\paperpart{Preliminaries}{Preliminaries}\label{part:pre}

We first reduce the cone problem to the study of a nef class
minimizing a height. Sections~\ref{cv:local}--\ref{pre:lift}
establish the covering and descent results used in that reduction.
Sections~\ref{fc:prelim}--\ref{fb:section} concern intersections,
nef faces and families of subvarieties.
Sections~\ref{pre:norm}--\ref{lowersec} give the tensor and jet
estimates. We end with the nef reduction and the diagonal case.

\section{Orbit minima and projected coverings}\label{pre:height}

\begin{proposition}\label{height}
Let $C$ be a full pointed closed cone in a finite-dimensional lattice
space, $\Gamma$ a group of integral automorphisms of $C$, and
$h$ a strictly positive integral height. Put
$R_h=\{x\in C:h(x)\le h(gx)\text{ for all }g\in\Gamma\}$.
For each nonzero $B\in C^+$ let $U$ be the span of its minimal
face in $C^+$ and $q$ the quotient by $U$. Suppose there is a
rational polyhedral $\Pi_B\subset C^+$ such that
\[
 q(C^\circ)\subset \Gamma_U q(\Pi_B),\qquad
 \Gamma_U=\{g\in\Gamma:g|_U=1\}.
\]
Then either $\Gamma$ has a rational polyhedral fundamental domain
on $C^+$ or there is $D\in R_h\setminus C^+$ with $h(D)=1$.
For any such $D$, its minimal face in $C$ meets $C^+$ only at
zero and $D+sB\in C^+$ for every nonzero $B\in C^+$ and $s>0$.
\end{proposition}
\begin{proof}
Call a nonzero $x\in C$ \emph{reduced} for $h$ if $x\in R_h$.
Every interior point has a height-minimal translate. Indeed bounding
$h(gx)$ bounds $g(x\pm\delta e_j)$ by positivity and hence bounds
the integral matrix $g$, for a basis $e_j$ and small $\delta>0$.
In particular $R_h$ has interior relative to $C^\circ$ (use Baire),
and is the closure of its intersection with $C^\circ$ by convexity.

Let $L_j$ be integral generators of $\Pi_B$. For a reduced interior
point write $x=u+\sum_{j\in I}a_jgL_j$ with $u\in U$, $a_j>0$
and $g\in\Gamma_U$, dropping zero projections. Comparing with
$kg^{-1}x$ for $k\in\Gamma_U$ shows that $(h(gL_j))_{j\in I}$
is coordinatewise minimal among the corresponding tuples. Dickson's
lemma gives finitely many possibilities, and a bounded-height
lattice slice in $C$ is finite. Thus $q(R_h)\subset q(\Sigma_B)$
for a fixed rational polyhedral $\Sigma_B\subset C^+$, by closedness
of a finitely generated cone. Since $C^+\cap U$ is the given face,
$q(C^+)$ is pointed. On the finitely many nonzero projected
generators a linear form can be chosen at least one. Consequently
as $x\to B$ in $R_h$ the sum of coefficients of these generators
tends to zero. The remainder lies near $B$ in $U$, where a small
simplex in the face, expanded into rational generators, controls it.
This proves local containment in a rational polyhedral subcone.

If $R_h\subset C^+$, compactness on $h=1$ gives a finite cover
by these cones. Their convex conical hull has translates covering
$C^\circ$, so the fundamental-domain criterion of \cite[Proposition--Definition~4.1 and Application~4.14]{Loo}
applies. Otherwise normalize a point of the difference.
If $B\ne0$ lies in its closed-cone face $F$ and in $C^+$, write
$D=u+W$ with $u\in U$, $W\in\Sigma_B$. Then $U$ is contained in
$\langle F\cap C^+\rangle$ and $W\in C\cap\langle F\rangle=F$.
The latter span $\langle F\cap C^+\rangle$ is rational and contains
$D$ in the relative interior of its intersection with $F$.
A rational simplex around $D$ contradicts the choice of $D$.

For arbitrary $B$ write $D=u+W$ by the same projection and choose $\lambda$ sufficiently large that
$u+\lambda B$ lies in the relative interior of the $C^+$-face of
$B$. Then $E=D+\lambda B=(u+\lambda B)+W$ is in $C^+$.
Its minimal face in $C^+$ contains $W$ and the entire face of $B$.
Thus $D+sB$ lies in its rational span $U_E$ for every $s>0$.
In $C$ the classes $D+sB$ and $E$ dominate positive multiples
of each other. The former therefore belongs to the relative
interior of $C\cap U_E$, since $E$ does. Rational approximation
in this subspace proves the last assertion.
\end{proof}

\begin{lemma}\label{height:shrink}
Let $C$ be a closed pointed convex cone in a finite-dimensional
real vector space with a lattice, and let $\Gamma$ be a group of
linear automorphisms preserving both the cone and the lattice. Suppose that the minimal face of $L\in C$
contains no nonzero rational point. If $x_i\in C$ tend to $L$ and
\[
          g_ix_i=\sum_{j=1}^m b_{ij}Q_j,\qquad
          g_i\in\Gamma,\qquad b_{ij}\ge0
\]
for fixed nonzero rational $Q_j\in C$, then all $b_{ij}$ tend to
zero. If also $x_i-L\in C$, then $g_iL\to0$.
\end{lemma}
\begin{proof}
If $b_{ij}\ge c>0$ along a subsequence for some $j$, then
$c g_i^{-1}Q_j$ and $x_i-c g_i^{-1}Q_j$ both belong to $C$.
They are bounded since their sum is bounded and $C$ is pointed
and closed. Indeed, normalization of an unbounded summand would
give opposite nonzero vectors in $C$. Clearing a fixed denominator
and passing to a subsequence gives $g_i^{-1}Q_j=Q$ independent of
$i$. Then $L-cQ\in C$, contrary to the face hypothesis.
For the last assertion apply the same boundedness argument to
$g_iL$ and $g_i(x_i-L)$, whose sum tends to zero. Every limit of
either summand is zero by pointedness.
\end{proof}

\subsection{Dominating classes when the nef dimension is maximal}
We write $B\ge_{\rm nef}D$ if $B-D$ is nef.
The following observation applies to the selected class and to
nef classes dominating it, including the perturbations used in
numerical dimension two.

\begin{lemma}\label{fin:dominate}
Let $X$ be a smooth fourfold with $K_X\equiv0$ on which the
projected coverings of Proposition~\ref{height} hold. Let
$D\in R_h\setminus C^+$ with $n(D)=4$. Then
\[
       D+sN\text{ is big}\qquad(0\ne N\in C^+,\ s>0).
\]
Consequently every nonbig nef $B\ge_{\rm nef} cD$, $c>0$, has
$n(B)=4$ and $\mathcal F_B\cap C^+=\{0\}$.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{height} to $D/h(D)$ and rescale. This puts $D+sN$ in $C^+$. Choose a finite
expression with positive coefficients in nonzero rational nef classes.
Each class has a semiample numerical representative by
\cite[Corollary~1.2]{NSA}. After passing to free multiples and
taking the product of the maps, the sum is the pullback of an
ample real class on the image. If the sum were nonbig, a general
fiber would have positive dimension. Any curve in this fiber through
a very general point has degree zero for the sum and hence for $D$.
This contradicts $n(D)=4$. The same curve test gives $n(B)=4$.
If $0\ne N\in\mathcal F_B\cap C^+$, then
$2B\ge_{\rm nef}cD+\eps N$ for some $\eps>0$, so $B$ is big.
\end{proof}

\section{Finiteness on a fixed cone of divisor classes}\label{cv:local}

Let $X$ be smooth and projective over $\C$, of dimension $n>0$, with
$K_X\equiv0$. By a marking we mean a birational map from $X$ to a
smooth projective $Y$ with $K_Y\equiv0$ which is an isomorphism in
codimension one. We use strict transform to identify the spaces of
numerical divisor classes, the lattices of integral classes and the
closed pseudoeffective cones. Indeed, let $p:Z\to X$ and $q:Z\to Y$
resolve the marking. For a numerically trivial divisor $D$ on $X$ the
difference $p^*D-q^*D_Y$ is $q$-exceptional and numerically trivial
over $Y$. Applying the negativity lemma \cite[Lemma~3.39(1)]{KM98} with both signs gives zero.
This also shows that $D_Y$ is numerically trivial. Applying the same
argument to canonical divisors obtained from one rational top form
shows that all log discrepancies agree. We write $V$ for the common
space and $\Lambda$ for its Cartier lattice.

\begin{theorem}\label{cv:chambers}
Let $\Pi\subset V$ be a rational polyhedral cone consisting of
pseudoeffective classes. As the marking varies, the cones
$\Pi\cap\Nef(Y)$ form a finite set of rational polyhedral cones. If
$\Pi$ has full dimension, only finitely many distinct marked ample
cones meet $\Pi$.
\end{theorem}

We will prove the theorem by extending segments near a limit point.
The uniformity required for this step concerns divisorial valuations
on a single variety. Positivity estimates involving auxiliary ample
divisors can then be made on one model at a time.

\subsection{Uniform continuity of normalized orders}
For a prime divisorial valuation $v$ of the common function field
write $A_X(v)$ for its log discrepancy. For a big rational class $D$
put $\sigma_v(D)=v(\|D\|)$, the asymptotic order of its complete
linear series. We use numerical invariance and the continuous
extension to the real big cone of Ein, Lazarsfeld, Musta\c t\u a,
Nakamaye and Popa \cite[Theorem~A]{ELMNP}. On the closed
pseudoeffective cone we use the limiting order of \cite[Chapter~III, \S1]{Nak} and set
\[
 \sigma_v(D)=\lim_{\eps\downarrow0}\sigma_v(D+\eps H),
 \qquad \mathbf b_X(D)_v=\frac{\sigma_v(D)}{A_X(v)},
\]
where $H$ is very ample. The order is subadditive and homogeneous on
the big cone by multiplication of sections. It vanishes on ample
classes, so the limit is monotone and independent of $H$ by comparing
two ample classes with positive multiples of each other. The same
subadditivity and homogeneity hold at the boundary, and $\mathbf b_X$ vanishes
on nef classes. Write $\|\,\cdot\,\|_\infty$ for the supremum over
all $v$, including divisors on higher models.

\begin{lemma}\label{cv:continuous}
On any rational polyhedral cone $\Pi\subset\overline{\Eff}(X)$ the map $\mathbf b_X$ takes
values in the space of bounded functions and is continuous in its
supremum norm.
\end{lemma}

\begin{proof}
For the uniform estimate along an ample ray we follow Liu
\cite[Lemma~20.4, Step~2, in particular (20.8)]{Liu}.
We then pass to the relative interior of each face.
For a rational big divisor $B$ the asymptotic multiplier ideal satisfies
\begin{equation}\label{cv:orders}
 \sigma_v(B)-A_X(v)\ \le\
 v\bigl(\mathcal J(\|B\|)\bigr)\ \le\ \sigma_v(B).
\end{equation}
Indeed, choose $r>0$ with $rB$ Cartier and $|rB|\ne\varnothing$ and apply \cite[Lemma~2.6, Definition~2.9 and Proposition~2.13]{JM} to the graded sequence of base ideals of $|krB|$ at parameter $1/r$. The asymptotic order of the sequence is $r\sigma_v(B)$, and the multiplier ideal at that parameter is $\mathcal J(\|B\|)$.

Fix a pseudoeffective rational divisor $D$ and a positive integer $m$.
As rational $t$ decreases to zero the ideals
$\mathcal J(\|mD+tH\|)$ decrease, by multiplying the systems for the
smaller parameter by a free system. They stabilize by Lehmann
\cite[Theorem~4.2]{LehIdeals}, since the classes $mD+tH$ for
$0<t<1$ form a bounded set of big classes.
Applying \eqref{cv:orders} with the same stabilized ideal and taking
the limit at the smaller parameter gives, for all $v$ simultaneously,
\[
 0\le \mathbf b_X(D)_v-\mathbf b_X\bigl(D+(t/m)H\bigr)_v\le 1/m
\]
for sufficiently small positive $t$. Monotonicity extends the bound
to real parameters in a possibly smaller interval. The orders of
the fixed nonzero ideal divided by $A_X(v)$ are bounded by the
reciprocal of its log canonical threshold, with bound zero for the
unit ideal. This proves boundedness at rational points and convergence
in norm along the ample direction at such points.

On bounded subsets of $\Pi$ the functions $\mathbf b_X$ are uniformly bounded.
Indeed, take nonzero rational generators and use subadditivity. Their
coefficients are bounded by applying a strictly positive functional
on the pointed cone $\Pi$. In the relative interior of any face, all
the functions $y\mapsto \mathbf b_X(y)_v$ and
$y\mapsto \mathbf b_X(y+\eps H)_v$, $\eps>0$, have a common local Lipschitz
bound. On a relative ball they are convex and lie between zero and
one common bound, so the one-dimensional slope estimate on chords
applies on the concentric ball of half the radius. Approximation by
rational points of that face therefore gives
\[
 \lim_{\eps\downarrow0}\|\mathbf b_X(s+\eps H)-\mathbf b_X(s)\|_\infty=0
 \qquad(s\in\Pi).
\]
Now let $x_i\to s$ in $\Pi$. For each fixed $\eps>0$ the class
$s+\eps H-x_i$ is eventually ample, whence
$\mathbf b_X(x_i)\ge \mathbf b_X(s+\eps H)$ coordinatewise. For an upper bound,
omit terms $x_i=s$ and set
$\delta_i=c|x_i-s|$ for a sufficiently large fixed $c$. Then
$z_i=s+(x_i-s)/\delta_i$ is bounded and lies in $\Pi$. Indeed the
defining inequalities vanishing at $s$ hold along the entire ray from
$s$ through $x_i$, and the remaining finitely many hold in a fixed
ball about $s$. Subadditivity applied to
$x_i=(1-\delta_i)s+\delta_i z_i$ gives the required upper bound.
Together the bounds give norm continuity.
\end{proof}

\subsection{Nefness of integral classes}
\begin{lemma}\label{cv:klt}
Let $B$ be a pseudoeffective real class on a marked model $Y$ and
let $a>0$ satisfy $a\|\mathbf b_Y(B)\|_\infty<1$. For every ample real class
$H'$ and every $\eps>0$, the class $aB+\eps H'$ has an effective
real representative $\Delta$ with $(Y,\Delta)$ klt. In particular,
if $B\in\Lambda$ and $\|\mathbf b_Y(B)\|_\infty<1/(2n)$, then $B$ is nef.
\end{lemma}

\begin{proof}
Choose a rational class $B'$ with both $B'-aB$ and
$aB+\eps H'-B'$ ample. Then $B'$ is big and
$\|\mathbf b_Y(B')\|_\infty<1$. Fix a rational divisor representing $B'$
and put $E=K_Y+(n+1)H_0$ with $H_0$ very ample. For sufficiently
divisible $m$ the sheaf
\[
 \mathcal J(\|mB'\|)\otimes\OO_Y(mB'+E)
\]
is globally generated by \cite[Theorem~1.8(iii)]{DEL},
applied on the smooth projective variety $Y$ to the big line
bundle $mB'$ and the very ample divisor $H_0$. Thus the base
ideal of the complete system $|mB'+E|$
contains this multiplier ideal. By \eqref{cv:orders} its order at
each $v$ is bounded above by $m\sigma_v(B')<mA_Y(v)$. On a log
resolution of the base ideal the fixed part divided by $m$ therefore
satisfies the strict discrepancy inequalities. A general member of
the free part meets the resolved divisors transversally, and its
coefficient $1/m$ is less than one. This gives a klt representative
of $B'+E/m$. For large $m$ the difference from the desired class is
ample. Express the difference as a positive combination of rational
ample classes and use general members of sufficiently high multiples
on the same resolution to retain the klt property.

For the last assertion choose $a>2n$ still satisfying the strict norm
inequality, then take $0<a_0<a-2n$. If $B$ is not nef,
$a_0B+\eps H'$ is negative on some extremal ray for small $\eps>0$,
by minimizing on a compact base of the closed cone of curves.
The same ray is negative for $K_Y+\Delta\equiv aB+\eps H'$.
By the length bound for negative extremal rays
\cite[Theorem~18.2]{FujMMP} it contains the class of an integral rational curve $R$
with $-(aB+\eps H')R\le 2n$. Since $BR\le-1$, we obtain
\[
 2n\ge -(aB+\eps H')R>-(a-a_0)BR\ge a-a_0>2n .\qedhere
\]
\end{proof}

\subsection{Varying the marking}
For a marking resolved by $p,q$ as above the map
\[
 \ell_{Y,v}(D)=\frac{v(p^*D-q^*D_Y)}{A_X(v)}
\]
is a well-defined linear functional, by the negativity argument at
the beginning of the section. The value on a higher model is computed
by pullback. Write $\ell_Y$ for the collection of these functionals.
For every pseudoeffective class we have
\begin{equation}\label{cv:compare}
 \mathbf b_Y(D)=\mathbf b_X(D)-\ell_Y(D)\ge0 .
\end{equation}
For big rational divisors this follows by identifying the rational
functions giving sections of corresponding multiples. The pullbacks
of the two effective divisors associated to the same section differ
by a fixed divisor. Continuity gives the real big case. For the
boundary it suffices to observe that approaching along any big
direction $B$ gives the defining limit. In fact choose $c,C>0$ with
$B-cH$ big and $CH-B$ ample. Then
\[
 \sigma_v(D+C\eps H)\le\sigma_v(D+\eps B)
 \le \sigma_v(D+c\eps H)+\eps\sigma_v(B-cH).
\]
One may therefore use a common big direction on the two models.

\begin{proof}[Proof of Theorem~\ref{cv:chambers}]
Suppose $x_i\in\Pi\cap\Nef(Y_i)$ and $x_i\to s\ne0$.
For fixed $k>1$ the classes $z_{ki}=kx_i-(k-1)s$ eventually lie in
$\Pi$, by its finitely many defining inequalities. Since
$\mathbf b_{Y_i}(x_i)=0$, equation \eqref{cv:compare} gives
\[
 \mathbf b_{Y_i}(z_{ki})+(k-1)\mathbf b_{Y_i}(s)
 = \mathbf b_X(z_{ki})-k \mathbf b_X(x_i)+(k-1)\mathbf b_X(s).
\]
The right side tends to zero in norm by Lemma~\ref{cv:continuous}.
Both terms on the left are nonnegative, so
\begin{equation}\label{cv:vanish}
 \|\mathbf b_{Y_i}(s)\|_\infty+\|\mathbf b_{Y_i}(z_{ki})\|_\infty\longrightarrow0 .
\end{equation}

Let $F$ be the smallest face of $\Pi$ containing $s$, and let $U$ be
its span. Choose a closed relative ball of radius $r>0$ about $s$
in $U$ contained in $F$. On this ball $\mathbf b_X$ is bounded. Also
$\ell_{Y_i}(s)=\mathbf b_X(s)-\mathbf b_{Y_i}(s)$ is uniformly bounded. Since
$\ell_{Y_i}(s\pm e)\le \mathbf b_X(s\pm e)$, adding the two values of the
linear map shows that each has a uniform lower bound. Thus
$\mathbf b_{Y_i}$ has a common upper bound $C_0$ on the ball for all large
$i$. For $e\in U$ with $|e|<r$ and $t\ge1$ this implies
\begin{equation}\label{cv:estimate}
 \|\mathbf b_{Y_i}(ts+e)\|_\infty
 \le t\|\mathbf b_{Y_i}(s)\|_\infty+C_0|e|/r.
\end{equation}
Indeed, for $e\ne0$ write $ts+e$ as the sum of $(t-|e|/r)s$ and
$(|e|/r)(s+r e/|e|)$.

For any $\eta>0$ there are finitely many nonzero $D_j\in F\cap\Lambda$
and real numbers $t_j\ge1$, $a_j>0$ such that
\begin{equation}\label{cv:lattice}
 |D_j-t_js|<\eta,\qquad s=\sum_j a_jD_j .
\end{equation}
To see this, take the smallest rational subspace $U_0$ containing
$s$. It lies in $U$, which is rational. Every positive tail of the
line $\R s$ is dense modulo $\Lambda\cap U_0$ in the corresponding
torus by Kronecker's theorem. Indeed, no nonzero integral character
vanishes on the line, and a positive tail has the same closure by
recurrence. In the open $\eta$-ball in $U_0$ choose a simplex about
zero with zero in its interior. Approximate its vertices by vectors
$D_j-t_js$ with $t_j$ arbitrarily large and $D_j\in\Lambda\cap U_0$,
keeping zero in the interior. Then $D_j/t_j$ lies in the chosen
relative ball about $s$. Taking positive barycentric coordinates of
zero and dividing by the corresponding weighted average of the $t_j$
gives \eqref{cv:lattice}.

Fix $\eta<r$ with $C_0\eta/r<1/(4n)$ and fix one such expression.
By \eqref{cv:vanish} and \eqref{cv:estimate} all its $D_j$ have
$\|\mathbf b_{Y_i}(D_j)\|_\infty<1/(2n)$ for all sufficiently large $i$.
Lemma~\ref{cv:klt} gives nefness on these models. In particular $s$
is nef there, and every integral curve $R$ on any such $Y_i$ satisfies
\[
 sR=0\qquad\text{or}\qquad sR\ge c:=\min_j a_j>0 ,
\]
since the same $D_j$ are integral Cartier classes on each model.

Now put $G_i=2x_i-s$ and $B_i=3x_i-2s=(3G_i-s)/2$. Fix $a>4n/c$.
By \eqref{cv:vanish} we may assume $a\|\mathbf b_{Y_i}(B_i)\|_\infty<1$.
If $G_i$ is negative on an extremal ray, then $s$ is positive there
since $x_i$ is nef. Choose an ample class $H_i$ and $\eps_i>0$ so
small that $(3a/2)G_i+\eps_iH_i$ is still negative on this ray.
Apply Lemma~\ref{cv:klt} to $aB_i+\eps_iH_i$ and use the length
bound on the same ray. The resulting integral rational curve $R$
satisfies
\[
 2n\ge-(aB_i+\eps_iH_i)R>(a/2)sR\ge ac/2>2n .
\]
Thus $s$ and $2x_i-s$ both lie in $\Pi\cap\Nef(Y_i)$ for all large $i$.

Cut $\Pi\ne\{0\}$ by a rational linear functional strictly positive
away from zero, at value one, obtaining a compact polytope $P$.
If the union of the extreme points of $P\cap\Nef(Y)$ were infinite,
choose pairwise distinct such points $x_i$ converging to $s\in P$.
Eventually $x_i$ is the midpoint of the two distinct points $s$ and
$2x_i-s$ of its own intersection, a contradiction. For any one
extreme point $s$, use the constant sequence on its marked model.
Equation \eqref{cv:lattice} expresses $s$ as a positive combination
of integral classes of the same intersection cone. Extremality
forces all their directions to agree with $s$, proving rationality.
Each compact convex intersection is the convex hull of its extreme
points, and there are only finitely many subsets of the common finite
set. This includes empty slices. The case $\Pi=\{0\}$ is immediate.

When $\Pi$ has full dimension a marked ample cone meeting it also
meets its interior, by openness. The interior of the intersection of
the closed cones is the intersection of the interiors. Two marked
ample cones having a common point coincide. Indeed, their open
intersection contains a rational ample class. A corresponding
multiple is represented by an ample divisor on each model, with
identical section rings under strict transform. Taking Proj identifies
the models by the given birational map. The finiteness of the
intersections therefore gives the last assertion.
\end{proof}

\section{Descent and projection along a rational nef face}\label{cv:global}

Here we pass from a cone on the geometric generic fiber to a cone
on the original variety. The passage has two steps. Galois descent
controls numerical classes, while the connected automorphism group
controls the difference between line bundles with the same numerical
class. We write the action of an automorphism $g$ on divisor classes
as $(g^{-1})^*$, and use $g^*$ explicitly when calculating a pullback.

For the use of connected automorphisms to account for numerically
trivial line bundles on a generic fiber, compare Z.~Li
\cite[Theorems~4.5 and~4.9]{ZLiII} and Z.~Li and Z.~Zheng
\cite[Theorem~4.6 and Remark~4.7]{LZIII}. In Lemma~\ref{cv:lift}
we keep track of the image of $\operatorname{Pic}^0(X)$ on the
generic fiber.

\subsection{Connected automorphisms}

Let $K$ be a finitely generated extension of $\C$ and let $S/K$ be
smooth, projective and geometrically integral with $K_S\equiv0$.
Set $\bar S=S_{\bar K}$,
$A=\Aut^0_{S/K}$ and $P=\operatorname{Pic}^0_{S/K}$. For a finite
extension $F/K$, denote by $P_{\rm act}(F)$ the subgroup of $P(F)$
represented by actual line bundles on $S_F$. This distinction allows
$S$ to have no $K$-rational point.

\begin{lemma}\label{cv:connected}
The group $A$ is an abelian variety. For a line bundle $L$ on $S$
the map
\[
 \phi_L:A\longrightarrow P,\qquad a\longmapsto a^*L-L
\]
is a homomorphism depending only on the numerical class of $L$.
It is an isogeny if $L$ is ample. For an ample line bundle $M$ and
an ample real class $x$ the element
$\phi_M^{-1}\phi_x$ of $\operatorname{End}_K(A)\otimes_{\Z}\R$ is
invertible, with $\phi_x$ defined by real linear extension.
\end{lemma}

\begin{proof}
For the geometric assertions identify $\bar K$ with $\C$ as abstract
fields. Both have characteristic zero and the same infinite
transcendence degree over $\Q$. This identification need not preserve
the given copy of the constants. By the Beauville--Bogomolov
decomposition \cite{Beauville} and the norm from a finite \'etale
cover, $K_{\bar S}\sim_\Q 0$. Thus Xu's theorem for klt pairs
\cite[Theorem~4.5(1)--(2)]{JXu}, in the form of
\cite[Theorem~4.1]{ZLiII}, shows that $A_{\bar K}$ is an abelian
variety acting on $\operatorname{Alb}(\bar S)$ by translations
through an isogeny. For a geometric point $z$, the composite of
the orbit map $u_z:A_{\bar K}\to\bar S$ with the Albanese map
based at $z$ is therefore an isogeny. Hence $u_z$ is finite onto
its image and $u_z^*:P_{\bar K}\to A^\vee_{\bar K}$ is an isogeny
by duality. Connected
automorphisms act trivially on $P$ by rigidity of homomorphisms of
abelian varieties. This proves the homomorphism assertion for
$\phi_L$. A numerically trivial line bundle has a power in $P$, and
the group of homomorphisms is torsion-free, so $\phi_L$ factors
through numerical equivalence.

The composite $u_z^*\phi_M$ is the polarization homomorphism of
$u_z^*M$, which is ample. This proves the isogeny assertion. For real
$x$, the pullback $u_z^*x$ is a positive combination of rational
ample classes, hence defines a positive definite Hermitian form.
On geometric real first homology the operator
$\phi_M^{-1}\phi_x$ is the relative operator of the forms associated
to $u_z^*M$ and $u_z^*x$. In particular it is invertible there.
The homology representation of the real endomorphism algebra is
faithful, as is seen first on rational homology and then by scalar
extension. Cayley--Hamilton expresses the inverse as a real polynomial
in the operator, proving invertibility in the asserted algebra.
When $A=0$ the assertion on vector spaces is vacuous.
\end{proof}

\begin{lemma}\label{cv:cohomology}
For every finite extension $F/K$ and $d>0$ integral,
$A(F)/dA(F)$ is finite. For every finite group $H$ acting by group
automorphisms on $A(F)$, the group $H^1(H,A(F))$ is finite.
\end{lemma}
\begin{proof}
The extension $F/\C$ is finitely generated and regular. By the Lang--N\'eron theorem \cite[Theorem~7.1]{Conrad}, $A(F)$ modulo the image of the $\C$-points of its $F/\C$-trace is finitely generated. That image is divisible, proving the first assertion.

Write $W=A(F)$ and take $d=|H|$. The cokernel of
$H^1(H,W)\to H^1(H,dW)$ is finite by the exact sequence with kernel
$W[d]$, a finite group. Composing with the map back to $H^1(H,W)$
induced by inclusion gives multiplication by $d$, which is zero.
Thus the map back has finite image. Its cokernel is also finite,
since it injects into $H^1(H,W/dW)$. This proves the lemma.
\end{proof}

\subsection{The numerical cone over the field of definition}

For the finite-conjugacy argument here and in
Proposition~\ref{ds:finite}, compare the proof of
\cite[Proposition~26.10]{Li}. For descent over the field of
definition we will also use Lemma~\ref{cv:cohomology}.

\begin{proposition}\label{cv:descent}
Suppose the translates of a rational polyhedral cone
$\Pi\subset\Nef(\bar S)$ by $\Aut(\bar S)$ cover $\Amp(\bar S)$.
Then there is a rational polyhedral cone $\Pi_K\subset\Nef(S)$
whose translates by $\Aut(S/K)$ cover $\Amp(S)$.
\end{proposition}

\begin{proof}
We may assume $\dim S>0$. Write $V_{\bar S}=N^1(\bar S)_{\R}$ and
let $\Delta$ be the image of $\Aut(\bar S)$ on $V_{\bar S}$. We
use the Siegel property \cite[Theorem~3.8]{Loo} in the following
form. For any lattice group preserving the ample cone, only finitely
many elements carry a given rational polyhedral cone in the nef
cone to one meeting another such cone at an ample point. Indeed,
pass to the relative interiors of the finitely many faces of the
two polyhedral cones. When the intersection point is ample, the
smallest face of the rational hull containing the relevant relative
interior is the whole rational hull. Its pointwise stabilizer in
the linear group is trivial.

The covering hypothesis on $\Pi$ makes $(\Amp(\bar S),\Delta)$ of polyhedral type. Thus $\Delta$ is finitely generated by \cite[Proposition--Definition~4.1 and Corollary~4.15]{Loo}.

Choose a finite Galois extension $F/K$ over which lifts of a finite
set of generators are defined and through which the action on the
geometric numerical lattice factors. The latter is possible by
choosing finitely many line bundles spanning that lattice. Put
$H=\operatorname{Gal}(F/K)$ and $G=\Aut(S_F/F)$. The action of
\[
 (G/A(F))\rtimes H\quad\text{on }V_{\bar S}
\]
has finite kernel. Indeed, the geometric numerical kernel fixes an
ample Cartier class and is finite modulo the identity component
by \cite[Theorem~2.10]{Brion}. Two such $F$-points in the same
geometric component differ
by an element of $A(F)$. The extra group $H$ is finite.

Let $x\in V_{\bar S}^H$ be ample and choose $g\in G$ with $gx\in\Pi$.
Each element $g\sigma g^{-1}$, $\sigma\in H$, of $G\rtimes H$ fixes
this ample point of $\Pi$. The Siegel property for the enlarged
numerical group implies that these elements have only finitely many
possible numerical actions. By the finite kernel just proved, the
labeled homomorphisms
$\sigma\mapsto g\sigma g^{-1}$ therefore have only finitely many
possibilities modulo $A(F)$.

For each possibility fix one actual lift $\rho:H\to G\rtimes H$
among the homomorphisms under consideration. Any other lift differs
from $\rho$ by a one-cocycle in $A(F)$ for the conjugation action
through $\rho$. Two such cocycles differing by a coboundary give
$A(F)$-conjugate lifts. By Lemma~\ref{cv:cohomology} we may choose
finitely many representatives $g_l\in G$ such that for each $g$
as above there is $a\in A(F)$ with
\[
 a g\sigma g^{-1}a^{-1}=g_l\sigma g_l^{-1}
 \quad\text{for all }\sigma\in H.
\]
Thus $g_l^{-1}ag$ descends to $K$. Since $a$ acts trivially on
numerical classes, the descended automorphism takes $x$ into
$g_l^{-1}\Pi\cap V_{\bar S}^H$.

The invariant space is $N^1(S)_{\R}$. Injectivity follows from
numerical equivalence after scalar extension, and for an invariant
rational class one takes a divisor representing it over a finite
Galois extension, sums its conjugates and divides by the degree.
Nefness and ampleness are detected after this field extension. We
can therefore take
\[
 \Pi_K=\sum_l\bigl(g_l^{-1}\Pi\cap V_{\bar S}^H\bigr).\qedhere
\]
\end{proof}

\subsection{Lifting the numerical covering}

Suppose $f:X\to Y$ is a surjective morphism with connected fibers
from a smooth projective complex variety to a normal projective
variety, with generic fiber $S$ over $K=\C(Y)$ as above. Write
$J\subset P_{\rm act}(K)$ for the image of
$\operatorname{Pic}^0(X)(\C)$ under restriction. Here
$\operatorname{Pic}(S)_{\R}$ denotes the tensor product over $\Z$
of the group of actual line bundles with $\R$.

\begin{lemma}\label{cv:lift}
Under the hypotheses of Proposition~\ref{cv:descent}, suppose also
that each rational nef class on $\bar S$ has an effective rational
representative. There are finitely many effective rational divisors
$L'_k$ on $S$ such that for each $L\in\operatorname{Pic}(S)_{\R}$
of ample numerical class, some $g\in\Aut(S/K)$ satisfies
\[
 gL\ \in\ \sum_k\R_{\ge0} L'_k+J\otimes_{\Z}\R
 \quad\text{in }\operatorname{Pic}(S)_{\R}.
\]
\end{lemma}

\begin{proof}
We may assume $\dim S>0$. Choose rational generators $\alpha_j$ of
$\Pi_K$. They admit effective rational representatives $L_j$ over
$K$, by taking Galois averages of geometric representatives. Put
\[
 T=(P_{\rm act}(K)/J)\otimes_{\Z}\R,\qquad
 W=(A(K)/A_{\rm div})\otimes_{\Z}\R ,
\]
where $A_{\rm div}$ is the largest divisible subgroup of $A(K)$.
Restriction $\operatorname{Pic}(X)\to\operatorname{Pic}(S)$ is surjective by taking closures on the regular variety $X$. Hence $P_{\rm act}(K)/J$ embeds into a quotient of $\operatorname{NS}(X)$ and is finitely generated. Thus $T$ is finite-dimensional and $J$, being divisible, is the largest divisible subgroup of $P_{\rm act}(K)$. In particular each $\phi_L$ for an actual line
bundle induces a map $W\to T$.

For $M$ ample, a homomorphism $P\to A$ inverse to $\phi_M$ up to
multiplication by an integer takes $J$ into $A_{\rm div}$. The induced
map $\phi_M:W\to T$ is thus an isomorphism. Every $K$-endomorphism
of $A$ preserves $A_{\rm div}$, so Lemma~\ref{cv:connected} gives
\[
 \phi_x:W\xrightarrow{\ \sim\ }T
 \qquad\text{for every ample real class }x .
\]
Passing to these quotients is what permits arbitrary irregularity
of $X$.

After applying Proposition~\ref{cv:descent} to $L$, denote the moved
line bundle again by $L$ and its numerical class by
$x=\sum_j t_j\alpha_j$, $t_j\ge0$. The difference $L-\sum_jt_jL_j$
belongs to $P_{\rm act}(K)\otimes_{\Z}\R$ since numerical triviality
for a line bundle implies algebraic triviality of some power over
$\bar K$. Choose $a_1,\ldots,a_b\in A(K)$ inducing a basis of $W$.
The image of the difference in $T$ is
$\phi_x(\sum_i r_i a_i)$ for real $r_i$. Pulling $L$ back by
$-\sum_i\lfloor r_i\rfloor a_i$ subtracts the integral parts of these
coefficients, by the definition of $\phi_x$. Write $r_i$ for the
resulting coefficients in $[0,1)$.
For $\epsilon\in\{0,1\}^b$ put
\[
 a_\epsilon=\sum_i\epsilon_i a_i,\qquad
 \lambda_\epsilon=
 \prod_{\epsilon_i=1}r_i\prod_{\epsilon_i=0}(1-r_i).
\]
The $\lambda_\epsilon$ sum to one and their weighted average of
$\epsilon_i$ is $r_i$. By bilinearity of $\phi$, the resulting
bundle is equal modulo $J\otimes_{\Z}\R$ to
\[
  \sum_{\epsilon\in\{0,1\}^b}\lambda_\epsilon
    \sum_j t_j\,a_\epsilon^*L_j .
\]
These finitely many divisors $a_\epsilon^*L_j$ are effective and
independent of $L$. Only the original class $x$ needs to be ample.
\end{proof}

\headingroom{14}
\subsection{Projection of the ample cone}

Write $\Nef^+(X)$ for the cone generated by the rational nef
classes on $X$.

\begin{theorem}\label{cv:projection}
Let $X$ be smooth projective over $\C$ of dimension $n$ with $K_X\equiv0$, and set
$V=N^1(X)_{\R}$, $C=\Nef(X)$ and $C^+=\Nef^+(X)$. Fix
$0\ne B\in C^+$. Write $F$ for its smallest face in $C^+$, $U$ for
the real span of $F$, $q:V\to V/U$ for the projection and
$\Gamma_U$ for the numerical automorphisms induced by $\Aut(X)$
fixing $U$ pointwise. Suppose that rational nef classes on $X$ admit
semiample rational representatives. Then $B$ comes from an ample real
class under a contraction $f:X\to Y$ with $U=f^*N^1(Y)_{\R}$.

Suppose, if the generic fiber is positive-dimensional, that on its
geometric generic fiber a rational polyhedral subcone of the nef
cone has automorphism translates covering the ample cone, and that
rational nef classes admit effective rational representatives. There
is a rational polyhedral cone $\Pi_B\subset C^+$ such that
\begin{equation}\label{cv:cover}
 q(\Amp(X))\subseteq\Gamma_U q(\Pi_B).
\end{equation}
\end{theorem}

\begin{proof}
The face $F$ need not be closed. Every point of it is a nonnegative
combination of integral nef classes in $F$, by the face property.
Since $B$ is in the relative interior of $F$, take a small relative
simplex around $B$ in $F$ and decompose its vertices in this way.
We obtain nonzero integral nef classes $B_i\in F$ with
\[
 \Pi_0=\sum_i\R_{\ge0} B_i,\qquad
 \operatorname{span}\Pi_0=U,\qquad B\in\operatorname{relint}\Pi_0 .
\]
In particular $U$ is rational. Use semiample representatives for the
$B_i$, take the product of their morphisms and then its Stein
factorization $f:X\to Y$. Thus $Y$ is normal and projective, each
$B_i$ is pulled back from a nef rational class on $Y$, and
$\sum_i B_i=f^*H$ for an ample rational class $H$ on $Y$. Here we
use that the induced morphism from $Y$ to the product is finite
onto its image. Since $B$ lies in the relative interior of $\Pi_0$,
it dominates a small positive multiple of $\sum_i B_i$ in $\Pi_0$,
so it too is the pullback of an ample real class.

Conversely, for any rational nef class $D$ on $Y$, the class $mH-D$
is ample for large $m$. Thus $f^*D$ and $f^*(mH-D)$ belong to $C^+$
and their sum belongs to $F$, so $f^*D\in F$. This proves
$U=f^*N^1(Y)_{\R}$. Since $B\ne0$, the base has positive dimension.

The generic fiber $S$ over $K=\C(Y)$ is smooth and geometrically
integral by generic smoothness and Stein factorization. Its canonical
class is numerically trivial. Indeed the canonical bundle of $X$
restricts to that of $S$ up to a one-dimensional factor over $K$,
and degrees on curves of $\bar S$ are computed by spreading out over
a finite cover of an open subset of $Y$ and specializing to closed
fibers. Every $K$-automorphism of $S$ gives a birational
self-map of $X$ over $Y$. Since $X$ is smooth and $K_X$ is nef,
this is an isomorphism in codimension one by
\cite[Theorem~1]{KawFlops}, applied over a point.
Denote by $G$ the resulting group of
pseudo-automorphisms. It fixes $U$ pointwise and acts on $V/U$.

We first obtain finitely many effective rational classes $T_j$ on $X$
such that
\begin{equation}\label{cv:pseudo}
 q(\Amp(X))\subseteq G\left(\sum_j\R_{\ge0}q(T_j)\right).
\end{equation}
Restriction of actual line bundles from $X$ to $S$ is surjective,
with kernel generated by vertical prime divisors. Surjectivity follows
by closure, and to see the kernel assertion subtract the divisor on
$X$ of a rational function trivializing the restriction. The function
fields of $S$ and $X$ are identical. Tensor this sequence with $\R$.
Only finitely many vertical primes $E$ are needed to span the image
of the kernel in $V/U$. Both signs of $q(E)$ admit effective lifts.
For the negative sign take $f^*M-E$ with $M$ an effective Cartier
divisor of a sufficiently high very ample system containing $f(E)$.
Its pullback vanishes along $E$ and $q(f^*M)=0$.

If $\dim S>0$, restrict an ample real divisor to the generic fiber
and apply Lemma~\ref{cv:lift}. Take the closures on $X$ of its fixed
list of effective rational divisors. Strict transform by $G$ commutes
with restriction to $S$. The error in $J\otimes_{\Z}\R$ lifts to a
numerically trivial class on $X$. After removing this lift the error
lies in the vertical kernel just treated. Thus the closures together
with the vertical lifts give \eqref{cv:pseudo}. When $S$ is a point,
the vertical lifts alone suffice.

Enlarge $\Pi_0+\sum_j\R_{\ge0}T_j$ by adjoining integral ample
generators spanning $V$. Call the resulting full-dimensional rational
polyhedral cone $\Pi$. It consists of pseudoeffective classes.
For $P\in\Amp(X)$, use \eqref{cv:pseudo} to write
$gP=u+\sum_j t_jT_j$ with $g\in G$, $u\in U$ and $t_j\ge0$.
Since $B\in\operatorname{relint}\Pi_0$, we have
$u+\lambda B\in\Pi_0$ for sufficiently large $\lambda$. Consequently
\[
 g(P+\lambda B)\in\Pi\cap g\Amp(X).
\]
By Theorem~\ref{cv:chambers} only finitely many distinct marked ample
cones of this form meet $\Pi$. Choose one representative $g_l\in G$
for each, and set
\[
 \Pi_B=\sum_l g_l^{-1}\bigl(\Pi\cap g_l\Nef(X)\bigr).
\]
This is rational polyhedral and contained in $C^+$ by the same
theorem. When $g\Amp(X)=g_l\Amp(X)$, the map $g_l^{-1}g$ is an
automorphism by the section ring argument, and fixes $U$ pointwise.
It takes $P+\lambda B$ into $\Pi_B$. Projection removes the term
$\lambda B$ and gives \eqref{cv:cover}.
\end{proof}

\begin{corollary}\label{cv:fourfold}
Using the numerical semiampleness statement of
\cite[Corollary~1.2]{NSA} and the threefold nef cone result of
\cite[Theorem~A]{Li}, equation \eqref{cv:cover} holds at every
nonzero $B\in\Nef^+(X)$ for smooth projective $X$ of dimension at
most four with $K_X\equiv0$. Also $\Nef^+(X)=\Nef(X)\cap\Eff(X)$.
\end{corollary}
\begin{proof}
By Lazi\'c, Oguiso and Peternell \cite[Theorem~2.15]{LOP},
$\Nef(X)\cap\Eff(X)\subseteq\Nef^+(X)$. For the extension to
klt Calabi--Yau pairs see \cite[Proposition~4.7]{GLSW}.
For the reverse inclusion, numerical semiampleness
\cite[Corollary~1.2]{NSA} gives an effective representative
of each rational nef class on $X$. Compare Wang's observation
under generalized abundance \cite[Remark~4.5]{Wang}.

Numerical semiampleness also applies with zero boundary on the
smooth geometric generic fiber. The fiber has dimension at most three.
After identifying $\bar K$ with $\C$, the covering of its ample cone
in dimension three is the nef assertion of \cite[Theorem~A]{Li}
with boundary zero, since every ample class belongs to the effective
cone. In dimension two use Totaro \cite[Theorem~4.1]{SqTot}.
In dimension one the nef cone is a rational ray. Thus
Theorem~\ref{cv:projection} applies.
\end{proof}

\section{Finite quotients and reduction to special unitary holonomy}\label{pre:hol}

\label{ds:section}

For a normal projective variety $T$ put
$C_T^+=\operatorname{cone}(\Nef(T)\cap N^1(T)_{\Q})$.
We say that $T$ has the covering property if a rational polyhedral
cone $\Pi\subset C_T^+$ has automorphism translates covering $\Amp(T)$.
This is precisely an action of polyhedral type on $\Nef(T)$ in the sense of \cite[Definition~3.2]{GLSW}. By Looijenga's criterion in the form of \cite[Proposition~3.3]{GLSW}, it gives a rational polyhedral fundamental domain on $C_T^+$ for the numerical group. A finite-index subgroup still gives a covering, by taking the
cone generated by finitely many translates of $\Pi$. We use the
left action $g\cdot x=(g^{-1})^*x$.

For finite quotients of products of abelian and symplectic
varieties under additional hypotheses, see also
\cite[Theorem~1.4]{Gachet}.

\begin{proposition}\label{ds:finite}
Let $Z$ be smooth projective with $K_Z\equiv0$. If $Z$ has the
covering property, so does $Z/G$ for every finite group
$G\subset\Aut(Z)$. In particular the property holds on every normal
projective variety admitting a finite quasi-\'etale cover by an
abelian variety.
\end{proposition}

\begin{proof}
Write $p:Z\to T=Z/G$. The quotient is $\Q$-factorial. Indeed
a prime Weil divisor pulls back as a Weil divisor on the smooth
cover, principal near the finite orbit over a given point by
semilocal triviality. The norm of an equation makes a positive
multiple of the original divisor principal there. By the finite
quotient identity \cite[Introduction, p.~1]{Gachet}, pullback
identifies $\Nef(T)$ with $\Nef(Z)^G$. The latter spans the
invariant subspace, since the pullback of an ample class
is an interior point relative to that subspace. As pullback is rational and injective, it identifies
$N^1(T)_\Q$ with $N^1(Z)_\Q^G$.
Ampleness is detected by finite pullback.

Fix a covering cone $\Pi$ upstairs and let $x\in p^*\Amp(T)$.
Choose $g$ with $g\cdot x\in\Pi$. We bound the possible labeled
homomorphisms $\gamma\mapsto g\gamma g^{-1}$ from $G$ in the
numerical representation. Each image element fixes the ample
point $g\cdot x$ in $\Pi$. By the Siegel property
\cite[Theorem~3.8]{Loo}, in the form used in the proof of
Proposition~\ref{cv:descent}, there are only finitely many
possibilities for each of the finitely many labels.

Let $A=\Aut^0(Z)$. The numerical kernel modulo $A$ is finite
by \cite[Theorem~2.10]{Brion}. We are left with finitely many
homomorphisms modulo $A$. For a fixed one, the pointwise quotient
of two lifts is a $1$-cocycle in $A(\C)$ for the conjugation action
defined by the first lift. Conjugation by $A$ changes the cocycle
by a coboundary. Here $A$ is an abelian variety by
Lemma~\ref{cv:connected}. Thus $H^1(G,A(\C))$ is finite by
Lemma~\ref{cv:cohomology} with $F=K=\C$.

Consequently we can choose finitely many $g_i$ so that for every $g$
as above there are $i$ and $a\in A$ with $g_i^{-1}ag$ centralizing
$G$. This automorphism descends and carries $x$ into
$g_i^{-1}\cdot\Pi$, since $A$ acts trivially on numerical classes.
Intersect these finitely many cones with the rational invariant space,
generate their convex cone and transport it to $T$.

For an abelian variety use Prendergast-Smith's theorem
\cite[Theorem~0.1]{PS}. A finite quasi-\'etale cover by an
abelian variety can be made Galois by normalization in the Galois
closure. Over the abelian variety the new cover is quasi-\'etale,
hence \'etale by purity \cite[Tag~0BMB]{Stacks}. A connected finite \'etale cover of an
abelian variety is abelian after choosing an origin.
\end{proof}

\begin{lemma}\label{ds:symplectic}
Projective irreducible holomorphic symplectic manifolds of dimension
two or four have the covering property.
\end{lemma}

\begin{proof}
For $b_2\ge5$ use Lehn, Mongardi and Pacienza
\cite[Theorem~1.2(1)]{LMP}. This includes K3 surfaces.
Since $\rho\le b_2-2$, the only remaining case requiring proof
is a fourfold $Z$ with $b_2=4$ and $\rho=h^{1,1}=2$.
By Oguiso \cite[Theorem~1.3(1)]{Og}, either both nef boundary rays are rational or $\Aut(Z)$ is infinite. In the first case take $\Pi=\Nef(Z)$. In the second case $\operatorname{Bir}(Z)$ is infinite as well. Since $K_Z\sim0$ and $h^1(\OO_Z)=0$, \cite[Theorem~1.4(2)]{LP} gives a rational polyhedral fundamental domain on $\Nef(Z)\cap\Eff(Z)$. Its rational nef generators lie in $C_Z^+$, and its translates cover $\Amp(Z)$.
\end{proof}

\begin{corollary}\label{ds:bb}
A counterexample to the covering property of least dimension at most four among smooth
projective varieties with numerically trivial canonical class can
be taken simply connected with holonomy $\SU(n)$, $n=3$ or $4$.
It has $K_X\sim0$ and $H^1(X,\OO_X)=H^{2,0}(X)=0$.
\end{corollary}

\begin{proof}
Apply the Beauville--Bogomolov decomposition \cite{Beauville} to obtain an \'etale
cover $A\times\prod_i Z_i$ with $A$ abelian and $Z_i$ simply
connected irreducible Calabi--Yau or irreducible holomorphic
symplectic. This cover may be made Galois without changing the
$Z_i$. The normal core of the covering subgroup is a finite-index
sublattice of $\pi_1(A)$, hence amounts to replacing $A$ by an
isogenous abelian variety. Since $h^1(\OO_{Z_i})=0$, the
divisor space splits by \cite[Chapter~III, Exercise~12.6(b)]{Hartshorne}.
Nefness and ampleness are factorwise. Covering
cones on the factors give a product covering under the product
subgroup. Proposition~\ref{ds:finite}, Lemma~\ref{ds:symplectic}
and minimality leave a single special unitary factor of the original
dimension. Its invariants follow from the parallel volume form and
the absence of invariant one- and two-forms.
\end{proof}

\section{Lifting the base action to a fixed smooth model}\label{pre:lift}

\label{ds:liftsection}

We prove a finite-index lifting statement that also works for a
non-$\Q$-factorial base. For a surjective morphism $r:X\to T$
with connected fibers let $\Aut(X,r)$ be the group of automorphisms
covering automorphisms of $T$.

\begin{theorem}\label{ds:lift}
Let $r:X\to T$ be a projective surjection with connected fibers
between projective varieties, with $X$ smooth, $T$ klt and
$K_X\sim_{\Q}0$, $K_T\sim_{\Q}0$. Then
\[
 [\Aut(T):\operatorname{im}(\Aut(X,r)\to\Aut(T))]<\infty.
\]
\end{theorem}

\begin{proof}
We may assume $\dim T>0$. Fix a very ample divisor $B$ on $X$.

\smallskip
\noindent\emph{A product over the generic point.}
The morphism with boundary zero is an lc-trivial fibration.
The rank condition follows from $r_*\OO_X=\OO_T$ on the smooth
model. Its canonical bundle formula gives
$K_T+B_T+M_T\sim_{\Q}0$ with effective discriminant $B_T$,
since a pullback of a local parameter at a prime divisor has
log canonical threshold at most one. By Ambro's theorem
\cite[Theorem~3.3]{NbAmb}, the moduli b-divisor is
b-nef and good. On a sufficiently high projective model it
therefore has an effective rationally equivalent representative,
obtained from a nef and big divisor on a contraction, with zero
allowed for a point. Push this representative to $T$. Its sum
with $B_T$ is effective and rationally linearly trivial, hence zero.
The effective representative upstairs is exceptional and nef,
hence zero by negativity. Thus $B_T=0$ and the moduli b-divisor
is rationally linearly trivial.

Ambro's theorem \cite[Theorem~4.7]{NbAmb} now gives a finite Galois
quasi-\'etale cover $S_1\to T$ with product $F\times U_1$ over
a dense open $U_1\subset S_1$. Here $F$ is smooth connected
projective with $K_F\sim_{\Q}0$. If $r$ is birational take the
identity cover and a point as $F$.

\smallskip
\noindent\emph{A fixed polarization.}
On the product over $U_1$, restrictions of $B$ to fibers define
a map to the component of $\operatorname{Pic}(F)$ containing one
of them, say $J$. Subtract $J$ to obtain a rational map
$S_1\dashrightarrow\operatorname{Pic}^0(F)$. It is regular on a
big open set by properness of the target and normality. The map
\[
 \Aut^0(F)\longrightarrow\operatorname{Pic}^0(F),
 \qquad a\longmapsto a^*J\otimes J^{-1}
\]
is an isogeny by Lemma~\ref{cv:connected}. Pull it back on that
big open set, choose a connected component and normalize in the
Galois closure over $T$. The resulting cover $S\to T$ remains
quasi-\'etale, since the isogeny is \'etale and the intervening
maps are finite over the generic points of all prime divisors.
Changing the product identification by the inverse of the lifted
translation makes the geometric generic restriction of $B$
isomorphic to $J$.

Put $G=\operatorname{Gal}(S/T)$. In this identification the deck
action has the form
\[
 (z,s)\longmapsto (a_\gamma z,\gamma s),
 \qquad a_\gamma\in\Aut(F,J).
\]
Indeed $B$ comes from $X$, so the fiber component preserves $J$.
The group preserving this line bundle is finite, since it is an
algebraic subgroup of a projective linear group for the complete
very ample embedding and its identity component lies in the finite
kernel of the isogeny. Hence the fiber component is constant.

\smallskip
\noindent\emph{Birational lifts.}
Each element of a finite-index subgroup of $\Aut(T)$ lifts to $S$. The cover is
\'etale over $T_{\reg}$ by purity. Its degree permits only
finitely many isomorphism classes of connected \'etale covers
there, since the fundamental group of a complex quasi-projective
variety is finitely generated. Stabilize this cover and extend
lifts by normalization. Conjugation by the lifts acts on the finite
group $G$, so those centralizing $G$ still have finite-index image
on $T$. For such a lift $\alpha$ of $\sigma$, the map
$\mathrm{id}_F\times\alpha$ commutes with the deck action and
descends at the function field level to a birational map
$g:X\dashrightarrow X$ covering $\sigma$. The construction respects
composition. Write $\mathcal G$ for the group of birational lifts
so obtained. Its elements are isomorphisms in codimension one
by \cite[Theorem~1]{KawFlops} applied over a point.

\smallskip
\noindent\emph{Finiteness of the marked ample cones.}
Let $g\in\mathcal G$ cover $\sigma\in\Aut(T)$ and use $g^*$ for
strict transform. By the polarized product description, the
difference $g^*B-B$ restricts to the trivial line bundle on the
geometric generic fiber. It is therefore trivial on the generic
fiber itself. Indeed global sections commute with field extension
and a nonzero section becomes nowhere vanishing over the algebraic
closure. Subtracting the divisor of a rational function on $X$
leaves a vertical divisor.

Choose finitely many vertical primes $E_i$ whose classes span the
image of all vertical divisors in $N^1(X)_\R/r^*N^1(T)_\R$.
For each $i$ choose an effective Cartier divisor $H_i$ on $T$
containing $r(E_i)$, using a sufficiently ample linear system.
Then $E_i$ and $r^*H_i-E_i$ are effective and give opposite
classes in this quotient. Denote this fixed finite list by $F_j$.
For every $g\in\mathcal G$ there is consequently a numerical
equality
\[
 g^*B=B+\sum_j c_{gj}F_j+r^*D_g,\qquad
 c_{gj}\ge0,\quad D_g\in N^1(T)_\R .
\]
Fix a very ample divisor $A$ on $T$ and take $m>0$ large enough
that $mA-D_g$ is ample. Since strict transform takes $r^*$ to
$r^*\sigma^*$, we have
\[
 B+\sum_j c_{gj}F_j+m r^*A
 =g^*\bigl(B+r^*(\sigma^{-1})^*(mA-D_g)\bigr)
 \in g^*\Amp(X).
\]
Indeed the class in parentheses is the sum of an ample and a nef
class. The left side lies in the fixed rational polyhedral cone
generated by $B$, the $F_j$ and $r^*A$. Enlarge this cone to full
dimension by adjoining ample integral generators.
Theorem~\ref{cv:chambers} gives only finitely many marked ample
cones $g^*\Amp(X)$. It follows that the stabilizer of $\Amp(X)$
has finite index in $\mathcal G$. Its elements are regular with
regular inverse by the section ring argument in the same theorem,
and its image in $\Aut(T)$ still has finite index.
\end{proof}

\begin{corollary}\label{ds:height}
In Theorem~\ref{ds:lift}, suppose $T$ has the covering property,
in particular if it admits a quasi-\'etale abelian variety cover.
Let $h$ be a strictly positive integral height on $\Nef(X)$.
If $D=r^*L$ is nef and $h(D)\le h(g^*D)$ for every $g\in\Aut(X)$,
then $L\in C_T^+$ and $D\in C_X^+$.
\end{corollary}

\begin{proof}
Pullback detects nefness and is injective by lifting curves.
The height $h_T=h\circ r^*$ is therefore integral and strictly
positive off zero on $\Nef(T)$. By Theorem~\ref{ds:lift}, $L$
minimizes $h_T$ on its orbit under a finite-index numerical
subgroup $\Gamma$.

For clarity, the entire set of such minima is contained in a
single rational polyhedral subcone of $C_T^+$. Choose integral
generators $M_1,\ldots,M_b$ for a covering cone for $\Gamma$.
Write a minimizing ample point as
$x=\sum_{j\in I}a_j\gamma M_j$, where $a_j>0$ and $\gamma\in\Gamma$.
The vector $(h_T(\gamma M_j))_{j\in I}$ is minimal for the coordinate
order among all such vectors with this index set. Otherwise applying
$\eta\gamma^{-1}$ for a strictly smaller tuple from $\eta$ would
lower the height. Dickson's lemma gives finitely many minimal
vectors and strict positivity gives finitely many lattice points of
bounded height in the nef cone. Thus the minimizing ample points
lie in a fixed finitely generated cone on integral nef classes.

A minimizing ample point $x_0$ exists by taking an integral ample
class and minimizing its positive integral orbit heights. For
any minimizing nef $L$, the class $L+\eps x_0$ is minimizing and
ample for every $\eps>0$, by linearity of all the inequalities.
The finitely generated cone is closed, so $L$ belongs to it.
Pulling back proves the last assertion.
\end{proof}

\begin{remark}\label{ds:graph}
Suppose instead that a rational map from $X$ to a quasi-\'etale
abelian quotient $T$ is given by a diagram
$X\xleftarrow{p}W\xrightarrow{q}T$, where $p$ is birational,
$W$ is smooth projective and $q$ is surjective with connected
fibers. Suppose $p^*D=q^*L$ with $L$ nef of maximal nef dimension.
Then $L$ is strictly nef. Otherwise a component over an $L$-null
curve on the abelian cover would have degree zero for the pulled
back class. All its translates have the same degree, so their
images give null curves through very general points of $T$.
Consequently $q$ contracts every $p$-fiber, since a positive-dimensional
image would be detected by a curve in the fiber.
By connectedness and normality $q$ factors through a morphism
$r:X\to T$ with connected fibers. If $X$ is smooth and projective
with $K_X\sim_\Q0$ and $D$ minimizes a strictly positive integral
height on its automorphism orbit, Proposition~\ref{ds:finite}
and Corollary~\ref{ds:height} give $D\in C_X^+$.

\end{remark}

\section{Bounded degree and compactness modulo automorphisms}\label{compactsec}

Let $X$ be a smooth projective fourfold with $K_X\sim0$ and
$h^1(\OO_X)=0$.

For a volume-one ample class $H$ write
\[
 b_X(H)=\inf\{H^3M:M\text{ big, integral Cartier on }X\}.
\]

Compare the threefold invariants of X.~Li \cite[Section~1.1]{Li}
and Liu \cite[Definition~4.1]{Liu}. Here we take the infimum
only over big integral Cartier divisors. The compactness argument
is modeled on \cite[Proposition~1.3]{Li}. For the use of periods
in dimension three, see Szendr\H{o}i \cite{Sz}. For related
finiteness results on minimal models see \cite[Section~4]{Sereb}.

This quantity relates the degrees of big integral divisors to
linear heights on the nef cone. We will apply the compactness
statement on the original smooth model even when the degree
estimates are obtained on another model.

\begin{lemma}\label{marked}
For fixed $v$, up to isomorphism there are only finitely many
numerically polarized pairs $(Z,A)$ with $Z$ canonical, $K_Z\sim0$,
$Z$ birational to $X$ and $A$ an ample $\Q$-Cartier integral Weil
divisor with $A^4\le v$.
\end{lemma}
\begin{proof}
We first show that in any bounded family of complete very ample
embeddings the indicated fibers form finitely many projective
orbits. For any smooth projective model $W$ birational to $X$ let
$T_W$ denote the smallest rational Hodge substructure in $H^4(W)$
containing $H^{4,0}(W)$, with its saturated integral lattice modulo
torsion. It is primitive for every polarization, since multiplication
by an ample class kills the top form. Thus the cup product on it
is a polarization independent of the choice of ample class.
For a birational morphism $p:W'\to W$ one has $p^*T_W=T_{W'}$.
One containment follows from the pullback of the top form and the
other from pushforward and $p_*p^*=1$. Both maps are integral,
and projection preserves the pairing. A common resolution therefore
identifies these polarized lattices with $T_X$.

Work over the closure of the locus in question in a finite union of
Hilbert schemes. By Noetherian induction we may shrink an irreducible
base $S$ on which the indicated points are dense. After shrinking
we can take $S$ smooth with geometrically integral normal Hilbert
fibers. These are open conditions in the flat projective family.
Choose a projective resolution of the generic fiber isomorphic
over its smooth locus and spread it out. After further shrinking,
we obtain a smooth projective family $W\to S$ mapping to the Hilbert
family $\mathcal Z\to S$ and an open set $\mathcal U\subset\mathcal Z$,
smooth over $S$, above which this map is an isomorphism.
By upper semicontinuity of fiber dimension, we can arrange that
$Z_s\setminus\mathcal U_s$ has codimension at least two in the
Hilbert fiber $Z_s$ for every $s$. We have $h^{4,0}=1$ on
the smooth family by constancy of Hodge numbers.

For a relative ample class let $\mathcal H$ be the torsion-free
integral primitive middle cohomology variation. Consider the weight
zero variation $\operatorname{Hom}(T_X,\mathcal H)$ with its induced
polarization, clearing a fixed denominator. Each indicated fiber
supplies an integral Hodge class representing an isometric embedding.
Its squared norm is fixed, equal to $\rk T_X$ before clearing the
denominator. By \cite[Theorem 1.1]{CDK} these classes lie on an
algebraic space finite over $S$ parametrizing integral Hodge
classes of bounded norm. The condition of being an isometry is
locally constant there. In this isometry locus take the reduced
Zariski closure of the lifts of the indicated points. On each
component start with a smooth dense open stratum disjoint from
the other components. On each such stratum
there is a flat Hodge embedding. In particular the top Hodge line
is the flat image of the fixed top line of $X$.

At an indicated fiber Griffiths' infinitesimal period formula \cite[Theorem~0.7(iii)]{VoiPeriods} gives
$\operatorname{KS}_{W_s}(v)\lrcorner\Omega_s=0$ in
$H^1(W_s,\Omega^3_{W_s})$ for every tangent direction $v$ of the
stratum. The top form $\Omega_s$ comes from the nowhere vanishing
form of the canonical fiber $Z_s$ on its smooth locus. On the
common open set contraction is a bundle isomorphism. Restricting
the equality there gives a trivial first order deformation on
that open set. This trivialization extends over $Z_s$. Indeed the
structure sheaf of a flat first order deformation is an extension
of two copies of $\OO_{Z_s}$ as sheaves of abelian groups. The local
cohomology in degrees zero and one along the complement vanishes
for both by normality, hence also for the extension. Push forward
the isomorphism of rings on the open set to get the assertion.
Since canonical singularities are rational and $h^1(\OO_X)=0$,
the polarization also has a unique infinitesimal lift up to
isomorphism. For a complete embedding its lifted basis differs
only by a change of coordinates.

Thus the differential of the Hilbert map at each indicated point
lies in the tangent space to its projective orbit. On an irreducible
smooth stratum with these points dense, the map from the product
of the projective linear group and the stratum to the Hilbert scheme
has generic rank equal to the dimension of one such orbit. Indeed
intersect the generic rank open set with the indicated points and
use invariance under the group. In characteristic zero the image
closure has that dimension. This locally closed orbit is therefore
open dense in the closure. The complement is handled by induction,
using finitely many components of the Hodge locus. This proves the
bounded-family assertion.

By \cite[Corollary 1.6]{Bir} the underlying varieties $Z$ are
bounded. A relative very ample embedding can be made complete after
stratification by cohomology and base change. Hence there are only
finitely many underlying varieties. On each, the class group is a
quotient of the Picard group of a resolution, finitely generated
since irregularity vanishes. The subgroup of $\Q$-Cartier divisors
modulo Cartier divisors is therefore finite. Take a common Cartier
multiple $bA$. Effective very ampleness \cite[Corollary~1.4(1)]{Fuj}, applied to $(Z,0)$ with $a=1$,
gives a common very ample multiple of these classes. Its degree is
bounded, hence so is the ambient dimension by nondegeneracy.
These complete embeddings again belong to a bounded family.
Applying the first assertion and dividing by the fixed multiple
gives the result.
\end{proof}

\begin{proposition}\label{compact}
The volume-one ample classes $H$ with $b_X(H)\le M$ are contained
in $\Gamma$-translates of a bounded set.
\end{proposition}
\begin{proof}
For a sequence $H_i$ in this set choose big integral Cartier $B_i$ with
$H_i^3 B_i\le M+1$. The tangent inequality for the fourth root of
volume \cite[Introduction]{BFJVol} gives $\vol(B_i)\le(M+1)^4$ and
$\vol(H_i+B_i)\le(M+2)^4$. Use an effective representative of a
multiple of $B_i$ and a small positive rational coefficient to
obtain a klt big boundary. Its ample model by \cite[Theorem~1.2(2)]{BCHM} gives
$f_i:X\dashrightarrow Z_i$ extracting no divisors. Its pushforward
$A_i=f_{i*}B_i$ is an ample $\Q$-Cartier integral Weil divisor,
$A_i^4=\vol(B_i)$. A nowhere vanishing volume form on $X$ has
trivial divisor on $Z_i$ since the map extracts no divisors.
Its divisor on a common resolution is effective, so $K_{Z_i}\sim0$
and $Z_i$ is canonical. On this resolution with projections
$p_i,q_i$ the difference $p_i^*B_i-q_i^*A_i$ is effective and
$q_i$-exceptional. In particular
$B_i=P_i+E_i$ with $P_i=p_{i*}q_i^*A_i$ big movable and $E_i\ge0$.

By Lemma~\ref{marked} we may identify all the polarized targets
after taking a subsequence. Under these identifications the prime
valuations on $X$ are exactly the primes on the common target
and the exceptional valuations of discrepancy zero over it.
Indeed the same volume form computes the discrepancies, and a
smooth model has positive discrepancy for every exceptional
valuation. Thus the different markings of $X$ differ by birational
self-maps isomorphic in codimension one. Write $g_i$ for their
actions taking $P_i$ to a fixed $P_*$. Indeed, on a common
resolution the pullbacks of numerically equivalent polarizations
are numerically equivalent. Their pushforwards to the smooth
model remain so by negativity for exceptional divisors, and
the prime valuations computing those pushforwards agree under
the markings. These maps preserve volume
by equality of sections in codimension one. Hence for the movable
$Q_i=g_i H_i$ we have $\vol(P_*+Q_i)\le(M+2)^4$.

Take an ample rational $B$ with $P_*-B$ pseudoeffective. Then
\[
 (M+2)^4\ge\vol(B+Q_i)\ge B^4+4B^3Q_i .
\]
For the second inequality resolve a movable system, expand the nef
sum of the pullback of $B$ and the free part, and push down the
linear term. Use continuity for limits. Thus $Q_i$ are bounded,
since $B^3$ is strictly positive on the nonzero pseudoeffective
cone. A subsequential limit has volume one, so it is big.

Choose a full-dimensional rational polytope of big classes with
that limit in its interior. Its conical hull meets all sufficiently
late marked ample cones, so Theorem~\ref{cv:chambers} leaves
only finitely many such cones. After extraction $g_1^{-1}g_i$ comes
from an automorphism of $X$. Indeed the identification in codimension
one takes an ample class to an ample class, and a common rational
ample class recovers the isomorphism by its section ring. We have
moved a subsequence into a bounded set by automorphisms. Applying
this to a hypothetical sequence whose infimum of translated norms goes
to infinity proves the assertion.
\end{proof}

\section{Volumes, general sections and the middle intersection form}\label{fc:prelim}

We use the Khovanskii--Teissier inequalities and the algebraic
Morse inequality for nef real classes in the form of
\cite[Theorem~2.15 and Proposition~3.3]{BFJVol}.

We work with integral complex projective varieties. All divisor classes
used in intersection products are real Cartier classes unless specified
otherwise. If $T$ is a product of $k$ such classes on a variety of
dimension $d$, the notation $T\simeq_{\rm div}0$ means
\[
             T B_1\cdots B_{d-k}=0
\]
for all Cartier divisors $B_i$. This notation makes no assertion about
pairing with arbitrary cycles. For a nef class $L$ we write $\nu(L)$ for
the largest $i$ such that $L^i A^{d-i}>0$ for an ample class $A$.
In particular, $L^{\nu(L)+1}\simeq_{\rm div}0$ by ample domination
and multilinearity. When writing a big real class as an ample class
plus an effective divisor, we may take the effective term to be a
positive real combination of effective Cartier divisors. This follows
by writing the class as a convex combination of nearby rational big
classes and applying Kodaira's lemma. Thus intersection away from the
support is nonnegative even without $\Q$-factoriality.

\smallskip\noindent\emph{Powers of a nef class on subvarieties.}
If $L^k A^{d-k}=0$ for $1\le k\le d$, then $L^k$ vanishes on every $k$-cycle.
Indeed, $L^k$ is nonnegative on the pseudoeffective cone of
$k$-cycles, and $A^{d-k}\cap[X]$ is interior to this cone by
\cite[Theorem~1.4(ii)]{FL}. By the projection formula the
vanishing persists under arbitrary pullbacks and is equivalent
to vanishing after a surjective pullback, since pushforward is
surjective on pseudoeffective cones \cite[Theorem~1.4(iv)]{FL}.
In particular surjective pullbacks preserve the numerical
dimension of a nef class.
\begin{lemma}[A volume test]\label{fc:volume}
Let $Z$ have dimension $d\ge 2$ and let $H$ be an effective very ample
Cartier divisor. If $B|_H$ is nef, then $\vol_Z(B)\ge B^d$. If $Z$ is
normal, equality holds precisely when $B$ is nef.
\end{lemma}

\begin{proof}
Fix an $\R$-Cartier representative of $B$ and work in the real
span of its finitely many Cartier summands and $H$.
Write $\widehat h^i$ for the asymptotic cohomological functions
of \cite[Definition~4.1]{Mur}. They are homogeneous of degree
$d$ and continuous on finite-dimensional spaces of real Cartier
divisors \cite[Proposition~4.2]{Mur}.

First let $B$ be Cartier with $B|_H$ ample. For $m\gg0$,
$\OO_H(mB)$ is $0$-regular with respect to $H|_H$, so
$H^i(H,\OO_H(mB+jH))=0$ for all $i>0$ and $j\ge0$.
By the restriction sequences, as $j\ge0$ increases,
$h^1(Z,mB+jH)$ is nonincreasing and the higher cohomology
dimensions in degrees at least two are constant, hence zero
by Serre vanishing for $j\gg0$. Asymptotic Riemann--Roch gives
\[
 \widehat h^1(B)=\vol_Z(B)-B^d,\qquad
 \widehat h^i(B)=0\quad(i\ge2).
\]
Moreover $\widehat h^1(B+uH)\le\widehat h^1(B)$ for rational
$u\ge0$, by clearing denominators and using the same restriction
sequences. By homogeneity and continuity all these conclusions
hold for real $u\ge0$ and real $B$ with $B|_H$ nef, approximating
by rational divisors with ample restriction.

This proves the inequality. In case of equality, all higher
asymptotic cohomological functions vanish at $B+uH$ for every
$u\ge0$. For each $s>0$ apply the ampleness criterion of
de Fernex, K\"uronya and Lazarsfeld \cite[Theorem~4.1]{dFKL}
in its real Cartier form \cite[Theorem~B]{Mur} to $B+sH$,
with $A=H$ and $\varepsilon=s$. Indeed, the required vanishing
holds at $B+(s-t)H$ for $0\le t<s$. Thus $B+sH$ is ample for every
$s>0$, so $B$ is nef. The converse is the volume formula for nef
classes.
\end{proof}

\begin{lemma}[Testing a perturbation on a section]\label{pre:sectiontest}
Let $L$ be nef on a normal projective fourfold $X$, and let $J$
be nonnegative on every integral curve of $L$-degree zero.
Suppose an integral normal very ample divisor $H$ satisfies
\[
 L^2 S>0\quad\text{for every integral surface }S\subset H,
 \qquad (L+sJ)^3H>0\quad(0<s\ll1).
\]
Then $(L+tJ)|_H$ is nef for all small $t>0$. In particular
$\vol_X(L+tJ)\ge (L+tJ)^4$, with equality precisely when
$L+tJ$ is nef.
\end{lemma}
\begin{proof}
On the normalization of each such $S$, write the pullback of
$L$ as an ample class plus an effective divisor. The ample term
absorbs small perturbations away from the support of that divisor.
On its finitely many components positive degrees stay positive,
while zero degrees have nonnegative increments. Thus $(L+tJ)|_S$
is nef for small $t>0$ depending on $S$.

Apply this first to one integral very ample section of $H$.
Lemma~\ref{fc:volume} on $H$ shows that $(L+sJ)|_H$ is big for
some $s>0$. Write it as an ample class plus an effective divisor.
For $0<t<s$ the identity
\[
 L+tJ=(1-t/s)L+(t/s)(L+sJ)
\]
gives positivity on curves in $H$ outside this divisor. Apply
the surface argument simultaneously to its finitely many
components. Now use Lemma~\ref{fc:volume} on $X$.
\end{proof}

\smallskip\noindent\emph{A bound in terms of the general fiber.}
Let $q:Y\to T$ be a dominant projective morphism, $N$ and $M$
nef classes on $Y$ and $T$, respectively, and $a$ a nonnegative
integer. If $N$ has numerical dimension at most $a$ on every
component of a general fiber, then
\begin{equation}\label{fc:fiber}
                 \nu(N+q^*M)\le\dim T+a .
\end{equation}
Indeed, write $b=\dim T$, $P=N+q^*M$ and take a very ample
class $A$ on $T$. If $\nu(P)\ge b+a+1$, pass to a smooth
projective resolution of $Y$, preserving numerical dimensions.
We keep the same notation for pullbacks. On the resolution the
numerical dimension of a nef class agrees with its cohomological
numerical dimension, since a nonzero nef power has positive
pairing with the complementary power of a K\"ahler class.
For an ample class $J$ there, the nonvanishing criterion of
Hu and Xiao \cite[Theorem~B]{HXpos} (see also \cite[Theorem~3.1]{HX}) gives
$P^{a+1}(q^*A)^bJ^{\dim Y-b-a-1}>0$. Indeed any subcollection
involving $J$ has big sum, one involving $P$ but no $J$ has
numerical dimension at least $b+a+1$, and $\nu(q^*A)=b$.
This contradicts the bound on the general fiber components,
since $(q^*A)^b$ is represented by general fibers and $P$ restricts
on their components to pullbacks of the restrictions of $N$.

\begin{lemma}[Lifting a subvariety of a general section]\label{fc:defect}
Let $X$ have dimension $n\ge 3$, let $A$ be very ample and let $L$ be
nef. For integral $W\subset X$ put $e(W)=\dim W-\nu(L|_W)$. For
$m\ge n$ and very general $H\in |mA|$, every integral $W\subset H$
with $e(W)>0$ is contained in an integral $V\subset X$ with
$e(V)\ge e(W)+1$. The assertion also holds for the subsystem given
by degree $m$ polynomials in an embedding by $A$.
\end{lemma}

\begin{proof}

Write $\Lambda$ for the system in the statement and $N=\dim\Lambda$.
Use the countably many Hilbert schemes and the incidences
$W\subset H$ in their products with $\Lambda$. Stratify into integral
locally closed families with integral fibers. Intersection numbers
with fixed divisor classes are constant in a connected flat family,
so $w=\dim W$ and $k=e(W)$ are constant on each stratum. We may
discard the closures in $\Lambda$ of the images of strata that do
not dominate. Fix a pair in a remaining stratum with $k>0$.
Cut the projective closure of the stratum by successive general
hypersurfaces of high degree through the chosen pair, until the
dimension is $N$. Away from the prescribed point each system is
base-point-free and induces an embedding. Bertini gives an
irreducible section there, and the prescribed point cannot be
an isolated component by the dimension theorem. Take the reduced
structure at each step. Dominance over $\Lambda$ persists, since
before each cut the projective general fiber has positive dimension
and meets the ample hypersurface. Thus we have an integral $T$
of dimension $N$ dominating $\Lambda$ and containing the pair
with the prescribed $W$.

Let $\mathcal U\subset X\times T$ be the closure of the integral
family over the stratum in $T$. Its image $V$ in $X$ contains $W$
by flatness over the stratum. Set $v=\dim V$ and $c=v-w$.
We have $1\le c\le n-1$, since $c=0$ would force a general $H$
to contain $V$. On a dense open set both maps from $\mathcal U$
to $V$ and $T$ are smooth, the bases are smooth, the fibers over
$T$ are taken from the original family and $T\to\Lambda$ is
quasi-finite. Over a general $x\in V$, the parameters $t$ so
obtained have image of dimension $N-c$ in $\Lambda$. The associated
$H_t$ cannot all contain any fixed curve. Containing a curve imposes
at least $m+1>c$ conditions, as seen from the degree $m$ monomials
in two sections with nonconstant ratio on that curve. By Noetherianity
there are finitely many $t_i$ among these parameters for which the
intersection of the $W_{t_i}$ contains $x$ and has dimension zero.

Through $t_i$ cut $T$ to a $c$-fold $T_i$ transverse to the smooth
fiber over $x$ in $T$. This fiber is locally a subscheme of $T$ since
$\mathcal U\subset X\times T$. The component $U_i$ of the restricted
family through $(x,t_i)$ maps \'etale to $V$ there, by transversality,
and smoothly to $T_i$ there, by base change. Thus it dominates both
and is generically finite over $V$. Its general fiber over $T_i$ is
an integral member of the original family. Take the component $Y$
of the fiber product of the $U_i$ over $V$ through the marked point.
The projections to the $U_i$ are dominant and generically finite,
as each is \'etale at the marked point. Write $p:Y\to V$ and
$q_i:Y\to T_i$. The product of the $q_i$ is quasi-finite at this
point by the zero-dimensional intersection. In particular
$M=\sum_i q_i^*M_i$ is big and nef for ample $M_i$ on $T_i$.

Set $L'=p^*(L|_V)$. Each component of a general fiber of $q_i$ maps
generically finitely onto $W_t$ for the corresponding parameter.
Indeed, the complement of the locus of quasi-finiteness in $Y\to U_i$
has dimension less than $v$ and cannot contain such a component over
a general parameter. By invariance under surjective pullback
as noted above and \eqref{fc:fiber},
\[
           \nu(L'+q_i^*M_i)\le c+w-k=v-k .
\]
If $e(V)\le k$, then $\nu(L')=v-k$. For ample $B$ on $Y$,
$\gamma=(L')^{v-k} B^{k-1}$ has positive degree against $B$ and
annihilates each $q_i^*M_i$ by expansion and nefness. This contradicts
$\gamma M>0$, obtained by writing $M$ as an ample class plus an
effective divisor. Thus $e(V)\ge k+1$.
\end{proof}

\begin{lemma}[Hu--Xiao {\cite[Theorems~6.1 and~6.7]{HX}}]\label{pre:bigkernel}
Let $H$ be a smooth projective threefold or fourfold and $l$ a nef class with
$\nu(l)\ge3$. In dimension three put $M=l$. In dimension four
put $M=la$ for a big and nef class $a$. In either case the radical
of $M(-)(-)$ on $N^1(H)_\R$ is spanned by the classes of prime
divisors $G$ with $M[G]=0$ in $N_1(H)_\R$.
\end{lemma}

Here the radical is precisely the kernel of multiplication by
$M$ into the numerical curve space. In dimension three $l$ is big,
and $l[G]=0$ is equivalent to $l|_G\equiv0$ by nefness and the
surface index theorem on a resolution of $G$. In dimension four
the ordering $(l,a)$ gives $\nu(l)\ge3$ and $\nu(a)=4$, as
required in \cite[Theorem~6.7]{HX}.

\subsection{The negative index on a resolution}
\begin{lemma}\label{pre:index}
Let $q:W\to Y$ be a projective resolution of a normal projective
$\Q$-factorial fourfold with $h^{2,0}(W)=0$. The real $(2,2)$
cohomology of $W$ contains a nondegenerate subspace of negative
index $\rho(Y)-1$ containing all products of two divisor classes
pulled back from $Y$.
\end{lemma}
\begin{proof}
Fix an ample class $A$ on $Y$ and suppress its pullback.

The real $(2,2)$ intersection form on $W$ has negative index
$\rho(W)-1$ by Hodge--Riemann, since $h^{2,0}(W)=0$.
If $E_i$ are the exceptional primes of $q$, then
$\rho(W)=\rho(Y)+\#\{E_i\}$ by $\Q$-factoriality and negativity.
Let $d_i=\dim q(E_i)$ and fix an ample $J$ on $W$. Reserve the vectors
\[
 e_i(s)=
 \begin{cases}
 E_i A&d_i=2,\\
 s^{-(2-d_i)/2} E_i(A+sJ)&d_i\le1 .
 \end{cases}
\]
They are exactly orthogonal to every product of two pullbacks.
For $s\downarrow0$ their Gram matrix tends to a block diagonal
matrix. Indeed $E_iE_j$ paired with more than
$\min(d_i,d_j)$ copies of $A$ vanishes, including the self-pairing
case. The block for $d$ is a positive multiple of
$(E_i E_j A^d J^{2-d})$. It is negative semidefinite by the mixed index
theorem, using $A$ as the positive vector. Off-diagonal entries are
nonnegative. A kernel vector could thus be replaced by its coordinatewise
absolute value. The resulting nonzero effective combination, orthogonal
to $A$ and of square zero, would be in the radical, contradicting its
positive pairing with $J$. Fix $s>0$ small. The orthogonal complement
of the reserved directions has negative index $\rho(Y)-1$.
\end{proof}

\subsection{Orbifold Chern classes on different models}\label{pre:orbifold}
Let $M$ be a projective klt variety of dimension $m=3$ or $4$.
By \cite[Remark~2.1]{NbLT}, removing a closed subset of dimension
at most $m-3$ leaves an open set with quotient singularities.
On its smooth canonical
stack \cite[Proposition~2.8]{Vis} take the second Chern class of the tangent bundle, cap
with the fundamental class and push to the coarse space with
rational coefficients \cite{Vis}. Localization gives a unique extension
$\gamma_M\in A_{m-2}(M)_\Q$, since the deleted locus has no
cycles of dimension $m-2$. Intersecting $\gamma_M$ with $m-2$
Cartier divisors computes the orbifold second Chern number.
Indeed by multilinearity we can use general very ample cuts.
Their surface intersection avoids the deleted set and the cuts on
the smooth quotient charts give the orbifold restriction of the
ambient tangent bundle, as in \cite[Theorem~3.13 and Lemma~3.19]{GKPT}.
We use the rank-$m$ bundle on this surface.
This is also the pairing in \cite[(2.0.2) and Remark~2.2]{NbLT}.

On a common resolution we may push the ordinary second Chern
cycle to either model and compare it with $\gamma_M$ on the
common smooth open set. Provided the resolution is an isomorphism
there, the difference is represented by cycles of dimension $m-2$
supported on the complement. In each application we must check
that the particular product of divisors kills these cycles.
\section{Minimal nef faces in numerical dimension two}\label{fc:facesec}

Let $X$ be normal, $\Q$-factorial and projective of dimension $d\ge3$,
$L$ a nef class with $\nu(L)=2$, and $A$ very ample. On
$V=N^1(X)_{\R}$ put
\[
 P=A^{d-3},\qquad h(B,C)=A^{d-2}BC,\qquad
 Q(B,C)=PLBC,\qquad z(B)=PL^2B.
\]
We denote the minimal face of the closed nef cone containing $L$ by
$\mathcal F_L$. Its span consists of those $B$ for which both
$L+\eps B$ and $L-\eps B$ are nef for some $\eps>0$. This follows
from relative interior at $L$ and the defining property of a face.
Also $\mathcal F_L=\Nef(X)\cap\operatorname{span}\mathcal F_L$,
as any element of the span is a difference of two elements of the
face.

\subsection{Intersection forms and projection}

By the mixed Hodge index theorem \cite[Proposition~2.9]{HuTits},
on any integral projective $m$-fold, $m\ge 2$, and for ample real
classes $A_1,\ldots,A_{m-2}$, the form $A_1\cdots A_{m-2}BC$ on
the numerical divisor space has signature $(1,\rho-1)$, where
$\rho$ is its dimension. For nef factors the form has at most one
positive direction by continuity. No normality assumption is needed.

\begin{lemma}\label{fc:rad}
Put $K=\operatorname{rad} Q$ and $W=\R L+K$. Then
\[
 K=\{B: LB\simeq_{\rm div}0\},\qquad
 W=\{B:z(B)=Q(B,B)=0\}.
\]
In particular $LB\simeq_{\rm div}a(B)L^2$ on $W$, where
$a(B)=h(B,L)/h(L,L)$.
\end{lemma}

\begin{proof}
For the first assertion start with any form
$L H_1\cdots H_{d-3}(-)(-)$ with ample factors $H_i$. If $d>3$,
take $B$ in its radical and replace $H_1$ by an arbitrary ample $J$.
For the new form $Q_J$ one has
\[
 Q_J(B,H_1)=0,\qquad Q_J(H_1,H_1)>0,\qquad Q_J(B,B)\le0 .
\]
The last expression is linear in $J$ and zero at the interior point
$H_1$, so it vanishes identically. Thus $B$ is in the new radical
by the index theorem. Replacing one factor at a time and using that
ample classes span $V$ proves the assertion, which is immediate in
dimension three. Now $Q(L,L)=0$ and $Q(L,A)>0$. In the Lorentz space
$V/K$, the only null vectors perpendicular to the image of $L$ are
multiples of that image. This proves the formula for $W$. Testing the
resulting proportionality with $A^{d-2}$ gives the coefficient.
\end{proof}

List all prime divisors $Z_i$ with $L|_{Z_i}\equiv0$. They form a
finite linearly independent family in $K$. In fact their classes
are perpendicular for $h$ to the positive vector $L$. In a relation,
separate positive and negative parts into effective combinations
without common components. If nonzero, they would have equal classes
of negative square and nonnegative mutual product for $h$. An
effective nonzero combination has positive degree against $A^{d-1}$.
Define
\[
         W_0=\{B\in W:B|_{Z_i}\equiv0\text{ for every }i\}.
\]

\begin{lemma}[Projection with varying polarization]\label{fc:projection}
For $B\in W$ there is a unique
$U=B+\sum_i b_i Z_i$ with $U\in W_0$. Its coefficients $b_i$ are
restrictions of rational linear functions on $V$, and
$U^3\simeq_{\rm div}0$. In particular
$W=W_0\oplus\bigoplus_i\R Z_i$.
\end{lemma}

\begin{proof}
For each ample $H$ solve
\begin{equation}\label{fc:system}
  U_H=B+\sum_i b_i(H) Z_i,\qquad PHU_H Z_i=0\quad\text{for all }i .
\end{equation}
The matrix $G_H=(PHZ_i Z_j)_{ij}$ is negative definite. Indeed write
$H=\alpha A+H'$ with $\alpha>0$ and $H'$ ample. The first term gives
a negative definite matrix, and the second is negative semidefinite
since $PH'L^2>0$ and $PH'L Z_i=0$. The solution therefore varies
smoothly with $H$. We have $U_H\in W$ by Lemma~\ref{fc:rad}.

First assume that $H$ is rational. Take $d-3$ successive very general
high multiples of $A$ to cut to a normal threefold $T$ and a final
very general high multiple of $H$ to cut to a normal surface $S$.
In dimension three take $T=X$. Multiples can be chosen to apply
Lemma~\ref{fc:defect} at each stage, using polynomials from the
ambient embeddings. The class $L|_S$ is big and nef since $PHL^2>0$.
All its degree zero curves are the intersections $S\cap Z_i$.
Indeed, starting with such a curve of defect one, lift successively
by Lemma~\ref{fc:defect}. The final subvariety has defect at least
$d-1$, whereas $X$ has defect $d-2$. It must be a prime divisor
on which $L$ has numerical dimension zero. The intersections with
the finitely many $Z_i$ are integral with generic multiplicity one
by Bertini. The reverse inclusion follows from the definition of $Z_i$.

By \eqref{fc:system}, $U_H$ has degree zero on all these curves.
Write $L|_S$ as an ample class plus an effective real divisor. Outside
its support the ample part absorbs a small perturbation of either
sign by $U_H$. On the finitely many component curves, positive degrees
remain positive for sufficiently small perturbations and zero degrees
remain zero. Hence $(L+uU_H)|_S$ is nef for all sufficiently small
$|u|$. On $T$, the class $(L+uU_H)|_T$ pairs to zero with $L^2|_T$,
a nonzero product of nef classes of positive degree against an ample
divisor. Thus the restriction is never big. Lemma~\ref{fc:volume}
on $T$ yields
\[
             0\ge P(L+uU_H)^3=u^3 P U_H^3
\]
after removal of the positive degree factors of the cuts. Both signs
of $u$ are available. Thus $P U_H^3=0$, and by continuity this holds
for every real ample $H$.

At a fixed $H$ vary the polarization along $H+sU_H$, with the tangent
vector kept fixed. Put $c_i=P U_H^2 Z_i$ and differentiate the vector
$b$ in this direction. Differentiating \eqref{fc:system} and the
cubic identity gives
\[
         G_H b'=-c,\qquad c^{\mathsf T}b'=0.
\]
Positive definiteness of $(-G_H)^{-1}$ forces $c=0$. On $Z_i$ the
restriction of $U_H$ thus has zero square for the index form defined
by $P$ and is perpendicular to the positive vector $H|_{Z_i}$.
It is numerically trivial there. This also proves uniqueness, since
any such correction solves \eqref{fc:system}. The solution $U$ is
independent of $H$ and of $A$ by this uniqueness and
Lemma~\ref{fc:rad}. Taking $H=A$ gives rational linear coefficients
in $B$. Finally $A^{d-3}U^3=0$ for every very ample $A$ gives the
claimed vanishing by homogeneity, continuity and polarization.
\end{proof}

\subsection{The face and its boundary}

\begin{theorem}\label{fc:face}
We have $\operatorname{span}\mathcal F_L=W_0$. For $B,C,U\in W_0$,
\begin{equation}\label{fc:prod}
   B C\simeq_{\rm div}\frac{h(B,C)}{h(L,L)}L^2,\qquad
   B C U\simeq_{\rm div}0 .
\end{equation}
If $E$ is a prime divisor with $z(E)=0$ and $L|_E\not\equiv0$, then
\[
 B|_E\equiv \frac{h(B,E)}{h(L,E)}L|_E\qquad(B\in W_0).
\]
The form $h|_{W_0}$ has signature $(1,\dim W_0-1)$. For
$\mathcal C^+=\{B\in W_0:h(B,B)>0,\ h(B,L)>0\}$ one has
\begin{equation}\label{fc:cone}
        \mathcal F_L=\overline{\mathcal C^+}
            \cap\bigcap_{E:\,z(E)=0}\{B:h(B,E)\ge0\},
\end{equation}
where the intersection ranges over prime divisors.
\end{theorem}

\begin{proof}
By Lemma~\ref{fc:projection} every class in $W_0$ has zero cube
against complementary divisor products. Polarization gives the
triple vanishing in \eqref{fc:prod}. For $B\in W_0$, choose the flag
in the proof of Lemma~\ref{fc:projection} with $H=A$, retaining all
intermediate normal varieties. The argument on the last surface
gives nefness there of $B_t=L+tB$ for $|t|$ small. On each preceding
member $X_j$ of dimension $j\ge3$, the top intersection of $B_t$
is zero. Its volume there also vanishes, since it pairs to zero with
$(L^2 A^{j-3})|_{X_j}$, a nonzero product of nef classes. Applying
Lemma~\ref{fc:volume} successively up the flag proves that $B_t$ is
nef on $X$. Conversely, if $L\pm\eps B$ are both nef, expand the
cube of their sum against $P$. All terms are nonnegative and their
sum is zero. By multilinearity $PL^2B=PLB^2=0$. Also the restrictions
of $\pm B$ are nef on each $Z_i$. This proves
$\operatorname{span}\mathcal F_L=W_0$.

Fix $B\in W_0$ and take a small nonzero $t$ such that $B_t$ is in
the relative interior of $\mathcal F_L$ and $h(B_t,B_t)>0$. It has
numerical dimension two. Applying Lemma~\ref{fc:rad} first at $L$
and then at $B_t$, with the same face, shows that $LB_t$ is
proportional to both $L^2$ and $B_t^2$ against divisor products.
Since $h(L,B_t)>0$, the common middle product is nonzero.
Expanding $B_t^2$ proves the square formula for $B$, and polarization
gives \eqref{fc:prod}. On a prime $E$ as in the statement the form
defined by $P|_E$ is Lorentzian and $L|_E$ is nonzero and isotropic.
The restriction of $B$ is isotropic and perpendicular to $L|_E$ by
\eqref{fc:prod}, hence proportional. Testing with $A$ gives the
displayed coefficient.

The assertion about the span has now been proved for every
nef class of numerical dimension two, independently of the cone
description. We use it in this generality in the next step.
Since $h(L,L)>0$, the restriction of $h$ to $W_0$ has the stated
signature. Nefness gives one inclusion in \eqref{fc:cone}. For the
other, join a point $B$ of the right hand side to $L$ by
$R_s=(1-s)L+sB$. For $0\le s<1$, $R_s\in\mathcal C^+$ and
$h(R_s,E)>0$ for every $E$ with $z(E)=0$ other than the $Z_i$.
If the segment first reaches the relative boundary of $\mathcal F_L$
at some $s<1$, then $R_s$ is nef of numerical dimension two by
\eqref{fc:prod}, with $R_s^2\simeq_{\rm div}cL^2$ for $c>0$.
A prime on which $R_s$ is trivial must have $z(E)=0$ and
$h(R_s,E)=0$. Thus the primes on which $R_s$ is trivial are exactly
the $Z_i$. The triple vanishing in \eqref{fc:prod} and the result
on the span, now applied to $R_s$, imply
$W_0\subset\operatorname{span}\mathcal F_{R_s}$. This contradicts
the strict dimension drop for a proper face. Consequently the
half-open segment stays in $\mathcal F_L$, and the endpoint belongs
to it by closedness. The argument allows infinitely many inequalities
in \eqref{fc:cone}.
\end{proof}

\begin{corollary}\label{fc:move}
If a nonzero effective Cartier divisor $B$ moves in a system without
fixed prime divisors and $z(B)=0$, its correction $U$ in
Lemma~\ref{fc:projection} is a nonzero rational nef class with
$U-B$ represented by an effective rational combination of the $Z_i$.
\end{corollary}

\begin{proof}
Two general members intersect properly, giving $Q(B,B)\ge0$.
The index theorem gives the reverse inequality since $z(B)=0$,
so $B\in W$. In \eqref{fc:system} with $H=A$, the matrix $-G_A$
is positive definite with nonpositive off-diagonal entries, and
$(-G_A)b=(h(B,Z_i))_i$ has nonnegative entries. It follows that
$b\ge0$. Indeed, testing with the negative part of $b$ would otherwise
give a strictly negative value. Take a general member for $B$ in
the resulting effective representative of $U$. On any component $E$
other than the $Z_i$ we have $z(E)=0$ and $h(U,E)\ge0$ by using a
member that avoids $E$. Theorem~\ref{fc:face} gives nefness on $E$,
while $U$ is numerically trivial on the $Z_i$. Curves outside the
support have nonnegative degree by effectivity.
\end{proof}

\begin{corollary}\label{fc:nodrop}
Suppose that $z(E)>0$ for every prime $E$. Then $W_0=W$ and
\[
 \overline{\Eff}(X)\cap z^\perp
    =\Nef(X)\cap z^\perp=\mathcal F_L=\overline{\mathcal C^+}.
\]
If $\dim W\ge2$ there are nonzero nef $P_1,P_2$ of numerical
dimension one with
\[
 P_1+P_2=2L,\qquad P_i^2\simeq_{\rm div}0,\qquad
 LP_i\simeq_{\rm div}L^2,\qquad P_1P_2\simeq_{\rm div}2L^2 .
\]
Neither $P_i$ is numerically trivial on a prime divisor.
\end{corollary}

\begin{proof}
Only the inclusion of the pseudoeffective face in
$\overline{\mathcal C^+}$ requires proof of the cone equalities.
Normalize prime classes by $A^{d-1}E=1$, using positive rescaling.
These classes are bounded. Indeed, for each vector $D$ of a fixed
basis choose $b>0$ with $bA\pm D$ ample. Then $|h(D,E)|\le b$,
and $h$ is nondegenerate. The slice of the pseudoeffective cone at
degree one is therefore the convex hull of the compact closure of
these normalized classes, by the finite-dimensional convex hull
theorem. The same bounds exclude a nonzero pseudoeffective class
of degree zero. Since $z$ is nonnegative, a point of the slice
annihilated by $z$ is a convex combination of points of that closure
annihilated by $z$.

Each such point $M$ is the limit of a sequence of pairwise distinct
normalized primes since each individual prime has positive $z$.
Intersecting two distinct terms and passing to the limit gives
\[
                  Q(M,M)\ge0,\qquad h(M,M)\ge0 .
\]
Here $\Q$-factoriality allows us to use the proper intersection of
the two primes. Since $z(M)=0$, the first inequality is equality
by the index theorem. Hence $M\in W$ by Lemma~\ref{fc:rad}.
The positive orientation is determined by $h(A,M)=1$ since $A$ and
$L$ lie in the same positive component of the ambient Lorentz space.
Thus $M\in\overline{\mathcal C^+}$, as desired.

If $\dim W\ge2$, choose $B\in W$ with $h(B,L)=0$ and
$h(B,B)=-h(L,L)$. Take $P_1=L+B$ and $P_2=L-B$. Both lie on the
boundary just described. The identities follow from
\eqref{fc:prod}, and testing $LP_i$ against $PE$ excludes trivial
restriction to any prime $E$.
\end{proof}

\subsection{Preserving a nef class under a big perturbation}

\begin{lemma}\label{pre:bigdirection}
Let $X$ be projective klt with $K_X\equiv0$, let $L$ be nef
and let $J$ be nonnegative on every integral $L$-trivial curve.
If $J+cL$ is big for some $c$, then $L+tJ$ is big and nef for
all small $t>0$. Its null curves are precisely the curves of
degree zero for both $L$ and $J$.
\end{lemma}
\begin{proof}
Write $J+cL=A'+E$ numerically with $A'$ ample real and $E$
effective rational, by approximating the effective part in a
Kodaira decomposition. Choose $\eta>0$ small and rational with
$(X,\eta E)$ klt. The cone theorem for this pair with a rational
ample perturbation smaller than $\eta A'$ leaves only finitely
many $(J+cL)$-negative rays to test. They are generated by
integral curves of positive $L$-degree. Increasing $c$ makes
$J+cL$ nef. The result follows by writing $L+tJ$ as a positive
combination of $L$ and $J+cL$.
\end{proof}

The next observation applies in all numerical dimensions. It
allows a real nef class to stay fixed under a program chosen by a
big direction. Only the direction and the initial nef class enter
the choice of the small parameter.

\begin{lemma}\label{pre:perturb}
Let $Y$ be a projective $\Q$-factorial canonical fourfold with
$K_Y\sim0$, $P$ a nef real class and $J$ a big real class.
Fix a very ample Cartier divisor $A$. For every sufficiently
small $u>0$ one can run a terminating minimal model program
for $P+uJ$ with scaling of $A$. At every step the selected ray
has degrees zero for $P$, negative for $J$ and positive for $A$,
using the current transforms. The models remain $\Q$-factorial
canonical with linearly trivial canonical class. The pullbacks
of $P$ agree on common resolutions and its transforms are nef.

In particular, if $J=x+bP$, then on the final model the class
$P'+t x'$ is big and nef for all sufficiently small $t>0$.
\end{lemma}
\begin{proof}
Choose integral Cartier divisors $Q_i$ whose classes form a basis
of the smallest rational subspace containing $P$. In
$P=\sum p_iQ_i$ the coefficients are rationally independent.
For some $\delta>0$ the classes $J$ and $J\pm\delta Q_i$ are big.
Fix effective representatives and a common multiplier $\eta>0$
making them klt boundaries.

For fixed $u>0$ put $D_u=P+uJ$. Choose $G_u\ge0$ representing
this big class, $a>0$ with $D_u+aA$ ample and $A_0\in|A|$
general. Take $\lambda>0$ small enough that
$(Y,\lambda G_u+\lambda aA_0)$ is klt. Use
\cite[Corollary~1.4.2]{BCHM} for the big boundary $\lambda G_u$
with scaling of $\lambda aA_0$. This program ends with a big nef
transform of $D_u$. Each selected ray is negative for $D_u$ and
positive for $A$, since adding a positive scaling multiple gives
degree zero. All steps are birational by bigness. They extract
no divisors, so a volume form with trivial divisor has trivial
divisor on every model. In particular the steps are crepant and
all models remain canonical.

Suppose inductively that $P$ has remained nef, the $Q_i$ have
descended as Cartier divisors, and all the fixed boundaries are
still klt. Choose a rational curve $C$ of least degree for a
current very ample divisor among rational curves on the next ray.
Since $D_u C<0$, we have $JC<0$. The length bound \cite[Theorem~1.1(5)]{FujMMP} for each fixed
boundary negative on the ray applies to this same curve, by
proportionality. Using the more negative sign for each $i$ gives
\[
       -8/\eta\le JC<0,\qquad 0\le PC<8u/\eta,\qquad
       \delta |Q_i C|\le8/\eta .
\]
The integral tuples $(Q_iC)_i$ belong to a fixed finite set.
Thus $u$ can be chosen independently of the step so that $PC=0$.
Rational independence gives $Q_i C=0$ for every $i$. All fixed
boundaries are now negative on the chosen ray, so their transforms
remain klt.

For an elementary contraction of a negative extremal ray of a
projective klt pair, every line bundle of degree zero on the ray
descends by \cite[Theorem~1.1(4)(iii)]{FujMMP}. Indeed, the non-lc
locus is empty. The annihilator of the ray is rational, so the
same holds numerically for real classes by choosing a basis of Cartier classes in this hyperplane.
In a flip, pull back the descended class on the other side. Here
each $Q_i$ descends as a Cartier divisor, with no multiple required.
This proves the induction.
In particular the bound on $u$ is independent of $\lambda$.
Finally $P'+uJ'=(1+ub)P'+ux'$ when $J=x+bP$. Taking $1+ub>0$
and adding nonnegative multiples of $P'$ gives the last assertion.
\end{proof}

\section{Rational pseudoeffective classes on fourfolds}\label{rat:section}

The following argument deals with rational points of the \emph{closed}
pseudoeffective cone. A change of birational model will be necessary.
We use the numerical semiampleness theorem
\cite[Corollary~1.2]{NSA} only after the termination argument.
For the threefold case compare \cite[Lemma~2.10]{Li} and
\cite[Lemma~20.4]{Liu}.

\begin{theorem}\label{rat:effectivity}
Let $X$ be a complex projective $\Q$-factorial canonical fourfold with
$K_X\equiv0$. Every rational pseudoeffective divisor class $L$ on $X$
is represented by an effective $\Q$-divisor. If $L\ne0$ belongs to the
closed movable cone, a positive integral multiple of $L$ is represented
by a linear system without fixed prime components whose rational map
has positive-dimensional image.
\end{theorem}

\begin{corollary}\label{rat:kernel}
Under the assumptions of Theorem~\ref{rat:effectivity}, let $\lambda$
be a real linear functional on $N^1(X)_\R$ which is strictly positive on
every prime divisor. The intersection of its kernel with the closed
pseudoeffective cone contains no nonzero rational class.
\end{corollary}

\begin{proof}
An effective representative of a nonzero class has a component with
positive coefficient. Each such component contributes positively.
\end{proof}

\subsection{Asymptotic orders and ordinary surface centers}

Let $Y$ be a projective $\Q$-factorial fourfold, $H$ a very ample
Cartier divisor and $D$ a pseudoeffective real class. For a divisorial
valuation $v$ of $\C(Y)$, normalized to have value group $\Z$, put
\[
 s_v(D,t)=\inf\{v(E):E\ge0,\ E\equiv D+tH\},\qquad
 \sigma_v(D)=\lim_{t\downarrow0}s_v(D,t).
\]
The divisors in the infimum are real. The value on an actual divisor
is its coefficient after pullback to a model carrying $v$.
The infima increase as $t$ decreases, since an ample real class has an
effective representative avoiding the generic point of any prescribed
center. They are bounded for $0<t\le1$ by intersecting the effective
pullbacks with the cube of a fixed very ample divisor on a projective
resolution carrying $v$. Comparison of two ample classes after scaling
shows independence of $H$. Addition of representatives gives
subadditivity of $\sigma_v$.

On a smooth projective variety this agrees with the convention of
Section~\ref{cv:local}. Choose a big real divisor $D$ representing
the given big class. In \cite[Section~2.1]{LehIdeals}, the members
of $|mD|$ are effective real divisors differing from $mD$ by a
principal divisor. The asymptotic valuation of
\cite[Definition~2.4 and Theorem~2.5]{LehIdeals} is numerically
invariant and continuous, and agrees with the usual order on
rational classes by clearing denominators. For $E\ge0$ with
$E\equiv D$, the value at $D$ equals that at $E$, which is at most
$v(E)$ since $mE\in |mE|$. Conversely,
each member of $|mD|$ divided by $m$ represents $[D]$.
Taking infima gives equality on the big cone, and the common
limit after ample perturbation gives equality on the boundary.

For a prime divisor $F$ on $Y$ write $\sigma_F$ for the order
of its valuation. Our limiting orders agree with those
defined using $\R$-linear equivalence. Indeed numerical equivalence
enlarges the set in the infimum, while for $E\ge0$ with
$E\equiv D+tH$, the divisor $D+2tH-E$ is ample and admits an
effective $\R$-linearly equivalent representative avoiding $F$.
Letting $t$ tend to zero gives equality.
We use the divisorial Zariski decomposition of Nakayama
\cite[Chapter~III, \S1]{Nak} in the form of
\cite[Sections~2.1--2.2]{SqDruel}. For finiteness see also
\cite[Lemma~3.5]{LXNZ}. For the last assertion below, apply
\cite[Lemmas~3.4(4) and~3.7(5)]{LXNZ} over a point with
$D'=\lfloor N\rfloor$. Indeed $0\le D'\le N$, and $D'$ is
$\Q$-Cartier by $\Q$-factoriality.

\begin{lemma}\label{rat:fixed}
The sum $N=\sum_F\sigma_F(D)F$ is finite. The class $M=D-[N]$ belongs
to the closed movable cone and $\sigma_F(M)=0$ for all $F$.
Moreover, $D-[\lfloor N\rfloor]$ is pseudoeffective with negative
part $N-\lfloor N\rfloor$, so all its divisorial orders on $Y$
are strictly less than one.
\end{lemma}

Suppose now that $Y$ is terminal. Every irreducible surface $Z$ is
generically in the smooth locus. Denote by $v_Z$ the valuation of the
first blowup of its generic point. Write $A_Y(v)$ for log discrepancy.

\begin{lemma}\label{rat:squares}
For a class $M$ in the closed movable cone and any finite set
$\mathcal S$ of distinct irreducible surfaces on $Y$,
\[
 \sum_{Z\in\mathcal S} \sigma_{v_Z}(M)^2 (H^2\cdot Z)
 \ \le\ H^2\cdot M^2 .
\]
If $B$ is pseudoeffective and $\sigma_F(B)<1$ for every prime $F$
on $Y$, then the set
\[
 \{v:A_Y(v)=2,\ \sigma_v(B)\ge1\}
\]
is finite.
\end{lemma}

\begin{proof}
Approximate $M$ by rational classes $M_j$ of linear systems without
fixed prime components, divided by positive integers. Sums of such
classes are allowed by taking products of systems. Two general
members, divided by the same integer, have no common prime component.
At the generic point of $Z$ in a regular local surface their local
intersection multiplicity is at least the product of their orders, by
the intersection formula on the blowup. For each $t>0$ and all large
$j$ both orders after division are at least $s_{v_Z}(M,t)$, since
$M+tH-M_j$ is ample. The proper intersection cycle is effective in
codimension two and can be computed on the smooth locus since the
complement has dimension at most one. Intersect with $H^2$, then let
$j\to\infty$ and $t\downarrow0$.

Apart from finitely many valuations every $v$ with $A_Y(v)=2$ is
some $v_Z$. To see this, take a fixed resolution $h:W\to Y$ which
is an isomorphism over the smooth locus and on which the inverse
image of the singular locus is divisorial. Every exceptional
coefficient of $K_W-h^*K_Y$ is positive. A center of codimension
at least two on $W$ gives $A_W(v)$ at least its codimension, so
equality $A_Y(v)=2$ forces codimension two away from the exceptional
divisor at the generic point. Blowing up that center shows that only
the first exceptional valuation gives equality, since any higher one
has log discrepancy at least two upstairs and positive order along
the first exceptional divisor. The remaining valuations are among
the finitely many $h$-exceptional primes.

Write $B=M+N$ as in Lemma~\ref{rat:fixed} and take $a<1$ to be
the maximum of zero and the coefficients of $N$. Except for finitely
many surfaces in the pairwise intersections and singular loci of
its components, $v_Z(N)\le a$. Hence $\sigma_{v_Z}(B)\ge1$ implies
$\sigma_{v_Z}(M)\ge1-a$ outside that finite set. Since $H^2\cdot Z\ge1$, the first inequality bounds the cardinality
of every finite set of such surfaces outside the exceptional set
by $H^2\cdot M^2/(1-a)^2$. This proves finiteness.
\end{proof}

\subsection{Orders along a sequence of contractions}

Let $Y_0$ be a projective $\Q$-factorial terminal fourfold with
$K_{Y_0}\equiv0$. Fix a pseudoeffective integral Weil divisor $B$
on $Y_0$ such that
\begin{equation}\label{rat:small}
             \sigma_F(B)<1\qquad(F\subset Y_0\text{ prime}).
\end{equation}
Consider a sequence of elementary divisorial contractions and flips
of klt pairs on $\Q$-factorial models, with the boundaries allowed
to change. Write $B_i$ for the transform of $B$ on $Y_i$. Require
that $-B_{i-1}$ be relatively ample on the contracting side of each
step and $B_i$ relatively ample on the new side of each flip.
We call such a sequence strictly directed by $B$.

None of the maps extracts a divisor. In particular, for any real
divisor $D$ on $Y_0$, any $i$ and a common resolution with maps
$p_0,p_i$, the divisor
\[
                p_0^*D-p_i^*D_i
\]
is $p_i$-exceptional. If $D\equiv0$, the difference is numerically
trivial over $Y_i$ and hence zero by the negativity lemma applied
with both signs. It follows that $D_i\equiv0$ and that the difference
depends linearly on the numerical class of $D$. Applying this to
compatible canonical divisors gives crepancy, $K_{Y_i}\equiv0$ and
canonicity of every $Y_i$. The transform also preserves
pseudo-effectivity by continuity and preservation of effectiveness.

For a divisorial valuation $v$ define
\[
            g_i^v(D)=v(p_0^*D-p_i^*D_i).
\]
This quantity is independent of the common resolution. We claim
\begin{equation}\label{rat:jump}
       0=g_0^v(B)\le g_{i-1}^v(B)\le g_i^v(B)\le\sigma_v(B).
\end{equation}
For the last bound, take $E\equiv B+tH$ effective on $Y_0$. Then
$g_i^v(B+tH)\le v(E)$ since $E_i$ is effective. Take the infimum
and let $t\downarrow0$ with $i$ fixed.

For a divisorial contraction $w:Y_{i-1}\to Y_i$,
$B_{i-1}-w^*B_i$ is a positive multiple of the contracted prime,
by the negativity lemma and relative ampleness of $-B_{i-1}$. Thus the
increment in \eqref{rat:jump} is nonnegative and is positive for
the valuation of this prime.

For a flip take compatible canonical divisors and put
$\Delta_j=B_j-K_{Y_j}$ on its two sides. These divisors correspond
by strict transform. The diagram is a flip for $K+\Delta$ in
the sense of \cite[Section~1]{AHK}, which permits arbitrary real
Weil divisors $\Delta$. Indeed both relative Picard numbers are one
and the relative ampleness conditions are precisely those on
$-B_{i-1}$ and $B_i$. The increment in \eqref{rat:jump} equals
\[
 a(v,Y_i,\Delta_i)-a(v,Y_{i-1},\Delta_{i-1}).
\]
Here $a$ denotes ordinary discrepancy for the auxiliary divisor,
with the same difference as for log discrepancies. By
\cite[Lemma~1.1]{AHK} the increment is nonnegative and is strictly positive
whenever the center on $Y_i$ lies in the flipped locus.
The possible pairs of dimensions of the flipping and flipped loci are $(1,2)$,
$(2,1)$ or $(2,2)$ by \cite[Lemma~5-1-17]{KMM}, as recorded
in \cite[Lemma~1.2]{AHK}.

\subsection{Denominators at singular surface centers}

A uniform bound is needed only at those steps at which a surface on
the new side is recorded. We give the details over its generic point
to account for possible permutations of exceptional curves in
families.

\begin{lemma}\label{rat:denominators}
Let $V$ be a projective $\Q$-factorial canonical fourfold with at most
$r$ exceptional divisorial valuations of log discrepancy one.
If $S$ is an irreducible surface in the singular locus of $V$, there is
at least one such valuation centered at $S$. There exists a positive
integer $q(r)$ such that for every such valuation $v$ centered at $S$
and every integral Weil divisor $D$ on $V$,
\[
                          q(r)v(D)\in\Z .
\]
\end{lemma}

\begin{proof}
Take a projective crepant $\Q$-factorial terminalization
$h:W\to V$ by \cite[Corollary~1.4.3]{BCHM}. All exceptional
valuations of log discrepancy one occur on $W$, by terminality.
Consider the resolution over the two-dimensional local ring
$\OO_{V,\eta_S}$. To make the surface intersection calculation
explicit, lift a separating transcendence basis of $\C(S)/\C$
to two rational functions regular near $\eta_S$. These give a
dominant map from an open neighborhood to $\mathbb A^2$,
generically finite on $S$. Over the generic point of the plane,
$\eta_S$ is a closed point of a normal surface with residue field
$k=\C(S)$. Its local ring is the one just specified. The source
surface is smooth because the singular locus of $W$ has dimension
at most one and cannot dominate the plane. Crepancy restricts to
these surfaces by the relative canonical divisor formula over the
smooth base. After passing to an algebraic closure of the field of
the plane, fix one point above $\eta_S$, or equivalently an embedding
of $k$ in that closure. The geometric exceptional curves over this
point are permuted by the absolute Galois group of $k$. The orbits
correspond to the irreducible exceptional curves over $k$, hence to
the exceptional primes of $h$ dominating $S$ by taking closures.
There is at least one curve, since a proper birational resolution
of a singular normal surface point cannot be finite over it.

Let $E_a$ be the geometric exceptional curves and $Q=(E_a\cdot E_b)$.
The exceptional intersection form is negative definite. Adjunction
and crepancy give $E_a^2=2p_a(E_a)-2$, so each curve is smooth
rational of square $-2$. The off-diagonal entries are zero or one
by the two-by-two principal minors. Each row has at most three
entries equal to one. Otherwise a vector with value two at that
vertex, one at four neighbors and zero elsewhere would have
nonnegative square.

Write the surface pullback of $D$ as its strict transform plus
$\sum_a c_a E_a$ near this fiber. Orthogonality to all $E_a$ gives
$Qc=b$ with $b$ integral, since the strict transform is an integral
divisor on a smooth surface. The coefficients $c_a$ are constant
on each orbit and equal to the orders of $D$ at the corresponding
primes of $W$. Here passage to the generic fiber is localization
and the field extension is separable, so coefficients acquire no
ramification factors.

For orbits $I,J$ put $\bar Q_{IJ}=\sum_{b\in J}Q_{ab}$ with $a\in I$.
The sum is independent of $a$. This matrix represents $Q$ on the
subspace of vectors constant on each orbit. It is invertible since
$Q$ is invertible and preserves this subspace. Its size is at most
$r$ and all entries have absolute value at most three. The system
on this subspace has integral right hand side. Taking the least
common multiple of the absolute nonzero determinants of all integral
matrices with these bounds gives the asserted $q(r)$.
\end{proof}

\subsection{Termination}

\begin{proposition}\label{rat:termination}
Every sequence strictly directed by $B$ as above terminates.
If its current transform is not nef, a further strictly directed
step can be taken.
Thus $B$ has a nef transform after finitely many steps.
\end{proposition}

\begin{proof}
Suppose first that such a sequence is infinite. Each divisorial
contraction decreases the Picard number by one and each flip preserves
it. Thus at most $r=\rho(Y_0)$ primes are contracted. Every exceptional
valuation over any $Y_i$ with log discrepancy one has to be one of
these primes on $Y_0$, by crepancy and terminality of $Y_0$.

Consider the indices $i$ for which the new side of a flip has an
exceptional surface $S$. Choose one such surface for each of these
indices. Write $d$ for a Cartier index of $B$ on $Y_0$.

If $Y_i$ is regular at $\eta_S$, take the valuation $v$ of the ordinary
blowup at that point. Its log discrepancy on $Y_0$ is two, and
$g_i^v(B)>g_{i-1}^v(B)\ge0$. The order $v(B_i)$ is integral
since the integral Weil divisor $B_i$ is Cartier at the regular
generic point of $S$. If $v$ is also an ordinary surface blowup
on $Y_0$, the same holds for $v(B)$. Thus
\[
 1\le g_i^v(B)=v(B)-v(B_i)\le\sigma_v(B)
\]
by \eqref{rat:jump}, so only finitely many such valuations
occur by Lemma~\ref{rat:squares}.
The other valuations of log discrepancy two belong to the fixed
finite exceptional list in the proof of that lemma. In either case
the values $g_i^v(B)$ at these indices lie in $d^{-1}\Z$.

If $Y_i$ is singular at $\eta_S$, take an exceptional valuation $v$
of log discrepancy one centered at $S$ as in
Lemma~\ref{rat:denominators}. It belongs to the finite list of
contracted primes. Again $g_i^v(B)>g_{i-1}^v(B)$, and now
$g_i^v(B)\in(dq(r))^{-1}\Z$.

For each of the finitely many possible $v$, the values at the
indices at which it was chosen form a strictly increasing sequence
in a fixed discrete subgroup, bounded above by $\sigma_v(B)$.
This uses monotonicity also at intervening steps but requires no
denominator estimate at those steps. There are consequently only
finitely many indices with an exceptional surface on the new side.

After discarding a finite initial segment only flips of type $(2,1)$
remain. By the rank inequality of \cite[Lemma~2.3]{FujFlip}
(see also \cite[proof of Theorem~5-1-15]{KMM}), each such flip
strictly decreases the rank of the image of the surface cycle map
in degree-four homology. This nonnegative integer depends only on
the underlying projective fourfold, so the boundaries may vary.
Here the log flip is taken with its defining klt boundary, independently
of the auxiliary divisors used to compute \eqref{rat:jump}.
An infinite tail is impossible.

Finally suppose $B_i$ is not nef. Choose an ample rational divisor
$A$ sufficiently small that $B_i+A$ is still negative on some
curve. It is big, so take an effective rational representative
$\Delta\equiv B_i+A$. For small rational $\delta>0$ the pair
$(Y_i,\delta\Delta)$ is klt. The cone and contraction theorems give
a $(K_{Y_i}+\delta\Delta)$-negative elementary contraction. Its ray
is $B_i$-negative. A fiber-type contraction would give a covering
family of curves of negative $B_i$-degree, obtained by cutting
general fibers with very ample divisors, contrary to
pseudo-effectivity. A divisorial contraction gives the required
step. In the small case take the flip by
\cite[Corollary~1.4.1]{BCHM}. Write $a:Y_i\to T$ for the small
contraction and $a^+:Y_{i+1}\to T$ for its flip. Set
$J=K_{Y_i}+\delta\Delta$. The ratio
$\lambda=(B_i\cdot C)/(J\cdot C)$ on any contracted integral
curve is positive, rational and independent of $C$. Applying
\cite[Theorem~1.1(4)(iii)]{FujMMP} to a Cartier multiple of
$B_i-\lambda J$, which has degree zero on the contracted ray, gives
$B_i-\lambda J\sim_\Q a^*D_T$ for a $\Q$-Cartier divisor $D_T$.
The two models are isomorphic in codimension one, whence
$B_{i+1}-\lambda J^+\sim_\Q (a^+)^*D_T$, with $J^+$ the strict
transform. Relative ampleness of $J^+$ gives that of $B_{i+1}$. The usual $\Q$-factoriality
and Picard number statements for elementary klt steps apply here.
This constructs a further step whenever the transform is not nef.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rat:effectivity}]
Take a projective crepant $\Q$-factorial terminalization
$f:Y_0\to X$ by \cite[Corollary~1.4.3]{BCHM}. Choose an integral
Cartier divisor $D$ representing $mL$ for some positive integer $m$.
On $Y_0$ put
\[
 N=\sum_F\sigma_F(f^*D)F,\qquad
 B=f^*D-\lfloor N\rfloor .
\]
The pullback is pseudoeffective, and Lemma~\ref{rat:fixed} shows
that $B$ is an integral Weil divisor satisfying \eqref{rat:small}
and is pseudoeffective. By Proposition~\ref{rat:termination} it has
a nef transform $B_n$. This is a rational Cartier divisor on a
projective klt fourfold with $K_{Y_n}\equiv0$. Apply
\cite[Corollary~1.2]{NSA} to $(Y_n,0)$ to obtain a semiample rational
Cartier divisor $P\equiv B_n$. On the common resolution the actual
difference
\[
                  E=p_0^*B-p_n^*B_n
\]
is effective and rational by \eqref{rat:jump}. Take $k$ sufficiently
divisible and $G\in |kP|$. Then
\[
  \frac{1}{m} f_*\left((p_0)_*
        \left(\frac{1}{k}p_n^*G+E\right)+\lfloor N\rfloor\right)
\]
is effective and numerically equivalent to $L$. Pushforward here
respects numerical equivalence by the same exceptional difference
argument as above, since the targets are $\Q$-factorial.

Suppose $L$ is movable. Then $N_\sigma(X,D)=0$ by
\cite[Section~2.2]{SqDruel}. By \cite[Lemma~3.4(1)]{LXNZ},
$N=N_\sigma(Y_0,f^*D)$ is $f$-exceptional. By
Lemma~\ref{rat:fixed}, the negative part of $B$ is
$N-\lfloor N\rfloor$. Hence $\sigma_F(B)=0$ for each prime $F$
on $Y_0$ dominating a divisor on $X$. By \eqref{rat:jump} and
strict increase at a divisorial contraction, no such $F$ can be
contracted and $(p_0)_*E$ is also $f$-exceptional.

Consequently the members $(fp_0)_*p_n^*G$ alone represent $kmL$.
They form a linear system, since ratios of sections are rational
functions in the common function field and principal divisors
push forward to principal divisors. For each prime on $X$ the
corresponding valuation is a prime on $Y_n$, so freeness of $|kP|$
excludes a fixed prime on $X$. Taking products of sections after
clearing the Cartier index of one member gives a Cartier system
with the same properties. If $L\ne0$, then $P$ is numerically
nonzero by the displayed pushforward formula. The free system has
a nonconstant section ratio and the same ratio defines a nonconstant
rational function on $X$. This proves the assertion about the image.
\end{proof}

\begin{remark}\label{rat:terminal}
If $X$ itself is terminal and $L$ lies in the closed movable cone,
one may take $f$ to be the identity. No prime can be contracted,
so the nef transform is obtained by small modifications alone.
The argument up to the nef transform is independent of numerical
semiampleness. For the existence of an effective representative alone
it suffices to assume numerical nonvanishing for rational nef classes
on the final canonical model.
\end{remark}

\section{Covering families and rational classes in nef faces}\label{fb:section}

Let $X$ be a smooth complex projective fourfold with $K_X\sim 0$ and
$h^1(X,\OO_X)=0$. Write $A$ for a very ample divisor and $n(D)$ for the
dimension of the base of the nef reduction of a nef real class $D$.
For a possibly singular integral subvariety $F$ we may compute
$\nu(D|_F)$ on a resolution. A covering family has integral general
member and dominant evaluation.

\begin{theorem}\label{fb:family}
Suppose that $v=\nu(D)\in\{2,3\}$ and $n(D)>v$. Put $k=4-v$.
If some covering family of proper subvarieties has general member $F$
with
\[
                     \dim F-\nu(D|_F)\ge k ,
\]
then there is a nonzero rational nef class $N$ on $X$ such that
$D-\eps N$ is nef for some $\eps>0$. In particular this conclusion
holds if a nonzero linear system of positive dimension without fixed
components has class $M$ satisfying $D^v A^{3-v}M=0$.
\end{theorem}

The conclusion puts $N$ in the smallest face of $\Nef(X)$ containing
$D$, since $D=(D-\eps N)+\eps N$. For the assertion about a linear
system, take a pencil without common prime components. The components
of a general member have zero intersection with $D^vA^{3-v}$ by
nonnegativity. A component of the geometric generic member spreads
out, after a finite base change, to give a covering family of divisors.
Indeed it varies, and a varying family of divisors covers $X$.

\subsection{A consequence of the cone conjecture in lower dimensions}

We first record how the lower-dimensional cone conjecture controls
vanishing along a fixed valuation. The threefold input in the next
lemma is the effective nef assertion of \cite[Theorem~A]{Li}.
Only the covering of the ample cone by translates is needed.

\begin{lemma}\label{fb:rigid}
Let $T$ be a projective $\Q$-factorial klt variety of dimension
$d\in\{2,3\}$ over $\C$ with $K_T\equiv0$. Let $J$ be very ample and
$L$ nef of numerical dimension $0<r<d$. Assume that there is no
covering family of prime divisors $W$ satisfying
$L^rJ^{d-r-1}W=0$. There are automorphisms $g_i$ of $T$ with
$g_i^*L\to0$. More precisely, for any fixed finite list of nonzero
rational nef classes $Q_j$, every sequence of expressions
\[
     g_i^*(L+t_iJ)=\sum_j b_{ij}Q_j,\qquad
     g_i\in\Aut(T),\quad t_i\downarrow0,\quad b_{ij}\ge0
\]
satisfies $\sum_j b_{ij}\to0$.
On every smooth projective birational modification
$a:V\to T$ one has
\begin{equation}\label{fb:order}
 G\ge0,\qquad a^*L-G\ \text{pseudoeffective}
                          \quad\Longrightarrow\quad G=0 .
\end{equation}
\end{lemma}

\begin{proof}
The surface and threefold cone theorems
\cite[Theorem~5.1]{XuSurf} and \cite[Theorem~A]{Li} provide
such expressions for a suitable list. For each nonzero rational
nef $N$, numerical semiampleness \cite[Corollary~1.2]{NSA} gives a
semiample rational representative. Thus $L^rJ^{d-r-1}N>0$, since
otherwise the moving components of a free multiple would violate
the hypothesis. As $L^{r+1}=0$, this excludes nonzero rational
classes in the minimal nef face of $L$. Lemma~\ref{height:shrink}
gives both convergence assertions.

Suppose now $G$ contains $\lambda F$ for a prime $F$ and
$\lambda>0$. Choose $0<\lambda'<\lambda$ rational. For the sequence
$g_i$ just obtained choose $s_i\downarrow0$ with $s_i g_i^*J\to0$.
Since $a^*J$ is big, $a^*(L+s_iJ)-\lambda' F$ is big. We can choose
ample rational Cartier classes $B_i$ close enough to $L+s_iJ$ that
$a^*B_i-\lambda' F$ is big and $g_i^*B_i\to0$. Choosing actual
rational representatives, take an effective rational divisor
linearly equivalent over $\Q$ to $a^*B_i-\lambda' F$, add
$\lambda' F$ and push down. This gives
\[
              \Delta_i\sim_\Q B_i,\qquad
              \Delta_i\ge0,\qquad a^*\Delta_i\ge\lambda' F.
\]
The pullback assertion holds because the principal terms in the
linear equivalence are given by the same rational functions.

Fix a closed point $z\in F$, set $x=a(z)$, and use the divisorial
valuation $w$ of the blowup of $z$ on $V$. Izumi's inequality on the
normal germ $(T,x)$, as recalled by Boucksom, Favre and Jonsson
\cite[Introduction]{BFJ}, gives
\[
           \lambda'\le w(\Delta_i)\le C\,\ord_x(\Delta_i).
\]
Here the ordinary order is taken on a Cartier multiple and divided
by that multiple for this inequality. The constant is independent of
the multiple. The same order on this multiple is preserved by
pullback under $g_i$ at $g_i^{-1}(x)$. It is bounded above by the
$J$-degree of the pulled back divisor, by cutting with $d-1$ general
hyperplanes through the point and passing to a branch of the
resulting curve. In fact the local equation restricts to at least
the given order on that branch. After division this gives
$J^{d-1} g_i^*B_i\ge\lambda'/C$, a contradiction.
\end{proof}

\subsection{The canonical divisor of a general fiber}

\begin{lemma}\label{fb:canonical}
Let $S$ be smooth projective of dimension $d\in\{2,3\}$ over $\C$.
Assume $K_S\sim_\Q E\ge0$ with $E$ rational, and let $L$ be nef
of numerical dimension $0<r<d$. Suppose $L-\delta E$ is
pseudoeffective for some $\delta>0$, and that no covering family of
prime divisors $W$ on $S$ has $\nu(L|_W)<r$. Then $E=0$ and
\eqref{fb:order} holds for $L$.
\end{lemma}

\begin{proof}
Write $H$ for a very ample divisor, chosen anew on every model.
Testing the pseudoeffective difference with $L^rH^{d-r-1}$ gives
$L^rH^{d-r-1}E=0$. In particular $\nu(L|_W)<r$ for every component
$W$ of $E$.

We run a canonical minimal model program, allowing the nef class
to change before a step. On each $\Q$-factorial terminal model we
keep $K_S\sim_\Q E\ge0$, the condition on the components of $E$,
the numerical dimension of $L$ and the exclusion of the indicated
covering families. The original pseudoeffective difference is saved
on the initial model.

Whenever there is a $K_S$-negative extremal ray annihilated by
$L$, perform its contraction or flip. All contracted curves are in
$\operatorname{Supp} E$, so a contraction of fiber type is excluded.
The hyperplane annihilating the extremal ray has a basis of Cartier
classes. By \cite[Theorem~1.1(4)(iii)]{FujMMP} they descend to the
contraction target. Thus $L$ descends by real linearity, and pulling
it back on the other side of a flip gives equal pullbacks on a
common resolution. This preserves its numerical dimension
and the numerical dimension of its restriction to every surviving
prime divisor. A covering family on the new model has a covering
strict transform on the old one. We use the pushforward of $E$ for
the next canonical representative.

Suppose $E\ne0$ and there is no such ray. Then
\begin{equation}\label{fb:closedface}
             K_S\ge0\quad\text{on}\quad
             \overline{\operatorname{NE}}(S)\cap L^\perp .
\end{equation}
Indeed any negative class in that face would give a negative
extremal ray in the same face, by minimizing on a compact ample
slice. If $r=1$, then $L$ is numerically trivial on every component
of $E$. A $K_S$-negative ray would automatically be annihilated by
$L$. Thus $K_S$ is nef and semiample by abundance \cite[Corollary~4.10]{FujAb}. Since $E\ne0$
its Iitaka dimension is positive. The components of a varying
member of a free multiple all have zero intersection with
$LH^{d-2}$, a contradiction.

It remains to consider $(d,r)=(3,2)$. We have $L^2E=0$.
The curve class $LE$ belongs to the closed face in
\eqref{fb:closedface}, so $LE^2\ge0$. The mixed Hodge index
inequality gives the reverse bound. Indeed the form
$(B,C)\mapsto LBC$ has at most one positive direction, and the
isotropic vector $L$ is outside its radical since $L^2H>0$.
Thus $LE^2=0$.

Since $L^2E=LE^2=0$, Lemma~\ref{fc:rad} puts $E$ in
$W=\R L+\operatorname{rad}(L(-)(-))$. Let $Z_i$ be the primes
on which $L$ is numerically trivial. Lemma~\ref{fc:projection}
and Theorem~\ref{fc:face} give
\[
       U=E+\sum_i b_i Z_i,\qquad U|_{Z_i}\equiv0,\qquad
       L^2U=LU^2=U^3=0 .
\]
The coefficients are rational and nonnegative. In fact the system
for $b$ has matrix $(-HZ_iZ_j)_{ij}$ and right hand side
$(HEZ_i)_i\ge0$ by \eqref{fb:closedface}. This positive definite
matrix has nonpositive off-diagonal entries, hence its inverse has
nonnegative entries (expand the inverse after dividing by a large
scalar as a geometric series). In particular $U$ is effective.
For each component $W$ of $U$ distinct from all the $Z_i$ we have
\begin{equation}\label{fb:restr}
                         U|_W\equiv a_W L|_W .
\end{equation}
Indeed $L|_W$ is a nonzero isotropic nef class on the surface and the
two small opposite perturbations by $U$ are nef there, so the Hodge
index theorem on a resolution gives proportionality.

We claim that $U$ cannot be nef. For sufficiently small rational
$\eta>0$, the pair $(S,\eta U)$ is klt. Every component of
$E+\eta U\sim_\Q K_S+\eta U$ has zero intersection with $L^2$.
Its Iitaka dimension is therefore zero, since two independent
sections of a multiple give a varying prime component with that
same vanishing. A good minimal model of this threefold pair exists
by the three-dimensional minimal model program and log abundance on the resulting minimal model \cite[Corollary~4.10]{FujAb}.
There the pushforward of $E+\eta U$ is effective and
$\Q$-linearly trivial, hence zero. On a common resolution the total
pullback of $U$ is thus a nonzero effective divisor exceptional
over this good minimal model. Here we used that a minimal model
program extracts no divisors. Nefness would contradict the negativity
lemma.

It follows from effectivity and \eqref{fb:restr} that some
$a_W<0$. Set
\[
          t=\min_{a_W<0}(-1/a_W),\qquad L'=L+tU .
\]
Then $L'$ is nef by restriction to the components and by effectivity
on curves outside the support. The cubic identities give $(L')^3=0$,
and $(L')^2H-L^2H=t(L'+L)UH\ge0$. On the components of $E$ we
still have $(L')^2W=0$. For all primes $V$ outside the list of
components of $U$ we have
$(L')^2V-L^2V=t(L'+L)UV\ge0$, which preserves the exclusion of
covering families. At a component $W$ attaining the minimum,
$L'|_W\equiv0$ and
\[
             K_SWH=UWH-\sum_i b_i Z_iWH
                    \le a_W LWH<0.
\]
Thus the new class admits an immediate $K_S$-negative step. Every
positive change of class is followed by such a step. All actual
flips are canonical flips. For both this program and the auxiliary
one, termination in dimension three follows from
\cite[Theorem~1]{NbHM}. The boundaries are rational, the effective
representatives give weak Zariski decompositions with nef part zero,
and there are no flips in dimension two. In particular the real
coefficients in $L'$ do not occur in the boundary of either program.
The process must therefore end with $E=0$.

Denote the final model by $T$, its nef class by $L_T$, and return
to the original notation $S,L,E$ at the start. On a common smooth
resolution $S\xleftarrow{a}V\xrightarrow{b}T$ dominating the finitely
many intervening graphs we have
\[
             b^*L_T\equiv a^*L+G,\qquad G\ge0 ,
\]
since every change of class added an effective real divisor. Hence
$b^*L_T-(G+\delta a^*E)$ is pseudoeffective. Lemma~\ref{fb:rigid}
applies to $T$ with the preserved exclusion of covering families.
It gives $G=0$ and $E=0$. Applying that lemma on the original
smooth $S$ now gives \eqref{fb:order} there as well.
\end{proof}

\subsection{From the incidence variety to an almost holomorphic map}

We prove Theorem~\ref{fb:family} using the fiber bound
\eqref{fc:fiber} repeatedly.

For any covering family with member of dimension $d$, take its
parameter image in the Chow variety and cut the closure down to
dimension $4-d$ by general very ample sections. The resulting
incidence variety still dominates $X$, since the dimension cut away
equals the dimension of the parameter locus through a general point.
One may first work over the open set of integral members. The part
of a general evaluation fiber in its complement has strictly smaller
dimension and is avoided by the cut. Thus after taking a dominating
component the evaluation is generically finite. Applying
\eqref{fc:fiber} to the pullback of $D$ gives
\[
                        d-\nu(D|_F)\le k .
\]
Choose a family of smallest $d$ realizing equality, and put
$b=4-d$ and $r=d-k$. Then $r>0$. Otherwise a subvariety of dimension
$k$ through a very general point would be numerically trivial for $D$.
It would lie in the closure of a fiber of the nef reduction, whose
dimension is $4-n(D)<k$. For this containment one cuts a curve
through the point with nonconstant image if the restriction of the
nef reduction to the subvariety is nonconstant. Consequently
$d=2$ or $3$.

We claim that the evaluation after the parameter cut is birational.
If its degree exceeds one, resolve an off-diagonal component of the
fiber product over $X$ dominating $X$. Write $p_0:Y\to X$ for the
resulting generically finite morphism, $P=p_0^*D$, and $H_1,H_2$
for the two pullbacks of a very ample parameter divisor. Each
projection dominates the original incidence variety generically
finitely. Thus every general fiber component for either parameter
map dominates the corresponding general member generically finitely.
Indeed, the complement of the locus where the projection is
quasi-finite has dimension at most three. In a general fiber
over the parameter space it has dimension at most $d-1$.
Every component of the fiber has dimension $d$, hence meets
the quasi-finite locus and dominates the integral member.
It follows from \eqref{fc:fiber} that $\nu(P+H_i)=v$. We also have
\[
                         \nu(P+H_1+H_2)=v .
\]
Indeed, on a general complete intersection of dimension $v+1$ the
class $P^v$ is nonzero and tests nonnegatively on effective divisors.
It annihilates each summand, so their sum cannot be big there.

The image of the joint parameter map has dimension $c>b$. Otherwise
a general component of a joint fiber, of dimension $d$, would
dominate a $d$-dimensional subvariety common to two distinct integral
members. We have $c\le v$ by the last numerical dimension equality.
Expanding the $(v+1)$-st power against an ample class $J$ on $Y$
gives
\[
               P^{v+1-c}(H_1+H_2)^c J^{3-v}=0 .
\]
On the components of a general joint fiber the numerical dimension
is therefore at most $v-c$. Their images through general points
have dimension $4-c<d$ and form a covering family, after a finite
base change to distinguish the components. This contradicts
minimality of $d$.

We obtain a rational fibration $\phi:X\dashrightarrow B$ with $B$
normal projective of dimension $b$, whose general fibers have the
selected members as closures. The generic fiber is geometrically
integral. Embed $B$ by a very ample divisor $H$, remove the fixed
prime components from the defining system on $X$, and denote its
class by $M$. Resolve just the base ideal to obtain
$X\xleftarrow{p}V\xrightarrow{q} B$ with $V$ smooth and
\[
            p^*M\sim q^*H+F_0,\qquad
            K_V\sim E_0,\qquad F_0,E_0\ge0 .
\]
Both supports are the union of all $p$-exceptional primes. In fact
the centers of all the blowups can be taken over the base locus,
so the ideal has positive order at each exceptional valuation,
and the discrepancies over $X$ are positive. By \eqref{fc:fiber}
we have $\nu(p^*D+q^*H)=v$, whence $D^vA^{k-1}M=0$ by projection.

There is a fixed $\delta>0$ with
\begin{equation}\label{fb:morse}
                        D-\delta M\ \text{pseudoeffective}.
\end{equation}
To see this put $P_t=D+tA$. The algebraic Morse inequality \cite[Proposition~3.3]{BFJVol} for the
two nef classes on $V$ gives
\begin{align*}
 \vol_V(p^*P_t-\delta q^*H)
    &\ge P_t^4-4\delta P_t^3M\\
    &=\binom4v t^k\big(D^vA^k-v\delta D^{v-1}A^kM\big)+O(t^{k+1}).
\end{align*}
For each $\delta$ making the parenthesis positive, push down and
let $t\downarrow0$.

Write $S$ for the smooth geometric generic fiber and
$L=(p^*D)|_S$, of numerical dimension $r$. On it we have
$K_S\sim E_0|_S$. Restriction to the geometric generic fiber
is continuous on numerical divisor spaces. Each test curve there
spreads out over an open subset of a generically finite base change,
where its degree is constant by flatness. Thus numerical triviality
on the total space implies numerical triviality after restriction.
The map is linear between finite-dimensional spaces. Restriction of \eqref{fb:morse} after pullback
gives $L-\delta F_0|_S$ pseudoeffective, by first restricting
effective approximations. This also holds with $E_0|_S$ in place
of $F_0|_S$ after decreasing $\delta$, by equality of supports.
There is no covering family of primes $W$ on $S$ with
$\nu(L|_W)<r$. Such a family spreads out after a finite extension
of $\C(B)$ and gives a covering family on $X$ of dimension $d-1$
and numerical dimension at most $r-1$, contrary to minimality.
More explicitly, the parameter variety, incidence and polarization
used to test the vanishing of the $r$-th power descend to a finite
extension. Spread these data over an open set of a generically finite
cover of $B$ and shrink the incidence parameters to obtain a flat
family of integral members. The intersection vanishing persists by
flatness. General members meet the isomorphism locus of $p$ and
retain their dimension and numerical dimension under pushforward.

We can use Lemma~\ref{fb:canonical} on $S$, since
$\overline{\C(B)}$ is abstractly isomorphic to $\C$ by equality of
transcendence degrees. Thus $E_0|_S=0$ and \eqref{fb:order} holds.
In particular all exceptional divisors of $p$ are vertical. Over a
nonempty open set of $B$ the fibers avoid the whole exceptional
locus, so the rational map is almost holomorphic. In particular
$K_S\sim0$ and $J=(p^*A)|_S$ is very ample.

The inequality $0<r=d-(4-v)$ leaves the triples
$(v,d,r)=(2,3,1),(3,3,2),(3,2,1)$. The same argument will now
work over either a curve or a surface.

\subsection{A vertical nef class from the generic fiber}

Put $K=\C(B)$, and let $S_\eta$ denote the generic fiber
over $K$, before algebraic closure. Let $U\subset N^1(X)_\R$ be
the span of all primes vertical over $B$. We need the exact sequence
for actual line bundles
\begin{equation}\label{fb:pic}
 0\longrightarrow U\longrightarrow N^1(X)_\R
  \xrightarrow{R}\operatorname{Pic}(S_\eta)\otimes_\Z\R
  \longrightarrow0 .
\end{equation}
Indeed $h^1(X,\OO_X)=0$ identifies the middle space with
$\operatorname{Pic}(X)\otimes_\Z\R$. Since $p$ has no horizontal
exceptional prime, the horizontal primes on $X$ correspond bijectively
to primes on $S_\eta$. Principal divisors are computed in the same
function field. These observations prove exactness and show that an
effective rational divisor on $S_\eta$ admits an effective rational
lift. The sequence commutes with the action of $\Aut(S_\eta/K)$.
These automorphisms give birational self-maps of $X$ over $B$,
which are isomorphisms in codimension one by
\cite[Theorem~1]{KawFlops} applied to $(X,0)$ over a point.

Let $\cP$ be the closed pseudoeffective cone of $X$. We have
\begin{equation}\label{fb:vertical}
 0\ne M\in\operatorname{int}_U(\cP\cap U),\qquad
 \#\operatorname{im}\big(\Aut(S_\eta/K)\to\operatorname{GL}(U)\big)
      <\infty .
\end{equation}
In fact if a vertical prime $Z$ has center $C$ on $B$, a sufficiently
high multiple of $H$ has a member containing $C$, giving an effective
representative of $mM-Z$ for some $m$. Taking finitely many such
primes spanning $U$ proves the interior assertion. Automorphisms over
$K$ preserve the center $C$ of the restricted valuation. All images
of $Z$ are therefore divisorial components of the proper closed set
$p(q^{-1}(C))$. Apply this to a basis to see finiteness.

Take $x_i=D+t_iA$ with $t_i\downarrow0$. Apply
Lemma~\ref{cv:lift} to $q:V\to B$ and the actual real line bundles
$R(x_i)$ on $S_\eta$. Indeed $S_\eta$ is smooth, projective and
geometrically integral. Its geometric canonical bundle is trivial,
so the cone theorem on the geometric fiber follows from
\cite[Theorem~5.1]{XuSurf} in dimension two or \cite[Theorem~A]{Li}
in dimension three. Numerical semiampleness supplies the required
effective representatives. Moreover $h^1(V,\OO_V)=h^1(X,\OO_X)=0$,
so the error from the connected Picard group of the total space
in Lemma~\ref{cv:lift} vanishes. The geometric generic fiber is
integral and $B$ is normal, so Stein factorization gives connected
fibers for $q$. The classes $R(x_i)$ are ample since $L$ is nef
and $J$ is very ample. We obtain
\[
  \sigma_i^* R(x_i)=\sum_j b_{ij}Q_j
     \quad\text{in }\operatorname{Pic}(S_\eta)\otimes_\Z\R,
  \qquad \sigma_i\in\Aut(S_\eta/K),\quad b_{ij}\ge0 ,
\]
for a fixed finite list of effective rational divisors $Q_j$.
In the construction of Lemma~\ref{cv:lift} these are translates
of representatives of rational nef generators, so after discarding
zeros their geometric numerical classes are nonzero and nef.
The equality restricts numerically to
$\sigma_i^*(L+t_iJ)=\sum_j b_{ij}[Q_j]$ on $S$. Hence
$\sum_j b_{ij}\to0$ by Lemma~\ref{fb:rigid}, using the exclusion
of covering families on the geometric generic fiber.

Let $g_i$ act by pullback under the birational map of $X$ induced
by $\sigma_i$, so $Rg_i=\sigma_i^*R$ on divisor classes.
Taking closures of the $Q_j$ on $X$ and using
\eqref{fb:pic}, we obtain
\[
               g_ix_i=v_i+e_i,\qquad v_i\in U,\quad
               e_i\in\Pi,\qquad e_i\to0 ,
\]
where $\Pi\subset\cP$ is fixed and rational polyhedral. By
\eqref{fb:vertical}, passing to a subsequence and composing on the
left with a fixed inverse, we can arrange that $g_i$ fixes $U$
pointwise. The same change is made on $v_i,e_i,\Pi$. Both
\[
          v_i+e_i-\delta M\in\cP,\qquad
          x_i-v_i=g_i^{-1}e_i\in\cP
\]
hold by \eqref{fb:morse} and invariance of $\cP$. Their sum is
bounded, so both sequences are bounded since $\cP$ is pointed.
After extraction $v_i\to w$ with $w-\delta M\in\cP\cap U$. Thus
$w$ is a nonzero interior point relative to $U$.

Choose a rational polyhedral cone $\Pi_0\subset\cP\cap U$ containing
a neighborhood of $w$ in $U$. For large $i$,
$g_i x_i\in(\Pi_0+\Pi)\cap g_i\Nef(X)$. By
Theorem~\ref{cv:chambers}, after extraction this intersection is
a single rational polyhedral cone. It contains the limit $w$ and
eventually $2g_i x_i-w$, as one sees from its finitely many linear
inequalities. Undoing each marking and passing to the limit gives
\[
                           w,\quad 2D-w\in\Nef(X).
\]
Finally $\Pi_0\cap\Nef(X)$ is rational polyhedral by the same theorem.
Any generator occurring with positive coefficient in an expression
of $w$ in this cone gives the required $N$. This completes the
proof of Theorem~\ref{fb:family}.\qed

\section{Galois covers of products}\label{pre:galois}

We record a construction for the finite quasi-\'etale covers
arising from the singular Beauville--Bogomolov decomposition
\cite[Theorem~1.5]{HP} and \cite[Proposition~12.10]{GGK}. We use it both for a fixed target and for varying
targets. In dimension four we need the abelian case, a product
of two surfaces and a product of an elliptic curve with a
threefold of restricted holonomy $\SU(3)$. After passing to
further product covers, each surface is abelian or a singular K3
surface with no reflexive one-forms on any further quasi-\'etale
cover. If both surfaces are abelian we use the torus case.

A torus cover can be made Galois by purity over the torus. For two
factors we explain the product version of this assertion. Remove
closed sets of codimension at least two so the cover is finite
\'etale between smooth open sets. The upstairs fundamental group
is a product $A_1\times A_2$ of the fundamental groups of the
regular loci of the factors. Let $N$ be its normal core in the
downstairs group and $N_j=N\cap A_j$. Then $N_1\times N_2$ has
finite index in $N$ and corresponds to a product cover, obtained
by normalization. The two distributions on the cover for $N$ are
permuted by its deck group. Indeed for two surfaces the space of
reflexive two-forms has dimension two, by pullback from the original
product and injection into the space upstairs on the product cover.
At least one factor is a singular K3 with no one-forms even on
further covers. If $\omega_i$ are the two pullbacks, the
square of $s\omega_1+t\omega_2$ equals
$2st\,\omega_1\wedge\omega_2$. The two square-zero lines of
forms recover the distributions as kernels. In the elliptic and
threefold case the restricted holonomy $\SU(3)$ of the threefold
precludes one- and two-forms even on further quasi-\'etale covers \cite[Corollary~4.8 and Theorem~8.2]{GGK}.
The one- and three-form lines thus recover the two distributions
separately. Over the \'etale open set, the leaves are the connected
components of the inverse images of factor slices. Indeed integral
manifolds of either distribution have constant complementary
projection. Choose a point whose translates all lie over general
slices, possible since the deck group is finite. Removing sets of
codimension at least two from these slices leaves their fundamental
groups unchanged. By covering theory the image in $N$ of the
fundamental group of a leaf of type $j$ is $N\cap A_j=N_j$,
independently of basepoint paths since $N_j$ is normal in $N$.
Conjugation by the downstairs group therefore permutes the $N_j$.
In particular $N_1\times N_2$ is normal downstairs. The resulting
Galois action preserves the factors up to permutation, since each
component map is constant along the complementary general slices.
The resulting factor maps extend by restriction to fixed general
slices, also for the inverse.

\section{Degrees, tensor twists and integral correction}\label{pre:norm}

For the normalized quadratic form and the use of tensor twists
in dimension three compare \cite[Sections~1.1 and~2.1--2.2]{Li}.
Here we allow singular models and arbitrary tensor orders.

For an ample class $P$ of volume one on a $\Q$-factorial canonical
fourfold $Z$ with $K_Z\sim0$, put
\[
 h_P(x)=P^3x,\quad Q_P(x,y)=P^2xy,\quad
 |x|_P^2=2h_P(x)^2-Q_P(x,x),\quad e_P=\widehat c_2(Z)P^2 .
\]
The index theorem makes this a Euclidean norm. We call an integral
Weil divisor $M$ a twist of order $a$ if
\[
 H^0(Z_{\reg},T_{Z_{\reg}}^{\otimes a}\otimes\OO(M))\ne0 .
\]
An order-zero twist is effective by normality. A twist of positive
order is pseudoeffective. Indeed on a
resolution a section gives a generically nonzero map from a cotangent
tensor power to the strict transform of the line bundle after addition
of an exceptional divisor to the target. Its rank-one image has
pseudoeffective determinant by generic semipositivity
\cite[Theorem~1.3]{CP}, since the canonical divisor of the resolution is
pseudoeffective. Add back the divisorial zeros and push down.
We call a section saturated here if its divisorial zero part is empty.

\begin{lemma}\label{log}
For a prime $F$ or a twist $F$ admitting a saturated section of
order $a\ge1$, respectively, one has
\[
 Q_P(F,F)\ge -2c e_P-h_P(F)^2,\qquad
 c=1\quad\text{or}\quad c=a4^{a-1}.
\]
\end{lemma}
\begin{proof}
Take $P$ rational up to scale and use the quotient charts in codimension
two. For a prime use $T\to\OO_F(F)$ given by differentiating a local
equation. For a twist use $(\Omega^1)^{\otimes a}\to\OO(F)$.
The image has first Chern class $F$ and second Chern character
$F^2/2$ minus an effective codimension-two cycle. In the prime case
this follows from $\OO\to\OO(F)\to\OO_F(F)$ and generic smoothness
of the reduced divisor in each chart. In the twist case it follows
from saturation. The ambient sheaf has second Chern character
$-c\widehat c_2$ and is semistable of slope zero \cite[Theorem~8.1(8.1.1)]{GGK}.
Filter the kernel by its Harder--Narasimhan filtration refined into
stable factors of ranks $r_j$ and degrees $d_j$. All $d_j\le0$ and
$\sum d_j=-h_P(F)$. On a smooth quotient chart intersect the
successive generic subspaces of the pulled-back filtration with the
kernel of the actual map on that chart. This gives an equivariant
saturated filtration with torsion-free successive quotients. In
codimension one the chart map is \'etale, so the filtration there
agrees with the ordinary pullback. The double dual of each quotient
therefore agrees with the reflexive pullback of the corresponding
stable hull downstairs, since both are reflexive and agree in
codimension one. Stability downstairs is unchanged by taking this
hull, as is the degree. Passing to the double dual on a chart adds
a nonnegative codimension-two length to the second Chern character.
Applying the rational Bogomolov--Gieseker
inequality \cite[Theorem~6.1]{GKPT} to these stable hulls, and the index
theorem to their determinants, gives
\[
 \ch_2(\ker)P^2\le \sum_j d_j^2/(2r_j)\le h_P(F)^2/2 .
\]
For rank one the same estimate follows directly from the determinant.
Add the image term and use continuity in $P$.
\end{proof}

For a projective klt variety $Z$ of dimension $m=3$ or $4$ with
$K_Z\equiv0$ and nef classes $P_1,\ldots,P_{m-2}$, we will use
\[
 \widehat c_2(Z)P_1\cdots P_{m-2}\ge0 .
\]
Indeed, $\Omega_Z^{[1]}$ is generically semipositive by
\cite[Proposition~2.9]{NbLT}. Its determinant is numerically
trivial, so it is semistable for every ample multipolarization.
First let the $P_i$ be ample Cartier divisors and take a further
ample Cartier divisor $H$. Apply \cite[Theorem~7.6]{LanMixed}
with zero boundary, zero Higgs field and the ordered polarization
$(H,P_1,\ldots,P_{m-2})$. Here $H^2P_1\cdots P_{m-2}>0$, and
the discriminant pairs with the remaining $m-2$ factors.
The klt assumption gives quotient singularities in codimension two,
where the Chern numbers of \cite[Section~7]{LanMixed} agree with
those of Section~\ref{pre:orbifold}. This gives
the assertion since duality preserves the second $\Q$-Chern class
(see also \cite[(2.3.2)]{NbLT}). The nef case follows by continuity.
\begin{lemma}\label{subtract}
On a normal projective $\Q$-factorial fourfold let $P$ be any
ample class and $B=\sum b_jF_j$ an effective real divisor with
$F_j$ prime. For $u\ge0$, set $d_j=P^3F_j$. Then
\[
 \vol(P-uB)\ge P^4-4\sum_j b_j\int_0^u
     \frac{(P^2(P-sB)F_j)_+^3}{d_j^2}\,ds .
\]
\end{lemma}
\begin{proof}
Set $D_s=P-sB$. As long as $D_s$ is big,
\[
 -\frac{d}{ds}\vol(D_s)
 \le 4\sum_j b_j\vol_{F_j}(D_s|_{F_j}).
\]
Take a projective log resolution $p$ of the support on the
fourfold. Volumes on the fourfold and on each prime are unchanged
under birational pullback \cite[Proposition~4.3]{Mur}. For rational
$P,B,s$, clear denominators of $p^*D_s$ and use homogeneity in
\cite[Theorems~A and~B]{BFJVol}. The differential in direction
$p^*B$ is four times the sum of the restricted volumes along its
prime components, weighted by their coefficients. Each restricted
volume is bounded by the volume of the restriction. This last volume
vanishes on every exceptional component since it pulls back from
a variety of dimension at most two. Continuity of the differential
on the big cone and of volume gives the real case.
On a resolution of $F_j$, concavity of the cube root of volume
and its differential at the pullback of $P|_{F_j}$ give
\[
 \vol_{F_j}(D_s|_{F_j})^{1/3}
 \le (P^2D_s F_j)_+/d_j^{2/3}.
\]
This bound is automatic if the restriction is not big. Integrate up to $u$ or the first
boundary point of the big cone, whichever comes first, and use
continuity and nonnegativity of the integrand.
\end{proof}

We return to the volume-one class $P$ on the $\Q$-factorial
canonical fourfold $Z$ fixed at the start of this section.
\begin{lemma}\label{correct}
There are constants $\delta>0,C$ depending only on the Picard number
such that if $|N-tP|_P\le\delta t$, $t>0$, one may add a nonnegative
combination of primes of degree at most $\sqrt{e_P}$ to $N$ to obtain
a big class. When $N$ is integral Cartier on a smooth variety the
coefficients may be integral and the final degree is at most
$C(t+\sqrt{e_P})$.
\end{lemma}
\begin{proof}
First suppose $h_P(U)=0$ and $|Q_P(U,F)|\le h_P(F)$ for every
prime. Then $P\pm U/16$ are big. Otherwise let $r\le1/16$ be the
first distance to the boundary along the two signs, choosing the
negative sign for the nearer boundary. For $0<r'<r$ take an
effective real representative $B$ of the big class $P+r'U$.
Then
$Q_P(P-sB,F)\le(1-(1-r')s)h_P(F)$. Lemma~\ref{subtract}
at $u=1/2$ gives
\[
 \vol((P-r'U)/2)\ge
 \frac{((1+r')/2)^4-r'}{1-r'} .
\]
The limit is positive, a contradiction.

Write $F=dP+f$ with $f\perp P$ in the Hodge norm. By
Lemma~\ref{log}, $|f|_P^2\le2d^2+2e_P$. The primes for which
$|f|_P>2d$ have $d<\sqrt{e_P}$. Distinct such primes have unit
primitive parts of scalar product less than $1/4$ since $P^2FF'\ge0$.
Packing bounds their number $m$ in terms of $\rho(Z)$.
Let $T$ have columns $f_j/d_j$ for these primes. For $N=aP+v$,
$v\perp P$, invert only the singular values of $T$ at least one.
This gives
\[
 v=Tb+v_0,\qquad
 \max(\|b\|,|v_0|_P,\|T^*v_0\|)\le |v|_P .
\]
Consequently $|Q_P(v_0,F)|\le2|v|_P h_P(F)$ for every prime.
Choose $\delta$ so $1-(1+\sqrt m)\delta>32\delta$ uniformly.
Then $(a-\sum b_j)P+v_0$ is big by the first paragraph. The
remaining coefficients $b_j/d_j$ can be made nonnegative by adding
$\lceil\max(0,-b_j/d_j)\rceil F_j$. The degree cost is at most
$\sqrt m|v|_P+m\sqrt{e_P}$.
\end{proof}

\section{Jet determinants, small curves and the upper Chern bound}\label{jetsec}

For polarized canonical varieties $(Z_i,H_i)$ with $H_i^4\to1$
we use the condition
\begin{equation}\label{gap}
 \inf\{H_i^3B:B\not\equiv0\text{ a twist of order }a\}
 \longrightarrow+\infty\quad\text{for each fixed }a\ge0 .
\end{equation}
The infimum of the empty set is $+\infty$.

Let $(Z_i,H_i)$ be a sequence of $\Q$-factorial canonical projective
fourfolds with rational ample polarizations. Suppose $K_{Z_i}\sim0$,
$h^1(\OO_{Z_i})=0$, $H_i^4\to1$, and assume \eqref{gap}.
Write $(Z,H)$ for one member and $U=Z_{\reg}$. Both the variety and
the polarization may vary. A constant with subscript $\mathrm{fix}$
may depend on this member. We take high multiples on each model
separately, after fixing the parameters in the estimates.

\subsection{An equation with a prescribed order}
For the flag count and the construction along the diagonal
compare Kai Xu \cite[Lemma~7.3 and Sections~12.1 and~12.3]{KXu} and the proof of
\cite[Lemma~2.2]{Li}. The passage from multiplicities of the
initial symbol to jet separation follows the strategy of
\cite[Proposition~6.5 and Lemma~6.6]{Liu}. We give the details
for the varying fourfolds considered here.

Choose a very general complete intersection flag from $|hH|$ for
$h$ sufficiently divisible, ending in a smooth curve in $U$ on which
the cotangent bundle is semistable of degree zero. Indeed apply
\cite[Theorem~8.1(8.1.1)]{GGK} and Flenner's restriction theorem for normal projective
varieties \cite{Flenner}, in the form of \cite[Theorem~7.1.1]{HL}, to the reflexive cotangent sheaf, using a
very ample multiple of $H$. Tensor and symmetric powers remain
semistable on the curve. If a reflexive sheaf $\cF$ restricts
to a bundle of nonpositive maximal slope there, then
\begin{equation}\label{count}
 h^0(Z,\cF(jH))\le\rk(\cF)
 \left(\frac{j^4H^4}{4!}+O_{\rm fix}((j+1)^3)\right)
\end{equation}
for $j\ge0$ with $jH$ Cartier. Indeed the curve bound per rank is
$\max(0,1+jh^3H^4)$ by point evaluation. Sum it at
$j-h(l_1+l_2+l_3)$ over nonnegative triples, using the successive
restriction sequences. A very general flag works for the countably
many reflexive extensions in question, with torsion-free restrictions
by general hyperplane restriction. The error per rank is independent
of the symmetric power.

Fix $\tau=1/8$ and discard finitely many members so that
$H^4>(2\tau)^4$. For sufficiently divisible $k$ there is a nonzero
section $\sigma$ of $k(H_1+H_2)$ on $Z^2$ of order $N\ge\tau k$
along the diagonal in $U^2$. Indeed the dimension of the source
has leading coefficient $(H^4)^2/(4!)^2$ in degree eight.
By \eqref{count} applied to $\Sym^j\Omega_U^1(2kH)$ the cost of
all symbols below $\tau k$ has leading coefficient at most
$(2\tau)^4H^4/(4!)^2$. Restriction to the regular locus suffices
to test vanishing. The initial symbol is a nonzero section
\[
 f\in H^0(\PP_U(\Omega_U^1),\OO(N\xi+2kH)),
\]
where projectivizations parametrize one-dimensional quotients.

\begin{lemma}\label{directions}
Let $F$ be the full tangent bundle on $U$ or a parallel summand
of rank $r\ge2$. For a nonzero symbol on $\PP_U(F^\vee)$ of
degree $N\ge\tau k/2$ and base twist $2kH$, and any fixed
$\alpha>0$, on a tail of the sequence the directions of order
at least $\alpha N$ at a general point are contained in a proper
closed subset invariant under restricted holonomy. The subset
may be empty.
\end{lemma}
\begin{proof}
Work with $0<\alpha\le1$. Replacing the symbol by a positive power
multiplies its order, $N$ and $k$ by the same integer. We can thus
assume $\alpha N\ge 4r$ without changing the high-order locus.
At a general point of a dominating component of the fiberwise
high-order locus the projection is submersive. Center relative
coordinates on a local analytic section of the component.
The Taylor coefficients in the relative variables of degree below
the threshold vanish identically along that section, so the total
order has the same lower bound. Choose $r+1$ integer thresholds
from one to
$\lceil\alpha N\rceil$, spaced by at least $\alpha N/(2r)$, by
rounding down an arithmetic progression. Follow nested irreducible components
from the highest threshold down. Two consecutive components coincide
since their codimensions lie in $[1,r-1]$. Call the common component
$W$, of codimension $a$, and the lower threshold $j$.
The component ideal of the complete $(j-1)$-jet of the symbol is
primary at the generic point of $W$ and is contained in the $w$-th
power of its maximal ideal for $w\ge c_{\alpha,r}N$.

Restrict to the bundle over the flag curve $C$. Its dimension is
$r$ and $\xi$ is nef. The ambient tangent bundle restricted there
is nef by the relative Euler sequence and semistability of both
base bundles. Put $M=N\xi+(2k+N)H$. The dual jet bundle twisted
by $M$ is nef, since its filtration quotients are symmetric powers
of the ambient tangent bundle twisted by $NH$. Blow up the jet
ideal on the slice with ideal divisor $E$. Then $M-E$ is a nef
quotient. With pullbacks understood,
\[
 rN^{r-1}(2k+N)HC=M^r\ge E(M-E)^{a-1}M^{r-a}
                  \ge w^a M^{r-a}[W_C] .
\]
The first inequality is a term of the difference of the two nef
powers. In the second, the exceptional components over $W_C$
give the Samuel multiplicity of the ideal, at least $w^a$ in the
regular local ring \cite[Corollary~4.2.2 and Example~4.3.4]{Ful}. Components over other centers contribute
nonnegatively. General slicing preserves the generic order and
codimension. Expand the last term using $\xi$ nef. If $b=r-1-a$
is the relative dimension, this bounds both the fiber degree
$\xi^b[W_x]$ and $H^3\pi_*(\xi^{b+1}[W])$ uniformly after division
by the flag multiplicity $h^3$. Here $\pi$ is the bundle projection.

The relative Chow form of the generic fiber has multidegree
$(e,\ldots,e)$ in $b+1$ hyperplanes, with $e=\xi^b[W_x]$.
Taking incidence with these hyperplanes and pushing forward gives
a section of $(\Sym^e F)^{\otimes(b+1)}\otimes\OO(B)$ with
$c_1(B)=\pi_*(\xi^{b+1}[W])$. Indeed each incidence divisor has
class $\xi+\eta_j$ with $\eta_j$ the dual hyperplane class, and
only the terms containing zero or one $\eta_j$ survive.
This construction is over $U$ and extends the divisor as an integral
Weil divisor. The tensor order is bounded. By \eqref{gap} the
twist is numerically trivial, hence torsion by $\Q$-factoriality
and $h^1=0$. A tensor power is parallel by
\cite[Theorem~8.2]{GGK}. Thus the line of the Chow form and the support
of its cycle are invariant. Taking the finite union over the
dominating components proves the assertion. Uniformity follows by
choosing one offending component per model in any contrary sequence.
\end{proof}

If the restricted holonomy is $\SU(4)$ or $\mathrm{Sp}(2)$, its
complexification acts transitively on directions. Lemma~\ref{directions}
with $\alpha=1/2$ gives $\eps(H;x)\ge\tau/2$ at a general point.
Indeed choose a branch of an integral curve through $x$ with tangent
$v$. Some partial derivative of order $a<N/2$ of $f_x$ is nonzero
at $v$. Differentiate $\sigma$ in its first variable that many
times at $x$ in a local frame. The resulting global section in the
second variable has initial term $(-1)^a\partial^a f_x$ of degree
$N-a$. It is nonzero on the branch. Counting all branch
multiplicities on the integral curve gives
$kHC\ge(N-a)\mult_x C$.

\subsection{An order estimate at an arbitrary smooth point}
For the generic-order estimate and Lemma~\ref{det}, compare
\cite[Lemma~13.1, Proposition~13.2 and Corollary~13.3]{KXu}. We adapt the
estimates of \cite[Lemma~13.3]{Liu} to dimension four.
The following argument works without \eqref{gap}. Suppose
$\epsilon=\eps(H;x)$, and an integral curve $C$ through $x$ has
$HC/\mult_x C\le1.01\epsilon$. If a section of $mH$ has order
at least $3tm/4$ at $x$, with $\epsilon\le t/2$, its generic order
on $C$ is at least $tm/512$. Write the generic order
as $ma$, put $\rho=t/16$ and let $j\to\infty$,
$l=\lceil j/(m\rho)\rceil$. Take divisible $d$ with
$d\epsilon>j+4$, $d/j\to1/\epsilon$. On the blowup $p$ at $x$
with exceptional divisor $E$ one has $K_{\widetilde Z}\sim3E$.
The divisor $p^*dH-(j+4)E$ is ample, so Kawamata--Viehweg
vanishing \cite[Theorem~3.2 with zero boundary]{FujMMP} gives $H^1(\widetilde Z,p^*dH-(j+1)E)=0$.
Thus $dH$ separates $j$-jets at $x$, hence also at a general
point of $C$. Write $R_j=\binom{j+4}4$, setting $R_j=0$ for $j<0$.
Multiplication by the $l$-th power of the section gives jet rank
$R_{j-lma}$ at that general point by the associated graded polynomial
ring. Complete these columns to a full jet determinant of $(d+lm)H$,
using that $lmH$ is eventually free. Trivialize the canonical factor
by the volume form. For this determinant construction see also
\cite[Definition~6.3 and Lemma~6.4]{Liu}. The determinant extends across codimension two
and does not vanish identically on $C$. Reading its order at $x$ gives
\[
 1.01\epsilon(d+lm)R_j\ge(3lmt/4-j)R_{j-lma}.
\]
Thus $(1-a/\rho)_+^4\le1.01(\epsilon+\rho)/(3t/4-\rho)<7/8$,
which implies the claimed bound.

\begin{lemma}\label{det}
Let $Z$ be a projective canonical fourfold with $K_Z\sim0$ and
$H$ an ample rational Cartier divisor. No sequence or condition
\eqref{gap} is needed. Let $t>0$ be rational. If
$\eps(H;x)>t$ at some smooth point, then for all sufficiently
large divisible $m$ there is a nonzero complete Taylor determinant
of order $p=tm$ in $|mR_pH|$. More generally, whenever $mH$
is Cartier and $p=tm$ is a sufficiently large integer, every such
nonzero determinant has multiplicity at least $c pR_p$ at each
smooth point $y$ with $\eps(H;y)\le t/2$. Both $c>0$ and the lower
threshold on $p$ in this last assertion are absolute.

\end{lemma}
\begin{proof}
Jet separation at the first point gives a nonzero determinant.
At a point of small Seshadri constant, take a curve as above.
For each integer $j$ between $3tm/4$ and $7tm/8$, the leading
forms of order $j$ of sections vanishing to that order belong to
the $\lfloor tm/1024\rfloor$-th power of the ideal of a fixed
tangent line. Indeed derivatives below the generic order vanish
along $C$, and taking the lowest term along a parametrized branch
gives the assertion. In coordinates with that line first, at least
$\binom{\lfloor tm/1024\rfloor+2}3$ degree-$j$ monomials are
missing. Thus at every order from $7tm/8$ to $tm$ the cumulative
rank deficit is at least a fixed positive fraction of $R_{tm}$.
Use a basis adapted to the order filtration of the chosen column
space. Each determinant term has order at least the sum of column
orders minus the sum of row derivative orders. This difference is
at least the sum of the cumulative deficits through order $tm-1$,
by counting columns of order greater than each integer. The
assertion follows.
The generic order estimate takes the auxiliary jet order $j$
to infinity for fixed $m,t$. The subsequent count of missing
monomials only involves $p=tm$, so the multiplicity bound also
applies when $t$ varies with the polarization and $m$.
\end{proof}

\subsection{Uniform estimates in codimension one}
\begin{theorem}\label{upperjets}
Let $(Z_i,P_i)$ satisfy the hypotheses at the start of this section,
with $P_i$ in place of $H_i$. Suppose the restricted holonomy group
of each member is $\SU(4)$ or $\mathrm{Sp}(2)$ in its standard
representation.
There exist absolute constants $\gamma>0$ and $C>0$ such that, for
all sufficiently large $i$, there is an open set
$G_i\subset (Z_i)_{\reg}$ whose complement in $Z_i$ has codimension
at least two, with $\eps(P_i;x)>\gamma$ for every $x\in G_i$.
On the projectivized cotangent bundle of the regular locus a
positive multiple of $\xi+CP_i$ has a linear subsystem generated
above $G_i$. Moreover, after increasing $C$ if necessary,
\begin{equation}\label{cupper}
 \widehat c_2(Z_i)P_i^2\le C P_i^4 .
\end{equation}
\end{theorem}
\begin{proof}
Suppress $i$ and take $t=\tau/4$ in Lemma~\ref{det}. The general
point estimate above supplies the required point. The locus of order at least
$ctmR_{tm}$ of a chosen nonzero determinant has no divisorial
component on a tail. Otherwise a prime has degree at most
$P^4/(ct)$, contrary to \eqref{gap}. Thus there is an open subset
of the regular locus with complement of codimension at least two on
which $\eps(P;x)>\gamma=t/2$. Denote this open set by $G$. Choose
$l$ large and $d$ sufficiently divisible with $l+4<dt/4$ and $d/l$
bounded in terms of $t$ alone. Since $2l+5<dt/2$, at each of
these points $dP$ separates $(2l+1)$-jets by vanishing on the blowup.
Furthermore, for distinct points $x,y\in G$ every integral curve $T$
satisfies
\[
 \mult_xT+\mult_yT\le (4/t)PT .
\]
On the simultaneous blowup this makes
$p^*dP-(l+4)(E_x+E_y)$ ample. As above, vanishing separates
$l$-jets simultaneously at $x$ and $y$. We use this second
assertion in Section~\ref{lowersec}.

To pass from jet separation to a Chern bound we follow the
threefold argument of Liu \cite[Lemma~6.7]{Liu}. The calculation
of the order along the diagonal is the four-dimensional case of
Kai Xu's formula \cite[Lemma~16.2]{KXu}.
Take the determinants evaluating jets through order $l$ at two
points. In a chart with displacement along the first coordinate,
group the rows by transverse multi-index $\alpha$, $|\alpha|\le l$,
and put $b_\alpha=l+1-|\alpha|$. For this group the first point uses
orders $0,\ldots,b_\alpha-1$ along the coordinate. Expanding the
second point, the earliest possible new rows have orders
$b_\alpha,\ldots,2b_\alpha-1$. The binomial matrix
$(\binom ji)_{0\le i<b_\alpha,\ b_\alpha\le j<2b_\alpha}$
is invertible by interpolation. Thus the initial coefficients in
degree $a=\sum b_\alpha^2=R_l(1+2l/5)$ are sections of
$a\xi+2dR_lP$ on $\PP_U(\Omega_U^1)$. They have no common zero
over the stated open set, since all the selected rows occur among
the independent $(2l+1)$-jet rows. The ratio $2dR_l/a$ is bounded
independently of the member. Choose an absolute integer $C_0$ above
this bound. Taking powers and multiplying by a free multiple of
$(C_0-2dR_l/a)P$ gives the assertion on generation for $\xi+C_0P$.

On a general complete intersection surface cut by two members of
$|hP|$, only isolated quotient points need be retained. Use the
smooth quotient charts there and the ambient orbifold cotangent
bundle restricted to the surface. The sections extend equivariantly
by Hartogs on each chart before restriction. The complement of
the good set on the surface is finite, so $\xi+C_0P$ is nef on
the projective bundle.
Indeed a nonvertical curve meets the generated locus and vertical
curves have positive tautological degree. This also tests the
corresponding rational class on the coarse space by finite pullback.
The projective bundle formula in these charts, equivalently on the
smooth quotient stack, gives
\[
 0\le\int(\xi+C_0P)^5
    =h^2(10C_0^2P^4-\widehat c_2(Z)P^2)
\]
by the restriction formula for rational Chern classes
\cite[Theorem~3.13]{GKPT}. Thus $C=10C_0^2$ works in \eqref{cupper}.
The same $C$ works for generation after multiplication by a free
system from the base.
\end{proof}

\section{Leading symbols at maximal nef dimension}\label{pre:symbols}

We isolate the part of the two-point calculation used both for
square-zero classes and for classes of numerical dimension two.
For the moment let $X$ be a smooth projective fourfold with
$K_X\sim0$, $A$ a very ample class and $D$ a nef real class with
$n(D)=4$. In particular, every curve through a very general point
has positive $D$-degree.

Put $L_k=A+kD$. Its Seshadri constant at a very general point tends
to infinity. Indeed for covering members $V$ of dimension $j$,
$L_k^jV\ge A^jV+jkDA^{j-1}V$. Bounded $A$-degree leaves finitely
many homology classes by the mass bound, and $DA^{j-1}V>0$ by
maximal nef dimension, cutting through a very general point.
Thus the assertion follows from \cite[Theorem 3.1]{EKL}, which bounds
the very general Seshadri constant from below by the infimum of
$(L_k^jV)^{1/j}/j$ over covering members. For real polarizations use
rational approximation between $(1\pm\delta)L_k$ in nef order.
We may replace $L_k$ by a rational approximation with difference
from $kD$ in a fixed bounded ample set.

We need only the local determinant calculation in the proof of
Theorem~\ref{upperjets}. Here jet separation follows from the
Seshadri bound without any assumption of the form \eqref{gap}.
Compare also the use of complete jet minors in
\cite[Lemma~16.1]{KXu}.
Use the two-point construction of Section~\ref{jetsec} for $mL_k$, choosing
$l/m\to\infty$ with $(2l+5)/m$ less than the general Seshadri
constant. Take $m$ sufficiently divisible for each $k$. Put
$Z=\PP_X(\Omega_X^1)$, with projection $\pi$ and tautological class
$\xi$. Resolve the ideal of the leading symbols by $g:Y'\to Z$.
Suppress pullbacks. The moving and fixed parts, divided by
$a=R_l(1+2l/5)$, give
\[
 \xi+v_k L_k=M_k+F_k,\quad M_k\ \text{nef},\quad
 0\le F_k\le_{\rm psef} w_kL_k,\quad
 v_k=\frac{2mR_l}a,\quad w_k=\frac{mR_{2l+1}}a .
\]
Here the last inequality follows by expanding a nonzero complete
$(2l+1)$-jet minor along the rows selected in the two-point
calculation. Locally choose the first frame vector in the given
direction, varying regularly on the direction chart. The minors on
those rows are exactly the symbols up to units, so their ideal
contains the complete minors. The fixed part is therefore bounded
by the pullback of a complete determinant divided by $a$. Both
$v_k,w_k$ tend to zero.

We also record how an order bound gives a degree inequality.
Let $T$ be a very ample divisor on $Z$. Choose $b$ so that
$T_Z(bT)$ is globally generated. Dualizing a generating evaluation
and twisting back gives a subbundle
$\Omega_Z^1\hookrightarrow\OO_Z(bT)^{\oplus q}$. Its symmetric
powers remain injective on the normalization of every curve.
Suppose a symbol, as a section of a line bundle $\mathcal L$ on
$Z$, has order at most $r_0$ at a point of an integral curve
$\Gamma$. Its generic order $r$ along $\Gamma$ is at most $r_0$.
Since the lower derivatives vanish on $\Gamma$, the first nonzero
ambient jet restricts on the normalization to a nonzero section of
$\mathcal L\otimes\Sym^r\Omega_Z^1$. The embedding above gives
\[
             (c_1(\mathcal L)+b r_0 T)\Gamma\ge0 .
\]
This last argument works in every dimension on the smooth ambient
space where the symbol is defined.

\begin{lemma}\label{sq:mixed}
Let $X$ be a smooth projective fourfold with $K_X\sim0$ and $D$
a nef real class with $n(D)=4$ and $v=\nu(D)\in\{1,2\}$. For
every very ample class $H$ one has
\[
                      c_2(X)D^vH^{2-v}=0 .
\]
\end{lemma}
\begin{proof}
Put $U=D^vH^{2-v}$. Since $D^{v+1}$ vanishes on every
$(v+1)$-cycle by Section~\ref{fc:prelim}, the product $UD$ is
numerically zero even after pullback to the resolutions below.
Use the
construction of Section~\ref{pre:symbols} with rational ample
$L_i=iD+A_i$ and $H\le_{\rm nef}A_i\le_{\rm nef}2H$. On the
resolution of the symbol ideal over $\PP_X(\Omega_X^1)$ we have
\[
 \xi+v_i L_i=M_i+F_i,\quad M_i\ \text{nef},\quad
 0\le F_i\le_{\rm psef} w_i L_i,\quad v_i,w_i\to0 .
\]
Choose $J=\xi+H'$ very ample on the projective bundle with $H'$
sufficiently ample on $X$ and suppress pullbacks. For $0\le j\le5$
replace nef factors one at a time to get
\[
 0\le\int U M_i^j J^{5-j}
    \le\int U(J+v_iL_i)^j J^{5-j}=O(1).
\]
Likewise $\int U F_i M_i^j J^{4-j}=O(w_i)$ for $0\le j\le4$,
with bound $O(v_i)$ for $v_iL_i$ in place of $F_i$. These estimates
hold with any of the $J$ factors replaced by $H'$, by using
$J+H'$ as majorant. Factor $M_i^5-\xi^5$ and expand $\xi=J-H'$.
The error tends to zero, hence
\[
 0\le\lim_i\int U M_i^5=\int U\xi^5=-c_2(X)U .
\]
The reverse inequality follows from the mixed nonnegativity
in Section~\ref{pre:norm}, applied to $D^vH^{2-v}$.
\end{proof}

\section{The lower Chern bound for varying polarizations}\label{lowersec}

We complement the upper bound of Theorem~\ref{upperjets} by a
strictly positive lower bound. The estimate will be used for the
three possible positive numerical dimensions of a nonbig class.

\begin{theorem}\label{lower}
Let $(Z_i,P_i)$ be a sequence of $\Q$-factorial canonical projective
fourfolds with rational ample polarizations. Suppose that
$K_{Z_i}\sim0$, $h^1(\OO_{Z_i})=0$, and the restricted holonomy
of each $Z_i$ is $\SU(4)$ in its standard representation.
Assume $P_i^4\to1$ and \eqref{gap} with $H_i=P_i$ for every fixed
tensor order, including zero. Then
\[
 0<\liminf_i\widehat c_2(Z_i)P_i^2
 \le\limsup_i\widehat c_2(Z_i)P_i^2<\infty .
\]
The underlying fourfolds may vary with $i$.
\end{theorem}

The upper bound follows from Theorem~\ref{upperjets}.
Nonnegativity follows from Section~\ref{pre:norm}.

For the lower bound suppose, after passage to a subsequence, that
$e=\widehat c_2(Z)P^2\to0$, where we suppress $i$ and write
$U=Z_{\reg}$ and $v=P^4$. On each member take the open set
$G\subset U$ supplied by Theorem~\ref{upperjets}. Its complement
in $Z$ has codimension at least two. On $\PP_U(\Omega_U^1)$ a
subsystem of a multiple of $\xi+cP$ is generated above $G$ for an
absolute integer $c$. We may always increase $c$.

We fix the rational parameters first, then pass to a tail of the
sequence, and finally take sufficiently large divisible multiples
on each member separately. The flag degree, the stabilizer orders
on a surface section, the divisibilities and the thresholds for
vanishing may all depend on the member. The notation $O_{\rm fix}$
allows this dependence. In each asymptotic estimate these errors
will be of lower degree in the multiple.

\subsection{Counting symmetric tensors}
For related cohomological estimates for symmetric powers on
threefolds see \cite[Section~8.2]{KXu}.
Put $r_m=\binom{m+3}3$. For fixed positive rational $a,s$, sufficiently
divisible $k$ and $0\le m\le ak$, we claim
\begin{equation}\label{symcount}
 \frac{h^0(U,\Sym^m\Omega_U^1(ksP))}{r_m}
 =\frac{v(ks)^4}{24}+O_{a,s}(ek^4)+O_{\rm fix}((k+1)^3).
\end{equation}
Choose a very general flag from $|lP|$ as in Section~\ref{jetsec}. Denote
$lP$ by $H$ for this calculation. A general complete intersection
surface avoids the codimension-three strata, and its quotient
charts have finite stabilizers in $\SL_2$ acting freely off the
origins. Indeed the slice meets the codimension-two strata
transversally and the ambient determinant is trivial. Write
$\mathcal S$ for its smooth canonical stack, and $E$ for the
ambient orbifold cotangent bundle restricted to it. Then
$K_{\mathcal S}=2H$, $\det E=\OO$ and $\int c_2(E)=l^2 e$ by
adjunction and \cite[Theorem~3.13]{GKPT}.
Reflexive symmetric powers restrict to the coarse pushforwards
of $\Sym^m E$ by exactness of invariants for the invariant slicing
equations. On $\PP_{\mathcal S}(E)$ the class $\xi+cP$ is nef by
the proof of Theorem~\ref{upperjets}. The corresponding assertion for
$E^\vee$ holds after replacing $c$ by $3c$, using
$E^\vee=\bigwedge^3 E$ and testing on curves.

Write $F_m=\Sym^m E$. Orbifold Riemann--Roch
\cite[Corollary~4.13]{Toen}, with the local corrections of
\cite[Theorem~2.4 and Proposition~3.6]{LR} summed over
the isolated stacky points, gives
\[
 \frac{\chi(F_m(jH))}{r_m}
 =\frac{l^4v}2 j^2-\frac{m(m+4)}{20}l^2 e+O_{\rm fix}(|j|+1).
\]
To check the coefficient let $(u_1,\ldots,u_4)$ range uniformly over
nonnegative quadruples of sum $m$. Counting monomials gives
$\mathbb E(u_1^2-u_1u_2)=m(m+4)/20$. For Chern roots $x_i$ of sum
zero, the mean of $(\sum u_ix_i)^2/2$ is therefore
$-m(m+4)c_2(E)/20$. At each
nonidentity stabilizer element the local trace is bounded by $r_m$
and the determinant denominator is nonzero. The number of terms
may depend on the surface. The flag-curve bound of Section~\ref{jetsec} gives
$h^0/r_m\le l^4v(j_+)^2/2+O_{\rm fix}(|j|+1)$, and duality gives
the same bound for $h^2$ with $j_-$ in place of $j_+$. Therefore
\[
 h^1(F_m(jH))/r_m\le m(m+4)l^2e/20+O_{\rm fix}(|j|+1).
\]
In addition $h^1$ vanishes for $|j|l>Cm+C_{\rm fix}$ with $C$
absolute. In fact a divisible multiple of $\xi+(3c+1)P$ descends
to an ample line bundle on the coarse projective bundle. It is
relatively ample and is a nef class plus an ample pullback.
Choose the denominator $q$ also divisible by $l$ and write
$m=uq+r$ with $0\le r<q$. With $c_1=3c+1$ the remaining twist on
the base after subtracting $uq(\xi+c_1P)$ is
$(j-uqc_1/l)H$. It is nef for $jl>c_1m$.
The cohomology for positive $j$ is then that of one of finitely
many coarse pushforwards twisted by a high power of this ample
bundle and a nonnegative multiple of $H$. Fujita vanishing \cite[Theorem~(5.1)]{FujitaVan} gives
the assertion, with bounded powers handled by Serre vanishing.
For negative $j$ apply the argument to $E^\vee$ with $2-j$ in
place of $j$ and use duality.

On the flag member of dimension $b$ denote the first two cohomology
dimensions of the restricted reflexive power twisted by $jH$ by
$A_b(j),B_b(j)$. Both vanish for sufficiently negative $j$ if
$b\ge2$. Indeed present the reflexive sheaf as a kernel between
sums of line bundles, preserve the kernel by general restriction,
and use the Cohen--Macaulay property and duality on the flag.
The restriction sequences give
\[
 A_b(j)-B_b(j)\ \ge\ \sum_{t\le j}(A_{b-1}(t)-B_{b-1}(t))
 \quad(b=3,4).
\]
For $t\ge0$ the surface lower estimate follows by subtracting
$h^2$ from $\chi$, and for $t<0$ use the negative of the $h^1$
estimate. Two summations give the main term in \eqref{symcount}.
The error involving $e$ is at most a constant times
$m(m+4)l^2 e((ks+Cm+C_{\rm fix})/l+2)^2$. Its degree-four part
is bounded by a constant times $a^2(s+Ca)^2ek^4$, independent of
$l$. All other terms, including the summed local corrections, are
$O_{\rm fix}((k+1)^3)$. The upper bound follows directly
from \eqref{count}. This proves \eqref{symcount}.

In particular, for each finite choice of positive $s$ and fixed $a$,
on a tail, for all sufficiently divisible large $k$ the generic
evaluation rank of every system in \eqref{symcount} is at least
$r_m/2$. Otherwise saturate the image after untwisting. Its
restriction to a general flag curve has nonpositive maximal slope.
Apply \eqref{count} with the smaller rank and compare leading terms.
Indeed the error proportional to $e$ can be made smaller than
one quarter of the leading term, and the remaining errors are of
lower order. A very general flag with the same degrees works
simultaneously for the countably many images and their saturations.

\subsection{Relations obtained from a diagonal equation}
For $u=1,2$ put $d=4u$, $N=2d-1$, $D_0=Z^u$,
$H_u=\sum P_i$ with $P_i$ from the $i$-th factor, and
\[
 B_u^\circ=\PP_{U^u}(\Omega^1_{U^u}),\qquad
 M=bH_u+a\xi,\qquad L=c'H_u+\xi .
\]
Here $a,b$ are fixed positive rationals, $\xi$ is tautological
and $c'$ is a sufficiently large absolute integer. Use a smooth
projective compactification $B_u$ as follows. Embed $\Omega_U^1$
as a subbundle of a sum of copies of a sufficiently positive line
bundle, by dualizing a generating system of a twist of $T_Z$.
Resolve the Grassmann graph over $Z$, isomorphically over $U$.
The tautological subbundle extends the cotangent bundle with
locally free quotient. Use the projective bundle of the direct sum
of its pullbacks. All sections of divisible powers of $M$ over
$B_u^\circ$ extend. Indeed their images in the symmetric powers
of the ambient sum extend coefficientwise by normality on $Z^u$,
and membership in the subbundle then follows on the resolution.
The same applies to products. A multiple of $L-H_u$ has a subsystem
generated over $G^u$, by using the pure weights in the direction
variables and free systems on the remaining base factors.

We need one extension of the Chow-form argument in
Lemma~\ref{directions}. Over $U^p$, let $J$ be a product of
projective bundles of direct sums of cotangent bundles pulled
from specified factors, allowing repetitions. Let $z_j$ be the
tautological classes and $H'=\sum P_i$ on the base of dimension $d'$.
For a dominating cycle $W$ of relative dimension $s$ suppose
\begin{equation}\label{chowprod}
 (H')^{d'}(\textstyle\sum z_j)^s[W]=O(1),\quad
 (H')^{d'-1}\big(\textstyle\sum(z_j+c'H')\big)^{s+1}[W]=O(1).
\end{equation}
These degrees are computed over general points and general flag
curves. Its general fiber support is then invariant under independent
$\SL_4$ actions, one for each distinct base coordinate. Indeed join
the directions by taking the projective bundle of the sum of the
tautological quotients over $W$ and map it to the projective bundle
of the direct sum. On the locus with every component nonzero this
recovers the directions and their relative scalars. The projective
bundle formula pushes the appropriate powers of the twisted
tautological class to complete homogeneous polynomials in
$z_j+c'H'$. They are bounded by the powers in \eqref{chowprod}
since these classes are nef over general flag curves. The ordinary
Chow form of the image now has bounded tensor order and bounded
twist degree as in Lemma~\ref{directions}. Every line bundle on
$U^p$ splits by factors. Extend a divisor to the product of smooth
resolutions and use \cite[Chapter~III, Exercise~12.6(b)]{Hartshorne},
since rational singularities give zero irregularity on the resolutions.
Take a nonzero tensor summand and use the product decomposition
of sections. The twist degree on each factor is nonnegative by
pseudoeffectivity and bounded by the total degree. Thus \eqref{gap}
makes each numerically trivial, hence torsion. Parallelism on the
factors after taking a common power preserves the Chow line, including
when there are several tensor summands. In detail, after trivializing
all the twist powers, every component of the tensor power of the
Chow form is a sum of products of ordinary reflexive tensors.
Apply \cite[Theorem~8.2]{GGK} on each factor and use the Zariski
density of $\SU(4)$ in $\SL_4(\C)$. Recover the support on the
open set and take closure. The tensor orders used in \eqref{gap}
are bounded before taking the power, so the orders of the torsion
twists need no uniform bound.

For the argument with successive orders and differentiation
at a marked point compare \cite[Lemmas~7.2--7.4]{OAILog},
\cite[Lemmas~4.4--4.6]{NSA} and \cite[Lemma~2.4]{Li}.
Here we start with a section on the product vanishing to
high order along the diagonal.

\begin{lemma}\label{relations}
Suppose $\vol(M)$ is uniformly bounded above and $M-\rho L$ is
big for some fixed rational $\rho>0$. Fix positive rational $A_0,\delta$.
Suppose a nonzero section of $kM\boxtimes kM$ vanishes to order
at least $k(A_0+(N-1)\delta)$ on the diagonal of $B_u^2$.
Take $k$ sufficiently large and divisible on the individual model,
using powers if necessary. Write $A_k$ for the moving part of
$|kM|$ on a resolution, divided by $k$. On a tail either the
asymptotic jet separation rate of $M$ at a very general point
is at least $A_0$, or there is an integral relation
$\Delta\subsetneq R\subsetneq B_u^2$ with general first fiber
$R_y$ of dimension $r$ satisfying
\begin{equation}\label{relbd}
 A_k^r[\wt R_y]\le\vol(M)/\delta^{N-r}.
\end{equation}
For $u=1$ this fiber is the entire projective fiber over the base
point of $y$. For $u=2$, at each of the two positions one can
either keep the base and direction fixed, keep the base and vary
the direction, or vary both. The last choice occurs at most once.
All relative scalar ratios of the two directions are allowed,
and the fiber is the closure of this locus.
\end{lemma}
\begin{proof}
Take all jets of the section in the first variable through orders
$jk\delta$, $0\le j<N$. The zero loci are nested proper sets
containing the diagonal. If the last fiber over a general $y$ has
$y$ isolated, the sections in the second variable vanish there
to order at least $kA_0$ and have no base curve through it.
Consequently $\eps(A_k;y)\ge A_0$. Indeed the moving system is
unchanged near a general point. Its image is birational and
isomorphic near that point for sufficiently divisible $k$ since
$M$ is big. On the image the ample hyperplane class has Seshadri
constant at least $kA_0$. Blow up the point and use Serre vanishing
for a smaller rational slope, then pull back and multiply by the
fixed part to obtain the asserted asymptotic rate.

Otherwise the maximum dimensions of components through the generic
diagonal point lie between $N+1$ and $2N-1$. Two adjacent levels
have a common component $R$ of the same maximum dimension.
Its projections dominate. At its general point the first-variable
directions surject onto the normal space, by smoothness of the
second projection there. Each component at the lower of the two
levels and its first-variable derivatives through order $k\delta$
vanish on $R$. Any nonzero normal Taylor term of degree at most
$k\delta$ would be detected by one of these derivatives. Thus
every such component vanishes to order at least $k\delta$ along
$R$. Restrict to a
general first fiber and remove the fixed part in the second variable.
The same blowup inequality as in Lemma~\ref{directions} yields
$(k\delta)^{N-r}(kA_k)^r[\wt R_y]\le(kA_k)^N$. This proves
\eqref{relbd}. We give the remaining degree estimates to justify
the assertion about the fibers.

Choose a divisible $q$ and multiply the indicated reference system
of $q(L-H_u)$ by the free system $|qH_u|$. Use powers of the
resulting subsystem of $|qL|$ to reach $k\rho L$, taking $k$
divisible so that $q$ divides $k\rho$. On a common resolution
$\mu:B'_u\to B_u$ of this system and $|kM|$ write
\[
 k\rho L'_k=\mu^*(k\rho L)-F_{\rm ref},\qquad
 kA_k=\mu^*(kM)-F_k
\]
for the two moving parts. The free factor gives
$L'_k\ge_{\rm nef}\mu^*H_u$. A nonzero section $s_0$ of
$k(M-\rho L)$ exists by bigness for sufficiently large divisible
$k$. Multiplying the reference system by $s_0$ gives a subsystem
of $|kM|$. In particular
\[
 k(A_k-\rho L'_k)\sim
 \operatorname{div}(\mu^*s_0)+F_{\rm ref}-F_k\ge0 .
\]
Over a general complete intersection
curve in the first base, $L_1$ is ample and dominates $H_{u,1}$
in nef order. The full ambient tangent bundle restricted to the
projective bundle there becomes nef after a bounded twist by $L_1$.
On this curve every coordinate lies in $G$. The pulled-back
cotangent bundles become nef after twisting by $cH_u$.
Their duals become nef after twisting by $3cH_u$ by the
triviality of the determinants. The relative Euler sequence
then makes the relative tangent bundle nef after a fixed
multiple of $L_1$ is added, since $\xi+cH_u$ is nef and
$L_1\ge_{\rm nef}H_u$ there. The tangent sequence gives the
same assertion for the ambient tangent bundle restricted to this projective bundle. If $C_*L_1$
is a sufficient twist, then
\[
 C_1L_1-M_1-(j/k)C_*L_1
 =(C_1-a-(j/k)C_*)L_1+(ac'-b)H_u
\]
is nef for $j\le Nk\delta$ upon taking $C_1$ sufficiently large.
This uses $L_1\ge_{\rm nef}H_u$ when $ac'-b<0$.
Thus the full first-variable jet dual twisted by $kC_1L_1$ is nef for
fixed large $C_1$, by its filtration with terms
$\Sym^j T_{B_u}\otimes\OO(k(C_1L_1-M_1))$ for $j\le Nk\delta$.
Here subscripts $1,2$ on classes denote the two copies in the square.

Blow up the jet ideal over this curve, retaining all ambient
derivatives. Writing $\Lambda=C_1L_1+A_{k,2}$, the class
$k\Lambda$ minus the ideal divisor is nef as a quotient. General
slicing preserves the generic multiplicity. Put $s=N+r-d+1$.
The same difference of nef powers gives, after dividing out the
flag degrees,
\[
 H_{u,1}^{d-1}\Lambda^s[\wt R]\le
 \delta^{-(N-r)}H_{u,1}^{d-1}\Lambda^{2N-d+1}[B_u\times B'_u]=O(1).
\]
Indeed the intersection on the right before multiplication by
$\delta^{-(N-r)}$ equals
\[
 \binom{2N-d+1}{N} C_1^{N-d+1}
 \big(H_u^{d-1}L^{N-d+1}\big) A_k^N .
\]
The first intersection factor is $d c'H_u^d$ by the projective
bundle formula on the curve, since the determinant of the
cotangent bundle is trivial there. Also $A_k^N\le\vol(M)$ by
multiplying powers of the moving system by the fixed part.
Since $R$ dominates the second factor, its transform
is not contained in the effective difference above. Replacing
factors one at a time gives
\begin{equation}\label{degrees}
 H_{u,1}^{d-1}(L_1+L'_{k,2})^s[\wt R]=O(1).
\end{equation}
Constants in \eqref{degrees} may depend on all fixed parameters.
The coefficient in \eqref{relbd} is independent of these estimates.

Let $S'$ be the base image of $R$. Merge each second base coordinate
identically equal to its first counterpart. Suppose $h$ second
coordinates remain, $f_0=\dim S'-d$, and write $H_0=H_{u,1}$ and
$H'$ for the sum on the $u+h$ distinct positions. By
\eqref{degrees},
\begin{equation}\label{sdeg}
 H_0^{d-1}(H')^{f_0+1}[S']=O(1).
\end{equation}
Indeed retain $\dim R-\dim S'$ reference factors to measure the
general relative degree, at least one, and dominate the base
classes by the remaining factors. Over the general base point
both reference systems agree with their original classes. If $h=0$
the base image is full. Otherwise $S'$ contains the graph of
coordinate equality. If $f_0=0$ it would equal this graph, contrary
to the merging. If $S'$ is a divisor, split its bundle on the smooth
product by factors. It has effective restrictions, at least one
nonzero. Expansion of \eqref{sdeg} bounds the degree of each.
For a missing degree on the first base use $H_0^{d-1}$ there, and
for a missing degree on the second base use one more first-base
factor from $H'$. This contradicts \eqref{gap}.

Suppose now $0<f_0\le4h-2$. Blow up the diagonal in each of the
$h$ pairs separately and take the product. The strict transform
of $S'$ is contained in none of the exceptional divisors $E_j$.
It maps onto $S'$, so its intersection with all $E_j$ has a
component $V'$ dominating the equality graph and of relative
dimension $r_0\le f_0-1$. Over a general first-base curve the
classes $C H'-E_j$ are nef for an absolute $C$. On $E_j$ this
uses the twisted tautological class over $G$. For a curve meeting
$E_j$ but not contained in it, the two points of that pair are
distinct good points generically, since the first is always good
and the second is good at the meeting point. Use the integers
$l,d_*$ of the proof of Theorem~\ref{upperjets}, writing $d_*$
for the multiple of $P$. Here $t=\tau/4$. The two-point Seshadri constant is at
least $t/4$ and $d_*t/4>l+4$. Thus a determinant of simultaneous
$l$-jet evaluations is nonzero at such a general pair. Trivializing
the canonical factors, we obtain a section of
$d_*R_l(P_x+P_y)$ on the pair of base factors, extending by
normality. Its order on their smooth diagonal is at least
$a_l=R_l(1+2l/5)$. Along the entire
curve the first point is smooth, so every encounter with this
diagonal lies in the smooth product. After subtracting $a_l E_j$
the determinant has nonnegative degree on the curve. It suffices
to take $C$ above the uniform bound for $d_*R_l/a_l$ and above
the constant for the twisted tautological class.
Curves disjoint from $E_j$ already have nonnegative degree.

Use \eqref{sdeg} and replace powers of $H'$ by $C H'-E_j$,
one at a time on the strict transform. All mixed degrees are
bounded by effectivity of $E_j$ and nefness of the other factors.
Next intersect successively with the $E_j$ along a component chain
ending at $V'$. If already contained, skip that intersection.
Otherwise each component degree is bounded by writing
$E_j=C H'-(C H'-E_j)$ and discarding the subtracted nef term.
Such a chain exists by maximality of the chosen component.
On $V'$ the classes $-E_j$ are the respective tautological classes
$z_j$. On the equality graph $H_0\le_{\rm nef}H'\le_{\rm nef}2H_0$.
Take the reference constant $c'$ at the outset to be at least
$2C$, which is possible since $C$ depends only on
Theorem~\ref{upperjets}. Then
\[
 z_j+c'H_0=(CH'-E_j)|_{V'}+(c'H_0-CH')|_{V'} ,
\]
where the second summand is nef and bounded above by $c'H'$ in
nef order. We have bounded all mixed degrees with $r_0+1$ factors
remaining after $H_0^{d-1}$. Expanding this identity gives the
second bound of \eqref{chowprod} over the equality graph. For the
first, take one further $H_0$ and observe that twists by the base
disappear over a point. Thus the fiber is invariant under the $h$ independent
special linear groups. It must be the entire product of directions,
whereas
\[
 r_0\le4h-3<3h\qquad(1\le h\le2).
\]
This proves that the merged base image is full.

To apply \eqref{chowprod} to $R$ over this full base, expand
$(H')^{d+4h-1}$ and $(H')^{d+4h}$. Every surviving term contains
at least $d-1$ first-base factors. The remaining base factors are
dominated by the reference classes, so \eqref{degrees} suffices.
Over a general curve in the merged base all coordinates are good,
and the second moving reference class agrees with $L$. Hence the
directions are invariant under the independent special linear groups.
For a common base coordinate $\SL_4$ acts transitively on ordered
independent pairs of vectors, and also on single nonzero vectors.
At different base coordinates the actions are independent. For
$u=1$ a free base would give the entire square, and at the same base
positive relative dimension forces all directions. For $u=2$ both
bases free would again give the entire square. At a common base a
pair of dependent vectors has the same projective direction. With
at most one such pair, rescaling representatives normalizes its
ratio and the remaining vectors vary freely. With two dependent
pairs the only remaining parameter is the relative scalar, which
must vary since $r>0$. These descriptions hold on a dense open
set of the integral relation, so closure gives exactly the asserted
fibers.
\end{proof}

\subsection{Two different volume scales}
Use $m_0=7$, $N=15$ for the two bundle dimensions. Choose $a,b>0$
rational with
\[
 \eta=b^4a^3\ \text{sufficiently small},\qquad
 a\eta^2\ \text{sufficiently large},\qquad a>9 .
\]
The first choice depends only on dimension and precedes the second.
They can be made by taking $\eta$ and $a$ fourth powers. Put
$M_1=2bP+a\xi_1$ on $B_1$ and $M_2=bH_2+a\xi_2$ on $B_2$.
Here the subscripts again refer to the number of base positions.
Write $V_j(s)=H^0(U,\Sym^j\Omega_U^1(ksP))$. By \eqref{symcount}
and the decomposition
\[
 H^0(B_2,kM_2)=\bigoplus_{j=0}^{ak} V_j(b)\otimes V_{ak-j}(b)
\]
we have, with absolute comparison constants,
\begin{equation}\label{volumes}
 \vol(M_1)\asymp\eta,\qquad \vol(M_2)\asymp a\eta^2 .
\end{equation}
Use $\sum r_jr_{ak-j}=\binom{ak+7}7$. These estimates hold by first
taking the model sufficiently late for the fixed $a,b$, then $k$
sufficiently divisible and large on that model. A small fixed
multiple of $L$ may be subtracted while retaining bigness, by the
same computation with slightly smaller coefficients. For later use
$bP+a'\xi_1$ is big for every rational $0<a'\le a$ on the same
tail, by the uniform error in \eqref{symcount}.

On a fiber in Lemma~\ref{relations} the moving degree is bounded
below by a constant times $a^3$ for $u=1$, from the evaluation
rank. For $u=2$, if $f$ positions vary only in direction and $h$
vary freely, it is bounded below by
\[
 c_* a(a^3)^f\eta^h,\qquad c_*>0\ \text{absolute},\quad h\le1 .
\]
Indeed keep $ak/3\le j\le2ak/3$ in the decomposition. A fixed
position contributes one dimension of values, a varying direction
at least a constant times $(ak)^3$, a free position at least
a constant times $\eta k^7$. The relative scalar varies over all
ratios, so the weight spaces are independent on the fiber. Their
number is at least a constant times $ak$. The restricted map has
image dimension $r=1+3f+7h$ since the full map is birational at
a general point. The degree in the actual linear span is at least
codimension plus one. Dividing by $k^r$ gives the bounds.

Consequently no nonzero section of $\ell M_1\boxtimes\ell M_1$
can vanish on the diagonal to order $\ell/2$ or higher. Apply
Lemma~\ref{relations} with $A_0=1/4$, $\delta=1/(4m_0)$, taking
powers first. The first alternative requires volume at least
$4^{-m_0}$ by counting jets. The second requires a constant times
$a^3$ to be at most $(4m_0)^4\vol(M_1)$. Both contradict
\eqref{volumes}.

\subsection{A determinant on the second bundle}
For $t,j\ge0$ and $s>0$ fixed rational, the following estimate holds
on $B_2^\circ$.
\begin{align*}
 &h^0\big(\Sym^j\Omega^1_{B_2^\circ}(ks H_2+t\xi_2)\big)\\
 &\qquad\le
 \binom{t+7}{7}\binom{j+N-1}{N-1}
 \left(\frac{(ks)^8v^2}{24^2}+O_{\rm fix}((k+1)^7)\right).
\end{align*}
Filter by relative cotangent degree $r$. The pushforward of the
relative symmetric power twisted by $t\xi_2$ vanishes for $t<r$
by the Euler sequence. Its rank otherwise is bounded by
$\binom{r+6}6\binom{t+7}7$. On the projective fiber project the eight
Euler coordinates to seven general ones, generically injective on
the cotangent subbundle, and take symmetric powers. After tensoring
with the base symmetric power of degree $j-r$, the resulting
representation of $\mathrm{GL}_4^2$ splits into exterior products
of direct summands of tensor powers on the factors. Use
\eqref{count} on each and sum the ranks by binomial convolution.

Put $A_0=N+2$, $\delta=1$, $D_1=2N+1$. The cost of vanishing
through orders below $kD_1$ on the diagonal of $B_2^2$ is at most
\[
 C D_1^N (a\eta^2) k^{2N}+O_{\rm fix}(k^{2N-1})
\]
by the estimate with $s=2b,t=2ka$, since symbols may be tested
on the dense open set. The square of the dimension of the section
space is at least $c_*(a\eta^2)^2 k^{2N}$ by the preceding count.
We thus have a diagonal equation for Lemma~\ref{relations}.
Its second alternative would force $c_*a\eta\le C a\eta^2$ by
\eqref{relbd}, impossible. Hence for some sufficiently divisible
$k$ we separate $(N+1)k$-jets at a general point. We may increase
$k$ by taking multiples, since initial monomials of products give
all the required monomials at the new order.

Consider the embedding
\[
 \iota:B_1^\circ\to B_2^\circ,\qquad
 (x,[v])\longmapsto(x,x,[v,v]).
\]
Its conormal sequence, first equating bases and then imposing the
diagonal linear subspace of directions, is
\[
 0\to p^*\Omega_U^1\to N_\iota^\vee\to
 p^*\Omega_U^1\otimes\OO(-\xi_1)\to0 .
\]
Also $\iota^*M_2=M_1$. Set $w=(N+1)k$, $J=(N+2)k$ and
$R=\binom{w+N}N$. The rank of restriction through order $J$
along $\iota$ is bounded by
\[
 \binom{J+8}8\binom{ka+3}3
 \left(\frac{(2bk)^4v}{24}+O_{\rm fix}(k^3)\right)
 \le C\eta k^N+O_{\rm fix}(k^{N-1}).
\]
Indeed the conormal filtration has direction degrees $ka-r$
with $0\le r\le J$. Drop negative degrees and bound the others
by \eqref{count}, summing ranks. By the first parameter choice
this is less than $R/2$.

For the weighted determinant and its descent to the two factors
we adapt the argument of \cite[Section~2.4, Lemma~2.5]{Li}.
For the earlier Frobenius comparison see \cite[Section~6]{NSA}.
Choose $R$ weight-homogeneous sections with nonzero full $w$-jet
determinant $\Delta$. A constant basis change makes at least $R/2$
columns vanish through order $J$ along the embedding. After taking
derivatives each still has order at least $k$, so the determinant
has order at least $kR/2$ there. Since $K_{B_2^\circ}=-8\xi_2$
and $wR/(N+1)=kR$, the determinant has class
$K(bH_2+(a-8)\xi_2)$ with $K=kR$. It remains an eigenvector for
scaling the first vector, by equivariance of jet evaluation and
the original weight choice. Thus it corresponds to a section on
$B_1^2$ of
\[
 (KbP+j_1\xi_1)\boxtimes(KbP+j_2\xi_1),
 \qquad j_1+j_2=K(a-8),\quad j_i\ge0 .
\]
Indeed where both vectors are nonzero the map forgetting their
relative scalar is a multiplicative group bundle. In a local frame
$\Delta$ is the pullback of this section times a unit monomial in
the scalar. Locally the ideal of the embedding is generated
by the pullback of the diagonal ideal and $\lambda-1$, where
$\lambda$ is the relative scalar in compatible frames. Setting
$\lambda=1$ shows that the descended section vanishes to order
at least $K/2$ on the diagonal. Both $a-j_i/K$ lie in $[8,a]$.
By bigness established above, after taking a common power we can
multiply by sections on both factors to fill the missing classes
$bP+(a-j_i/K)\xi_1$. We obtain the excluded diagonal equation for
$M_1$. This proves Theorem~\ref{lower}.\qed

\section{Nef reduction and the case \texorpdfstring{$\nu(D)=n(D)$}{\unichar{"03BD}(D)=n(D)}}\label{pre:nef}

Here $P$ denotes an arbitrary nef class. The construction is also
used for nef classes on auxiliary varieties. We allow the dimension
of the variety to vary.

\begin{lemma}\label{nb:reduction}
Let $P$ be a nef real class on a smooth projective variety $X$ of
dimension $n$. Suppose $0<s=n(P)<n$. There is a diagram of smooth
projective varieties
\[
       X\xleftarrow{p}V\xrightarrow{q}S,\qquad
       p^*P=q^*L,\qquad n(L)=s=\dim S,\qquad \nu(L)=\nu(P)
\]
where $p$ is birational, $q$ has connected fibers, $L$ is nef, and
$qp^{-1}$ represents the nef reduction. The map $p$ is an isomorphism
near a general fiber of $q$. Every prime on $X$ has strict transform
dominating $S$ or a prime of $S$. We can take $S$ arbitrarily high
among smooth birational models of the base.

More generally, for any smooth projective $S$ with a nef real
class $L$ satisfying $n(L)=\dim S>0$, and any very ample divisor
$H$ on $S$, there are positive numbers $x\to\infty$ and
$u_x\to\infty$ for which
\begin{equation}\label{nb:transverse}
                 xL+2H+u_x K_S\quad\text{is pseudoeffective}.
\end{equation}
\end{lemma}

\begin{proof}
Use the almost holomorphic nef reduction of a real class
\cite[Theorem~2.6]{NbBCE}. Take the closure of its graph and
apply Raynaud--Gruson flattening \cite[Theorem~5.2.2]{RG} over a projective modification of the base, retaining the
main component. We can resolve the modified base by further base
change. The flat family is integral since it has integral generic
fiber and the base is integral. It has pure relative dimension
$r=n-s$, by the dimension formula for flat morphisms. All changes
can be made away from the smooth family of general compact fibers
on which the projection to $X$ is an isomorphism onto an open set.
In the flat family the intersection of the pullback of $P$ with
$r-1$ relative very ample classes on a fiber is constant and is
zero on the general fiber. Nefness gives zero on every component.
A nef class of zero ample degree is numerically trivial, so this
pullback has degree zero on all vertical curves.

Resolving the total space gives $V$, and vertical numerical
triviality persists. The geometric generic fiber is connected,
so $q$ has connected fibers by Stein factorization. Apply
\cite[Theorem~1.2]{NbLeh} to the pseudoeffective, relatively
numerically trivial class $p^*P$ to obtain $L$. Surjective pullback
detects nefness and preserves the numerical dimension of nef
classes. For the latter assertion, a nonzero nef power downstairs
is detected after pullback by intersecting with relative ample
classes and ample pullbacks, whereas a numerically zero power
remains zero by projection. A prime nonexceptional over $X$ was
already a divisor on the equidimensional family, so its image there
has codimension at most one. Further modifications of the smooth
base preserve this condition at the generic points in question.
If an $L$-trivial curve passed through a very general point of $S$,
one could take a curve above it through a very general point of
$V$ dominating it. Indeed, $q$ is smooth there, and one cuts the
dominating component of the inverse image through that point.
This contradicts the defining property of the nef reduction.

For the last assertion put $s=\dim S$ and choose rational ample classes
$B_x=xL+H_x$ with $H_x-H$ and $2H-H_x$ ample. The very general
Seshadri constants of $B_x$ tend to infinity. In fact, for a
$j$-dimensional subvariety $Z$ through a very general point,
$j>0$, one has
\[
             B_x^j Z\ \ge\ H^j Z+jx LH^{j-1}Z .
\]
The second intersection on the right is strictly positive since
$L|_Z$ is nontrivial and nef. A bound on the first leaves only
finitely many numerical classes, by boundedness of cycles of
bounded degree. The assertion follows from
\cite[Theorem~3.1]{EKL}, applied to divisible integral multiples
and rescaled.

For each $x$ choose a very general $y_x$ and clear the Cartier
denominators of $B_x$. By \cite[(6.3) and Theorem~6.4]{DemJets},
we can choose $m=m(x)$ so that $mB_x$ separates $k$-jets at
$y_x$ with $k/m\ge\eps(B_x;y_x)/2\to\infty$.
Taking the top exterior power of evaluation gives a nonzero
section of the determinant of the principal parts bundle.
By \cite[Lemma~4.8]{MurJets}, its class is
$\binom{s+k}{s}(mB_x+kK_S/(s+1))$. Dividing by
$m\binom{s+k}{s}$ and adding $2H-H_x$ gives
\eqref{nb:transverse} with $u_x=k/(m(s+1))$.
\end{proof}

\subsection{The diagonal case}

\begin{corollary}\label{nb:equal}
If $K_X\equiv0$ and $\nu(P)=n(P)$ on a smooth projective variety,
then $P\in C^+(X)$.
\end{corollary}
\begin{proof}
The assertion is immediate for the zero class. For a big class
use $S=V=X$, and otherwise use Lemma~\ref{nb:reduction}.
The nef class $L$ is big on $S$, so it is a positive combination
of finitely many rational big classes, by openness of the big cone.
Each has an effective rational representative. Pull these back to
$V$ and push forward to $X$. The resulting effective real divisor
represents $P$. Since $P$ is nef, \cite[Theorem~2.15]{LOP}
gives $P\in C^+(X)$.
\end{proof}

\subsection{Descent from a threefold of maximal nef dimension}

The threefold in the following proposition occurs as a factor on a
cover in Part~\ref{part:one} and as the base of a nef
reduction in Part~\ref{part:base}. The same sequence of
automorphisms controls the boundary and produces a contraction
with vanishing second Chern number.

\begin{proposition}\label{sq:threefold}
Let $(T,\Delta)$ be a projective $\Q$-factorial klt threefold
pair with effective rational boundary and $K_T+\Delta\sim_\Q0$.
Let $L$ be nef with $n(L)=3$, $v=\nu(L)\in\{1,2\}$, and assume
$\Delta=0$ if $v=1$. For a very ample integral $J$ suppose
\[
        L^vJ^{2-v}N>0
       \quad\text{for every nonzero rational nef class }N.
\]
There is a birational morphism $f:T\to Z$ to a projective klt
threefold with $K_Z\sim_\Q0$ and a finite quasi-\'etale abelian
cover such that $L=f^*\ell$ with $\ell$ strictly nef. Each component of $\Delta$ maps to a point.
If $L$ is numerically trivial on no prime divisor, $f$ is an
isomorphism.
\end{proposition}

\begin{proof}
Let $G$ be the subgroup of $\Aut(T,\Delta)$ fixing the components
of $\Delta$ individually. It has finite index. By
\cite[Theorem~A]{Li}, taking finitely many translates of a
covering cone, for $t_i\downarrow0$ we can write
\begin{equation}\label{nb:poly}
      B_i=g_i^*(L+t_iJ)=\sum_{j=1}^m a_{ij}P_j,\qquad
      g_i\in G,\quad a_{ij}\ge0 ,
\end{equation}
with fixed nonzero nef Cartier divisors $P_j$. Each rational
nef class has a semiample rational representative by
\cite[Corollary~1.2]{NSA}. The functional $L^vJ^{2-v}(-)$
is nonnegative on the nef cone and kills $L$. Its strict
positivity on nonzero rational nef classes therefore excludes
them from the minimal nef face of $L$. Lemma~\ref{height:shrink} and expansion give
\[
      \max_j a_{ij}\longrightarrow0,\qquad
      g_i^*L\longrightarrow0,\qquad
      B_i^3\sim\binom{3}{v}t_i^{3-v}L^vJ^{3-v}.
\]

\smallskip
\noindent\emph{The boundary.}
If $E$ is a component of $\Delta$, then $v=2$.
Since $g_i$ fixes $E$ and $g_i^*L\to0$, invariance gives
$L^2E=LE^2=0$. Suppose $L|_E\not\equiv0$. The form $L(-)(-)$
has at most one positive direction. Its isotropic vectors $L,E$
are orthogonal, so are proportional modulo the radical, and
\[
                 LE=\lambda_E L^2,\qquad
                 \lambda_E=LJE/(L^2J)>0 .
\]
Thus $LEP_j>0$ for all $j$. Choosing $b$ with $bJ-L$ ample
gives $bJEP_j\ge LEP_j>0$. The fixed finite list gives $B_iEJ\ge c\|B_i\|$ for a fixed $c>0$.
On the other hand $B_i^2E=O(t_i)$ and $B_iE^2=O(t_i)$ by
invariance. Orthogonal projection off $B_i$ for the form
$B_i(-)(-)$ and Cauchy--Schwarz on the negative part give
\[
 B_iEJ\le \frac{(B_i^2E)(B_i^2J)}{B_i^3}
 +\sqrt{\left(\frac{(B_i^2E)^2}{B_i^3}-B_iE^2\right)
         \left(\frac{(B_i^2J)^2}{B_i^3}-B_iJ^2\right)} .
\]
Since $B_i^3\asymp t_i$ and $B_iJ^2>0$, the right side is
$O(B_i^2J)=O(\|B_i\|^2)$. This contradicts $B_i\to0$ and proves
$L|_E\equiv0$.

\smallskip
\noindent\emph{A big sum of generators.}
After passage to a subsequence there is a fixed set $I$ such that
\[
 a_{ij}/t_i\to\infty\quad(j\in I),\qquad
 a_{ij}=O(t_i)\quad(j\notin I).
\]
For every component $E$ of $\Delta$,
\[
       t_iJ^2E=\sum_j a_{ij}JE(g_i^{-1})^*P_j .
\]
If $P_j|_E\not\equiv0$, the corresponding intersection on the
right is a positive integer. Hence every $P_j$ with $j\in I$
is trivial on each boundary component.

Put $U_i=\sum_{j\in I}a_{ij}P_j$ and $U=\sum_{j\in I}P_j$.
For $v=2$, the estimate $B_i-U_i=O(t_i)$ and $B_i\to0$ give
$U_i^3=B_i^3+o(t_i)>0$ for large $i$. Thus $U$ is big.
For $v=1$ we have $\nu(U)\ge2$. Otherwise $U_i^2=0$
by nefness and expansion would give
$B_i^3=O(t_i^2\|U_i\|+t_i^3)=o(t_i^2)$.

If $\nu(U)=2$, some $U+g^*U$, $g\in G$, is big. Indeed, a
semiample representative of a multiple of $U$ defines a contraction
$a:T\to S$ onto a surface. If every sum were nonbig, the joint
image of $a$ and $ag$ would have dimension two for every $g$.
Thus $ag$ is constant on a general fiber of $a$, by connectedness.
Applying this also to $g^{-1}$ shows that $g$ maps general fibers
isomorphically onto general fibers. Their numerical curve class
$C$ would be $G$-invariant. But $LC>0$ by maximal nef dimension,
whereas $LC=(g_i^*L)C\to0$. Accordingly, let $U_0$ be $U$ if
it is big and such a sum $U+g^*U$ otherwise.

\smallskip
\noindent\emph{One contraction.}
The big nef class $U_0+L$ is effective. Apply the effective nef
assertion of \cite[Theorem~A]{Li} to write it as
$\sum_\alpha r_\alpha V_\alpha$ with $r_\alpha>0$ and rational
nef $V_\alpha$. By nefness each $V_\alpha$ is trivial on the
boundary. Take the product of the morphisms defined by free
multiples of semiample representatives of the summands of $U_0$
and the $V_\alpha$, followed by Stein factorization $f:T\to Z$.
Bigness gives birationality. Each summand descends, so $L=f^*\ell$
with $\ell$ nef by lifting curves. The sum $U_0+\sum_\alpha V_\alpha$
is the pullback of an ample rational class $H_Z$, by the product
polarization and finiteness of the second Stein map. Each
component of $\Delta$ maps to a point. Pushing down a principal
multiple of $K_T+\Delta$ and pulling back gives
$K_T+\Delta=f^*K_Z$ for compatible canonical divisors. Thus
$Z$ is klt and $K_Z\sim_\Q0$.

\smallskip
\noindent\emph{The Chern functional.}
Take a functorial projective resolution $u:W\to T$ as in
\cite[Theorem~36]{NbKol}. All automorphisms of $T$ lift to $W$,
so $\lambda(N)=c_2(W)u^*N$ is invariant. For any ample Cartier
class $H$ on $Z$ we have
\begin{equation}\label{sq:compare}
              0\le\widehat c_2(Z)H\le c_2(W)(fu)^*H .
\end{equation}
The left inequality follows from Section~\ref{pre:norm}.
The right inequality and its strictness when $Z$ is singular in
codimension two are given by \cite[Remark~1.5]{NbLT}.
Additional blowups on a general surface section only increase
the right side. If it vanishes, \cite[Theorem~1.2]{NbLT}
gives a quasi-\'etale abelian cover and $Z$ is smooth in
codimension two. A general member of $|mH|$ for $m\gg0$ is
then smooth, and its pullback is a sequence of point blowups
of it. By adjunction, $m$ times the difference in
\eqref{sq:compare} counts these blowups. Thus there are none,
so no divisor on $W$ maps to a curve on $Z$.

By continuity $\lambda$ is nonnegative on $f^*\Nef(Z)$. This
includes $P_j$ for $j\in I$ and all $V_\alpha$. Invariance and
$g_i^*L\to0$ give $\lambda(L)=0$, so
\[
 0\le\sum_{j\in I} a_{ij}\lambda(P_j)
       = t_i\lambda(J)-\sum_{j\notin I}a_{ij}\lambda(P_j)=O(t_i).
\]
No sign on the discarded terms is needed. Thus every retained
generator has $\lambda(P_j)=0$, and invariance gives
$\lambda(U_0)=0$. Evaluating $U_0+L$ shows $\lambda(V_\alpha)=0$
for all $\alpha$. Apply \eqref{sq:compare} to a Cartier multiple
of $H_Z$. This gives the claimed abelian cover. Since $L=f^*\ell$ and $f$ is birational, $n(\ell)=3$.
A null curve on the abelian cover would have translates covering
the abelian variety,
contradicting $n(\ell)=3$ on taking their images. Thus $\ell$ is
strictly nef.

Finally no divisor of $T$ can map to a curve by the equality
case just discussed. A divisor contracted to a point would be
$L$-trivial. In the absence of such primes $f$ is small. The
finite cover by a smooth variety makes $Z$ $\Q$-factorial by the
norm argument. Thus $f$ is an isomorphism, since a relatively ample
divisor would be the pullback of its pushforward.
\end{proof}

\paperpart{Square-zero classes with \texorpdfstring{$\nu(D)=1$}{\unichar{"03BD}(D)=1} and \texorpdfstring{$2\le n(D)\le4$}{2 \unichar{"2264} n(D) \unichar{"2264} 4}}{$\nu(D)=1$ and $2\le n(D)\le4$}\label{part:one}

We write $P$ for the class under consideration.
In the application to Theorem~\ref{fin:main} we take $P=D$.
The formulation with arbitrary $P$ will be needed again for
auxiliary classes in Part~\ref{part:two}.

\section{Trivial primes and the foliation of the nef reduction}\label{sq:section}

Let $X$ be a smooth projective fourfold with $K_X\sim0$. In this
part $P\in N^1(X)_\R$ is nef, $\nu(P)=1$, and the ray of $P$ is
irrational unless otherwise specified. Write $s=n(P)$. We need the
structure of $P$ even when it satisfies no condition on its orbit
under automorphisms. A prime is called $P$-trivial if the restriction
of $P$ to it is numerically trivial.

\begin{lemma}\label{sq:contract}
The $P$-trivial primes $E_1,\ldots,E_b$ are finite in number.
For any very ample class $H$, every rational pseudoeffective class
annihilated by $PH^2$ is a nonnegative rational combination of them.
There is a birational contraction without extractions
$\phi:X\dashrightarrow Y$ to a projective $\Q$-factorial canonical
fourfold with $K_Y\sim0$ contracting precisely these primes.
Writing $L=\phi_*P$, on a common resolution
$X\xleftarrow{p}V\xrightarrow{q}Y$ we have
\[
 p^*P=q^*L,\qquad L\text{ nef},\qquad \nu(L)=1,\quad n(L)=s .
\]
There is an isomorphism of open sets $X^\circ\simeq Y^\circ$ such
that the classes are numerically trivial on every component of the
respective complements, and $\operatorname{codim}(Y\setminus Y^\circ)
\ge2$. No prime of $Y$ is $L$-trivial. The equality of pullbacks
also holds for every class in the smallest rational vector space
containing $P$, with its pushforward on the right.
\end{lemma}

\begin{proof}
Use the nondegenerate index form $h(x,y)=H^2xy$. For a prime $E$,
$h(P,E)=0$ is equivalent to $P|_E\equiv0$ by the ample degree test
for a nef class. Every rational subspace of $P^{\perp_h}$ is negative
definite. Otherwise it contains $P$ and its radical is precisely
$\R P$, which would be rational. Any finite set of distinct
$P$-trivial primes is linearly independent. Indeed, splitting a
relation into two effective parts with disjoint sets of components
would give their common class nonnegative square, while an effective
nonzero part has strictly positive ample degree. This proves
finiteness. Write $W$ for their span.

The pseudoeffective cone cut by $H^3x=1$ is compact and is the
convex hull of the closure of the normalized prime classes. This
follows from positivity of ample degree on the punctured cone and
finite-dimensional convexity. A limit of pairwise distinct normalized
primes has nonnegative $h$-square, by intersecting distinct terms.
Thus the only possible such limit annihilated by $PH^2$ is the
normalization of $P$. In the zero face each summand of a convex
combination belongs to that face. Consequently every class in it is
a nonnegative combination of $P$ and the $E_j$. For a rational
class the projection onto $W^{\perp_h}$ along $W$ is rational,
hence its $P$-coefficient vanishes. Independence gives rationality
of the remaining coefficients.

Put $E=\sum E_j$. The positive part of the divisorial Zariski
decomposition of $E$ is movable, is annihilated by $PH^2$, and
belongs to $W$ since the negative part is bounded by $E$. Its
$h$-square is nonnegative by approximation by moving divisors, so
it is zero as a class. Thus the entire divisor $E$ is the negative
part. For small rational $\eta>0$ run a minimal model program
for $(X,\eta E)$ with scaling of an effective ample rational
divisor $H'$ chosen so that $(X,\eta E+H')$ is klt and
$K_X+\eta E+H'$ is nef. By Druel's
contraction theorem \cite[Th\'eor\`eme~3.3]{SqDruel}, the components
of the negative part are all contracted after finitely many steps.
We stop at that point. Each negative curve lies in the current
support, so no other prime can be contracted. The case $E=0$
requires no steps.

At a step all contracted curves lie in the transform of $E$, on
each component of which the current class is numerically trivial
by induction. It descends to the common target and in a flip pulls
back from there to the other side. Indeed the hyperplane annihilating the ray is rational, and its
Cartier classes descend by \cite[Theorem~1.1(4)(iii)]{FujMMP}.
Nefness follows by lifting curves.
On the graph of the step the two pullbacks agree. This preserves
triviality on every surviving component, and the class is trivial
on the image of each exceptional locus and on the exceptional
locus on the other side as well. The canonical divisor stays
linearly trivial by transporting a volume form. The models are klt
for the underlying varieties and therefore canonical since the
canonical class is Cartier.

Keep the open set on which all successive maps are isomorphisms,
deleting also the initial $E$. Triviality on the components of the
complements follows inductively by the graph equality, both for
proper transforms and for the newly introduced loci. The target
complement has codimension at least two since the program extracts
nothing. For any prime on the target its strict transform on $X$
dominates it on the graph, so it cannot be $L$-trivial. Pullback
under birational morphisms preserves numerical and nef dimensions,
the latter also following by strict transform of curves through
very general points. Finally $p^*-q^*\phi_*$ is a rational linear
map, giving the last assertion.
\end{proof}

\begin{proposition}\label{sq:foliation}
Suppose $s<4$. Let $\cF_X$ be the saturated tangent sheaf of the
general fibers of the nef reduction of $P$. The class of
$K_{\cF_X}$ is a nonnegative rational combination of the $E_j$.
On the target of any birational contraction without extractions
to a $\Q$-factorial canonical model with trivial canonical class
contracting all these primes, the corresponding saturated foliation
has numerically trivial determinant and is parallel on the regular
locus for a Ricci-flat metric of any ample rational polarization.
\end{proposition}
\begin{proof}
Use Lemma~\ref{nb:reduction} and write the flattened nef reduction
as $X\xleftarrow{a}W\xrightarrow{b}S$, with $a^*P=b^*\lambda$ and
$S$ smooth of dimension $s$. Put $R(B)=a_*b^*B$ and
$N=c_1(K_{\cF_X})$. The saturated conormal has first Chern class
$-N$, and taking the top exterior power of the differential at the
generic point of each prime gives
$R(K_S)=-N-J$ with $J$ effective.
The image of $\Omega_X^1\to\cF_X^\vee$ is a torsion-free
quotient, equal to $\cF_X^\vee$ in codimension one by saturation.
Thus $N$ is pseudoeffective by \cite[Theorem~1.3]{CP}.
The transverse jet inequality of
Lemma~\ref{nb:reduction} gives, for fixed very ample $H_S$ and
$u_x\to\infty$, the pseudoeffectivity of
\[
 xP+2R(H_S)-u_x(N+J).
\]
Intersect with $PH^2$ and use $P^2\equiv0$ to obtain $PH^2N=0$.
Apply Lemma~\ref{sq:contract}. Saturation on the target gives the
pushforward of the determinant class, as can be checked at every
prime there. Its vanishing gives parallelism and a direct summand
by the holonomy principle \cite[Claim~9.17]{GGK}.
\end{proof}

\section{Splitting over a factor of dimension \texorpdfstring{$n(D)=2$}{n(D)=2} or \texorpdfstring{$3$}{3}}\label{sq:factors}

\begin{lemma}\label{sq:split}
For $s<4$ there is a finite quasi-\'etale cover
$\pi:F\times T\to Y$ of the target in Lemma~\ref{sq:contract} with
\[
 \dim T=s,\qquad
 \pi^*L=\operatorname{pr}_T^*L_T,\qquad
 \nu(L_T)=1,\qquad n(L_T)=s.
\]
Here $s=2$ or $3$, $T$ is abelian or a canonical variety with
$K_T\sim0$ and strongly stable tangent sheaf, and no prime of $T$
is $L_T$-trivial. For $s=3$ the factor $F$ is an elliptic curve.
\end{lemma}

\begin{proof}
If $s=1$, then $\lambda$ in the proof of
Proposition~\ref{sq:foliation} lies on a rational
ray, as does $P=R(\lambda)$. This is impossible.

With an ample Cartier polarization on $Y$, pass to its
holonomy cover \cite[Theorem~7.1]{GGK}. The orthogonal projector
onto the parallel summand in Proposition~\ref{sq:foliation} pulls
back over the \'etale locus and extends reflexively as an idempotent
of the tangent sheaf. Its image $\mathcal G$ is the saturated
foliation induced by the lifted rational map to $S$, so it is
algebraically integrable. The projector is parallel by
\cite[Theorem~8.2]{GGK}. The full holonomy now equals the restricted
holonomy, a product of special unitary and symplectic groups acting
trivially on the flat summand \cite[Proposition~5.3]{GGK}. Hence
the character on the determinant of the invariant subspace is
trivial. A nonzero vector of this determinant extends by
\cite[Theorem~8.2]{GGK} to a nowhere vanishing parallel exterior
tensor on the regular locus. Thus $\det\mathcal G$ is trivial
by reflexivity.
As a direct summand, $\mathcal G$ is weakly regular
\cite[Lemma~5.8]{DruFol}. Now \cite[Theorem~8.1]{DruFol} gives a
further quasi-\'etale product cover $F\times T$ with $\mathcal G$
pulled back to the foliation tangent to the $F$-fibers.
Both factors are klt, and their canonical classes are trivial by
restriction to smooth slices of the product on the regular loci
and reflexive extension. In particular, if $s=3$ then $F$ is a
smooth projective curve of genus one. Replacing $T$ by the cover of
\cite[Theorem~1.5]{HP}, we may assume that it is a product of an
abelian variety and factors with trivial canonical class, zero
irregularity and strongly stable tangent sheaf
\cite[Corollary~7.4 and Proposition~12.10]{GGK}.

The map to $S$ is
constant on general $F$-slices, and factors rationally through a
generically finite map $T\dashrightarrow S$ by dimension.
Resolve the latter by $T'\to T$, $T'\to S$. On $F\times T'$ the
pullback of $\pi^*L$ is the pullback of $\lambda$ from $S$.
Indeed these equalities hold on a common resolution by
Lemma~\ref{sq:contract} and Lemma~\ref{nb:reduction}, and pullback
under a surjection is injective. Restrict to a constant section
of the product to see that $\pi^*L$ is pulled back from a nef
class $L_T$ on $T$. Finite surjections preserve nef dimension
by taking images and inverse images of curves through very general
points, and the fibers of the product projection account for the
entire dimension $4-s$. This gives $n(L_T)=\dim T=s$.
Also $\nu(L_T)=1$.

Keeping the abelian variety as a single factor, all remaining
factors have zero irregularity. Thus $L_T$ is a sum of classes
from the factors by \cite[Chapter~III, Exercise~12.6(b)]{Hartshorne}.
Each is nef and nonzero
in positive dimension by maximal nef dimension. Two such summands
would give positive square against a suitable ample power on the
product. Thus $T$ is a single factor. A trivial prime for $L_T$
would yield an $L$-trivial prime by taking its product with $F$
and mapping it to $Y$. This completes the proof.
\end{proof}

\section{The fourfold of maximal nef dimension}\label{sq:models}

Now assume $s=4$ and $h^1(X,\OO_X)=0$. Put $D=P$, $Z=Y$, $B=L$
in Lemma~\ref{sq:contract}. Thus $B$ is nef of numerical dimension
one and maximal nef dimension on $Z$, and no prime there is
$B$-trivial. By rational singularities $h^1(Z,\OO_Z)=0$.
The numerical image of integral Weil divisors on $Z$ is a lattice
since its class group is a quotient of the finitely generated
Picard group of a resolution and $Z$ is $\Q$-factorial.

\begin{lemma}\label{sq:jet}
A prime on $X$ covered by $D$-trivial curves is $D$-trivial.
There are effective Cartier divisors $G_i$ on $X$ and positive
numbers $a_i$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item For every prime $E$ on $X$ with $D|_E\not\equiv0$,
$\ord_E G_i/a_i\to0$.
\item Let $j:W\to X$ be a morphism from a smooth projective variety
of dimension $w\ge2$. Suppose the order $r_i$ of $G_i$ at a
general point of $j(W)$ satisfies $r_i/a_i\to0$. For either bundle
$j^*T_X,j^*\Omega_X^1$ every subsheaf has nonpositive degree against
$j^*D\,J_1\cdots J_{w-2}$ for any nef classes $J_k$ on $W$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a very ample $H$ on $X$. Choose rational ample $L_i=iD+A_i$
with $H\le_{\rm nef}A_i\le_{\rm nef}2H$. Use a nonzero complete $(2l+1)$-jet determinant
$G_i$ of $mL_i$ from Section~\ref{pre:symbols}. With the notation
there, $a_i=R_l(1+2l/5)$, $G_i\sim mR_{2l+1}L_i$ and
$mR_{2l+1}/a_i=w_i\to0$. Put $z(E)=DH^2E$. If $z(E)>0$ then
\[
             \ord_E G_i/a_i\le w_i z(A_i)/z(E)\to0 .
\]
A covering family of $D$-trivial curves in $E$ would bound the
Seshadri constants of $L_i$ at general points of $E$. Since
$(2l+1)/m\to\infty$, Lemma~\ref{det} gives order at least
$c(2l+1)R_{2l+1}$ there for a fixed $c>0$, a contradiction.

At every direction above a general point of $j(W)$ some leading
symbol of class $a_i\xi+2mR_l L_i$ has order at most $r_i$, by
the ideal containment in Section~\ref{pre:symbols}. The degree
inequality there, with $J=\xi+H'$ as above and fixed $b$, tests
the class
\[
              (a_i+br_i)\xi+2mR_l L_i+br_i H'
\]
on every curve through that direction. Hence on a general complete
intersection curve in $W$ the bundle $j^*\Omega_X^1$ is nef after
twisting by the pullback of
\[
                 \Theta_i=\frac{2mR_l L_i+br_i H'}{a_i+br_i}.
\]
This tests all finite pullbacks as well. The dual is nef after
twisting by $3\Theta_i$ by the exterior power formula and $K_X\sim0$.
Test determinants of quotients, first against ample factors and then
by continuity against nef factors. The multiple of $D$ in the
twist disappears against the given product and the other terms
tend to zero. Both total degrees vanish, giving (ii).
\end{proof}

Let $A$ be a very ample Cartier divisor on $Z$. Define the
symmetric form and linear functional
\[
 Q_A(u,v)=BAuv,\qquad z_A(u)=Q_A(A,u).
\]

\begin{lemma}\label{sq:flag}
On $Z$ we have $\widehat c_2(Z)BA=0$ and $Q_A(E,E)\ge0$
for every prime $E$. Let $Z_3\supset Z_2$ be a very general flag
of dimensions three and two obtained by successive cuts by $|A|$. Then $Z_3$ is $\Q$-factorial,
$Z_2$ has at most quotient singularities and $B|_{Z_2}$ is strictly
nef. For every integral surface $W\subset Z_3$ there is a resolution
$g:S\to W$ mapping by $j$ to $X$, with
\[
 0\ne P_S=g^*B=j^*D,\qquad
 \mu_{\max,P_S}(j^*T_{X})=
 \mu_{\max,P_S}(j^*\Omega^1_{X})=0 .
\]
Here the maximal slope uses intersection with the indicated real
nef class. The maps agree over a fixed common smooth open set of
$X$ and $Z$ whose complement in $Z$ has codimension at least
two and on each component of which $B$ is trivial.
\end{lemma}

\begin{proof}
The common open set is given by Lemma~\ref{sq:contract}. On a
smooth graph $X\xleftarrow{u}V\xrightarrow{v}Z$, the cycle
$v_*u^*c_2(X)$ agrees with the orbifold Chern cycle on this open
set. By localization as in Section~\ref{pre:orbifold}, the
difference is supported where $B$ is numerically trivial. Thus
\[
             \widehat c_2(Z)BA=c_2(X)D\,u_*v^*A=0
\]
by Lemma~\ref{sq:mixed} and linearity.

For a prime $E\subset Z$ let $E'$ be its transform on $X$.
On a resolution of $E'$ dominating $E$ the normal derivative
gives a generically nonzero morphism from the pullback of
$T_{X}$ to that of $\OO_{X}(E')$. By parts~(i) and~(ii) of
Lemma~\ref{sq:jet}, its rank-one image has nonnegative
degree against the pullback of $BA$, so the target does
too. The difference between the pullbacks of $E'$ and $E$ is
supported over the complements of the common open set. Intersecting with
$B$ kills that difference and gives $Q_A(E,E)\ge0$.

No prime on $Z$ is covered by $B$-trivial curves. Otherwise its
transform on $X$ is covered by $D$-trivial curves, by the equality
of pullbacks on the graph, contradicting Lemma~\ref{sq:jet} and
the absence of $B$-trivial primes. By maximal nef dimension the
loci swept by $B$-trivial curves are therefore contained in a
countable union of closed sets of dimension at most two, using
components of the Chow varieties of curves. Thus $Z_2$ contains
no such curve and every $W\subset Z_3$ of dimension two meets the
common open set and has $B|_W\not\equiv0$. Indeed a $B$-trivial
surface would be covered by $B$-trivial curves. The flag is normal
and canonical by Bertini, and $Z_2$ meets only the quotient locus.
$\Q$-factoriality of $Z_3$ follows from the
Grothendieck--Lefschetz theorem for class groups
\cite[Theorem~1]{SqRS}.

Finally let $\mathcal B$ be the countable set of primes meeting
the common open set which occur in at least one of the $G_i$.
Choose $Z_3$ meeting properly the closures in $Z$ of all pairwise
intersections of distinct members of $\mathcal B$ on that open set,
and of their singular loci there.
This imposes countably many conditions. Consequently at a general
point of $W$ at most one of these distinct primes occurs, and it
is smooth there. Its coefficient in $G_i$ divided by $a_i$ tends
to zero by Lemma~\ref{sq:jet}(i).
A resolution of the graph over $W$ therefore satisfies (ii) of
that lemma. Both bundles have total degree zero as
$K_X\sim0$, giving the claimed maximal slopes.
\end{proof}

\subsection{A rational supporting functional on the threefold}

\begin{proposition}\label{sq:support}
On $Z_3$ there is a rational linear functional $b_A$ on numerical
divisor classes with
\[
 b_A(C|_{Z_3})=\widehat c_2(Z) AC,\qquad
 b_A(B|_{Z_3})=0,\qquad
 b_A|_{\overline{\Eff}(Z_3)}\ge0 .
\]
Unless $Z$ has a finite quasi-\'etale abelian cover,
$b_A(A|_{Z_3})>0$.
\end{proposition}
\begin{proof}
Delete a finite set $\Sigma$ from $Z_3$, leaving its quotient
locus with the transversal orbifold charts induced from $Z$.
Write $\rho:\mathcal U\to U=Z_3\setminus\Sigma$ for its smooth
canonical stack. Let $\mathcal V$ be the restriction of the
orbifold tangent bundle of $Z$. It has rank $r=4$ and trivial
determinant. The reflexive extension $\mathcal E$ of
$\rho_*\mathcal V$ has rational second Chern functional
$b_A=\widehat c_2(\mathcal E)$ as in \cite[Theorem~3.13]{GKPT}.
Compatibility with general sections gives the first identity, and
Lemma~\ref{sq:flag} gives the second. Put
$\cF_m=\Sym^{[m]}\mathcal E$. Its restriction to $U$ is
$\rho_*\Sym^m\mathcal V$, as follows by reflexivity on quotient
charts. Put $r_m=\binom{m+r-1}{r-1}$.

Fix an arbitrary prime surface $W\subset Z_3$ and an effective
Cartier multiple $G=eW$. We claim
\begin{equation}\label{sq:ends}
 h^0(G,\cF_m|_G)+h^2(G,\cF_m|_G)=o(m^2 r_m).
\end{equation}
Since $\cF_m$ has depth at least two at $\Sigma$, its quotient by
a local equation of $G$ has depth at least one there. Thus sections
inject into those over $U$. By adjunction $Z_3$ is Gorenstein, and
Serre duality identifies the dual of $H^2$ with homomorphisms from
$\cF_m|_G$ to $\OO_G(K_{Z_3}+G)$. They too are detected over $U$,
as the target has no subsheaf of finite length. On $U$, $\cF_m$
is maximal Cohen--Macaulay, being locally a direct summand of the
finite pushforward of a locally free sheaf from a smooth chart.
Thus $\mathcal Ext^1(\cF_m,\OO_U)=0$ there, and dualizing commutes
with restriction to $G\cap U$. Its dual on $U$ is the pushforward
of $\Sym^m\mathcal V^\vee$.

Let $\mathcal W$ be the reduced divisor above $W\cap U$.
There is no generic stabilizer and $\rho^*G=e\mathcal W$.
Exactness of coarse pushforward \cite[Definition~3.1 and Theorem~3.2]{AOV} and the filtration of
$e\mathcal W$ by successive copies of $\mathcal W$ now reduce
\eqref{sq:ends} to
\[
 h^0(\mathcal W,\Sym^m\mathcal V_0|_{\mathcal W}
                 \otimes\mathcal N)=o(m^2r_m)
\]
for $\mathcal V_0=\mathcal V,\mathcal V^\vee$ and finitely many
fixed line bundles $\mathcal N$.

We give the pole estimate needed for this assertion, including
surfaces passing through $\Sigma$. Take $g:S\to W$ and $j:S\to
X$ from Lemma~\ref{sq:flag}. Let $V$ be $j^*T_{X}$ or
$j^*\Omega^1_{X}$ accordingly. For a very ample $J$ on $W$
choose generically invertible maps on $\mathcal W$
\[
 \mathcal V_0|_{\mathcal W}\to\OO(a_0J)^{\oplus r},
 \qquad \mathcal N\to\OO(a_1J).
\]
These are obtained by coherently extending the coarse pushforwards
of the dual bundles to $W$, twisting sufficiently and choosing
generic bases. The scalar entries of the image of a section are
regular on $W\cap U$, with the indicated twists, since the coarse
space of $\mathcal W$ is $W\cap U$. Pull them to the normalization
of $W$. Its omitted set is finite and hence they extend and pull
back to $S$. Fix a rational trivialization of $\mathcal N$. In local frames
at the generic point of a curve $C'\subset S$, recovering the
section uses the $m$-th symmetric power of a fixed inverse matrix
and a fixed line bundle inverse. Hence the pole order is at most
$mc_{C'}+n_{C'}$ with nonnegative constants supported on a fixed
finite set of curves. Over the common smooth open set away from
$\Sigma$ the original section pulls back directly, so only the
fixed trivialization can contribute poles there and we can take
$c_{C'}=0$. Every remaining curve lies over $\Sigma$ or maps
into the complement of the common open set and therefore has
$P_S$-degree zero. Taking integral
upper bounds on the pole orders thus gives fixed Cartier divisors
$C,N$ with $P_SC=0$ and an injection into
\[
 H^0(S,\Sym^m(V(C))\otimes\OO_S(N)).
\]
The nonzero nef class $P_S$ is movable as a curve class on $S$
\cite[Definition~2.1]{CP}. By Lemma~\ref{sq:flag} and
\cite[Theorem~2.9]{CP}, the maximal $P_S$-slope of $\Sym^m(V(C))$
is zero. Replacing $N$ by $-J_S$ for an ample Cartier divisor $J_S$
therefore gives a space of dimension zero by \cite[Lemma~2.5]{CP}, since
$P_SJ_S>0$. On the bundle $\pi:\PP_S(V(C))\to S$ of
one-dimensional quotients we have
$\pi_*\OO_\pi(m)=\Sym^m(V(C))$ for $m\ge0$. By
\cite[Proposition~2.5]{KurAsym}, the two fixed rank-one twists
$\pi^*\OO_S(-J_S)$ and $\pi^*\OO_S(N)$ give the same upper limit
of $h^0/m^{r+1}$, since $\dim\PP_S(V(C))=r+1$. That limit is
zero, so the displayed dimension is $o(m^{r+1})=o(m^2r_m)$.
This proves \eqref{sq:ends}.

Take general very ample surfaces $H_1,H_2$ with $G\sim H_1-H_2$.
Subtracting the two restriction sequences with common term
$\cF_m(-H_1)\simeq\cF_m(-G-H_2)$ yields
\[
 \chi(G,\cF_m|_G)=\chi(H_1,\cF_m|_{H_1})
                    -\chi(H_2,\cF_m(-G)|_{H_2}).
\]
Both surfaces avoid $\Sigma$ and have only isolated quotient
points. Invariant restriction equations commute with taking
invariants, so orbifold Riemann--Roch \cite[Corollary~4.13]{Toen} (see also \cite[Theorem~2.4]{LR}) for either fixed
twist $N'$ gives
\[
 \frac{\chi(H_i,\cF_m(N')|_{H_i})}{r_m}
   =-\frac{m(m+r)}{r(r+1)}b_A(H_i)+O(1).
\]
Indeed the sum of the Chern roots is zero. Averaging the squares
of the weights over all degree-$m$ monomials gives
$m(m+r)/(r(r+1))$ times the sum of squares of the roots.
At each nonidentity stabilizer element the trace has absolute
value at most $r_m$, and the number of such terms and all
denominators are fixed. It follows that
\[
 -\frac{b_A(G)}{r(r+1)}
    =\lim_m \frac{\chi(G,\cF_m|_G)}{m^2r_m}\le0
\]
by \eqref{sq:ends}. As $W$ was arbitrary this gives the required
nonnegativity. The final assertion follows from the uniformization
criterion \cite[Theorem~1.2]{NbLT} applied to $Z$.
\end{proof}

\subsection{A positive lower bound on integral classes}

\begin{proposition}\label{sq:height}
Unless $Z$ has a finite quasi-\'etale abelian cover, for each ample
class $H$ on $Z$ we have
\[
 \inf_{N\in\overline{\Eff}(Z)\cap\Lambda,\ N\ne0} BH^2N>0,
\]
where $\Lambda$ denotes the image of integral Weil classes.
\end{proposition}

\begin{proof}
Assume there is no such cover. Fix $A$ and the flag of
Lemma~\ref{sq:flag}, and set $c_A(x)=b_A(x|_{Z_3})$.
Proposition~\ref{sq:support} makes $c_A$ rational,
nonnegative on the pseudoeffective cone and positive on $A$.
Indeed restriction preserves pseudoeffectivity here. A prime
distinct from $Z_3$ has an effective restriction after taking a
Cartier multiple, and $Z_3|_{Z_3}$ is ample.
The form $Q_A$ has exactly one positive direction by mixed index,
allowing a radical. Its positive cone is taken to be
\[
 \cC_A=\{x:Q_A(x,x)>0,\ z_A(x)>0\}.
\]
By Lemma~\ref{sq:flag}, the closure of $\cC_A$ contains all primes
and hence the pseudoeffective cone.

We first show that $c_A$ is strictly positive on $\cC_A$.
Whenever $z_A(x)>0$ the restriction of $B+ux$ to $Z_2$ is ample
for small positive $u$. In fact normalize the curves of the
$\Q$-factorial surface $Z_2$ to ample degree one. A limit of these
classes orthogonal to $B|_{Z_2}$ must be a limit of distinct
curves, by strict nefness. Its square is nonnegative by pairwise
intersection, so it is proportional to $B|_{Z_2}$ by the index
theorem. Thus $x|_{Z_2}$ is strictly positive on those limits,
and the assertion follows from compactness and Kleiman's criterion.
For $x\in\cC_A$, Lemma~\ref{fc:volume} gives
\[
 \vol_{Z_3}((B+ux)|_{Z_3})
 \ge 3u^2 Q_A(x,x)+u^3 Ax^3>0 .
\]
The nonzero functional $b_A$ is positive on big classes and
vanishes at $B|_{Z_3}$. This proves the assertion.

Consequently $Q_A|_{\ker c_A}$ is negative semidefinite.
Reflecting $N\in\overline{\Eff}(Z)$ in the $A$-axis gives
$2z_A(N)A/z_A(A)-N\in\overline{\cC_A}$. Applying $c_A$ gives
\begin{equation}\label{sq:bound}
 0\le c_A(N)\le 2c_A(A)\frac{BA^2N}{BA^3} .
\end{equation}

Suppose nonzero $N_i$ from the indicated lattice and cone satisfy
$BH^2N_i\to0$. We can take $H$ very ample integral since
ample classes dominate positive multiples of one another in nef
order. The zero face of $BH^2$ on $\overline{\Eff}(Z)$ is
$\R_{\ge0}B$. Indeed the normalized-prime argument of
Lemma~\ref{sq:contract} applies with the nondegenerate index form
$H^2xy$, and no individual prime lies in the face.
Since $H^3N_i$ is bounded away from zero, we obtain
\[
 \frac{N_i}{H^3N_i}\longrightarrow\frac B{H^3B}.
\]
Choose a finite set of very ample classes $A$ spanning
$N^1(Z)_\R$. By comparability of the mixed degrees and
\eqref{sq:bound}, $c_A(N_i)\to0$ simultaneously. Rationality
on a fixed lattice makes each pairing exactly zero on a common
tail. Its real span $V$ is rational and contains $B$, hence
contains the smallest rational subspace $U$ containing $B$.

For each chosen $A$, the form $Q_A$ is negative semidefinite on $V$
and each generator $N_i$ has nonnegative square. Therefore
$BAVV=0$. For rational $x,y\in V$ the rational linear form
$(-)Axy$ vanishes on $B$, hence on $U$. Using rationality
of $V$ and varying $A$ now gives
\[
 U\cdot V\cdot V\cdot N^1(Z)_\R=0 .
\]
In particular all triple products from $U$ vanish against the
remaining divisor factors.

The ray of $B$ is irrational, since a nonzero rational nef class
of numerical dimension one has covering null curves by numerical
semiampleness \cite[Corollary~1.2]{NSA}. Fix one chosen $A$.
There is $x\in U$ with $BA^2x>0$. Otherwise the radical of
$A^2(-)(-)$ on the rational subspace $U$ would be precisely
the irrational line $\R B$. By the surface assertion above there
is a relatively open set $\mathcal O$ in $U$ around $B+ux$, for
some small positive $u$, whose classes are ample on $Z_2$.
For every $C\in\mathcal O$,
\[
 c_A(C)=0,\qquad AC^3=0,\qquad C^4=0 .
\]
Neither $C|_{Z_3}$ nor $C$ is big, since $b_A,c_A$ are nonzero
and nonnegative on the respective pseudoeffective cones. Thus
volume equals top self-intersection on both models. Apply
Lemma~\ref{fc:volume} first on $Z_3$ and then on $Z$.
We conclude that all of $\mathcal O$ is nef on $Z$. A rational
$C$ in it satisfies $C-\delta B\in\mathcal O$ for sufficiently
small $\delta>0$. Since $C$ is rational, nef and nonbig, it has covering null
curves by \cite[Corollary~1.2]{NSA}. Each is $B$-trivial by
nefness of $C-\delta B$ and $B$. This contradicts maximal nef
dimension.
\end{proof}

\section{Descent to a strictly nef class for \texorpdfstring{$n(D)=2,3,4$}{n(D)=2,3,4}}\label{sq:targets}

We keep the notation of Sections~\ref{sq:section}--\ref{sq:models}.
The first step identifies the targets of dimensions three and four.
Theorem~\ref{sq:base} then treats all three base dimensions.

\begin{theorem}\label{sq:flat}
Suppose $h^1(X,\OO_X)=0$ and $\nu(P)=1$. If $n(P)=4$, then
the target $Y$ of Lemma~\ref{sq:contract} admits a finite
quasi-\'etale abelian cover and $L$ is strictly nef. The map
$X\dashrightarrow Y$ is a crepant morphism and $P$ is the
pullback of $L$ in this case. If $n(P)=3$, the threefold factor
$T$ of Lemma~\ref{sq:split} is abelian and $L_T$ is strictly nef.
\end{theorem}
\begin{proof}
For $s=3$ take the threefold $T$ of Lemma~\ref{sq:split}.
If $T$ is abelian, translations of any $L_T$-trivial curve would
contradict $n(L_T)=3$. Otherwise take a small projective
$\Q$-factorialization $V\to T$ by \cite[Corollary~1.4.3]{BCHM}.
The pullback $B$ of $L_T$ has maximal nef dimension and is
numerically trivial on no prime divisor by smallness. For every
nonzero rational nef class $N$, numerical semiampleness gives
a nonzero effective representative. Thus $BAN>0$ for $A$ very
ample on $V$. Proposition~\ref{sq:threefold} with $\Delta=0$ and $v=1$ shows that $V$ admits
a quasi-\'etale abelian cover and $B$ is strictly nef. Therefore
$V\to T$ has no positive-dimensional fibers and is an isomorphism.
This contradicts strong stability of the tangent sheaf of $T$,
whose reflexive pullback to the abelian cover would be trivial.

For $s=4$ use $Z=Y$, $B=L$ and a very ample $A$ on $Z$. Suppose
that $Z$ has no finite quasi-\'etale abelian cover. For $t\to\infty$
consider
\[
 P_t=\frac{t^3B+t^{-1}A}{(4BA^3+t^{-4}A^4)^{1/4}}.
\]
It is ample of volume one. The term $3tBA^2N$ in the
unnormalized degree, together with Proposition~\ref{sq:height},
gives
\begin{equation}\label{sq:divergence}
 \inf_{N\in\overline{\Eff}(Z)\cap\Lambda,\ N\ne0}P_t^3N
 \longrightarrow+\infty .
\end{equation}

The decomposition \cite[Theorem~1.5]{HP} and \cite[Proposition~12.10]{GGK} gives only one factor
on a quasi-\'etale product cover. Indeed numerical classes split
as in Lemma~\ref{sq:split}, all positive-dimensional restrictions
are nonzero by maximal nef dimension and two such restrictions
contradict $B^2=0$. A symplectic factor is impossible by the Fujiki
relation \cite[Theorem~2]{Schwald}. For the pullbacks $A',B'$ on
the cover, $(A'+uB')^4$ is a nonconstant linear polynomial,
whereas the relation expresses it as a constant times a polynomial
square. Hence $Z$ has standard restricted holonomy $\SU(4)$,
since the restricted holonomy is unchanged under the cover \cite[Corollary~4.8]{GGK}.

By Section~\ref{pre:norm},
each integral twist is pseudoeffective. Thus \eqref{sq:divergence}
implies \eqref{gap}. On the other hand
$\widehat c_2(Z)P_t^2=O(t^{-2})$ by Lemma~\ref{sq:flag} and
$B^2=0$. Indeed $B^2$ vanishes on every integral surface by
Section~\ref{fc:prelim}, hence also on the orbifold Chern cycle. Approximate at each stage by a rational ample class,
preserving volume and Chern number up to $o(1)$ and keeping
the class between $\frac12P_t$ and $2P_t$ in nef order.
Degrees of pseudoeffective classes stay comparable. This
contradicts Theorem~\ref{lower}.

We have proved that $Y=Z$ in the fourfold case admits the
claimed cover. Translation gives strict nefness of
$L$. On the graph $p^*P=q^*L$ implies that $q$ contracts every
curve in a fiber of $p$, hence is constant on every such connected
projective fiber. It factors through $X$ by normality. The
morphism is crepant by the common volume form and $P$ is the
pullback of $L$.
\end{proof}

\begin{theorem}\label{sq:base}
Let $X$ be a smooth projective fourfold with $K_X\sim0$ and
$h^1(X,\OO_X)=0$. For a nef class $P$ of numerical dimension one
on an irrational ray there is a surjective morphism with connected
fibers
\[
 f:X\longrightarrow U,\qquad P=f^*\ell ,
\]
where $U$ is projective klt with $K_U\sim_\Q0$, $\dim U=n(P)$
and $\ell$ is strictly nef. In dimensions three and four the base
has a finite quasi-\'etale abelian cover. In particular a nef class
of numerical dimension one minimizing a strictly positive integral height on its
automorphism orbit lies on a rational ray.
\end{theorem}

\begin{proof}
Write $s=n(P)$. For $s=4$ take $U=Y$, $\ell=L$ and the crepant birational
morphism $f$ of Theorem~\ref{sq:flat}. For the construction of the
base in the remaining cases let $s=2$ or $3$ and use the product
cover of Lemma~\ref{sq:split}. For $s=3$ the factor $T$ is abelian and the class $L_T$ is
strictly nef by Theorem~\ref{sq:flat}, and for $s=2$ this follows
from the absence of trivial primes.

Take the normalization $W$ of $Y$ in the Galois closure of the
product cover, with group $G$. The finite covers of $Y$ and of
$F\times T$ are quasi-\'etale by restriction to a big \'etale
locus. Factor the induced map to $T$ as
$W\xrightarrow{r}T'\xrightarrow{\tau}T$ by Stein factorization.
The natural map $W\to F\times T'$ is finite surjective, by
properness and finiteness over $F\times T$. It follows that
$\tau$ is quasi-\'etale. Ramification along a prime would give
ramification over the corresponding product prime. Thus $T'$ is
klt \cite[Proposition~5.20]{KM98} with $\Q$-linearly trivial canonical class. When $T$ is
abelian, $T'$ is abelian by purity.

The pullback of $L$ to $W$ is $r^*\tau^*L_T$. Its null curves
are precisely the vertical curves of $r$. Hence $G$ acts on
$T'$, since for every $\sigma\in G$ the map $r\sigma$ is constant
on each connected projective fiber of $r$ and factors through
the normal base. Put $U=T'/G$, dividing out the kernel of the
action. We obtain an equidimensional map $f_Y:Y\to U$ with
connected fibers. Indeed the fibers of $r$ are finite over
$F$-slices, and the points above a fixed point of $U$ form a
single orbit. The class $\tau^*L_T$ is invariant by injectivity
of pullback under $r$. Thus $\tau^*L_T$ descends to a nef class $\ell$ on $U$ by the
finite quotient identity in \cite[Introduction, p.~1]{Gachet}. Lifting curves proves strict
nefness, and $L=f_Y^*\ell$.

The composite $f_Yq$ factors through $p$ by strict nefness as
in Theorem~\ref{sq:flat}. The resulting map $f$ has connected
fibers since $p,q,f_Y$ do.

It remains to exclude divisorial ramification of $T'\to U$.
The ramification formula gives an effective rational divisor
$\Delta$ with $K_U+\Delta\sim_\Q0$ and coefficients $1-1/e$
at primes of ramification index $e$. The sum is $\Q$-Cartier by
finite descent. Choose a smooth resolution $\mu:S\to U$. The
class $\mu^*\ell$ has maximal nef dimension, so the transverse
jet inequality of Lemma~\ref{nb:reduction} on $S$ applies to it.
Pull back via the graph of $Y\dashrightarrow S$ and push forward
to $Y$, denoting this operation by $R_Y$. By equidimensionality
every prime of $Y$ dominates either $U$ or a prime of $U$. Hence
$R_Y(\mu^*\ell)=L$ and $R_Y(K_S)=-f_Y^{[*]}\Delta$ numerically,
where the latter pullback is taken over the smooth locus of $U$
and closed up. In particular
\[
 xL+2R_Y(H_S)-u_x f_Y^{[*]}\Delta
\]
is pseudoeffective for fixed very ample $H_S$ and $u_x\to\infty$.
Pair with $L A_Y^2$ for $A_Y$ ample. The first term vanishes,
and any nonzero $\Delta$ would give a strictly negative unbounded
contribution since $Y$ has no $L$-trivial prime. Thus $\Delta=0$.
It follows by quasi-\'etale descent \cite[Proposition~5.20]{KM98} that $U$ is klt and
$K_U\sim_\Q0$.

In all cases $U$ has the covering property. For $s=2$ use
\cite[Theorem~4.1]{SqTot}. For $s=3$ the quasi-\'etale cover
$T'\to U$ is abelian, and for $s=4$ we have such a cover by
Theorem~\ref{sq:flat}. In both cases apply Proposition~\ref{ds:finite}.
If $P$ minimizes height, Corollary~\ref{ds:height}
places it in the cone generated
by rational nef classes. All nonzero summands of such a class
of numerical dimension one are proportional by the index theorem
and nefness. This contradicts irrationality and proves the last
assertion.
\end{proof}

\smallskip
\noindent\emph{Conclusion for $\nu(D)=1$.}
The class supplied by Proposition~\ref{height} is reduced and
lies on an irrational ray. Theorem~\ref{sq:base} with $P=D$
excludes all three remaining values of $n(D)$.
We will use the structural part of Theorem~\ref{sq:flat} again
in the proof of Theorem~\ref{ct:contraction}, where the auxiliary
square-zero class need not minimize a height.

\paperpart{The threefold base when \texorpdfstring{$\nu(D)=2$}{\unichar{"03BD}(D)=2} and \texorpdfstring{$n(D)=3$}{n(D)=3}}{$\nu(D)=2$ and $n(D)=3$}\label{part:base}

If a moving system has $D^2 A$-degree zero, Theorem~\ref{fb:family}
produces a rational class in the minimal nef face under the
hypotheses of the main reduction. In its absence we will exhibit a
morphism from the original fourfold to a finite quotient of an
abelian threefold. After removing the negative part of the
discriminant, we can apply Proposition~\ref{sq:threefold} to the
resulting klt pair.

\section{The threefold base and its discriminant}\label{nb:section}

Throughout this part let $X$ be a smooth projective
fourfold with $K_X\sim_\Q0$ and let $D$ be nef with
\[
                         \nu(D)=2,\qquad n(D)=3 .
\]
Fix a very ample $A$ on $X$. We impose the condition
\begin{equation}\label{nb:nomover}
   D^2 A M>0
   \quad\text{if $|M|$ has positive dimension and no fixed divisor}.
\end{equation}
Here $M$ is Cartier. Theorem~\ref{fb:family} treats a violation of
this condition when $K_X\sim0$ and $h^1(X,\OO_X)=0$.

Let $S$ be the base in Lemma~\ref{nb:reduction} for $P=D$.
We will change $S$ by birational maps, using only projective
$\Q$-factorial models. On each of them $L$ will be nef and will
satisfy the equality of pullbacks $p^*D=q^*L$ on a smooth resolution
of the map from $X$. Put
\[
                   R(B)=p_*q^*B,\qquad e=\deg(p^*A|_{V_\eta})>0 ,
\]
where $V_\eta$ is the generic fiber of $q$. For any rational
Cartier divisor $B$ on the base, projection gives
\begin{equation}\label{nb:pull}
                        D^2 A R(B)=eL^2B .
\end{equation}
In particular, every such model satisfies
\begin{equation}\label{nb:base}
           L^2 B>0 \quad\text{for every Cartier divisor $B$
                               with $h^0(B)\ge2$.}
\end{equation}
Indeed the pullback and pushforward preserve the distinctness
of divisors in a linear system. Ratios of sections are pulled back
by the injection of function fields, and a rational function with
zero divisor on $X$ is constant. If $L^2B=0$, removing the fixed
part of the resulting system leaves a system of positive dimension
with zero intersection with $D^2A$, by nonnegativity on effective
divisors. Its complete system also has no fixed divisor. This
contradicts \eqref{nb:nomover}.

\subsection{Removing the negative discriminant}

\begin{lemma}\label{nb:logbase}
There is a projective $\Q$-factorial klt threefold pair $(T,\Delta)$
with effective rational boundary, birational to the base, such that
\[
        K_T+\Delta\sim_\Q0,\qquad L^2\Delta=0,\qquad
        L\text{ nef},\qquad \nu(L)=2,\qquad n(L)=3 .
\]
The pullbacks of $D$ and $L$ agree on a resolution of $X\dashrightarrow T$.
In particular \eqref{nb:base} holds on $T$.
\end{lemma}

\begin{proof}
Define $B_V$ by $K_V+B_V=p^*K_X$. It is nonpositive and
$p$-exceptional. Its restriction to the geometric generic fiber
of $q$ is zero by the almost holomorphic property. The pair is
sub-klt and the rank condition for an lc-trivial fibration holds
because this fiber is smooth, integral and has zero boundary.
Since $K_V+B_V\sim_\Q0$, the canonical bundle formula and
\cite[Definition~3.2 and Theorem~3.3]{NbAmb} apply. On a sufficiently high smooth
model of the base we have
\begin{equation}\label{nb:cbf}
           K_S+B^+-E+M_S\sim_\Q0 .
\end{equation}
Here $B^+-E$ is the discriminant written as its positive part
minus its negative part, and $M_S$ is nef and abundant. Indeed
the moduli b-divisor descends on a high model on which it is
$\Q$-linearly equivalent to the pullback of a big and nef rational
divisor by a contraction. Its trace on higher models is obtained
by pullback. We may therefore arrange that the discriminant is
supported on a simple normal crossings divisor. All its coefficients
are less than one, so $(S,B^+)$ is klt. The last assertion follows
also from positivity of the generic log canonical thresholds for
the sub-klt pair.

Here and below, after a modification of $S$ we use a resolution of
the main component of the corresponding base change dominating $V$.
The boundary is always defined by crepant pullback from $X$.
The two pullbacks of $D$ and $L$ still agree, with $L$ replaced by
its pullback on the higher base. A birational morphism to the old
smooth base is an isomorphism over the generic point of each of
its prime divisors. Thus the assertion of Lemma~\ref{nb:reduction}
about the images of primes on $X$ still holds.

If $F$ is a prime component of $E$, the log canonical threshold
of $q^*F$ over its generic point is greater than one. A prime on
$X$ dominating $F$ would have coefficient zero in $B_V$ on its
strict transform and positive integral multiplicity in $q^*F$.
It would give threshold at most one. As no prime on $X$ maps into
codimension at least two on $S$, we get
\begin{equation}\label{nb:invisible}
                         R(F)=0,\qquad L^2F=0 .
\end{equation}
For this argument, the modifications made for the canonical bundle
formula are taken above the flattened base of
Lemma~\ref{nb:reduction}.

Intersect \eqref{nb:transverse} with $L^2$. As $L^3=0$ and
$u_x\to\infty$, we obtain $K_S L^2\ge0$. Now \eqref{nb:cbf} and
\eqref{nb:invisible} imply
\[
                K_S L^2=B^+L^2=M_S L^2=0 .
\]
By \eqref{nb:base}, no divisible multiple of $M_S$ has two
independent sections. Abundance gives $M_S\sim_\Q0$. We have
therefore reduced the problem to
\begin{equation}\label{nb:negative}
                K_S+B^+\sim_\Q E,\qquad E\ge0 .
\end{equation}

We explain why there is always an $L$-trivial negative extremal ray
as long as $E\ne0$. Work on a current $\Q$-factorial model on which
\eqref{nb:invisible} and \eqref{nb:negative} hold. First suppose
$LE\ne0$ in $N_1(S)_\R$. The bilinear form $Q(U,W)=LUW$ has
at most one positive direction, by approximating $L$ by ample
classes and applying the index theorem. Moreover $L$ is isotropic
for this form and lies outside its radical since $L^2\ne0$.
As $Q(L,E)=0$, we have $LE^2\le0$. Equality implies
$LE=cL^2$ for some $c>0$, by the index theorem on the quotient by
the radical and positivity against an ample class. This is impossible.
Indeed $J=q_*((p^*A)^2)$ is a rational Cartier class by
$\Q$-factoriality, and
\[
         LEJ= D A^2 R(E)=0,\qquad L^2J=D^2A^2>0 .
\]
Consequently the nonzero class $LE$ in the closed cone of curves
belongs to $L^\perp$ and has negative intersection with $K_S+B^+$.

If $LE=0$, take a very ample $H$. We have $HLE=0$ and $HL^2>0$,
so $HE^2<0$ by the index theorem on a resolution of a general
member of $|H|$. Indeed the restriction of $E$ is numerically
nonzero by its positive ample degree. Thus $HE$ gives a class of
curves with the same two properties. In either case we may minimize
$K_S+B^+$ on the compact slice of the face
$\overline{\mathrm{NE}}(S)\cap L^\perp$ of ample degree one and
choose an extreme point of the minimizing face. This gives the
required extremal ray.

Apply the cone and contraction theorems \cite[Theorem~1.1]{FujMMP} to $(S,B^+)$ and flip the
contraction if it is small \cite[Corollary~1.4.1]{BCHM}. Every contracted curve lies in the
support of $E$ by \eqref{nb:negative}, so a contraction is birational
and any contracted prime is a component of $E$. The real class $L$ descends to the contraction target by
\cite[Theorem~1.1(4)(iii)]{FujMMP} applied to a Cartier basis of
the rational hyperplane annihilating the extremal ray. Pulling back from the common target after a
flip preserves nefness and equality of the pullbacks on all higher
models. In particular $\nu(L)$ and $n(L)$ are unchanged.

The maps are isomorphisms at the generic points of all surviving
primes of the base. The only divisorial images that could disappear
are components of $E$, and no prime of $X$ dominates such a
component. Thus every prime on $X$ still dominates the base or a
prime on it, and \eqref{nb:invisible} persists. Equation
\eqref{nb:negative} pushes forward. The intersection $L^2B^+$
is unchanged by the projection formula on a common resolution,
since $L$ is pulled back from the contraction target and a
contracted divisor has image of dimension at most one.

These operations constitute a minimal model program for the fixed
rational klt pair $(S,B^+)$. It terminates by threefold termination
of flips. For instance, \cite[Theorem~1]{NbHM} applies with zero
moduli part and weak Zariski decomposition $0+E$ from
\eqref{nb:negative}. Its lower-dimensional termination assumption
is automatic for surfaces. The existence of a negative ray at every
stage with $E\ne0$ forces $E=0$ at the end. With $\Delta$ the
transform of $B^+$ this proves the lemma.
\end{proof}

\section{Descent to a quotient of an abelian threefold}\label{nb:action}

\begin{theorem}\label{nb:three}
Let $D$ be a nef real class with $\nu(D)=2$ and $n(D)=3$ on a
smooth projective fourfold $X$ with $K_X\sim_\Q0$. Assume
\eqref{nb:nomover}. There is a surjective morphism $r:X\to Z$
with connected fibers to a quasi-\'etale quotient of an abelian
threefold and a strictly nef class $\ell$ with $D=r^*\ell$.
In particular, if $D$ minimizes a strictly positive integral
height on its automorphism orbit, then $D\in C^+(X)$.
\end{theorem}

\begin{proof}
Take $(T,\Delta)$ and $L$ as in Lemma~\ref{nb:logbase}.
Every nonzero rational nef class on $T$ has a semiample rational
representative by \cite[Corollary~1.2]{NSA}. A suitable multiple
has at least two sections, so \eqref{nb:base} gives $L^2N>0$ for
every such class $N$. Proposition~\ref{sq:threefold} with $v=2$
gives $f:T\to Z$ and a strictly nef $\ell$ on $Z$. On a resolution
$X\xleftarrow p V\xrightarrow q T$ we have
$p^*D=q^*L=(fq)^*\ell$. Strict
nefness forces $fq$ to be constant on every connected fiber of
$p$. Indeed a positive-dimensional image would admit a curve
dominated by a curve in that fiber, contrary to the pullback
identity. As $X$ is normal, the image of $(p,fq)$ in $X\times Z$
is the graph of a morphism $r:X\to Z$. It has connected fibers
because the geometric generic fiber is integral by the initial
nef reduction, all changes of base were birational, and $Z$ is
normal. Injectivity of $p^*$ yields $D=r^*\ell$.
The morphism $r$ has connected fibers, $X$ is smooth,
$Z$ is klt and $K_X\sim_\Q0$, $K_Z\sim_\Q0$.
Proposition~\ref{ds:finite} gives the covering property of $Z$
from its quasi-\'etale abelian cover. Thus Theorem~\ref{ds:lift}
and Corollary~\ref{ds:height} apply to $r$ and the original height
minimum $D=r^*\ell$.
\end{proof}

\smallskip
\noindent\emph{Conclusion for $\nu(D)=2$ and $n(D)=3$.}
Let $D$ be the class in Proposition~\ref{height} on the smooth
fourfold of the main reduction. If \eqref{nb:nomover} fails, a
moving system yields a nonzero rational class in $\mathcal F_D$
by Theorem~\ref{fb:family}. This contradicts
Proposition~\ref{height}. If \eqref{nb:nomover} holds,
Theorem~\ref{nb:three} puts $D$ in $C^+$, again a contradiction.
Thus this pair of dimensions cannot occur.

\paperpart{The Chern number when \texorpdfstring{$\nu(D)=3$}{\unichar{"03BD}(D)=3} and \texorpdfstring{$n(D)=4$}{n(D)=4}}{$\nu(D)=3$ and $n(D)=4$}\label{part:three}

Take a smooth projective fourfold $X$ with $K_X\sim0$ and
$h^1(\OO_X)=h^{2,0}(X)=0$. Suppose $\nu(D)=3$, $n(D)=4$
and $\mathcal F_D$ contains no nonzero rational point. Then
Theorem~\ref{fb:family} excludes a covering family of surfaces
of zero $D^2$-degree. A positive second Chern number gives just
such a family. For zero second Chern number we study the restriction
of the class to prime divisors and the rational projections of its
cubic functional. Several steps of the latter argument, including
Theorem~\ref{ze:pencil}, require only $\nu(D)=3$ as a dimension
hypothesis. We return to $n(D)=4$ in Section~\ref{case:three}.

\section{Covering surfaces when \texorpdfstring{$c_2(X)D^2>0$}{c\unichar{"2082}(X)D\unichar{"00B2}>0}}\label{case:positive}

Let $X$ be a smooth projective fourfold with $K_X\sim0$ and let
$A$ be very ample. A covering family has integral general member
and dominant evaluation. We begin with a lemma on chains of curves.

For the propagation of multiplicity along a moving curve compare
\cite[Lemma~7.1 and Proposition~7.2]{KXu}. For the construction
by chains of curves see also \cite[Section~3, (3.5)--(3.8)]{EKL}.

\begin{lemma}\label{chains}
Let $P$ be an ample real class on a smooth fourfold. Suppose two
covering families of curves have different $A$-degrees and both
have $P$-degree at most $b$. Then there is a covering family of
dimension-$j$ subvarieties $V$, $j\ge2$, with $P^jV\le(4b)^j$.
\end{lemma}
\begin{proof}
Normalize the two incidence varieties. After shrinking their
parameter spaces, this gives smooth proper families
$\bar p_i:\bar U_i\to S_i$ of geometrically integral curves
with evaluation maps $\bar q_i:\bar U_i\to X$ birational onto
their images on the fibers. Here we use generic
smoothness and geometric integrality at the generic point.
Restrict to opens $U_i$ where evaluation is smooth and dominant,
shrinking $S_i$ to the image. Write $p_i,q_i$ for the restrictions.
An allowed step joins the images of two points in the same
$p_i$-fiber.

Work over an algebraic closure of $\C(X)$ and start at the geometric
generic point $x$. For an integral closed $V$ containing $x$, the
endpoint set after one step of type $i$ from $V$ is
\[
                 q_i p_i^{-1}p_i q_i^{-1}(V).
\]
Every irreducible component of $q_i^{-1}(V)$ dominates $V$ by
smoothness. Above each such component the choices of a second
point form an irreducible family by smoothness and geometric
integrality of the $p_i$-fibers. Its endpoint closure contains $V$
by the diagonal section. Starting with $\{x\}$, replace $V$ by
one of these closures of larger dimension whenever possible.
This takes at most four steps. At each stage endpoints reachable
in the indicated number of steps are dense. Indeed, the start map
from each step component to $V$ is dominant, so the image of
any nonempty open there contains a dense open of $V$. The final $V$
is preserved by all allowed steps and contains both curves through
$x$, which are distinct by their $A$-degrees. Thus $j=\dim V\ge2$.

Put $Z_i=q_i^{-1}(V)$ and $B_i=p_i(Z_i)$. Invariance gives
$Z_i=p_i^{-1}(B_i)$, and $B_i$ is closed since its complement
is the open image of $U_i\setminus Z_i$. These equalities hold
for reduced structures by smooth base change. Both $Z_i\to V$
and $Z_i\to B_i$ are smooth. Consequently regularity on $V$ is
preserved in both directions along every allowed step. Indeed, at closed points smooth morphisms both preserve and
reflect regularity of the local rings. Thus $x$ is smooth on $V$,
since otherwise the dense set of reachable points would be singular. The whole proper family over $B_i$ maps
to $V$ by density on each fiber.

Take $P$ rational and $m$ sufficiently divisible. A nonzero section
of $mP|_V$ drops in order by at most $mb$ along an allowed step
from a smooth point. Indeed, at the corresponding parameter $B_i$
is smooth. Pull the section back to the proper family over this
smooth locus. Its first nonzero normal coefficient along the chosen
fiber, of order $e$, is a section on the complete curve with values
in the pullback of $mP$ tensored by a constant vector space.
Indeed, for the ideal $I$ of this fiber over $b_i\in B_i$,
flatness identifies $I^e/I^{e+1}$ on the fiber with the trivial
bundle with fiber $\Sym^e T^*_{b_i}B_i$. Vanishing at the generic
point thus implies vanishing along the whole integral fiber.
The order is finite by smoothness of evaluation on the open part.
If the starting order is $h$, the coefficient vanishes there
to order at least $h-e$ when $h>e$. Thus $h-e\le mb$ and at the
endpoint the order is at least $e$, since smooth pullback preserves
point orders. By density, some reachable endpoint avoids the zero
divisor. Evaluation of jets through order $\lfloor4mb\rfloor$
at $x$ is therefore injective. Counting jets and using asymptotic
Riemann--Roch gives $P^jV\le(4b)^j$. Rational approximation gives
the same bound for real $P$ with the two degrees and their maximum
varying continuously. Finally spread out $V$ over a finite extension
of $\C(X)$. After shrinking the parameter space the fibers are integral
with the same degrees, and they cover $X$ since $x\in V$.
\end{proof}

\begin{proposition}\label{defect}
Suppose $D$ has maximal nef dimension, $\nu(D)=3$ and
$c=c_2(X)D^2>0$. Then a covering family of integral surfaces $W$
satisfies $D^2W=0$ and $DAW>0$.
\end{proposition}
\begin{proof}
Fix a very general smooth $H\in|A|$. The class $D|_H$ is nef and
big. Write it as an ample class plus an effective real divisor $E$.
For some small $\delta>0$ the pair $(H,\delta E)$ is klt and
$D|_H-\delta E$ is ample. Thus for an integral divisor $B=yD+U$
numerically, with $y\ge1$ and $\|U\|$ sufficiently small, one has
\[
 (B+jH)|_H-(K_H+\delta E)
 =(y-1)D|_H+(D|_H-\delta E+U|_H)+(j-1)A|_H
\]
ample for $j\ge1$. Vanishing on $H$ and descent from a large twist
by the restriction sequences give $H^{\ge2}(X,B)=0$, hence
$h^0(B)\ge\chi(B)$. If the ray is rational, take arbitrarily large
integral multiples of a rational class on it. The estimate gives
at least two sections by Riemann--Roch. The moving part on a
resolution has zero intersection with $D^3$. In the argument below
this is also covered by the short-vector case, taking multiples
of size tending to infinity but $o(q)$.

Put $P_q=qD+A/q$ and $u_q=\eps(P_q;x_{\rm vg})$. We claim $u_q$
is bounded as $q\to\infty$. For any ample $P$ and effective integral
$B$ we use
\begin{equation}\label{eval}
 24h^0(B)\le\vol(B+4P/u)\le P^4\left(BP^3/P^4+4/u\right)^4,
 \qquad u=\eps(P;x).
\end{equation}
Indeed for rational $P$ and rational $\tau>4/u$, choose a basis
of sections with distinct initial monomials at $x$ in graded
lexicographic order. For sufficiently divisible large $m$, $m\tau P$
separates $4m$-jets. Multiply the $m$-th powers of the basis sections
by sections with initial exponents in $\{0,\ldots,m-1\}^4$.
The resulting $m^4 h^0(B)$ exponents are distinct by reduction
modulo $m$. Pass to volumes, then let $\tau$ decrease to $4/u$.
The second bound follows by resolving the moving systems and
applying the mixed intersection inequalities to their free parts.
Continuity gives the real case.

Suppose $u_q\to\infty$ along a sequence. Decompose
$\ker(D^3)=\R D\oplus T$ and put
\[
 G_q(x,w,z)=qxD+w+q^{-1}zA,\quad e=(1,0,1),\quad \kappa=D^3A.
\]
The inverse images of the numerical Cartier lattice have constant
covolume. If their shortest lengths are bounded away from zero along
a subsequence, take a full lattice limit by Mahler's compactness theorem \cite[Theorem~2]{Mahler}.
There are points $v_j=(x_j,w_j,z_j)=s_j e+o(1)$ in this limit
lattice with $s_j\to\infty$, by recurrence on a compact torus.
For fixed large $j$, approximate $v_j$ by lattice points at scale
$q$ and let $B$ be their images under $G_q$. The vanishing above
applies. Coefficientwise,
\[
 q^{-2}(G_q v)^4\longrightarrow F(v)=4\kappa x^3z+6x^2D^2w^2 .
\]
The limiting value of $24\chi(B)/q^2$ is $F(v_j)+cx_j^2>0$.
Apply \eqref{eval} with $P=P_q$, then let $q\to\infty$. Writing
$\ell(v)=dF_e(v)/(4F(e))$ gives
\[
 cx_j^2\le F(e)\ell(v_j)^4-F(v_j)=o(s_j^2),
\]
since the homogeneous difference vanishes to second order at $e$.
This is impossible.

Otherwise take a shortest vector on a subsequence tending to zero.
Changing sign, it gives a nonzero integral class
$B=yD+w+zA$ with $y=o(q)$, $y\to\infty$, $w=o(1)$ in $T$ and
$z=o(1/q)$. For an irrational ray the growth of $y$ follows by
discreteness, and for a rational ray use the multiples described
above. Since $yz\to0$, $B^4=o(y^2)$. Thus
$h^0(B)\ge(c/24+o(1))y^2$ and $z\ge0$. Resolve the moving part $M$.
For $1\le j\le4$ the mixed inequalities give
\[
 M^j A^{4-j}=O(y^j),\qquad M^jD^{4-j}=O(y^{j-1}z).
\]
For the latter bound use $D+sA$ in place of $D$, with fourth power
comparable to $s$ and $M(D+sA)^3\le O(z+sy)$. Take $s=z/y$ when
$z>0$, and let $s$ decrease to zero otherwise.

Let $j$ and $d$ be the dimension and degree of the image of
$|M|$. Nondegeneracy gives $d\ge h^0(B)-j\gg y^2$.
Intersecting the image with $j$ general hyperplanes represents
$M^j$ by the sum of the fibers over the resulting $d$ points.
Each such fiber meets the isomorphism locus of the resolution,
so $M^jA^{4-j}\ge d$ by integrality. Thus the first bound
excludes $j=1$, and $M^4=o(y^2)$ excludes $j=4$. For $j=2,3$
the geometric generic fiber components spread out after a finite
base change. Their images on $X$ form covering families, and
their degrees against $A$ and $D$ are constant by conjugacy
and flatness. As all summands are nonnegative, division by $d$
bounds the corresponding intersections on each component.
For $j=3$ their
images are covering curves with $P_q$-degree $O(qz+y/q)=o(1)$.
For $j=2$ they are covering surfaces of bounded $A$-degree and
$D^2$-degree $O(z/y)$. Finiteness of integral classes of bounded
degree implies that eventually $D^2W=0$ and $P_q^2W$ is bounded.
Both alternatives contradict $u_q\to\infty$. This proves the claim.

Let $V$ be a general member of any dominating Hilbert component
whose general member is integral of dimension $j\ge2$. Then
$H\cap V$ is integral and moves across $H$. One may choose $H$
simultaneously for these components by Bertini and countability.
This suffices for arbitrary covering families of integral
subvarieties, since their members have the same numerical class
as the general member of a containing Hilbert component, by flatness.
In the big decomposition on $H$ one can write
$D|_H=\alpha A|_H+E'$ with $\alpha>0$ independent of the family.
As $H\cap V$ is not contained in the support of $E'$, replacing
one factor at a time gives
\[
 D^{j-1}AV\ge\alpha^{j-1} A^jV,\qquad
 P_q^jV\ge j\alpha^{j-1} q^{j-2} A^jV .
\]
If the assertion fails, the infimum of $(P_q^jV)^{1/j}$ over these
families tends to infinity. For $j=2$ this again uses finiteness of
classes of bounded degree. By \cite[Theorem 3.1]{EKL} and the claim,
for each large $q$ a covering curve family has $P_q$-degree at most
a fixed $b$. To see the uniformity for real classes, approximate
each $P_q$ by rational ample classes between $(1-\delta)P_q$ and
$(1+\delta)P_q$ in nef order. These bounds hold both for Seshadri
constants and for roots of restricted intersection numbers.
Through a very general point any integral subvariety belongs to
a dominating Hilbert component by countability. Thus the same
degree bound, after increasing the absolute constant, applies
to $P_q$ itself. Any two such families even with bound $2b$ must have
the same $A$-degree by Lemma~\ref{chains}. When $1/2\le q'/q\le2$,
a family with bound $b$ at $q$ has bound $2b$ at $q'$. Hence the
integer $A$-degree is locally constant on a tail. This leaves only
finitely many numerical curve classes, all of positive $D$-degree.
Their $P_q$-degrees tend to infinity, a contradiction.
\end{proof}

For the next consequence we return to the hypotheses of
Section~\ref{fb:section}, in particular $h^1(X,\OO_X)=0$.
We include the assertion about moving systems for both numerical
dimensions in which it applies.

\begin{corollary}\label{fb:exclude}
Suppose $h^1(X,\OO_X)=0$, $n(D)>v=\nu(D)\in\{2,3\}$ and the
smallest nef face containing $D$ contains no nonzero rational class.
Then $D^vA^{3-v}M>0$ for each nonzero class of a system of positive
dimension without fixed components. If $v=3$, every covering family
of proper integral subvarieties has general member $F$ with
$\nu(D|_F)=\dim F$, and $c_2(X)D^2=0$.
\end{corollary}
\begin{proof}
The assertions about families and linear systems follow from
Theorem~\ref{fb:family}. For $v=3$, a positive second Chern
intersection would give a covering family of surfaces with
$D^2F=0$ by Proposition~\ref{defect}. Nonnegativity follows
from Section~\ref{pre:norm}.
\end{proof}

\section{The lattice estimate on a fixed model when \texorpdfstring{$c_2(X)D^2=0$}{c\unichar{"2082}(X)D\unichar{"00B2}=0}}\label{case:fixed}

To obtain integral classes on the final model we use both Chern
bounds. The estimate here does not require the vanishing of the
second Chern intersection on that model.

\begin{proposition}\label{defectzero}
Let $Z$ be a fixed projective $\Q$-factorial canonical fourfold
with $K_Z\sim0$, $h^1(\OO_Z)=0$ and standard restricted holonomy
$\SU(4)$. Let $L$ be a nef class of numerical dimension three
with $L^3F>0$ for every prime $F$. For a fixed very ample integral $A$ and all large
$t$ there are nonzero numerical integral pseudoeffective Weil classes
$M_t$ with
\[
 \|M_t\|=O(t),\qquad 0\le L^3M_t=O(t^{-3}).
\]
\end{proposition}
\begin{proof}
Set $J_t=tL+t^{-3}A$. Its volume tends to $4L^3 A>0$.

We make no gap assumption on $Z$. We will derive \eqref{gap}
for a sequence of rational polarizations from the negation of
boundedness.
If there were no constants $a_0,B$ such that for every large $t$
some numerically nonzero twist of order at most $a_0$ has
$J_t^3$-degree at most $B$,
one could choose a sequence for which the infima in \eqref{gap}
through order $j$ exceed $j$ at step $j$. After normalizing the
volume, approximate each polarization $P_j$ by a rational ample
class between $(1-\delta_j)P_j$ and $(1+\delta_j)P_j$ in nef
order, with $\delta_j\downarrow0$. By pseudoeffectivity of twists
the resulting sequence still satisfies \eqref{gap}. By continuity
we may require in addition that the normalized Chern numbers
change by $o(1)$. But
\[
 \widehat c_2(Z)J_t^2=t^2\widehat c_2(Z)L^2
       +2t^{-2}\widehat c_2(Z)LA+t^{-6}\widehat c_2(Z)A^2
\]
tends either to zero or to positive infinity, since
$\widehat c_2(Z)L^2\ge0$ by Section~\ref{pre:norm}. Dividing by
$(J_t^4)^{1/2}$ preserves this alternative. The rational
approximations therefore contradict Theorem~\ref{lower}, which
applies to the constant sequence of underlying varieties $Z$
with these varying polarizations. Thus there are
nonzero pseudoeffective twists $M_t$ with $J_t^3M_t=O(1)$.
Nonnegativity of each summand gives the required estimate for
$L^3M_t$. We claim that $L^2 A$ is strictly positive with a uniform lower
bound on pseudoeffective classes normalized by $A^3$. Otherwise,
by linearity take normalized primes tending to a limit $F_*$ with
$L^2 A F_*=0$. The primes may be taken distinct since $L^3 F>0$
implies $L^2AF>0$ by comparison with $A$. Hence $F_*^2$ pairs
nonnegatively with any two nef classes. For the form $LA(-)(-)$,
$L$ has positive square $L^3 A$ and $F_*$ is orthogonal to it
with nonnegative square. Mixed index forces $F_*$ into the radical,
so $LA^2 F_*=0$. Repeat with $A^2(-)(-)$, where $L$ has square
$L^2 A^2>0$, to get $A^3 F_*=0$, a contradiction. Thus
$\|M_t\|\ll L^2 A M_t\ll t$, using the second term of the cubic.
\end{proof}

The classes just obtained will be transported to the original smooth
fourfold, where the vanishing of the Chern intersection gives the
distance estimate in Lemma~\ref{r2:estimate}. We carry out the
lattice argument there in Section~\ref{ze:section}.

\section{Primes of restriction rank at most two when \texorpdfstring{$c_2(X)D^2=0$}{c\unichar{"2082}(X)D\unichar{"00B2}=0}}

\label{r2:section}

Let $Y$ be a projective $\Q$-factorial canonical fourfold with
$K_Y\sim 0$. For a nef real class $P$ of numerical dimension three put
\[
 V_Y=N^1(Y)_\R,\quad \alpha_P=P^3,\quad K_P=\ker\alpha_P,\quad
 Q_P(x,y)=P^2xy,\quad W_P=\operatorname{rad}(Q_P|_{K_P}).
\]
We use $Q_P$ also for nonample classes, without volume normalization.
The \emph{rank} of a prime $F$ in this section means $\nu(P|_F)$,
computed on a resolution of $F$. It is the largest $i$ with
$P^i A^{3-i}F>0$ for any ample $A$. A \emph{null prime} is a prime of
rank at most two. A \emph{null pencil} means a Cartier divisor $M$
with $\alpha_P(M)=0$ and $h^0(Y,M)\ge 2$. Base points and fixed
components are allowed. We denote the closed pseudoeffective cone
by $\operatorname{Psef}(Y)$.

The form $Q_P$ has at most one positive direction by mixed index,
and $P$ is isotropic with $Q_P(P,A)>0$. Thus $Q_P|_{K_P}\le0$,
$P\in W_P$, and $P^2w$ is proportional to $\alpha_P$ for $w\in W_P$.
The cubic functional also has the following uniqueness property.
If $\beta$ is nonnegative on $\operatorname{Psef}(Y)$ and $\beta(P)=0$,
then $\beta\in\R_{\ge0}\alpha_P$. In fact, if $\alpha_P(x)>0$,
write $x=A_1-A_2$ with both $A_i$ ample. For small $s>0$,
\[
 (P+sA_1)^4-4s(P+sA_1)^3 A_2=4s\alpha_P(x)+O(s^2)>0.
\]
The algebraic Morse inequality \cite[Proposition~3.3]{BFJVol}, applied on a resolution, makes
$P+sx$ big. Hence $\beta$ is nonnegative on the open half-space
$\{\alpha_P>0\}$, as required.

\subsection{A uniform estimate on the original model}

\begin{lemma}\label{r2:estimate}
Let $X$ be a smooth projective fourfold with $K_X\sim0$, and let $D$
be nef of numerical dimension three with $c_2(X)D^2=0$. In any fixed
norm there is a constant $C$ such that for all $x\in\operatorname{Psef}(X)$
\begin{equation}\label{r2:dist}
 D^2x^2\ge-C\alpha_D(x)\|x\|,\qquad
 \operatorname{dist}(x,W_D)^2\le C\alpha_D(x)\|x\|.
\end{equation}
\end{lemma}
\begin{proof}
Fix a very ample $A$. For $0<u\le1$ one has $J=D+uA$ ample,
$J^4\asymp u$ and $c_2(X)J^2=O(u)$. Apply Lemma~\ref{log}
with polarization $J/(J^4)^{1/4}$ to a prime $F$. This gives
\[
 J^2F^2\ge -2c_2(X)J^2-\frac{(J^3F)^2}{J^4}.
\]
Since $A^3F$ is a positive integer, $\|F\|$ is bounded away from zero.
Expanding both sides now gives
\[
 D^2 F^2\ge -C_1\left(u\|F\|^2+u^{-1}\alpha_D(F)^2\right).
\]
Take $u=\alpha_D(F)/(C_2\|F\|)$ for a fixed sufficiently large
$C_2$, using the limit $u\downarrow0$ if $\alpha_D(F)=0$.
On the pseudoeffective cone $\|x\|\asymp A^3x$. Indeed the
functionals $(A\pm\eps B)A^2$ are nonnegative there for a basis
of classes $B$ and small $\eps$, and the ample index form $A^2(-)(-)$
is nondegenerate. As $D^2FF'\ge0$ for distinct primes, the bound
with $A^3F$ in place of $\|F\|$ extends to positive sums and their
limits. For the second estimate subtract $\alpha_D(x)A/\alpha_D(A)$
from $x$. This changes the quadratic value by at most
$C_3\alpha_D(x)\|x\|$. Apply negative definiteness on $K_D/W_D$
and use $\alpha_D(x)^2\ll\alpha_D(x)\|x\|$.
\end{proof}

\subsection{Contracting all primes of ranks zero and one}

\begin{proposition}\label{r2:low}
For $(Y,P)$ as at the beginning of this section, there is a finite
sequence of birational steps of a klt minimal model program
$f:Y\dashrightarrow Z$ contracting precisely the primes of rank at
most one. The target is $\Q$-factorial canonical with $K_Z\sim0$,
$L=f_*P$ is nef of numerical dimension three, and $P,L$ have equal
pullbacks on a common resolution. For $\pi=f_*$ one has
\begin{equation}\label{r2:push}
 \alpha_P=\alpha_L\pi,\qquad Q_P=\pi^*Q_L,\qquad
 W_P=\pi^{-1}(W_L).
\end{equation}
The ranks of all surviving primes are unchanged.
\end{proposition}
\begin{proof}
Let $A$ be very ample. For any finite collections of rank-one primes
$E_i$ and rank-zero primes $G_j$, the two matrices
\[
 R=(PAE_iE_{i'})_{ii'},\qquad S=(A^2G_jG_{j'})_{jj'}
\]
are negative definite. Indeed $P$ has positive square for each
ambient form and is orthogonal to the corresponding primes. Mixed
index gives negative semidefiniteness. As the off-diagonal entries
are nonnegative, the absolute values of the coordinates of a kernel
vector give another kernel vector. The resulting nonzero effective
combination would be isotropic and orthogonal to a positive vector,
hence in the radical of the ambient form. Its pairing with $A$
is strictly positive, a contradiction. Each collection is therefore
linearly independent, and the full lists are finite.

Let $B=\sum E_i+\sum G_j$ for the full lists. If both are empty
there is nothing to prove. Consider an effective divisor
\[
 \Delta=\sum e_i E_i+\sum g_jG_j+\Delta_0
       \equiv \mu P+B+\eps A,\qquad \mu\ge0,
\]
where the indicated primes do not occur in $\Delta_0$.
Intersecting with $PAE_i$ gives
$R(\mathbf 1-e)\ge-\eps(PA^2E_i)_i$ componentwise.
The inverse of $R$ has nonpositive entries, as does that of $S$.
For example if $-Rv\ge0$, pairing with the negative part $v^-$
in $v=v^+-v^-$ forces $v^-=0$. Thus $\mathbf 1-e\le O(\eps)$.
Intersecting next with $A^2G_j$ gives
\[
 S(\mathbf 1-g)\ \ge\
 -\eps(A^3G_j)_j-\left(\sum_i(1-e_i)A^2E_iG_j\right)_j
 \ \ge\ -O(\eps)\mathbf 1 .
\]
This yields $\mathbf 1-g\le O(\eps)$ as well. All constants are
independent of $\mu$. Fix $\eps>0$ so small that every listed
coefficient must be at least $1/2$.

Set $J=B+\eps A$. By Lemma~\ref{pre:perturb}, for sufficiently
small $t>0$ a program for $P+tJ$ with scaling of $A$ ends with a
big nef transform and preserves the pullback of $P$. At each
step $J$ is negative and $A$ is positive on the ray, hence $B$
is negative there. Any contracted
prime belongs to the list. Conversely, the final model is $\Q$-factorial canonical with trivial
canonical class. By \cite[Theorem~3.8(1)]{KKL} the final big nef class
is semiample, so it has an effective representative avoiding any
given surviving prime. Pull it back on the graph,
add the effective exceptional difference given by negativity for
the program, and push to the original model. If a listed prime
survived this would give a representative of $P+tJ$ missing that
prime. Division by $t$ contradicts the coefficient estimate.

Equal pullbacks of the nef classes give preservation of numerical
dimension on surviving primes by restriction to their strict
transforms. For a small step the exceptional image on the common
base has dimension at most one. For a divisorial step the descended
class has rank at most one on the image of the exceptional prime.
In both cases the square of the common nef pullback pairs to zero
on each exceptional correction to a transformed divisor, against
any further divisor. This follows by restricting to the exceptional
component and using the projection formula. Thus the quadratic form
and cubic functional descend at each step. Surjectivity of divisor
pushforward gives the radical identity in \eqref{r2:push}.
\end{proof}

For any such birational contraction $f$ the linear map $\pi=f_*$
has a rational right inverse $\ell=p_*q^*$, for a resolution of
the graph $p:U\to Y$, $q:U\to Z$. Indeed, no prime is extracted,
and pushforward to a $\Q$-factorial target is defined on numerical
classes by the exceptional divisor decomposition. Both $\pi$ and
$\ell$ preserve pseudoeffectivity. Whenever $\alpha_P$ is a positive
multiple of $\alpha_L\pi$, absence of null pencils descends as well.
Pull back a pair of distinct linearly equivalent effective divisors
from $Z$ and push to $Y$. Their pushforwards remain distinct since
pushing forward once more recovers the pair on $Z$. A common
Cartier multiple gives the desired pencil upstairs.

\begin{corollary}\label{r2:disk}
Apply Proposition~\ref{r2:low} to $(X,D)$ in
Lemma~\ref{r2:estimate}, writing $(Y,P)$ for its output. Then
\[
 \operatorname{span}(\operatorname{Psef}(Y)\cap K_P)=W_P,
 \qquad P\in\operatorname{relint}(\operatorname{Psef}(Y)\cap K_P).
\]
In particular each null prime belongs to $W_P$ and has rank two.
\end{corollary}
\begin{proof}
Using the fixed right inverse $\ell$, \eqref{r2:dist} and
\eqref{r2:push} give
\begin{equation}\label{r2:down}
 P^2x^2\ge-C\alpha_P(x)\|x\|\qquad(x\in\operatorname{Psef}(Y)).
\end{equation}
This proves the inclusion of the face in $W_P$. We claim that for
a fixed very ample $A$,
\[
 P^2Ax\gg\|x\|\qquad(x\in\operatorname{Psef}(Y)).
\]
Otherwise, using compactness of the section $A^3x=1$ by the ample
index theorem, take normalized primes converging to $x_*$ with
$A^3x_*=1$ and $P^2Ax_*=0$. As each prime has rank at least two,
one may take distinct primes. Thus $x_*^2$ pairs nonnegatively
with any pair of nef classes, by taking two disjoint subsequences.
For $PA(-)(-)$ the vector $P$ has positive square, and $x_*$
is orthogonal to it with nonnegative square. Thus $x_*$ is in
the radical and $PA^2x_*=0$. Repeat with $A^2(-)(-)$ to get
$A^3x_*=0$, a contradiction.

For $t\ge1$ let $J_t=tP+t^{-3}A$ and $H_t=J_t/(J_t^4)^{1/4}$.
Here $J_t^4\to 4P^3A>0$. For pseudoeffective $x$ we have uniformly
\[
 \begin{split}
 J_t^3x&\asymp t^3\alpha_P(x)+t^{-1}\|x\|,\\
 J_t^2x^2&\ge-C'\left(t^2\alpha_P(x)\|x\|+t^{-2}\|x\|^2\right)
 \end{split}
\]
by \eqref{r2:down}. Consequently $|x|_{H_t}\le C''h_{H_t}(x)$.
By the first paragraph of the proof of Lemma~\ref{correct} there
is a fixed $\delta>0$ such that $H_t+v$ is big if
$|v|_{H_t}\le\delta$. Indeed, write $v=aH_t+v_0$ with $v_0$
primitive. Then $|a|,|v_0|_{H_t}\le\delta$ and
$|Q_{H_t}(v_0,F)|\le C''\delta h_{H_t}(F)$ for every prime $F$.
Use that paragraph with $16v_0/(1+a)$.

For $w\in W_P$ of bounded norm, $J_t^3w=O(t^{-1})$ and
$J_t^2w^2=O(t^{-2})$. Hence $|w|_{H_t}=O(t^{-1})$ on the unit
ball of $W_P$. Taking $v=\pm\eta t w/(J_t^4)^{1/4}$ for a fixed
small $\eta>0$, rescaling and passing to the limit proves that
$P\pm\eta w$ are pseudoeffective, as claimed.
\end{proof}

\subsection{A high hyperplane section and the middle intersection form}

\begin{lemma}\label{r2:sectioncut}
Here $Y$ can be any normal projective fourfold and $P$ any nef
class of numerical dimension three. Suppose each prime on $Y$ has
rank at least two. For a very ample $A$ and $m\ge4$, a very general
$H\in|mA|$ satisfies $P^2S>0$ for every integral surface $S\subset H$.
The form $PA(-)(-)$ on $V_Y$ is nondegenerate.
\end{lemma}
\begin{proof}
Otherwise a surface with $P^2S=0$ would have
$\dim S-\nu(P|_S)\ge1$. Lemma~\ref{fc:defect} gives a strictly
larger integral subvariety $V\subset Y$ with $\dim V-\nu(P|_V)\ge2$,
contrary to the rank bound on primes and $\nu(P)=3$.

For nondegeneracy take $z$ in the radical and pull the classes
back to a smooth projective resolution of $Y$. Since
$PAz^2=PA^2z=0$ and $PA^3>0$, mixed index puts the pullback of
$z$ in the radical of $PA(-)(-)$ on the entire numerical divisor
space of the resolution. Apply Lemma~\ref{pre:bigkernel} with the
ordered pair $(P,A)$, of numerical dimensions three and four.
Thus $z$ pulls back to a linear combination of primes $E$ with
$PA[E]=0$. Each is exceptional, since $PA^2G>0$ for every prime
$G$ on $Y$. For each such $E$, both $A^3E$ and $A^2zE$ vanish by
projection. Hence $A^3z=A^2z^2=0$ on $Y$, so ample index gives $z=0$.
\end{proof}

\begin{lemma}\label{r2:quartic}
Suppose $Y$ is $\Q$-factorial, all primes have rank at least two and a resolution
$q:\widetilde Y\to Y$ satisfies $h^{2,0}(\widetilde Y)=0$. Then
for $w,w'\in W_P$ one has
\[
 Pww'\in\R\alpha_P,\qquad w^4\ge0,\qquad
 w^4=0\ \Longrightarrow\ w^2=Pu \text{ for some } u\in W_P .
\]
The last equality holds in $H^4(\widetilde Y,\R)$ after pullback.
\end{lemma}
\begin{proof}
Subtract a multiple of $P$ from $w$ to get $w_0$ with $P^2w_0=0$.
For each prime $G$, in the form $PG(-)(-)$ the vector $P$ is
nonradical and of nonnegative square, since $P^2AG>0$. Orthogonality
to $P$ gives $PGw_0^2\le0$ by mixed index. The functional $-Pw_0^2$
is therefore nonnegative on the pseudoeffective cone and vanishes
at $P$. By the uniqueness at the beginning of the section it is
a multiple of $\alpha_P$. Adding back the subtracted term and
polarizing gives $Pww'\in\R\alpha_P$.

Inside the real $(2,2)$ cohomology of $\widetilde Y$ use the
reserved negative directions of Lemma~\ref{pre:index},
with any ample $A$ on $Y$. Their construction uses only
$\Q$-factoriality and the Hodge number assumed here. Their orthogonal
complement is nondegenerate, has negative index $\rho(Y)-1$, and
contains all products of pullbacks of two divisors. In this
complement $PK_P$ is negative semidefinite with radical $PW_P$
and dimension $\rho(Y)-1$. Indeed multiplication by $P$ is injective
on $V_Y$ by Lemma~\ref{r2:sectioncut}. A Witt decomposition now
shows that $(PK_P)^\perp$ inside the complement is positive
semidefinite with radical $PW_P$. Each independent radical vector
uses one of the remaining negative directions after splitting off
the negative definite part of $PK_P$. Since $Pw^2\in\R\alpha_P$,
the class $w^2$ belongs to $(PK_P)^\perp$. This proves both
remaining assertions.
\end{proof}

\begin{corollary}\label{r2:direction}
Under the hypotheses of Lemma~\ref{r2:quartic}, let $w\in W_P$
be nonnegative on the $P$-trivial curves. Then $P+tw$ is nef
for all small $t>0$ and $w^2=Pu$ for some $u\in W_P$ on the
resolution.
\end{corollary}
\begin{proof}
Choose a normal section $H$ as in Lemma~\ref{r2:sectioncut}.
Since $P^3H>0$, Lemma~\ref{pre:sectiontest} applies to $P+tw$.
The supporting functional $\alpha_P$ annihilates this class.
Also $P^2w^2=Pw^3=0$ by $w\in W_P$ and Lemma~\ref{r2:quartic}.
Thus for all small $t>0$,
\[
           0=\vol(P+tw)\ge(P+tw)^4=t^4w^4\ge0.
\]
Equality in Lemmas~\ref{pre:sectiontest} and~\ref{r2:quartic}
gives both assertions.
\end{proof}

\subsection{Moving along a null prime of rank two}

\begin{proposition}\label{r2:projection}
Assume the hypotheses of Lemma~\ref{r2:estimate}, $h^{2,0}(X)=0$,
and the absence of a null pencil on $(X,D)$. Use numerical
semiampleness \cite[Corollary~1.2]{NSA} for effective nef rational
divisors on the canonical models below. There is a birational
contraction $f:X\dashrightarrow Y$, a composition of finitely many
steps extracting no divisors, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $Y$ is $\Q$-factorial canonical with $K_Y\sim0$, $L=f_*D$
is nef of numerical dimension three, and $L^3G>0$ for each prime $G$.
No prime of positive $\alpha_D$-degree is lost, and
$\alpha_D=c\,\alpha_L\circ f_*$ for some $c>0$.
\item If $X$ has a rank-two prime, there is a rational linear map
$T:V_X\to U$ to a space with rational structure and a real linear
functional $d$ with
\begin{equation}\label{r2:map}
 \alpha_D=d\circ T,\qquad \dim T(W_D)\le1.
\end{equation}
In this case the final positive-length nef segment on a model $T_0$
has the form $P_1=P_0+bF$, $b>0$, with $F$ prime. The ensuing
contraction $T_0\dashrightarrow Y$ loses precisely $F$, and $P_1,L$
have equal pullbacks on a common resolution.
\item In the absence of rank-two primes on $X$ the map in
Proposition~\ref{r2:low} suffices, with equal pullbacks of $D,L$.
\end{enumerate}
\end{proposition}
\begin{proof}
First apply Proposition~\ref{r2:low}. We work on its output and
successively on new models, denoting the current fourfold and nef
class by $Z,P$. By
Corollary~\ref{r2:disk} and the descent of the absence of pencils,
there is no null pencil, all primes have rank at least two, and
each null prime lies in $W_P$. The vanishing of $h^{2,0}$ on
resolutions is birationally invariant. If there is no null prime,
we are done. Otherwise fix one such prime $F$, and take a rational
$\delta>0$ making $(Z,\delta F)$ klt. This coefficient stays fixed
until $F$ is contracted.

\smallskip
\noindent\emph{Steps on which the nef class descends.}
If a $P$-trivial $F$-negative extremal ray exists, contract it for
the pair $(Z,\delta F)$. The class $P$ descends, by applying the
Cartier descent argument of Lemma~\ref{pre:perturb} to the
rational span of $P$. All contracted curves lie in $F$, so the
contraction is birational. If divisorial it contracts $F$ to a
surface, since $P|_F$ has rank two. Denote the contraction by $g$
and the descended class by $P'$. The cycle $g_*(F^2)$ is a
strictly negative multiple of $[g(F)]$, by the negative degree
of $F$ on the general fiber of $F\to g(F)$. Since
$(P')^2[g(F)]>0$, we obtain $P^2F^2<0$, contradicting $F\in W_P$.

We therefore perform the small log flip. As in
Proposition~\ref{r2:low}, the new model is $\Q$-factorial canonical
with trivial canonical class and the new pair is klt. The cubic
functional, the form $Q_P$ and hence $W_P$ are identified by strict
transform, since the small contraction has exceptional image of
dimension at most one. The ranks of the primes and the absence of
a null pencil are preserved.

\smallskip
\noindent\emph{A positive-length nef segment.}
Suppose no such ray exists. Then $F$ is nonnegative on every
$P$-trivial curve. Indeed, if some such curve had negative
$F$-degree, we could minimize the degree against $F$ on the compact
slice $A\cdot z=1$ of the face
$\overline{\mathrm{NE}}(Z)\cap P^\perp$, with $A$ ample. A
minimizing extreme point generates an $F$-negative extremal ray
of the full cone, a contradiction.
Consequently Corollary~\ref{r2:direction} gives a nef segment
$P_t=P+tF$ for small $t>0$ and an identity
\begin{equation}\label{r2:square}
 F^2=Pu\qquad\text{for some }u\in W_P
\end{equation}
on the resolution. Only pairings against two pulled back divisors
will be needed.

Consider the closed interval of $t\ge0$ for which $P_t$ is nef.
Since $\alpha_P$ is a nonzero supporting functional and
$\alpha_P(P_t)=0$, none of these classes is big. For any ample
$A$ we have
\[
 P_t^3A-P^3A=tF(P_t^2+P_tP+P^2)A\ge0.
\]
Thus $\nu(P_t)=3$. As $\alpha_P$ kills $P_t$, uniqueness of
support at $P_t$ shows that $\alpha_{P_t}$ is a positive multiple
of $\alpha_P$. In particular $K_{P_t}=K_P$. For $w\in W_P$,
Lemma~\ref{r2:quartic} and \eqref{r2:square} give
\[
 PFw^2=0,\qquad F^2w^2=Puw^2=0 .
\]
Consequently $P_t^2 w^2=0$, and semidefiniteness on $K_P$ gives
$W_P\subset W_{P_t}$. For each prime $G\ne F$ we also have
\[
 P_t^2AG-P^2AG=tFG(P_t+P)A\ge0.
\]
Only the rank of $F$ can fall. The unchanged supporting ray ensures
that no null pencil appears.

The interval has a finite right endpoint. Otherwise $F$ is nef,
and \cite[Corollary~1.2]{NSA}, applied with trivial canonical
class and nef rational summand $F$, gives a semiample rational
divisor numerically equivalent to $F$. Its numerical class is
nonzero since $F$ is effective and nonzero. A sufficiently divisible
multiple gives a null pencil. Stop the segment at the first point
where $P_t^2AF=0$, if such a point occurs. If the right endpoint
is reached while $F$ still has rank two, there must be a trivial
negative ray for the new nef class and $F$, since otherwise the
preceding construction extends the interval.

\smallskip
\noindent\emph{Termination and the rational map.}
Until the rank drops, every flip is a log flip for the same initial
effective pair $(Z,\delta F)$ and its transforms. The intervening
nef segments change only the test class. Since
$K_Z+\delta F\sim_\Q\delta F\ge0$, termination follows from
\cite[Corollary~1.2]{HMX} and three-dimensional termination
\cite{KawTermination}. In this setting
\cite[Corollary~1]{NbHM} applies directly, since the boundary
is rational and the moduli part is zero.
Hence there is a final positive-length segment for this prime,
starting at a class again called $P$, and ending at $P+bF$ with
$\nu((P+bF)|_F)\le1$. On this model
\begin{equation}\label{r2:drop}
 0=(P+bF)^2 F=P^2F+2b PF^2+b^2 F^3,\qquad P^2F\ne0
\end{equation}
as linear functionals on $V_Z$. Consider the rational linear map
\[
 B:V_Z\longrightarrow V_Z^*,\qquad B(x)(z)=F^2xz.
\]
By \eqref{r2:square} and Lemma~\ref{r2:quartic},
$B(w)=Puw\in\R\alpha_P$ for $w\in W_P$, since $u\in W_P$.
This image is nonzero, since $P,F\in W_P$ and
$B(-2bP-b^2F)=P^2F$ by \eqref{r2:drop}.
Choose $v\in W_P$ with $B(v)=\alpha_P$.

Use the first prime so treated. The composite rational
pushforward $\pi:V_X\to V_Z$ up to the start of this last
segment maps $W_D$ into $W_P$ by \eqref{r2:push} and the
inclusions along segments, and $\alpha_D=a\,\alpha_P\pi$ for
some $a>0$. By symmetry $T=B\pi$ and $d(y)=a\,y(v)$ give
\eqref{r2:map}.

\smallskip
\noindent\emph{Removal and iteration.}
Apply Proposition~\ref{r2:low} to $(Z,P+bF)$. It contracts only
$F$, the unique prime now of rank at most one. Every other null
prime had rank two and belonged to the enlarged radical, and
retains both properties by \eqref{r2:push}. The added multiples
of $F$ all disappear on pushforward. Hence the new nef class is
the pushforward of the original $D$, the supporting ray still
pulls back to $\R_{\ge0}\alpha_D$, and absence of a null pencil
descends. We may repeat with any remaining null prime. Each such
round lowers the Picard number, so there are finitely many rounds.
No positive-degree prime has been lost. The last segment and the
subsequent contraction have the stated properties by construction.
\end{proof}

\section{A rational projection from the Chern form when \texorpdfstring{$c_2(X)D^2=0$}{c\unichar{"2082}(X)D\unichar{"00B2}=0}}

\label{cp:section}

Let $X$ be a smooth projective fourfold with $K_X\sim 0$ and
$h^{2,0}(X)=0$. Let $Y$ be a $\Q$-factorial canonical projective
fourfold with $K_Y\sim 0$, birational to $X$. Fix a common
resolution $X\xleftarrow{p}U\xrightarrow{q}Y$ and a real nef
divisor $L$ on $Y$ such that
\begin{equation}\label{cp:conditions}
 \nu(L)=3,\qquad L^3 F>0\quad\text{for every prime divisor }F\subset Y,
 \qquad p^*c_2(X)(q^*L)^2=0 .
\end{equation}
In this section write
\[
 V=N^1(Y)_\R,\quad \alpha=L^3,\quad K=\ker\alpha,\quad
 W=\operatorname{rad}\big(L^2(-)(-)|_K\big),\qquad
 \cP=\operatorname{Psef}(Y)\cap K .
\]
Let $S_L$ and $S_W$ denote the smallest rational subspaces containing
$L$ and $W$, respectively. Since $L\in W$, we have $S_L\subset S_W$.
We use the rational symmetric bilinear form on $V$ given by
\[
 c=p^*c_2(X),\qquad B(x,y)=c\,q^*x\,q^*y .
\]
The projection formula makes this definition independent of the
common resolution. The marking by $X$ is fixed throughout the proof.

\begin{theorem}\label{cp:main}
Suppose that $\cP$ spans $W$, that $L$ is in the relative interior of
$\cP$, and that $Y$ admits no finite quasi-\'etale cover by an abelian
variety. If $\alpha|_{S_W}\ne0$, then there exists $a>0$ such that
\begin{align}
 B(L,x)&=a\,\alpha(x) &&(x\in S_W),\label{cp:first}\\
 B(w,-)|_{S_L}&\in\R\,\alpha|_{S_L} &&(w\in W).\label{cp:second}
\end{align}
In particular the rational linear map
$\Phi:S_W\to S_L^*$ defined by $x\mapsto B(x,-)|_{S_L}$ satisfies
$\dim\Phi(W)\le1$ and $\alpha(x)=\Phi(x)(L/a)$ for $x\in S_W$.
If $\alpha|_{S_W}=0$, the zero map already gives the required
factorization on $S_W$.
\end{theorem}

\subsection{Slopes on a common resolution}

Let $Z$ be any canonical projective fourfold birational to $X$ with
$K_Z\sim_\Q0$. For the next two subsections let $q:U\to Z$ denote
the second map of a common resolution. We suppress pullbacks of
divisors, and set $\mathcal E=p^*T_X$ and $D_p=K_{U/X}$. Each
$p$-exceptional divisor is $q$-exceptional. Indeed, $D_p$ is effective,
contains every $p$-exceptional prime and is $\Q$-linearly equivalent
to $K_{U/Z}$. Pushing forward to $Z$ proves the assertion.

\begin{lemma}\label{cp:slopes}
Let $I$ be a product of two nef divisors on $U$ and let $J$ be nef
with $IJ^2>0$. If $D_pIJ=0$, then $\mathcal E$ is semistable with
respect to $IJ$ and $c_2(\mathcal E)I\ge0$. In particular
$c_2(\mathcal E)$ has nonnegative intersection with any two nef
classes from $Z$.
\end{lemma}

\begin{proof}
For a subsheaf $\mathcal G\subset\mathcal E$, intersect it with
$T_U\subset\mathcal E$ via the differential of $p$. The saturation
$\mathcal S$ of the intersection in $T_U$ has nonpositive degree
for $IJ$. Indeed the image of $\Omega^1_U\to\mathcal S^\vee$ is
a torsion-free quotient with determinant $\det\mathcal S^\vee$
by saturation. Apply \cite[Theorem~1.3]{CP}, since $K_U$ is
pseudoeffective and $IJ$ is movable. Before saturation the degree
is no larger. Along each prime the length lost in intersecting
$\mathcal G$ with $T_U$ is at most the order of $\det(dp)$, so
$c_1(\mathcal G)IJ\le D_pIJ=0$.

Here and below, approximate the three nef factors by rational ample
classes from above, adding ample classes tending to zero. Write
$I_\delta,J_\delta$ for the results. For any fixed torsion-free
sheaf, the increments of the slopes of its subsheaves are bounded
above by $o(1)$ uniformly in the subsheaf. Indeed the determinants
of rank-$k$ subsheaves inject into the reflexive hull of the $k$th
exterior power, which embeds into a finite sum of copies of a fixed
ample line bundle. Every term in the increment of the curve class
is a nef product.

For a torsion-free sheaf $\mathcal G$ of rank $r$, put
$\Delta(\mathcal G)=c_1(\mathcal G)^2-2r\ch_2(\mathcal G)$ and
$d_\delta=I_\delta J_\delta^2$. By
\cite[Theorem~5.1, (5.1.1)]{Lan} in characteristic zero with
$D_1=J_\delta$ and $D_2D_3=I_\delta$ after clearing denominators,
\begin{equation}\label{cp:hn}
 d_\delta\Delta(\mathcal G)I_\delta
   +r^2(\mu_{\max}-\mu)(\mu-\mu_{\min})\ge0 ,
\end{equation}
where the slopes are taken for $I_\delta J_\delta$.
For $\mathcal E$ the upper bound just proved and the vanishing
of the total degree imply that both extreme slopes tend to zero,
since each nonzero factor has rank at least one.
Since $IJ^2>0$, this gives $c_2(\mathcal E)I\ge0$.
For two ample classes from $Z$ take any third ample class from $Z$
and use $q_*D_p=0$. Continuity gives the nef case.
\end{proof}

\begin{lemma}\label{cp:restriction}
Suppose $H\subset U$ is a smooth integral nef divisor, $I$ is a
product of two nef classes, $d=IH^2>0$, $c_2(\mathcal E)I=0$ and
$\mathcal E$ is semistable for $IH$. Then $\mathcal E|_H$ is
semistable for $I|_H$.
\end{lemma}

\begin{proof}
Given a torsion-free quotient $Q$ of $\mathcal E|_H$ of rank
$0<a<r=\operatorname{rk}\mathcal E$, put
$\mathcal G=\ker(\mathcal E\to i_*Q)$ for $i:H\hookrightarrow U$.
Then $c_1(\mathcal G)=-aH$. We use only the elementary transform
identity from the proof of \cite[Theorem~5.2]{Lan}. It follows from
the exact sequence by Riemann--Roch \cite[Chapter~15]{Ful} and
requires no stability assumption. Since $c_1(\mathcal E)=0$
and $c_2(\mathcal E)I=0$, it gives
\[
 \Delta(\mathcal G)I=-a(r-a)d+2r c_1(Q)I|_H .
\]
Apply \eqref{cp:hn} to $\mathcal G$ using rational ample
approximations of the factors of $I$ and of $J=H$. The inclusions
$\mathcal G\subset\mathcal E$ and
$\mathcal G^\vee\subset\mathcal E^\vee(H)$, the latter from
$\mathcal E(-H)\subset\mathcal G$, give
$\mu_{\max}\le o(1)$ and $\mu_{\min}\ge-d-o(1)$ by the uniform
upper bound above. Indeed $\mathcal E^\vee(H)$ is semistable of
slope $d$ for $IH$, and the dual of the last Harder--Narasimhan
quotient injects into $\mathcal G^\vee$. Since $\mu\to-ad/r$,
the limsup of the slope term in \eqref{cp:hn} is at most
$a(r-a)d^2$. Hence
\[
 0\le d\Delta(\mathcal G)I+a(r-a)d^2=2rd\,c_1(Q)I|_H ,
\]
as required.
\end{proof}

\subsection{The equality case on a hyperplane section}

\begin{lemma}\label{cp:hol}
Let $Z$ be a projective canonical fourfold with $K_Z\sim_\Q0$.
Suppose that a nef class $L$ has numerical dimension three and
$L^3F>0$ for every prime divisor $F$. If $Z$ has no finite
quasi-\'etale abelian cover, its restricted holonomy is standard
$\SU(4)$ and $T_Z$ is stable for every ample polarization.
\end{lemma}
\begin{proof}
On the quasi-\'etale product cover of \cite[Theorem~1.5]{HP},
combine the abelian factors. The remaining factors have
irregularity zero, so by \cite[Chapter~III, Exercise~12.6(b)]{Hartshorne}
the pullback of $L$ is a sum of nef classes from the factors. Their numerical
dimensions add to three. If there are several factors, one has
full numerical dimension. A very ample divisor from that factor
pairs to zero with the cube of the lifted class, by expansion.
Its pushforward is a nonzero effective cycle of zero $L^3$-degree,
a contradiction. This argument does not require $\Q$-factoriality.
A single symplectic factor is impossible by the Fujiki relation
\cite[Theorem~2]{Schwald}, since the first derivative of the
quartic is nonzero at the lifted class whereas a square has zero
derivative there. The remaining possibility gives standard
restricted holonomy $\SU(4)$ by \cite[Proposition~12.10]{GGK},
since restricted holonomy is unchanged under quasi-\'etale cover \cite[Corollary~4.8]{GGK}.
Irreducibility implies stability by \cite[Corollary~6.8]{GGK}.
\end{proof}

\begin{proposition}\label{cp:abelian}
Let $L$ be nef on $Z$, with $\nu(L)=3$ and $L^3F>0$ on each prime
divisor. If $cL^2=cLA=0$ for some ample rational class $A$ on $Z$,
then $Z$ admits a finite quasi-\'etale abelian cover.
\end{proposition}

\begin{proof}
Suppose otherwise. By Lemma~\ref{cp:hol}, $T_Z$ is stable.
Replace $A$ by a very ample multiple and choose a very general
$B_0\in|mA|$ for $m$ sufficiently large. Take $B_0$ normal,
$H=q^*B_0$ smooth and integral, and $f=q|_H:H\to B_0$ birational.
By \cite[Lemma~2.11 and Remark~2.12(1)]{HP} we may also arrange
that $T_Z$ restricts stably to the curve cut on $B_0$ by two
general further members of $|mA|$.
Also $L^2T>0$ for every integral surface $T\subset B_0$ by
Lemma~\ref{r2:sectioncut}.

Put $l=L|_H$. It is nef and big since $l^3=mL^3 A>0$.
Apply Lemmas~\ref{cp:slopes}
and~\ref{cp:restriction} with $I=L^2$ and $J=H$, using
$L^2H^2>0$, $D_pL^2H=0$ by $q_*D_p=0$, and $cL^2=0$. Thus $\mathcal E_H=\mathcal E|_H$
is semistable for $l^2$, with trivial determinant and
$c_2(\mathcal E_H)l=0$ by $cLA=0$.

In fact $\mathcal E_H$ is stable. Suppose that a proper nonzero
saturated subsheaf $\mathcal F$ of smaller rank has slope zero.
Both $\mathcal F$ and its quotient are torsion-free semistable
of slope zero. For either sheaf $\mathcal G$, of rank $r$ and
first Chern class $v$, we have
\[
       2\ch_2(\mathcal G)l\le r^{-1}v^2l\le0 .
\]
Indeed, for rational ample approximations $l_\delta$ from above,
both extreme slopes tend to zero as in Lemma~\ref{cp:slopes}.
The first inequality follows from \cite[Theorem~5.1, (5.1.1)]{Lan}
with $D_1=D_2=l_\delta$ up to scaling, since $l_\delta^3\to l^3>0$.
The second follows from $vl^2=0$ by mixed index.
Additivity and $\ch_2(\mathcal E_H)l=0$ force equality.
In particular $v=c_1(\mathcal F)$ lies in the radical of $l(-)(-)$.

By the threefold case of Lemma~\ref{pre:bigkernel}, the class $v$ is a combination of
primes on which $l$ is numerically trivial. All are $f$-exceptional
by the surface condition on $B_0$.

After fixing $\mathcal F$, cut out the curve $C$ on $B_0$
by two general members of $|mA|$.
Then $C$ avoids the images of the exceptional locus of $f$, the singular
locus of $Z$ and the images of the non-locally-free loci of
$\mathcal F$ and its quotient. These subsets have codimension at
least two in $B_0$. The lift of $C$ therefore has $v$-degree zero
and $\mathcal E_H$ identifies with $T_Z$ along it, since every
$p$-exceptional prime is $q$-exceptional. Restriction gives a
slope-zero subbundle of $T_Z|_C$ of smaller rank, a contradiction.

Now apply \cite[Definition~4.7 and Theorem~4.9(1)]{Jin} directly
to the stable vector bundle $\mathcal E_H$ on the smooth
projective threefold $H$. The class $l$ is nef and big.
The identity is an admissible modification in the discriminant
infimum, with ordinary intersection products and value zero since
$c_1(\mathcal E_H)=0$ and $c_2(\mathcal E_H)l=0$. The inequality
therefore gives equality and $\mathcal E_H$ is projectively flat
on $\Amp(l)$. By \cite[Theorem~1.1]{CT}, a divisor in
$H\setminus\Amp(l)$ has $l^2$-degree zero, so is $f$-exceptional by
the surface condition on $B_0$. The other components have dimension
at most one. Removing their images, the exceptional images and the
singular locus of $Z$ thus discards a subset of codimension at least
two in $B_0$. On the remaining open set the endomorphism bundle
of $\mathcal E_H$ identifies with the restriction of
$\operatorname{End}(T_Z)$ and is flat.

The sheaf $\operatorname{End}(T_Z)$ is reflexive, as is clear
by extension from the regular locus. The system $|mA|$ is
base-point-free and every member is connected by ampleness. We may
therefore use \cite[Theorem~3.13, part (3.13.2)]{GKPT} in the
choice of $B_0$ to ensure that $B_0$ is klt and
$\mathcal B=\operatorname{End}(T_Z)|_{B_0}$ is reflexive.
Its flat structure extends throughout the smooth locus of $B_0$.
Indeed a coordinate ball minus an analytic subset of complex
codimension at least two is simply connected by transversality.
A flat frame and its inverse both extend by reflexivity, and
the transition matrices remain locally constant. Thus
\cite[Theorem~3.13 and Lemmas~3.17--3.18]{GKPT} give
\[
 0=\widehat c_2(\mathcal B)(A|_{B_0})
   =m\widehat c_2(\operatorname{End}T_Z)A^2
   =8m\widehat c_2(T_Z)A^2 ,
\]
where the last equality uses $\widehat c_1(T_Z)\equiv0$.
Lu--Taji \cite[Theorem~1.2]{NbLT} now gives the excluded cover.
\end{proof}

\subsection{Small modifications in the directions of the radical}

Return to $Y$ and \eqref{cp:conditions}. For $x\in V$ with
$\alpha(x)>0$, choose $b$ such that $J=bL+x$ is big by the
algebraic Morse inequality as in Section~\ref{r2:section}.
Lemma~\ref{pre:perturb} applied with $P=L$ and scaling by a
very ample $A$ gives a sequence of $L$-trivial steps with
$tL+x'$ big and nef on the final model for all large $t$.
Each step is negative for $x$ and positive for $A$. A divisorial
contraction would have
a prime of zero $L^3$-degree, impossible by \eqref{cp:conditions}
and equality of the pullbacks of $L$. All steps are therefore small.
In particular if $x$ vanishes on all $L$-trivial curves, there can be
no first step, and $tL+x$ is already nef on $Y$ for $t\gg1$.

\begin{lemma}\label{cp:flops}
If $x\in S_W$ with $\alpha(x)>0$, the preceding program changes only
subvarieties on which $L$ is numerically trivial. Moreover for every
integral surface $T\subset Y$,
\[
 L^2T=0\quad\Longrightarrow\quad LwT=0\qquad(w\in W).
\]
\end{lemma}

\begin{proof}
Each step preserves all products containing two copies of $L$ since
the image of the exceptional locus on its base has dimension at
most one. Thus the rational identifications by strict transform
preserve $K,W,S_W$ and $\alpha$. On a ray where $x$ is negative some
$w\in W$ must be negative, since a rational hyperplane containing $W$
contains $S_W$.

Consider such a step $Y_-\to T_0\leftarrow Y_+$. On the normalization
of its graph, with map $g$ to $T_0$, denote the pullbacks of the two
transforms of $w$ by $b_-,b_+$. Their difference $N=b_--b_+$ is
exceptional over both sides, using compatible representatives.
Let $D_-$ be the log canonical divisor of the contracting klt
pair. Since $w$ and $D_-$ both have negative degree on the ray,
$w-\lambda D_-$ has degree zero there for some $\lambda>0$.
It descends numerically by \cite[Theorem~1.1(4)(iii)]{FujMMP}
on a Cartier basis. Thus the transform of $w$ is relatively
ample on the flipped side, as is the transform of $D_-$.
The divisor $-N$ is $g$-ample, since $-b_-$ and $b_+$ come from
relatively ample classes on the two sides and the graph is finite
over its image in their fiber product. Negativity gives $N\ge0$.
Each $g$-contracted curve lies in its support since $N$ has
negative degree there. For this assertion one can express the
effective real Cartier divisor $N$ as a positive linear combination
of effective rational Cartier divisors with the same support.
Indeed in a fixed finite Cartier presentation the vanishing of
the coefficients outside that support is a rational linear
condition and positivity on the support is open.

Every model here is $\Q$-factorial and has a resolution with
$h^{2,0}=0$ by birational invariance. The primes on each have
positive intersection with $L^3$, by smallness and descent of $L$.
This verifies the hypotheses of Lemma~\ref{r2:quartic} throughout.
By Lemma~\ref{r2:quartic} on each model, $Lw^2$ is proportional
to $L^3$ and hence $Lw^3=0$. Since $N$ is exceptional on both sides,
$LNb_-^2=LNb_+^2=0$. Consequently
\[
 0=Lb_-^3-Lb_+^3=LN b_-b_+ .
\]
If a component of $N$ maps onto a curve of positive $L$-degree,
the mixed degree of $-b_-$ and $b_+$ on a general surface fiber
is strictly positive. Indeed its image on each side has dimension
at most one, so it maps finitely onto a product of curves there.
All such components contribute strictly negatively to the displayed
intersection. Components over points or curves of degree zero
contribute zero. Hence every component of $N$ lies over a point
or a curve of $L$-degree zero. Each point of a nontrivial fiber
of either contraction lies on a contracted curve, and these
curves are covered by $g$-contracted curves on the graph.
It follows from the support assertion above that the entire
changed locus is $L$-trivial. On a common resolution the
difference of compatible transforms is supported over this locus.
Intersecting it with $L$ and any codimension-two cycle gives
zero by restriction to each supporting divisor. In particular
this applies to the pullback of $c_2(X)$.

For $w\in W$, fix a very ample $A$ and run the two programs for
$x=\pm w+\eps A$, scaling by $A$. At each step the current transform
of $A$ is positive on the ray, since a positive scaling multiple makes
the negative degree zero. Thus $\pm w$ is negative there and the
same argument applies. If $L|_T$ has numerical dimension one, its
generic point survives each step. On a common resolution of the
strict transforms of $T$ the divisor corrections are supported where
$L$ is numerically trivial. Intersecting with the final nef class
therefore gives
\[
 0\le L(tL\pm w'+\eps A')T'=\pm LwT+\eps LAT .
\]
Let $\eps$ decrease to zero. For $L|_T\equiv0$ the assertion is
immediate.
\end{proof}

\subsection{Strict positivity of the coefficient}

For $\alpha(x)>0$ in $S_W$, take the model $Y'$ in
Lemma~\ref{cp:flops}. On a higher common resolution the difference
of the transforms of $x$ is supported over loci of $L$-rank zero.
Thus by Lemma~\ref{cp:slopes} with $Z=Y'$,
\[
 B(L,x)=c L(tL+x')\ge0 .
\]
Linearity gives \eqref{cp:first} with $a\ge0$. Suppose that $a=0$.
For $t$ in the interior of the final half-line, the minimal nef face
containing the big class $tL+x'$ has rational span by
\cite[Theorem~3.8(1)]{KKL}, applied to the $\Q$-factorial canonical
model $Y'$ with trivial canonical class. This face contains $L$,
since $tL+x'$ is the sum of a nearby nef class on the half-line
and a positive multiple of $L$.

Write $F$ for this face. Since $tL+x'$ lies in $S_W$ and both
$S_W$ and $\operatorname{span} F$ are rational, choose a nearby
rational big class $J\in S_W\cap\operatorname{relint} F$.
By \cite[Theorem~3.8(1)]{KKL} a sufficiently divisible multiple of $J$
gives, after Stein
factorization, a birational contraction $g:Y'\to Z$ with
$J=g^*A$ for a rational ample class $A$. Choose a basis of
$\operatorname{span} F$ consisting of rational big nef classes
near $J$ in $F$. Each is semiample and vanishes on the curves
contracted by $g$, since $J$ lies in the relative interior of $F$.
Its morphism therefore factors through $g$ by connectedness of
the fibers and normality of $Z$. Thus $L$ descends to a nef
class as well. The contraction is small since any contracted
prime would have $L^3$-degree zero. Hence $Z$ is canonical with
$K_Z\sim_\Q0$ and positive $L^3$-degree on every prime. On a higher
common resolution $cL^2=0$ by \eqref{cp:conditions}, and
$cLA=cLJ=B(L,J)=0$ by the support assertion of
Lemma~\ref{cp:flops} and \eqref{cp:first} with $a=0$, using the
strict-transform identification of $S_W$. Thus
Proposition~\ref{cp:abelian} applies.

Taking the Galois closure and using purity as in
Proposition~\ref{ds:finite}, we may present $Z$ as a finite
quotient of an abelian variety.
A finite quotient of an abelian variety is $\Q$-factorial, so a
projective small birational morphism to it is an isomorphism. Indeed
the pushforward of an ample divisor would pull back to that divisor.
Thus $Z=Y'$. Every big nef class on $Z$ is ample by finite pullback
to the abelian variety. The final flop, if present, would give a
nontrivial birational contraction from $Y'$, contradicting this
property. Hence $Y=Z$, contrary to the assumption in
Theorem~\ref{cp:main}. This proves $a>0$.

\subsection{The case where the rational span of the ray is transverse}

Assume $\alpha|_{S_L}\ne0$ and fix $w\in W$. It suffices to
prove $B(w,s)=0$ for each $s\in S_L\cap K$. We will make
$L+uw$ nef for small $u>0$ on a single small modification.

Choose $x\in S_L$ with $\alpha(x)>0$. Since every $L$-trivial
curve annihilates $S_L$, the program at the beginning of
Lemma~\ref{cp:flops} requires no step in this direction. Thus
$J=L+t x$ is big and nef for small $t>0$, with
$J\ge_{\rm nef}L/2$ by using $2t$ as well. Apply
Lemma~\ref{pre:perturb} with nef class $J$ and big direction
$w+bJ$ for $b$ large. Every step is $J$-trivial and $w$-negative.
It is also $L$-trivial by domination. Indeed both $L$ and
$J-L/2$ descend at each step, so this domination persists.
There are no divisorial steps by positivity of $L^3$ on primes.
The pullbacks of $J,L$ agree with those of their transforms
on a common resolution. Thus $J$ still belongs to the smallest
rational subspace containing $L$, and every $L$-trivial curve
remains $J$-trivial.

Write $Y'$ for the final model, suppressing primes on transforms
other than $w'$. Since $J+\delta w'$ is nef for small
$\delta>0$, $w'$ is nonnegative on the $L$-trivial curves.
The argument of Lemma~\ref{cp:flops} applies to every step since
it is $w$-negative with $w\in W$. Thus the changed loci are
$L$-trivial, and hence $s$-trivial by rationality of restriction.
On a common resolution the two pullbacks of $s$ agree, and the
difference of the pullbacks of $w,w'$ is supported over those
loci. Consequently
\[
              c\,w's=B(w,s),\qquad c\,w'L=B(w,L)=0
\]
by \eqref{cp:first}.

The transform $w'$ remains in the radical $W'$ since products
with two copies of $L$ are preserved. The hypotheses of
Lemma~\ref{r2:quartic} hold as in Lemma~\ref{cp:flops}.
Corollary~\ref{r2:direction} therefore makes $M=L+uw'$ nef
on $Y'$ for all sufficiently small $u>0$.

Fix such a $u$. For a very ample $A'$ on $Y'$ and each
$\eps>0$, the classes $T L\pm s+\eps A'$ are nef for $T\gg1$
by the same perturbation argument as for $x$.
Since $cML=cLs=0$, Lemma~\ref{cp:slopes} gives
\[
 0\le c M(TL\pm s+\eps A')=\pm u B(w,s)+\eps\, c M A' .
\]
Letting $\eps$ tend to zero proves \eqref{cp:second}.

\subsection{The case where the rational span of the ray is tangent}

Assume for the rest of the proof that $\alpha|_{S_L}=0$ and
$\alpha|_{S_W}\ne0$. For a very ample $A$, every $s\in S_L$ and
every $\eps>0$ we have
\begin{equation}\label{cp:perturb}
 TL\pm s+\eps A\quad\text{nef for }T\gg_{\eps,s}1 .
\end{equation}
Indeed $\alpha(\pm s+\eps A)>0$, and this class is strictly positive
on each $L$-trivial curve, so the fixed boundary argument applies.

\begin{lemma}\label{cp:rational}
For every integral surface $Z\subset Y$ of $L$-rank one, the ray of
$L$ on a resolution of $Z$ is rational. In particular
\[
 LxZ=0\qquad(x\in S_W)
\]
for every surface $Z$ with $L^2Z=0$.
\end{lemma}

\begin{proof}
Intersect \eqref{cp:perturb} with $L$ on $Z$ and let $\eps$ tend to
zero to get $LsZ=0$ for all $s\in S_L$. On a resolution of $Z$
write $M$ for the pullback of $L$. The image of $S_L$ under
restriction is a rational subspace containing $M$ and contained in
$M^\perp$. For $M\ne0$, the intersection form there is negative
semidefinite with radical exactly $\R M$, by the surface index
theorem and $M^2=0$. The radical of a rational form on a rational
space is rational. Thus the linear equation $LxZ=0$ is rational up
to a nonzero scalar. It holds on $W$ by Lemma~\ref{cp:flops}, hence
on $S_W$. When $M=0$ it is automatic.
\end{proof}

\begin{lemma}\label{cp:approx}
For each $R\in\cP$ there exist rational classes $R_m\to R$ and
smooth projective birational models $g_m:U_m\to Y$ dominating $U$
such that
\[
 g_m^*R_m=M_m+E_m,\qquad M_m\ \text{semiample},\qquad
 E_m\ge0\ \text{exceptional},
\]
and $L$ is numerically trivial on the image of every component of $E_m$.
\end{lemma}

\begin{proof}
Choose rational classes $R_m$ approaching $R$ with $R_m-R$
ample. Take an effective rational representative and a small
positive rational multiple giving a klt boundary. As $K_Y\sim0$
and $R_m$ is big, \cite[Theorem~1.2(2) and Lemma~3.6.5(4)]{BCHM}
give a birational ample model which is $R_m$-nonpositive.
On the normalization of its graph write
\[
          g_m^*R_m=M_m+E_m,\qquad M_m=h_m^*A_m ,
\]
where $g_m$ maps to $Y$, $h_m$ to the ample model, and $A_m$
is the ample rational pushforward of $R_m$. Indeed the difference
on a common resolution is effective and $h_m$-exceptional and
pushes forward to the displayed difference on the graph.
There $-E_m$ is $g_m$-ample, since $(g_m,h_m)$ is finite onto
its image. Pull the decomposition back to a smooth resolution
dominating $U$. The pullback of $-E_m$ is now $g_m$-nef, and every
component of the pulled-back error maps into the support of
the original error on the graph. We use the same notation on higher models.

For fixed $m$ and large $j$, the difference $R_m-R_j$ is ample.
On a common resolution with map $g$ to $Y$ the divisor
\[
 E_m-E_j=M_j+g^*(R_m-R_j)-M_m
\]
is nef over the ample model of $R_m$ and has nonpositive
pushforward there. Thus $E_j\ge E_m$ by negativity.
A component of $E_m$ mapping onto a prime $F$ of $Y$ would
force $R_j-\delta F$ to be pseudoeffective for some fixed
$\delta>0$ on a tail, contrary to $\alpha(R)=0<\alpha(F)$.

Choose $Z$ maximal under inclusion among the images of components
of all $E_m$, and choose $m$ for which it occurs. Every image lies
in a maximal one by dimension. Put $d=\operatorname{codim}_Y Z$.
The contribution at $Z$ to $(g_m)_*(E_m M_m^{d-1})$, computed
using general members of free multiples, is
\[
                      b_Z=E_m(-E_m)^{d-1}>0
\]
over the generic point of $Z$. Indeed $M_m$ and $-E_m$ agree
on fibers. On the normalized graph $-E_m$ is relatively ample
and some component of $E_m$ dominates $Z$ by maximality.
The projection formula preserves this degree on a resolution.

Pass to a smooth common resolution and base change to
$\operatorname{Spec}\mathcal O_{Y,\eta_Z}$. By maximality, every
component of $E_m$ or $E_j$ still present lies in the closed
fiber. For $d$ such divisors we take the degree over $\kappa(Z)$
by restricting the other $d-1$ factors to each prime in the first.
These primes are proper of dimension $d-1$ over $\kappa(Z)$.
The degree is symmetric. Indeed two distinct primes meet properly
on the regular model over the local base, and repeated factors use
their restricted line bundles. Thus
\[
 E_j(-E_j)^{d-1}-E_m(-E_m)^{d-1}
 =(E_j-E_m)\sum_{a=0}^{d-1}(-E_j)^a(-E_m)^{d-1-a}\ge0
\]
by effectivity and relative nefness. Consequently, as effective
cycles obtained from the free systems,
\begin{equation}\label{cp:mult}
               (g_j)_*(E_j M_j^{d-1})\ge b_Z[Z]
                                \qquad(j\gg1).
\end{equation}

By relative interior choose $b_0>0$ with $b_0L-R$ pseudoeffective.
For a fixed very ample $A$ take $\delta_j\downarrow0$ with
$\delta_jA-(R_j-R)$ ample. Both $E_j$ and $M_j$ are then bounded
above in the pseudoeffective order by the pullback of
$N_j=b_0L+\delta_jA$. In \eqref{cp:mult} replace $E_j$ first and
then each nef factor $M_j$ by this upper bound. At each stage
the other factors are nef, so
\[
                    b_Z L^{4-d}Z\le L^{4-d}N_j^d=o(1).
\]
Thus no maximal center is a point, each maximal curve has degree
zero, and each maximal surface has $L$-square zero.

To exclude a maximal surface of rank one, form numerical curve
classes on $Y$ by
\[
 \gamma_j=(g_j)_*(L M_j^2),\qquad
 \beta_j=(g_j)_*(L E_j M_j).
\]
Since $(g_j)_*E_j=0$, the projection formula yields
\[
 LR_j^2=(g_j)_*(L\,g_j^*R_j\,M_j)=\gamma_j+\beta_j .
\]
Here $\gamma_j$ is nonnegative on the
pseudoeffective cone, while $\beta_j$ is a nonnegative combination
of classes $LZ_i$ for surface images $Z_i$ of components of $E_j$.
All these surface images are maximal, since there are no divisorial
images. Thus $L^2 Z_i=0$ for each of them and $\beta_j(L)=0$.
In particular both belong to the closed cone of curves and their
degrees against $A$ are bounded. Every limit of $\gamma_j$ vanishes
at $L$, since $L^2R_j^2\to L^2R^2=0$. By the uniqueness of the
supporting functional, it is a multiple of $\alpha$. By
Lemma~\ref{r2:quartic}, $LR^2$ is also a multiple of $\alpha$.
Thus every limit of $\beta_j$ is a multiple of $\alpha$. But
Lemma~\ref{cp:rational} says that $\beta_j$ vanishes on $S_W$, and
$\alpha|_{S_W}\ne0$. It follows that $\beta_j\to0$. A maximal
surface $Z$ of rank one would give $\beta_j A\ge b_Z LAZ>0$
by \eqref{cp:mult}, a contradiction. All maximal centers have
rank zero, which proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{cp:main}]
It remains to prove $B(R,s)=0$ for $R\in\cP$ and $s\in S_L$ in
the tangent case. Choose the approximation of Lemma~\ref{cp:approx}.
Write $p_m:U_m\to X$ and $g_m:U_m\to Y$ for the maps, and suppress
pullbacks as before. Every component of $E_m$ has numerically
trivial restriction of $L$, and hence of each $s\in S_L$ since
restriction is rational. Fix $\eps>0$ and use \eqref{cp:perturb}
to fix a nef class $H=TL+s+\eps A$. On $U_m$ put
$I=H(M_m+L)$ and $J=L$. Then
\[
 IJ^2\ge \eps\alpha(A)>0,\qquad K_{U_m/X} IJ=0 .
\]
For the second equality replace $M_m$ by $g_m^*R_m-E_m$.
Three factors from $Y$ give zero by exceptionality. The remaining
term vanishes by numerical triviality of $L$ on the support of $E_m$.
By Lemma~\ref{cp:slopes} we obtain
\[
 B(H,R_m+L)\ge p_m^*c_2(X)H E_m
             =\eps\, p_m^*c_2(X) A E_m .
\]
The coefficient of $\eps$ is bounded independently of $m,T,\eps$.
In fact the pushforwards $\overline E_m$ to the fixed resolution $U$
are effective and bounded above by $q^*R_m$ in the pseudoeffective
order. Their classes are bounded by taking degrees against a fixed
ample class there, and the coefficient is $c\,q^*A\,\overline E_m$.

First let $m\to\infty$ for the fixed $H$. By \eqref{cp:first} we
have $B(L,R)=B(L,L)=B(L,s)=0$. We obtain $B(s,R)\ge-C\eps$ for
a constant independent of $\eps$. Now let $\eps\downarrow0$ and
repeat with $-s$. This proves the vanishing, and \eqref{cp:second}
follows because $\cP$ spans $W$. The assertion about $\Phi$ follows
from the two identities and symmetry of $B$.
\end{proof}

\begin{corollary}\label{cp:original}
Let $D$ be nef on the smooth fourfold $X$, with $h^{2,0}(X)=0$,
$\nu(D)=3$ and
$c_2(X)D^2=0$. Suppose the contraction of
Proposition~\ref{r2:low} gives a marking $Y$ with no null primes,
$p^*D=q^*L$ and $Y$ admitting no quasi-\'etale abelian cover. Then on
a rational subspace of $N^1(X)_\R$ containing $W_D$ there is a
rational linear map with image of $W_D$ of dimension at most one
through which $D^3$ factors by a real linear functional.
\end{corollary}
\begin{proof}
For the pushforward $\pi$ of Proposition~\ref{r2:low}, we have
$W_D=\pi^{-1}(W)$ and $D^3=\alpha\pi$. Corollary~\ref{r2:disk}
gives the relative interior and span hypotheses.
If $\alpha|_{S_W}=0$, then $D^3$ vanishes on $\pi^{-1}(S_W)$
and we take the zero map there. Otherwise apply
Theorem~\ref{cp:main} and use $\Phi\pi$ on $\pi^{-1}(S_W)$.
In either case the domain is rational and contains $W_D$.
\end{proof}

\section{A pencil or an abelian quotient when \texorpdfstring{$c_2(X)D^2=0$}{c\unichar{"2082}(X)D\unichar{"00B2}=0}}

\label{ze:section}

We continue to write $\alpha_D=D^3$, $K_D=\ker\alpha_D$ and
$W_D=\operatorname{rad}(D^2(-)(-)|_{K_D})$. The distinction between
the two ends of the birational construction is important here. We
estimate the distance to $W_D$ on the initial smooth fourfold. We
apply the bounds for twisted tensors on a single final model, where
every prime has positive degree. No comparison between the second
Chern numbers at these two ends is needed.

\begin{lemma}\label{ze:lattice}
Let $X,D$ satisfy the hypotheses of Lemma~\ref{r2:estimate}. Suppose
there are a rational subspace $V_0\subset N^1(X)_\R$ containing
$W_D$, a rational linear map $T:V_0\to U$ to a finite-dimensional
space with rational structure, and a real linear functional $d$ on
$U$ such that
\[
 \alpha_D|_{V_0}=d\circ T,\qquad \dim T(W_D)\le1.
\]
Fix a norm on $N^1(X)_\R$. For each $C>0$ there are arbitrarily
large integers $j$ for which, with $t=2^j$, no numerical integral
Cartier class $M\in\operatorname{Psef}(X)$ satisfies
\begin{equation}\label{ze:small}
 \|M\|\le Ct,\qquad 0<\alpha_D(M)\le Ct^{-3}.
\end{equation}
\end{lemma}

\begin{proof}
Otherwise choose such a class $M_j$ for every sufficiently large
$j$. Lemma~\ref{r2:estimate} gives
\[
 \operatorname{dist}(M_j,W_D)^2
 \le C_1\alpha_D(M_j)\|M_j\|=O(t^{-2}).
\]
The image of the numerical Cartier lattice in the quotient by $V_0$
is discrete, so $M_j\in V_0$ on a tail. Put $y_j=T(M_j)$ and
$\ell=T(W_D)$. Rationality places the $y_j$ in a fixed lattice in
$U$. We have
\[
 \|y_j\|=O(t),\qquad \operatorname{dist}(y_j,\ell)=O(t^{-1}),
 \qquad 0<d(y_j)\le Ct^{-3}.
\]
In particular $\ell$ is a line, since nonzero lattice vectors have
length bounded away from zero. Also $d$ vanishes on $\ell$.

Write $y_j$ as a vector in $\ell$ plus an error of size $O(t^{-1})$.
The same estimates hold with $2t$ for $y_{j+1}$, so the lattice
vectors $y_j\wedge y_{j+1}$ are bounded. If infinitely many are
nonzero, a fixed nonzero exterior product occurs infinitely often.
All corresponding pairs span the same plane, which contains $\ell$
by convergence of the directions in projective space. On this plane
$d$ is nonzero with kernel $\ell$. The distances of both vectors
from $\ell$ are therefore $O(t^{-3})$, and the exterior product is
$O(t^{-2})$, a contradiction. Thus all sufficiently late $y_j$
lie on a single rational line. The values of $d$ on the lattice in
that line form a discrete group, again contradicting the strictly
positive values tending to zero.
\end{proof}

\begin{theorem}\label{ze:pencil}
Let $X$ be a smooth complex projective fourfold with $K_X\sim0$ and
$h^1(\OO_X)=h^{2,0}(X)=0$. Let $D$ be a nef real class with
$\nu(D)=3$ and $c_2(X)D^2=0$. At least one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item There is an integral Cartier divisor $M$ on $X$ with
      $D^3M=0$ and $h^0(X,M)\ge2$.
\item There is a birational contraction morphism $f:X\to Y$ onto
      a $\Q$-factorial canonical fourfold admitting a finite
      quasi-\'etale cover by an abelian variety, and $D=f^*L$ for a
      nef real class $L$ whose restriction to every positive-dimensional
      proper integral subvariety of $Y$ is big.
\end{enumerate}
In particular, if $D\in R_h\setminus C^+$ for a strictly positive
integral height $h$ on the nef cone, then (i) holds.
\end{theorem}

\begin{proof}
Suppose (i) fails. Apply Proposition~\ref{r2:projection} and denote
the resulting birational contraction by $f:X\dashrightarrow Y$.
Write $\pi=f_*$ and $L=\pi D$. Then $K_Y\sim0$, $L$ is nef of
numerical dimension three, and
\begin{equation}\label{ze:target}
 \alpha_L(G)>0\quad\text{for every prime }G\subset Y,\qquad
 \alpha_D=c\,\alpha_L\circ\pi\quad(c>0).
\end{equation}
Here and below $Y$ is fixed. In particular, we may choose a common
resolution $X\xleftarrow{p}V\xrightarrow{q}Y$ once and for all.

\smallskip\noindent\emph{The rational projection on the source.}
For now suppose $Y$ has no finite quasi-\'etale abelian cover.
If a prime on $X$ has restriction rank two,
Proposition~\ref{r2:projection}(ii) supplies the map in
Lemma~\ref{ze:lattice} on $V_0=N^1(X)_\R$. Otherwise the contraction
is the one in Proposition~\ref{r2:low} and the pullbacks of $D$
and $L$ agree. In particular the marked Chern intersection is
\[
 p^*c_2(X)(q^*L)^2=p^*c_2(X)(p^*D)^2=c_2(X)D^2=0 .
\]
Corollary~\ref{cp:original} then supplies the rational linear map
on a rational subspace containing $W_D$. Thus the
hypotheses of Lemma~\ref{ze:lattice} hold in either case.

\smallskip\noindent\emph{Integral classes on the target.}
The rational map of vector spaces $\sigma=p_*q^*$ sends
pseudoeffective classes to pseudoeffective classes and
$\pi\sigma=1$. Indeed an effective $\Q$-Cartier divisor pulls back
effectively, and no prime over $X$ exceptional for $p$ can dominate
a prime of $Y$, since $f$ extracts no divisors. These statements
extend by linearity and continuity as appropriate. There is a
single integer $m>0$ for which $m\sigma$ takes every integral Weil
class on $Y$ into the numerical Cartier lattice of $X$. In fact
$\operatorname{Pic}(X)$ is finitely generated since $h^1(\OO_X)=0$,
and surjects onto $\operatorname{Cl}(Y)$ by pushforward. Clear the
Cartier indices of finitely many generators on the $\Q$-factorial
variety $Y$. The target in Proposition~\ref{r2:projection}
is projective, $\Q$-factorial and canonical with $K_Y\sim0$.
By \eqref{ze:target} the linear functional $\alpha_L$ is
positive on every prime divisor. Applying
Theorem~\ref{rat:effectivity} to a nonzero rational pseudoeffective
class gives a nonzero effective rational representative, so
Corollary~\ref{rat:kernel} yields
\begin{equation}\label{ze:strict}
 0\ne G\in \operatorname{Psef}(Y)\cap N^1(Y)_\Q
 \quad\Longrightarrow\quad \alpha_L(G)>0.
\end{equation}

By Lemma~\ref{cp:hol}, $Y$ has standard restricted holonomy
$\SU(4)$. Proposition~\ref{defectzero} applies, since rational
singularities give $h^1(\OO_Y)=h^1(\OO_X)=0$. For every large
$t$ it gives a nonzero integral pseudoeffective Weil class $G_t$
of norm $O(t)$ with $\alpha_L(G_t)=O(t^{-3})$. By
\eqref{ze:strict} this degree is strictly positive. For
$M_t=m\sigma(G_t)$ the fixed linear map gives $\|M_t\|=O(t)$ and
\[
  0<\alpha_D(M_t)=mc\,\alpha_L(G_t)=O(t^{-3})
\]
by \eqref{ze:target}. Thus a single constant in \eqref{ze:small}
works at every sufficiently large dyadic scale, contradicting
Lemma~\ref{ze:lattice}.
This treats both possibilities for $\widehat c_2(Y)L^2$.

\smallskip\noindent\emph{Positivity on the abelian quotient.}
Consequently there is a finite quasi-\'etale cover $\rho:A\to Y$
by an abelian fourfold. The class $\rho^*L$ is represented by a
translation-invariant semipositive Hermitian form with kernel a
complex line $U\subset\operatorname{Lie}(A)$. The Zariski closure
of $\exp U$ is all of $A$. Otherwise it is a proper abelian
subvariety, and the pullback of a very ample divisor from the
positive-dimensional quotient pairs to zero with $(\rho^*L)^3$,
since both forms annihilate $U$. Pushing down again contradicts
\eqref{ze:target}.

If $\rho^*L$ were not big on a positive-dimensional proper integral
subvariety $B$ of $A$, its top power there would vanish. Its
nonnegative volume density must then vanish throughout $B_{\reg}$,
so $U$ is tangent to $B$ at every smooth point. The flow of the
constant vector field thus preserves $B$ locally. More explicitly,
for each smooth point $x$ the holomorphic map
$U\to A$, $u\mapsto x+\exp u$, maps a neighborhood of zero into
$B$, hence all of $U$ into $B$ by analytic continuation. Density
gives a contradiction. Finite pullback now proves the assertion
about all proper subvarieties of $Y$. In particular $L$ is strictly
nef.

\smallskip\noindent\emph{Excluding the last change of the nef class.}
Whenever a nef class on a normal projective model agrees with $L$
after pullback to a common resolution, the map of that model to $Y$
is a morphism. In fact, each fiber of the resolution over the model
has point image in $Y$. Otherwise a curve in the fiber would map
onto a curve of positive $L$-degree. Connectedness of the fibers
and normality of the model give descent.

If the construction of Proposition~\ref{r2:projection} changed the
nef class along a segment, take its last such segment on $T_0$,
with endpoints $P_0$ and $P_1=P_0+bF$, $b>0$, $F$ a prime.
The preceding observation gives a morphism $g:T_0\to Y$ with
$P_1=g^*L$ and $F$ exceptional. By
Proposition~\ref{r2:projection}(ii), $F$ is the
only exceptional prime of $g$. For an ample Cartier divisor $H$
on $T_0$ the difference $H-g^*g_*H$ is therefore a multiple
of $F$, using $\Q$-factoriality of $Y$. It is $g$-ample and
exceptional, hence a strictly negative multiple by negativity.
Thus $-F$ is $g$-ample, and so is $P_0=g^*L-bF$.

Put $r=\dim g(F)$. The cycle $g_*(P_0^{3-r}F)$ is a strictly
positive multiple of $[g(F)]$, by relative ampleness.
Therefore
\[
 P_1^r P_0^{3-r} F>0,
\]
using the positivity of $L^r$ on $g(F)$ when $r>0$. On the other
hand the midpoint is nef and has fourth power zero. Its binomial
expansion therefore gives $P_1^jP_0^{4-j}=0$ for every $0\le j\le4$.
It follows that
\[
 bP_1^rP_0^{3-r}F=P_1^{r+1}P_0^{3-r}-P_1^rP_0^{4-r}=0,
\]
a contradiction.
There was no change of the nef class. Thus $p^*D=q^*L$, and the
same descent gives $f:X\to Y$ and $D=f^*L$, as asserted in (ii).

Finally the base of (ii) has a rational polyhedral covering by
Proposition~\ref{ds:finite}. If $D$ is reduced, Corollary~\ref{ds:height}
puts $D$ in $C^+$, proving the last assertion.
\end{proof}

\section{Excluding \texorpdfstring{$\nu(B)=3$}{\unichar{"03BD}(B)=3} for classes dominating \texorpdfstring{$D$}{D}}\label{case:three}

We now return to the height-minimizing class $D$ with $n(D)=4$.
The following result excludes $(\nu(D),n(D))=(3,4)$ by taking
$B=D$. Its full strength will be needed when $\nu(D)=2$.

\begin{proposition}\label{fin:three}
In Lemma~\ref{fin:dominate}, assume $K_X\sim0$ and
$h^1(\OO_X)=h^{2,0}(X)=0$. No nef $B\ge_{\rm nef}cD$, $c>0$,
can have numerical dimension three.
\end{proposition}
\begin{proof}
Suppose such a $B$ exists. Its nef dimension is four and its
minimal face contains no nonzero rational class. The Chern number
$c_2(X)B^2$ is nonnegative by Section~\ref{pre:norm}. If positive,
Proposition~\ref{defect} supplies a covering family of surfaces
of $B^2$-degree zero. Theorem~\ref{fb:family} gives a nonzero
rational nef class in $\mathcal F_B$, a contradiction.

For zero Chern number apply Theorem~\ref{ze:pencil}. In case (i)
remove the common fixed divisor of two independent sections.
The residual pencil has no fixed prime component and still has
$B^3$-degree zero, since both the fixed and the residual parts
are effective and $B$ is nef. The last assertion of
Theorem~\ref{fb:family} gives the same contradiction. In case (ii)
write $B=f^*B_Y$. For every curve $C$ contracted by $f$ we have
$0\le cDC\le BC=0$. Set $D_Y=f_*D$ using $\Q$-factoriality.
The difference $D-f^*D_Y$
is exceptional and relatively numerically trivial, hence zero by
negativity with both signs. Lifting curves proves nefness of $D_Y$.
Theorem~\ref{ze:pencil} gives a canonical target $Y$. The
pushforward of a volume form on $X$ has zero divisor on $Y$,
so $K_Y\sim0$. The target has the
covering property by Proposition~\ref{ds:finite}. The morphism
$f$ has connected fibers by normality. Thus Corollary~\ref{ds:height}
applied to $D=f^*D_Y$ gives $D\in C^+$, again impossible.
This use of height minimality
concerns the original class $D$ alone.
\end{proof}

\paperpart{Birational reduction for \texorpdfstring{$\nu(D)=2$}{\unichar{"03BD}(D)=2} and \texorpdfstring{$n(D)=4$}{n(D)=4}}{$\nu(D)=2$, $n(D)=4$ \quad Birational reduction}\label{part:two}

Here the quadratic form $D^2(-)(-)$ is retained under the
birational steps. The first task is to show that the primes on
which the numerical dimension drops can all be contracted with
the nef ray fixed. We then analyze the mixed form on the resulting
model and the image of the smallest rational subspace containing
the transformed class. Proposition~\ref{fin:three} will apply to
the numerical dimension three perturbations that occur in this
analysis.

\section{Vanishing of \texorpdfstring{$c_2(X)D^2$}{c\unichar{"2082}(X)D\unichar{"00B2}} and the big cone}\label{coversec}

Let us work on a smooth projective fourfold $X$ with $K_X\sim0$ and a fixed
very ample $A$. A covering family means a family of integral
subvarieties with dominant evaluation map. We say that a nef real
class $D$ has maximal nef dimension if every curve through a very
general point has positive $D$-degree.

By Lemma~\ref{sq:mixed}, if $n(D)=4$ and $\nu(D)=2$ then
$c_2(X)D^2=0$.

\subsection{The big cone in numerical dimension two}\label{tangsec}
The jet calculation used in Lemma~\ref{sq:mixed} also works
along a fixed prime. This gives a useful way to pass from the smooth
model to any model reached by steps trivial on the given divisor.

\begin{proposition}\label{tangent}
Suppose $D$ has maximal nef dimension and numerical dimension two.
Set $R(x,y)=D^2xy$, $z=R(A,-)$,
$\cC=\{x:R(x,x)>0,\ z(x)>0\}$. Then
\begin{enumerate}[label=(\roman*)]
\item $D^2E^2\ge0$ for every prime $E$. If $E$ is covered by
$D$-trivial curves then $z(E)=0$.
\item $\operatorname{Big}(X)+\R D=\cC$. Each $x\in\cC$ has
$x+dD$ equal to a movable class plus a nonnegative combination
of primes with $z(E)=0$ for some $d$.
\item Consider a finite succession of birational steps with
$\Q$-factorial targets, each a step for some klt pair and trivial
for the current transform of $D$. The boundary may change between
steps. The original form $R$ is the pullback of the corresponding
form on each target by numerical pushforward. The big-cone
equality and (i) hold on each target for the transformed nef class.

\end{enumerate}
\end{proposition}
\begin{proof}
Use the rational $L_k=kD+A_k$ in Section~\ref{pre:symbols}, with
$A_k$ in a fixed compact subset of the ample cone. Write $m,l,a$
as there, $p=2l+1$ and choose a nonzero complete $p$-jet determinant
$G_k$ of $mL_k$. If $z(E)>0$, its order $r_k$ along $E$ satisfies
\[
 \frac{r_k}{a}\le \frac{mR_p}{a}\frac{z(A_k)}{z(E)}
 =O_E(m/l)\to0 .
\]
If $D$-trivial curves cover $E$, fix a covering family of them on
$E$. Their $L_k$-degrees are bounded, so at a general smooth point
of $E$ the Seshadri constants of $L_k$ are bounded. Apply the
order estimate in Lemma~\ref{det} with $t=p/m$. Its deficit proof
is uniform when $tm=p$ grows, and bounds every nonzero complete
determinant of this order. It gives $r_k\ge c p R_p$, contradicting
$r_k/a\to0$.

Still assuming $z(E)>0$, take any point in the smooth open
stratum of $E$ where the determinant has order $r_k$. Over
this point, in every direction some two-point symbol has
ordinary order at most $r_k$ by the ideal containment in
Section~\ref{pre:symbols}. On $Z=\PP_X(\Omega_X^1)$ fix a very
ample $T=\xi+\pi^*H$ and the subbundle inclusion
$\Omega_Z^1\hookrightarrow\OO_Z(bT)^{\oplus q}$ constructed there.
On any integral curve $\Gamma$ through that direction, the first
nonzero ambient derivative along its generic point has order
$r\le r_k$. It gives a nonzero section on the normalization with
values in the symbol line tensored by the $r$-th symmetric power
of the ambient cotangent bundle. Indeed all lower derivatives
vanish identically along the curve. Consequently
\[
 \big(a\xi+2mR_l\pi^*L_k+b r_k T\big)\Gamma\ge0 .
\]
For a curve in $X$ meeting the specified open stratum of $E$,
this tests every horizontal curve on the projectivization over
its normalization, since all directions were allowed. Vertical
curves have positive degree. Thus the restricted $\Omega_X^1$
becomes nef after the rational twist
$\Theta_k=(2mR_l L_k+b r_k H)/(a+b r_k)$, also under finite
pullback. Since $\det\Omega_X^1$ is trivial, taking the third exterior
power gives nefness of the restricted $T_X$ after twist
$3\Theta_k$.

On a resolution $j:W\to E\subset X$ differentiation gives a
generically nonzero map $j^*T_X\to j^*\OO_X(E)$. On general
complete intersection curves it has a line bundle image with
degree at most that of the target. The dual nef estimate just
proved bounds that degree below by the negative of the degree
of $3j^*\Theta_k$. Passing by continuity to two factors $j^*D$
gives $D^2E^2\ge-3D^2 E\Theta_k=o(1)$ since $D^3=0$. If $z(E)=0$,
$D^2$ restricts numerically to zero on $E$ by nefness and the
ample mass test. This proves (i). In particular the pseudoeffective
cone maps into the closed future cone by mixed index.

At each step choose a basis of Cartier classes for the hyperplane
annihilating the contracted ray. These classes descend by
\cite[Theorem~1.1(4)(iii)]{FujMMP} for the contracting klt pair.
Thus the nef class descends by real linearity and, in a flip,
pulls back to the other side. The volume form on the smooth source
has zero divisor on each target because no step extracts a divisor.
Its pullback to a common resolution has effective divisor, so the
targets have trivial canonical class and canonical singularities.
For a small $D$-trivial step the common contraction center has
dimension at most one. The square of the pullback of $D$, descending
from that center's ambient base, kills every exceptional correction
on the graph. For a divisorial step the contracted prime is covered
by $D$-trivial curves. Transport this covering family back to the
smooth source by strict transform. This is possible at a general
point of the prime since earlier steps extract no divisors, and
common pullbacks preserve the degrees. Thus $D^2$ restricts to zero
on the prime, and the same graph calculation works. This proves compatibility of $R$ inductively.
For a surviving prime the sign of its square is therefore
preserved. If its transform is covered by curves of degree zero,
the same strict-transform argument shows its class on $X$ is
in the radical of $R$. Thus (i) holds on each target.
Numerical pushforward is surjective, as each target prime has
a strict transform. It maps the pseudoeffective cone onto the
pseudoeffective cone, since pulling back to a common resolution
and pushing to the source supplies a pseudoeffective lift.
Taking interiors gives the same assertion for big classes.

For $x\in\operatorname{Big}(X)+\R D$ choose $b$ with $J=x+bD$
big. Lemma~\ref{pre:perturb} gives a program for $D+uJ$ consisting
of $D$-trivial steps, with $D'+tx'$ big and nef on the final model
for all small $t>0$. As each step is negative for $J$ and
trivial for $D$, negativity gives on a graph $p,q$ the equality
$p^*(D+tx)=q^*(D'+tx')+F_t$, with $F_t$ effective and exceptional
over the new model. After pushing down to $X$ and dividing
by $t$, the first term is movable by approximating the nef
class on the target by rational ample classes and pushing
down their free pullbacks. Every prime in the remaining
effective term is contracted, hence annihilated by $z$.

The image of the pseudoeffective cone in the nondegenerate
quotient of $R$ lies in the closed future cone by (i).
The image of the big cone is open and thus lies in its
interior. Hence $\operatorname{Big}(X)+\R D\subseteq\cC$.
Suppose this open cone had a boundary point $x$ in $\cC$.
Then $x_\epsilon=x+\epsilon A$ lies inside for every
$\epsilon>0$. For each fixed $\epsilon$ choose one of the
preceding programs, which works for all sufficiently small $t$.
Set $G_t=q^*(D'+t x'_\epsilon)$, $H=p^*A$ and $A'=q_*H$.
By projection and compatibility of $R$,
\[
 G_t^4=6t^2R(x_\epsilon,x_\epsilon)+O_\epsilon(t^3),\qquad
 G_t^3H=(D'+t x'_\epsilon)^3 A'
       =3tR(x_\epsilon,A)+O_\epsilon(t^2).
\]
Consequently
\[
 G_t^4-4\epsilon t G_t^3 H
 =6t^2\big(R(x,x)-\epsilon^2R(A,A)\big)+O_\epsilon(t^3).
\]
Choose $\epsilon$ first and then $t$ small. The algebraic Morse
inequality \cite[Proposition~3.3]{BFJVol} makes $G_t-\epsilon t H$ big. Adding $F_t$ makes
$p^*(D+tx)$ big, a contradiction. Connectedness gives equality.
Push down using the cone surjectivity above to finish (ii) and (iii).
\end{proof}

On a target $Y$ write $R(x,y)=L^2xy$, $K=\ker R$ and denote the
quotient map by $\pi$. The future cone is the component of the
positive cone in the quotient containing $\pi A$.

\begin{corollary}\label{future}
Let $Y,L$ be a target as in Proposition~\ref{tangent}, and suppose
$L^2AF>0$ for every prime on $Y$ and a very ample $A$ there.
Then $LK^3=0$ and for every $k\in K$ there is a vector $u_k$
in the closed future cone with $R(u_k,\pi v)=-Lk^2v$ for all $v$.
If $J$ is future timelike and nonnegative
on all $L$-trivial curves, $L+tJ$ is big and nef for small $t>0$.
\end{corollary}
\begin{proof}
On the resolution of each $F$ the form $LFxy$ has at most one
positive direction and $L$ is a nonradical isotropic vector.
Hence $LFk^2\le0$ for $k\in K$. The functional $-Lk^2$ is
nonnegative on the pseudoeffective cone and kills $L$. By the
big-cone equality it is nonnegative on the future cone, annihilates
$K$, and is represented by a future vector by self-duality.
Polarizing gives $LK^3=0$. For the last assertion use
$J+cL$ big for $c\gg1$ and Lemma~\ref{pre:bigdirection}.
\end{proof}

\section{Preserving the nef ray while contracting primes with \texorpdfstring{$\nu(D|_T)\le1$}{\unichar{"03BD}(D|T) \unichar{"2264} 1}}

\label{ct:sec}

Let $X$ be a smooth projective fourfold with $K_X\sim0$ and
$h^1(X,\OO_X)=0$. Let $D$ be a real nef class with
$\nu(D)=2$ and $n(D)=4$. For a very ample divisor $A$ write
$\gamma=D^2A\in N_1(X)_\R$. A prime divisor $T$ satisfies
$\gamma T=0$ precisely when $\nu(D|_T)\le1$. We assume in this
section that there is no covering family of prime divisors of
$\gamma$-degree zero. Here covering means that the union of the
members is dense in $X$.

\begin{theorem}\label{ct:contraction}
There are finitely many primes of $\gamma$-degree zero. Denote
their reduced sum by $E$ and fix a sufficiently small rational
$\eta>0$. At every stage of a $(K_X+\eta E)$-minimal model program
consisting of $D$-trivial steps, if the transform of $E$ is nonzero
there exists a further negative extremal ray trivial for the
transform of $D$. Such a program continued until the transform of
$E$ vanishes gives a birational contraction
$\phi:X\dashrightarrow Y$ without extractions. Here $Y$ is projective,
$\Q$-factorial and canonical, $K_Y\sim0$ and $h^1(Y,\OO_Y)=0$.
For $L=\phi_*D$ and a common resolution
$X\xleftarrow{p}W\xrightarrow{q}Y$ we have
\[
 p^*D=q^*L,\quad L\ \text{nef},\quad
 \nu(L)=2,\quad n(L)=4,\quad
 \nu(L|_G)=2\quad\text{for every prime }G\subset Y.
\]
The equality is numerical. The primes contracted by $\phi$ are
precisely the components of $E$.
\end{theorem}

The choice of a ray matters here. Moving $D$ by a divisor that
will eventually be contracted can preserve its final pushforward
while changing its pullback on the graph. We prove the existence
of a ray for the original class by studying the other boundary
of a two-dimensional section of the nef cone.

\subsection{Finiteness and the invariants of the program}

\begin{lemma}\label{ct:finite}
The classes of the primes of $\gamma$-degree zero are linearly
independent. In particular their number is at most $\rho(X)$.
\end{lemma}

\begin{proof}
A dependence among finitely many of the classes can be taken
integral. Since each prime has positive ample degree, the relation
gives two nonzero effective divisors with disjoint sets of
components and the same numerical class. Numerically trivial
line bundles on $X$ are torsion since $h^1(X,\OO_X)=0$.
Passing to a common multiple, the two divisors therefore generate
a pencil without a fixed divisor. Every component of every member
has $\gamma$-degree zero, by nonnegativity on effective divisors.
Take the geometric generic components and spread them out after
a finite base change of the parameter curve. At least one such
family dominates $X$, since the pencil covers $X$ and the geometric
generic member has only finitely many components. This contradicts
the hypothesis.
\end{proof}

We shall use the following consequence of numerical semiampleness
\cite[Corollary~1.2]{NSA}. On a projective klt variety with
$\Q$-linearly trivial canonical class, a nonzero rational nef
numerical class is represented up to a positive multiple by a
base-point-free Cartier divisor with positive-dimensional image.
In particular on $X$ there is no such class annihilated by
$\gamma$. Otherwise varying hyperplane sections on the image
would give infinitely many primes of degree zero.

Fix $\eta$ making $(X,\eta E)$ klt. Denote a current model by
$M$, and the transforms of $D,E$ by $B,E_M$. Every negative
ray is represented by curves in $\operatorname{Supp}E_M$, since
$K_M\sim0$. Its contraction is birational.
The negative ray is rational by the cone theorem for the current
klt pair $(M,\eta E_M)$, so its annihilator is defined over $\Q$.
For a $B$-trivial ray,
$B$ descends by \cite[Theorem~1.1(4)(iii)]{FujMMP}, applied to
a Cartier basis of the hyperplane annihilating the ray.
The descended class is nef by lifting curves and is pulled
back on the other side of a flip.
Thus on a common resolution the two pullbacks agree at every
step. We use the cone and contraction theorems
\cite[Theorem~1.1]{FujMMP} and the existence of klt flips
\cite[Corollary~1.4.1]{BCHM} throughout.

Each step preserves $\Q$-factoriality and klt singularities of the
pair. A rational volume form with zero divisor remains so since
no divisor is extracted. Thus $K_M\sim0$ and the underlying variety
is canonical by integrality of the discrepancies. Rational
singularities preserve the vanishing of $h^1(\OO)$. Equality of
pullbacks preserves the numerical dimension on the ambient variety
and on each surviving prime, by restricting to the common strict
transform and using birational invariance for nef classes. It also
preserves maximal nef dimension, by testing curves through very
general points in the isomorphism locus on a common resolution.
Consequently
\begin{equation}\label{ct:invariants}
 \nu(B)=2,\qquad n(B)=4,\qquad
 \operatorname{Supp} E_M
   =\bigcup_{\nu(B|_T)\le1}T ,
\end{equation}
where the union is over prime divisors. In particular the union
is finite. For every very ample $H$ on $M$ there is no nonzero
rational nef class annihilated by $B^2H$, by the same numerical
semiampleness argument on $M$.

\subsection{What happens if there is no further trivial ray}

Suppose $E_M\ne0$ and no $B$-trivial extremal ray is
$E_M$-negative. Then $E_M$ is nonnegative on the entire face
$\overline{\operatorname{NE}}(M)\cap B^\perp$. Indeed the minimum
on a nonempty compact slice by $H=1$ is attained at an extreme
point of the slice, which generates an extremal ray of the full
cone. Write
\[
 E_M=\sum_i T_i+\sum_j Z_j,\qquad
 \nu(B|_{T_i})=1,\qquad B|_{Z_j}\equiv0 ,
\]
and put $Q(v,w)=BHv w$, $h(v,w)=H^2v w$.
The class $BHE_M$ is a limit of effective curve classes by ample
approximation on the components of $E_M$. Its $B$-degree vanishes
by \eqref{ct:invariants}, so $Q(E_M,E_M)\ge0$ by the face
inequality, including when $BHE_M=0$. Conversely the mixed index theorem makes
$Q$ negative semidefinite on $B^{\perp_Q}$, since
$Q(B,B)=0$ and $Q(B,H)>0$. Therefore
\begin{equation}\label{ct:zero}
                  Q(E_M,E_M)=0.
\end{equation}
Every $Z_j$ lies in the radical of $Q$. If there were no $T_i$,
all curves in the support of $E_M$ would be $B$-trivial, so
$E_M$ would be nef by the face inequality and effectivity.
This contradicts the exclusion of rational nef classes above.

Join distinct indices $i,i'$ by an edge when
$Q(T_i,T_{i'})>0$. The off-diagonal intersections are nonnegative,
since the two effective $\Q$-Cartier divisors have no common
component. For each connected component $I_a$ put
$F_a=\sum_{i\in I_a}T_i$. These sums are pairwise $Q$-orthogonal
and $Q(B,F_a)=0$. Their squares are thus nonpositive, and sum
to zero by \eqref{ct:zero}. We conclude that
\[
               Q(F_a,F_a)=Q(B,F_a)=0 \quad\text{for every }a.
\]
In particular $F_a\in\R B+\operatorname{rad}Q$, by passing to
the nondegenerate quotient of $Q$.

Apply Lemma~\ref{fc:projection} and Theorem~\ref{fc:face} to
project each $F_a$ orthogonally for $h$ away from the $Z_j$.
We obtain
\[
 U_a=F_a+\sum_j b_{aj}Z_j,\qquad U_a|_{Z_j}\equiv0,\qquad
 U_a\in\operatorname{span}\mathcal F_B .
\]
Here $\mathcal F_B$ is the minimal nef face containing $B$.
All $b_{aj}$ are nonnegative rational numbers. Indeed the
matrix $(h(Z_j,Z_k))$ is rational negative definite with
nonnegative off-diagonal entries, and $h(F_a,Z_k)\ge0$.
For any such matrix $C$ the inverse of $-C$ has nonnegative
entries and positive diagonal, by the convergent series
$\lambda^{-1}\sum_{r\ge0}(I+C/\lambda)^r$ for $\lambda$
sufficiently large. When the list of $Z_j$ is empty we take
$U_a=F_a$.

For $V\in\operatorname{span}\mathcal F_B$, the restriction
$V|_{T_i}$ is numerically proportional to $B|_{T_i}$ by
Theorem~\ref{fc:face}. The proportionality factors of adjacent
vertices agree, as is seen by testing both on the cycle
$HT_iT_{i'}$ of positive $B$-degree. Write $d_a(V)$ for the
common factor in $I_a$. Since $V|_{Z_j}\equiv0$, we have
\begin{equation}\label{ct:block}
 h(V,U_a)=m_a d_a(V),\qquad
 m_a=\sum_{i\in I_a}h(B,T_i)>0 .
\end{equation}

\begin{lemma}\label{ct:negative}
The rational symmetric matrix $G=(h(U_a,U_b))_{a,b}$ is negative
definite. There is a nonzero effective rational divisor $U$ in
the span of $\mathcal F_B$ with $h(U,U)<0$ and
\begin{equation}\label{ct:restrictions}
 U|_{T_i}\equiv -m_a^{-1}B|_{T_i}\quad (i\in I_a),\qquad
 U|_{Z_j}\equiv0 .
\end{equation}
\end{lemma}

\begin{proof}
For $a\ne b$ we have $h(U_a,U_b)=h(U_a,F_b)\ge0$, since $U_a$
and $F_b$ have no common component. If the largest eigenvalue
of $G$ were nonnegative, maximizing the Rayleigh quotient and
taking coordinatewise absolute values would give a nonzero
vector $x\ge0$ with $Gx\ge0$. Imposing $\sum x_a=1$, these
rational linear constraints would have a rational solution.
For such a solution $V=\sum_a x_a U_a$ is effective and nonzero.
By \eqref{ct:block}, its restriction to every $T_i$ is nef.
It is trivial on all $Z_j$ and has nonnegative degree on every
curve outside its support. This makes $V$ a nonzero rational nef
class annihilated by $B^2H$, a contradiction.

Now take $x=(-G)^{-1}\mathbf{1}$, with $\mathbf{1}$ the column of
ones. All coordinates are positive rational numbers by the
inverse formula above. Then $U=\sum_a x_aU_a$ has negative
square and satisfies \eqref{ct:restrictions} by \eqref{ct:block}.
\end{proof}

Set
\[
 a_0=h(B,B)>0,\qquad b=h(B,U)>0,\qquad e=h(U,U)<0,\qquad
 t=\frac{a_0}{b+\sqrt{b^2-a_0e}} .
\]
Then $P_M=B-tU$ has $h$-square zero and
$h(B,P_M)=a_0-tb>0$. Since $P_M\in\operatorname{span}\mathcal F_B$,
this places it on the boundary of the positive component
in \eqref{fc:cone}. On each $T_i$ in block $I_a$ its restriction
is $(1+t/m_a)B|_{T_i}$ by \eqref{ct:restrictions}, and on each
$Z_j$ it vanishes. Hence $h(P_M,T_i)>0$ and $h(P_M,Z_j)=0$.
By \eqref{ct:invariants} these are all the prime inequalities
in Theorem~\ref{fc:face}. Thus $P_M\in\mathcal F_B$. It is
nonzero and nef with $P_M^2H^2=0$, so $\nu(P_M)=1$.

\subsection{Returning to the smooth fourfold}

Take a smooth common resolution $X\xleftarrow{u}V\xrightarrow{v}M$.
Since $P_M\in\mathcal F_B$ we have, for some $c_0>0$,
\[
 0\le_{\rm nef} v^*P_M\le_{\rm nef}c_0 v^*B=c_0u^*D .
\]
It follows that $v^*P_M$ has degree zero on every $u$-contracted
curve. For a divisor representative put $P=u_*v^*P_M$.
The difference $v^*P_M-u^*P$ is $u$-exceptional and relatively
numerically trivial, hence vanishes by the negativity lemma
applied with both signs. Thus $P$ is nef, belongs to
$\mathcal F_D$ and has numerical dimension one. The same
argument applied to $v^*U$ gives
\begin{equation}\label{ct:endpoint}
 D=P+tU_X,\qquad U_X=u_*v^*U\ge0,\qquad
 u^*U_X=v^*U .
\end{equation}
Indeed the relative triviality follows by subtracting the two
pullback identities. The divisor $U_X$ is rational and nonzero
since $X\dashrightarrow M$ extracts no prime divisor. This
argument gives descent across the entire sequence, including
the reverse direction of every flip.

\begin{lemma}\label{ct:degree}
For the classes in \eqref{ct:endpoint} we have
\[
 DP\simeq_{\rm div} cD^2,\qquad c=\frac{DPA^2}{D^2A^2}>0.
\]
Every $P$-trivial prime has $\gamma$-degree zero. Moreover
$\gamma U_X=0$, $P U_X A^2>0$ and $\R P$ is irrational.
\end{lemma}

\begin{proof}
The product formula \eqref{fc:prod} applies to $D,P\in\mathcal F_D$,
and $DPA^2>0$ by the index theorem since $D^2A^2>0$ and $P$ is
nonzero and nef. A $P$-trivial prime $G$ thus satisfies
$c\gamma G=DPAG=0$. Since $P$ is dominated by a multiple of $D$
in nef order, $\gamma P=0$. This excludes a rational ray by
numerical semiampleness and Lemma~\ref{ct:finite}. Substituting
$D=P+tU_X$ gives $\gamma U_X=0$ and $t P U_X A^2=DPA^2>0$.
\end{proof}

\subsection{Excluding the square-zero endpoint}

Apply Theorem~\ref{sq:base} to $P$. Its geometric conclusion
requires no height assumption. We obtain a morphism $r:X\to U$
with connected fibers, $P=r^*\ell$ and $\dim U=s=n(P)$.
Irrationality excludes $s=1$. Suppose $s=2$ and fix a very ample
divisor $J$ on $U$. Lemma~\ref{ct:degree} gives
\[
               cD^2(r^*J)^2=DP(r^*J)^2=0 .
\]
The last equality holds because $\ell J^2=0$ on the surface.
By the projection formula
$D^2(r^*J)^2=J^2(D|_F)^2$ for a general fiber $F$.
Choose a very general $x\in X$ through which every curve has
positive $D$-degree, with $r(x)$ in the smooth locus of $U$ over
which $r$ is smooth. Then $F=r^{-1}(r(x))$ is a smooth connected
surface with $K_F\sim0$ and $(D|_F)^2=0$. The rational class
$U_X|_F\equiv t^{-1}D|_F$ is nef. A semiample numerical
representative exists by \cite[Corollary~1.2]{NSA}. Its image
has dimension at most one by the vanishing of the square.
The fiber of its morphism through $x$ therefore contains a curve
through $x$ of $D$-degree zero, a contradiction.

For both remaining values $s=3,4$ let $\psi:X\dashrightarrow Z$
be the contraction of the $P$-trivial primes in
Lemma~\ref{sq:contract}. The variety $Z$ admits a finite
quasi-\'etale abelian cover. For $s=4$ this is Theorem~\ref{sq:flat}.
For $s=3$ the cover in Lemma~\ref{sq:split} is a product of an
elliptic curve and a threefold which is abelian by the same theorem.

Let $X\xleftarrow{p'}V'\xrightarrow{q'}Z$ resolve $\psi$.
Numerical pushforward $\psi_*=q'_*p'^*$ is well defined and
surjective. Indeed, a numerically trivial divisor on $V'$ equals
the pullback of its pushforward to either $\Q$-factorial base,
by relative negativity applied with both signs. The strict
transform of a divisor from $Z$ pushes forward to that divisor.
As $\psi$ extracts no divisor, for every class $v$ on $X$ the
difference $v-p'_*q'^*\psi_*v$ is a linear combination of
contracted primes. Thus these primes span $\ker\psi_*$.
By Lemma~\ref{ct:degree},
$\gamma$ annihilates them and induces a functional $\bar\gamma$
on $N^1(Z)_\R$. Taking strict transforms on $X$ shows that
$\bar\gamma$ is nonnegative on primes and vanishes on only
finitely many of them.
Since $PU_XA^2>0$, some component of $U_X$ is not $P$-trivial
and survives on $Z$. Thus $\psi_*U_X$ is a nonzero effective
rational divisor of $\bar\gamma$-degree zero. Its pullback to the
abelian cover is nef by translation, so $\psi_*U_X$ is nef.
By \cite[Corollary~1.2]{NSA} a positive multiple of its class
is represented by a base-point-free divisor with positive-dimensional
image. Its members yield infinitely many primes, each of
$\bar\gamma$-degree zero, a contradiction.

\begin{proof}[Conclusion of the proof of Theorem~\ref{ct:contraction}]
The endpoint forced by a failure of the program is impossible.
Hence a next step exists whenever $E_M\ne0$. Divisorial steps lower the
Picard number. An infinite program would therefore have a tail
of flips of a fixed projective $\Q$-factorial klt fourfold pair
and its transforms, with
$K_M+\eta E_M\sim_\Q\eta E_M\ge0$. This contradicts termination
of effective fourfold flips. Indeed \cite[Corollary~1]{NbHM}
applies directly to this pseudoeffective pair with rational
boundary and zero moduli part. In particular this use of
termination allows the prescribed choice of extremal rays.
At the last model \eqref{ct:invariants} excludes all primes
of restriction dimension at most one. For any prime $G$ on $Y$
we also have $L^3G=0$, since $G$ is $\Q$-Cartier and $\nu(L)=2$.
Thus $\nu(L|_G)=2$. Each divisorial step contracts a component
of the current boundary, and no such component survives.
The equality of pullbacks holds throughout.
\end{proof}

\section{Product covers and the null face of the mixed form}\label{pr:section}

Let $X$ be a smooth projective fourfold with $K_X\sim0$ and
$h^1(\OO_X)=h^{2,0}(X)=0$. Throughout this section $D$ is nef,
$\nu(D)=2$ and $n(D)=4$. Consider a finite succession
$X\dashrightarrow Y$ of $D$-trivial divisorial contractions and flips
between $\Q$-factorial canonical models with trivial canonical class.
Each step is taken for a klt pair as in
Proposition~\ref{tangent}(iii).
Here the nef classes on both sides of a flip come from its common
base. On a smooth common resolution we have
\[
       X\xleftarrow{p} W\xrightarrow{q}Y,\qquad p^*D=q^*L .
\]
In particular $\nu(L)=2$ and $n(L)=4$. For the latter assertion,
a covering family of curves of degree zero on either side would
give one on the other by strict transform. Let $A$ be very ample on
$Y$ and put
\[
     R(x,y)=L^2xy,\qquad Q(x,y)=LAxy,\qquad z(x)=L^2Ax .
\]
We first record a comparison that also applies before the last
divisorial contraction.

\begin{lemma}\label{pr:chern}
At every stage of the succession one has
$\widehat c_2(T_Y)L^2=c_2(T_X)D^2=0$.
\end{lemma}
\begin{proof}
Use the classes $\gamma_M$ of Section~\ref{pre:orbifold} on the
successive canonical fourfolds. We compare their pushforwards over
each step.

For a small step $M\to Z\leftarrow M'$ each exceptional image has
dimension at most one. The pushforwards of $\gamma_M$ and
$\gamma_{M'}$ to $Z$ agree off these images, hence agree in
$A_2(Z)_\Q$ by localization \cite[Proposition~1.8]{Ful}. Pair with the square of the class
on $Z$. For a divisorial contraction $u:M\to M'$ the difference
$u_*\gamma_M-\gamma_{M'}$ is represented by a cycle supported on
the exceptional image. Only a surface $S$ in that image can
contribute. A contracted prime $E$ dominating $S$ is covered by
curves of degree zero for the current nef class $u^*L'$. Thus
$(u^*L')^2HE=0$ for a very ample $H$ on $M$ by
Proposition~\ref{tangent}. Since $u_*(HE)$ is a positive multiple
of $[S]$, we have $(L')^2[S]=0$. The projection formula gives
the same pairing on the two sides in this case as well.
Now apply Lemma~\ref{sq:mixed} on $X$.
\end{proof}

\subsection{Lifting automorphisms and reducing heights}

\begin{lemma}\label{pr:shrink}
Suppose $f:X\to Y$ is a crepant birational morphism, $D=f^*L$, and
a rational polyhedral cone in $\Nef(Y)$ has translates covering
$\Amp(Y)$. If $z(N)>0$ for every nonzero rational nef class $N$
on $Y$, then a sequence of automorphisms of $X$ takes $D$ to
classes converging to zero.
\end{lemma}
\begin{proof}
By Theorem~\ref{ds:lift} the automorphisms of $Y$ admitting lifts
to $X$ form a subgroup of finite index. Taking finitely many
translates gives a covering cone for this subgroup, with nonzero
integral nef generators $N_j$. Write
\[
               g_t^*(L+tA)=\sum_j a_j(t)N_j,\qquad a_j(t)\ge0,
\]
for $g_t$ in the subgroup and $0<t\le1$. Since $z(L)=0$ and $z$ is
nonnegative on the nef cone and positive on its nonzero rational
classes, the minimal nef face of $L$ contains no nonzero rational
class. Lemma~\ref{height:shrink} gives $g_t^*L\to0$ as $t\to0$.
Pull back by $f$ and use lifts of the $g_t$.
\end{proof}

\subsection{Excluding finite product covers}

Through Proposition~\ref{pr:face} we impose
\begin{equation}\label{pr:conditions}
    z(F)>0\text{ for every prime divisor }F\text{ on }Y,\qquad
    \inf_{g\in\Aut(X)}h(g^*D)>0 ,
\end{equation}
where $h$ is linear and strictly positive on nonzero nef classes.
The first condition says precisely that $\nu(L|_F)=2$ for all $F$.
In particular $z(N)>0$ for each nonzero rational nef class, since
\cite[Corollary~1.2]{NSA} gives a semiample numerical representative
on the klt variety $Y$ with $K_Y\sim0$.

\begin{proposition}\label{pr:exclude}
There is no finite quasi-\'etale cover of $Y$ by an abelian variety
or by a product of two positive-dimensional varieties. The
restricted holonomy representation on $Y_{\reg}$ is irreducible.
If $\rk R\ge2$ it is the standard representation of $\SU(4)$.
\end{proposition}
\begin{proof}
Apply \cite[Theorem~1.5]{HP}, combining all abelian factors into
one. If we start with a quasi-\'etale product cover, we can first
apply the theorem separately to its factors. Indeed the product
is canonical with trivial canonical class, so the same holds for
each factor by restricting to its product with a smooth point on
the other factor. Write $v:Z\to Y$ for the resulting finite cover.
All factors except possibly the abelian one have zero irregularity.
Thus \cite[Chapter~III, Exercise~12.6(b)]{Hartshorne}, applied
successively to the Picard groups, writes $v^*L$ as a sum of
classes $l_j$ from the factors.
Each $l_j$ is nef and nonzero, since a zero summand would give
covering curves of $L$-degree zero. Expanding on the product yields
\[
                     \sum_j\nu(l_j)=2 .
\]
If there is more than one factor, no $l_j$ can be big. Otherwise
take the inverse image of a very ample divisor in that factor.
On every component of the resulting divisor the numerical dimension
of $v^*L$ is at most one, since the dimension of the big factor
has dropped by one. Pushing forward contradicts
\eqref{pr:conditions}. Thus in a nontrivial product there are
exactly two factors, both surfaces, each with a class of numerical
dimension one.

In the abelian case $L$ is strictly nef. A curve of degree zero
would lift to a curve whose translates cover $Z$. In the case of
two surfaces both $l_j$ are strictly nef, since a curve of degree
zero times the other factor would give a divisor contradicting
\eqref{pr:conditions}. Their sum is therefore strictly nef, and
so is $L$. In either case $q$ maps every fiber of $p$ to a point.
Indeed a positive-dimensional image would contain a curve dominated
by a curve in the fiber, contradicting $p^*D=q^*L$. The fibers are
connected and $X$ is normal, so we get a birational morphism
$f:X\to Y$ with $D=f^*L$. It is crepant since both canonical
classes are trivial.

For the two surfaces use the Galois product presentation explained
in Section~\ref{pre:galois}. At least one
surface is a canonical surface with trivial canonical class and
zero irregularity on every further quasi-\'etale cover. Such a
surface is primitive symplectic. In fact its two-form trivializes
the canonical class on the regular locus, extends to a resolution
and spans the space of reflexive two-forms. The other factor
is of the same type or abelian. The product cover may be refined
by finite quasi-\'etale covers of the two factors without changing
these properties. The minimal resolution of each primitive
symplectic surface is crepant and is a K3 surface. Thus it is a
terminalization with second Betti number $22$, as allowed in the
paragraph following \cite[Theorem~1.4]{Gachet} already in the
first version. The revised statement also allows dimension two
explicitly. The theorem therefore applies to the Galois quotient
with zero branch divisor. For its nef conclusion the identity is
a small $\Q$-factorial modification, since $Y$ is $\Q$-factorial.
In the abelian case use Proposition~\ref{ds:finite}. In both the
abelian and the surface product cases we have obtained a rational
polyhedral covering of the ample cone of $Y$. Lemma~\ref{pr:shrink}
contradicts the second inequality in \eqref{pr:conditions}.

The remaining cover is a single irreducible Calabi--Yau or
irreducible symplectic fourfold. By
\cite[Proposition~12.10]{GGK} its holonomy is standard $\SU(4)$
or $\mathrm{Sp}(2)$, respectively. For an ample Cartier class
$A$ on $Y$ and its pullback $v^*A$, the Ricci-flat metrics
of \cite[Theorem~7.5]{EGZ} (in the smooth case, \cite{Yau})
have the same restricted holonomy by \cite[Corollary~4.8]{GGK}.
In the symplectic case write $b$ for the
Beauville--Bogomolov bilinear form on the cover. By
\cite[Theorem~2]{Schwald} the quartic there is $c\,b(x,x)^2$
with $c>0$. For $l=v^*L$ we have $b(l,l)=0$, so polarization gives
\[
       (\deg v)R(x,y)=\tfrac{2c}{3}\,b(l,v^*x)b(l,v^*y).
\]
This form has rank one because $R(A,A)>0$.
\end{proof}

\subsection{The null face of the pseudoeffective cone}

\begin{proposition}\label{pr:face}
Under \eqref{pr:conditions} the form $Q$ is nondegenerate. Writing
$\cP=\overline{\Eff}(Y)$ and fixing a norm on $N^1(Y)_\R$, one has
\[
   \cP\cap z^\perp=\cP\cap\ker R=\R_{\ge0}L,\qquad
   LA^2B\ge c_A\|B\|\quad(B\in\cP)
\]
for some $c_A>0$. The ray of $L$ is irrational. Moreover
\[
       \mathcal F_L=\R_{\ge0}L,\qquad
       \mathcal F_D=\R_{\ge0}D .
\]
\end{proposition}
\begin{proof}
We first record a consequence of equality of the pullbacks. If
$0\le_{\rm nef}P\le_{\rm nef} aL$ for some $a>0$, then $q^*P$
vanishes on every $p$-contracted curve. The difference
$q^*P-p^*p_*q^*P$ is $p$-exceptional and relatively numerically
trivial, hence zero by negativity. This gives a nef $P_X$ with
$p^*P_X=q^*P$ and $P_X\le_{\rm nef}aD$. The same argument works
from $X$ to $Y$ because $Y$ is $\Q$-factorial. In particular these
two correspondences identify the minimal nef faces, since the
minimal face of a point consists of the nef classes bounded by
some positive multiple of that point in nef order.

Suppose $Q$ is degenerate. Since $Q(L,A)>0$, the space
$\R L+\operatorname{rad}Q$ has dimension at least two.
By Corollary~\ref{fc:nodrop} there
exists a nonzero $P$ in the minimal nef face of $L$ with
\[
             P^2\simeq_{\rm div}0,\qquad
             LP\simeq_{\rm div}L^2 ,
\]
where the equalities mean equality against products of two
divisors. Thus $\nu(P)=1$ and $P|_F$ is numerically nontrivial
on every prime divisor $F$, by $LPAF=z(F)>0$. Its ray is
irrational. Otherwise numerical semiampleness
\cite[Corollary~1.2]{NSA} would give a morphism to a curve and
the components of a fiber would be $P$-trivial divisors.
The corresponding $P_X$ has numerical dimension one, and its
ray is irrational as well by rationality of the pullback and
pushforward maps. Every prime on which $P_X$ is numerically
trivial is contracted by $X\dashrightarrow Y$. Indeed a surviving
prime has a common strict transform on $W$, and numerical
triviality descends by surjectivity from that transform.

If $n(P_X)<4$, Proposition~\ref{sq:foliation} applies on $Y$
itself, since $X\dashrightarrow Y$ extracts no divisors and
contracts every $P_X$-trivial prime. The resulting parallel
foliation of rank $4-n(P_X)$ contradicts the irreducibility in
Proposition~\ref{pr:exclude}.

If $n(P_X)=4$, take the contraction $u:X\to T$ of
Lemma~\ref{sq:contract} for $P_X$. By Theorem~\ref{sq:flat} this
is a morphism to a $\Q$-factorial quasi-\'etale abelian quotient
and $P_X=u^*P_T$ for a strictly nef class $P_T$. Since
$q^*P=(up)^*P_T$, the map $up$ is constant on every fiber of $q$,
giving a birational morphism $d:Y\to T$. Any $d$-exceptional prime
would have a strict transform on $X$ contracted by $u$, hence
$P_X$-trivial by the choice of $u$. This is impossible for a prime
surviving on $Y$. Thus $d$ is small and therefore an isomorphism
by $\Q$-factoriality of $T$, contradicting
Proposition~\ref{pr:exclude}.

We have proved nondegeneracy. Corollary~\ref{fc:nodrop} now
gives $\cP\cap z^\perp=\R_{\ge0}L$. Since $L\in\ker R\subset
z^\perp$, this also computes $\cP\cap\ker R$. The ray is
irrational by positivity of $z$ on nonzero rational nef classes.
For $N\in\mathcal F_L$ we have $0\le_{\rm nef}N\le_{\rm nef}cL$
for some $c>0$, so $0\le z(N)\le c z(L)=0$. Thus $N$ lies on
the ray of $L$. The identification of minimal faces at the
start of the proof gives $\mathcal F_D=\R_{\ge0}D$ on $X$.

If $B\in\cP$ satisfies $LA^2B=0$, choose $c$ with $cA-L$
ample. Then $0\le z(B)\le cLA^2B=0$, so $B$ is a multiple of
$L$. As $L^2A^2>0$, this forces $B=0$. Compactness on the unit
sphere proves the asserted estimate.
\end{proof}

\section{The transverse image of the rational span}\label{lr:sec}

Let $X$ be a smooth projective fourfold with $K_X\sim0$ and
$h^1(\OO_X)=h^{2,0}(X)=0$. Let $D$ be nef with $\nu(D)=2$ and
$n(D)=4$. Assume that for a linear form $h$ strictly positive on
the nonzero nef classes,
\begin{equation}\label{lr:height}
 \inf_{\gamma\in\Aut(X)} h(\gamma^*D)>0 .
\end{equation}
Suppose a finite sequence as in Proposition~\ref{tangent} leads to
a $\Q$-factorial canonical model $Y$ with transformed class $L$
such that
\begin{equation}\label{lr:prime}
 L^2 A F>0\qquad\text{for every prime divisor }F\text{ on }Y ,
\end{equation}
where $A$ is very ample. Thus the hypotheses of
Propositions~\ref{pr:exclude} and \ref{pr:face} hold. In particular
$[L]$ is irrational, $Q=LA(-)(-)$ is nondegenerate and
$\cP\cap K=\R_{\ge0}L$. Here $V=N^1(Y)_\R$,
$\cP=\overline{\Eff}(Y)$, $R(x,y)=L^2xy$, $K=\ker R$,
$\pi:V\to V/K$, $z=R(A,-)$ and $S$ is the smallest rational real
subspace of $V$ containing $L$. Write $\cC$ for the component of
the positive cone in $V/K$ containing $\pi A$. We freely evaluate
$R$ on vectors or their projections.

\begin{proposition}\label{lr:transverse}
One has $\rk R\ge2$. Moreover $\pi S$ is either a null line or
has dimension at least two and contains a positive vector. In the
first case there exists $J\in S$ such that
\begin{equation}\label{lr:null}
 z(J)>0,\qquad R(J,J)=LJ^3=J^4=0 .
\end{equation}
In particular the second alternative holds if \eqref{lr:null}
is excluded.
\end{proposition}

We first exclude a positive line using the quartic on $S$. To
detect a nonzero future vector in $\pi S$ we then produce integral
classes of bounded degree at all large scales. For this purpose
we can vary the polarization on $Y$ itself if $S\not\subset K$.
Only when $S\subset K$ will we need to follow the Chern pairing
across small modifications.

Allow any further finite sequence of $L$-trivial small flips
of the type in Proposition~\ref{tangent}, and denote a resulting
model by $Z$. We include $Y$ itself. By strict transform we
identify $V$, the Weil lattice and $\cP$ on all these models.
In fact $\operatorname{Pic}(X)$ is finitely generated by
$h^1(\OO_X)=0$ and the N\'eron--Severi theorem, and maps onto
$\operatorname{Cl}(Y)$ since the map extracts no divisors.
Strict transform identifies $\operatorname{Cl}(Y)$ and
$\operatorname{Cl}(Z)$. On each of these $\Q$-factorial models
the irregularity vanishes by rational singularities. Thus a Weil
divisor is numerically trivial exactly when its class is torsion.
The common torsion-free quotient is a lattice in $V$, and its
image in $V/S$ is discrete because $S$ is rational. By Proposition~\ref{tangent} the form $R$
is unchanged. The future component is determined by the common
big cone. Condition \eqref{lr:prime} persists since the projection
of each prime is nonzero and future causal. Write
\[
 C_Z(x,y)=\widehat c_2(T_Z)xy,\qquad \beta_Z=C_Z(L,-) .
\]
By Lemma~\ref{pr:chern}, $C_Z(L,L)=0$.

\subsection{The equality case in arbitrary rank}

\begin{lemma}\label{lr:middle}
On $Y$ the vectors $u_w$ given by Corollary~\ref{future} are
nonzero for $w\in K\setminus\R L$, and
\[
 w^4\ge R(u_w,u_w)\ge0 .
\]
In case of equality in the first inequality there is a lift
$U_w\in V$ of $u_w$ such that $w^2=-LU_w$ in real cohomology on
a smooth resolution. In particular $C_Y(w,w)=-\beta_Y(U_w)$.
\end{lemma}
\begin{proof}
The nondegenerate form $Q=LA(-)(-)$ has one positive direction.
Since $K\subset L^{\perp_Q}$, its restriction to $K/\R L$ is
negative definite. Thus $R(u_w,A)=-Q(w,w)>0$ for
$w\in K\setminus\R L$.

On any smooth projective resolution $\widetilde Y$ one has
$h^{2,0}(\widetilde Y)=h^{2,0}(X)=0$ by birational invariance.
In Lemma~\ref{pre:index} the reserved exceptional
directions and their negative definiteness are independent of
the rank of $R$. Their orthogonal complement on a resolution of
$Y$ has negative index $\rho(Y)-1$. Multiplication by $L$ embeds
$V$ in that complement by the nondegeneracy just proved. If
$r_0=\rk R$, the restriction to $LV$ has $r_0-1$ negative
directions and radical $LK$ of dimension $\rho(Y)-r_0$. Pairing
the latter with dual isotropic directions accounts for all the
remaining negative directions. Thus the orthogonal complement of
$LV$ inside the reserved complement is positive semidefinite with
radical $LK$. For any lift $U$ of $u_w$, $w^2+LU$ lies there and
has square $w^4-R(u_w,u_w)$. In case of equality change $U$ by
an element of $K$ to obtain the asserted identity. To pair this
identity with the Chern cycle, lift each of its component surfaces
to a rational cycle on the resolution by taking a generically
finite multisection and dividing by its generic degree. Apply
the projection formula.
\end{proof}

\subsection{A positive transverse line}

\begin{lemma}\label{lr:line}
The space $\pi S$ cannot be a positive line, and $\rk R\ge2$.
\end{lemma}
\begin{proof}
Suppose first that $\pi S$ is a positive line. Choose $A_0\in S$
with $\pi A_0\in\cC$. On a common resolution the pullbacks of
$D$ and $L$ agree. The rational injections by pullback therefore
identify their smallest rational subspaces, since taking this
subspace commutes with a rational injection. We use $S$ and $A_0$
on both sides. All quartic intersections on $S$ agree. Every
$L$-trivial curve kills $S$ by rationality of its equation, so
Corollary~\ref{future} gives $L+sA_0$ big and nef for small
$s>0$. The same holds for $D+sA_0$ on $X$ by common pullback.

Write $F$ for the rational symmetric quartic tensor on $S$.
There is a linear form $\ell_L$ such that
\[
 F(L,L,x,y)=\ell_L(x)\ell_L(y),\qquad \ell_L(A_0)>0.
\]
Since $\ker\ell_L=K\cap S$ and $LK^3=0$, division of the
cubic $F(L,x,x,x)$ by $3\ell_L(x)$ and polarization give a
unique symmetric form $B_L$ satisfying
\begin{equation}\label{lr:factor}
 F(L,x,y,z)=\ell_L(x)B_L(y,z)+\ell_L(y)B_L(x,z)
                      +\ell_L(z)B_L(x,y).
\end{equation}
Substitution of $x=L$ gives $2B_L(L,-)=\ell_L$. For
$w\in\ker\ell_L$ we have
\[
 \ell_L(A_0)B_L(w,w)=-R(u_w,A_0)\le0,
\]
with equality precisely on $\R L$ by Lemma~\ref{lr:middle}.
Since $B_L(L,A_0)\ne0$, $B_L$ is nondegenerate of Lorentz
signature.

\smallskip
\noindent\emph{A finite family of quadratic forms.}
The conjugates $E=\sigma L$ for $\sigma\in\Aut(\C/\Q)$ span
$S_\C$. Indeed the reduced echelon basis of their span is fixed
by all field automorphisms, hence rational, and one applies
minimality of $S$. Here the fixed field is $\Q$ by extension of
embeddings of algebraic fields and change of transcendence basis.
Conjugating \eqref{lr:factor} gives forms $\ell_E,B_E$, determined
up to simultaneous sign, with
\[
 F(E,E,-,-)=\ell_E\otimes\ell_E,\qquad 2B_E(E,-)=\ell_E .
\]
If two conjugates $E,J$ satisfy $a=\ell_E(J)\ne0$, then
$b=\ell_J(E)=\pm a$ by $F(E,E,J,J)$. Since $F(E,J,J,J)=0$,
we have $B_E(J,J)=0$. Comparing the two expressions for
$F(E,J,J,x)$ gives $2aB_E(J,x)=b\ell_J(x)$. Similarly
$2bB_J(E,x)=a\ell_E(x)$. Since $a/b=b/a$, the two expressions
for $F(E,J,x,y)$ have the same cross term
\[
 \frac{b}{2a}\big(\ell_E(x)\ell_J(y)+\ell_E(y)\ell_J(x)\big).
\]
Thus $aB_E=bB_J$. Choose a basis of $S_\C$ consisting of
conjugates. Each $\ell_E$ is nonzero on some basis vector $J$,
so $B_E=\pm B_J$ and only finitely many forms occur up to sign.

Every one of these forms satisfies $B_E(L,\ker\ell_L)=0$.
Indeed this holds for $B_E=\pm B_L$. Otherwise
$\ell_E(L)=\ell_L(E)=0$ and $\ell_E,\ell_L$ are independent,
since a conjugate on which both were nonzero would give
$B_E=\pm B_L$. Comparing $F(E,L,x,x)$ gives
\[
 \ell_E(x)B_E(L,x)=\ell_L(x)B_L(E,x).
\]
Divisibility by $\ell_L$ proves the assertion.

\smallskip
\noindent\emph{A sequence of bounded bases.}
Write $\ker\ell_L=\R L\oplus W$ and use the determinant-one maps
\[
 g_t(yL+w+zA_0)=tyL+w+t^{-1}zA_0,\qquad w\in W,\quad t\ge1.
\]
Each $B_E(g_t x,g_t x)$ has uniformly bounded coefficients by
the preceding orthogonality. The same holds for $F(g_t x,g_t x,g_t x,g_t x)$
by $L^3=0$, $W\subset K$ and $LK^3=0$. The polynomial
\[
 \mathcal N(x)=\prod_{B\in\{B_E\}/\{\pm1\}} B(x,x)^2
\]
has rational coefficients, since field automorphisms permute
its factors. For rational $x$, vanishing of any factor implies
$B_L(x,x)=0$ by conjugation.

Let $\Lambda_X$ be the lattice of numerical Cartier classes on
$X$ in $S$. The values of $\mathcal N$ on $\Lambda_X$ have
bounded denominators. Hence for a fixed sufficiently small
$\delta>0$, every $v\in\Lambda_X$ with
$\|g_t^{-1}v\|<2\delta$ satisfies $\mathcal N(v)=0$. Applying
this to two vectors of scaled length less than $\delta$ and
their sum shows that they span a totally $B_L$-isotropic space,
so are collinear. If a nonzero such vector existed for every
large $t$, its line in the original lattice would be locally
constant by continuity and the strict bound, hence constant.
A primitive generator would have bounded scaled length on the
entire tail. Its $A_0$ coefficient would vanish, and isotropy
in $\ker\ell_L$ would put it in $\R L$, contrary to irrationality.

Thus for some $t_i\to\infty$ the shortest nonzero lengths in
$g_{t_i}^{-1}\Lambda_X$ are bounded below. Since the covolumes
are fixed, Mahler's compactness theorem \cite[Theorem~2]{Mahler} gives bases $v_{ij}$ of $\Lambda_X$
with $\|g_{t_i}^{-1}v_{ij}\|=O(1)$ uniformly in $i,j$.

\smallskip
\noindent\emph{Integral correction on the smooth variety.}
Set
\[
 T_i=t_iD+t_i^{-1}A_0,\qquad P_i=T_i/(T_i^4)^{1/4} .
\]
Then $T_i\ge_{\rm nef} t_iD/2$ for large $i$ and
$T_i^4\to6R(A_0,A_0)>0$. The vectors $g_{t_i}^{-1}P_i$ are
bounded. The coefficient bound for the rescaled quartic and Lemma~\ref{sq:mixed} give
\[
 2(P_i^3v_{ij})^2-P_i^2v_{ij}^2=O(1),\qquad c_2(X)P_i^2=O(1).
\]
Add an arbitrarily small ample perturbation to $P_i$ and normalize
again to obtain $\wt P_i$. By continuity for each $i$ we can
retain both estimates, ensure $\wt P_i\ge_{\rm nef} c t_iD$ for
some fixed $c>0$, and have $|\wt P_i-P_i|_{\wt P_i}\to0$.
Round the coordinates of $mP_i$ in the basis $v_{ij}$ to obtain
a Cartier class $N_i$. Then
\[
 |N_i-m\wt P_i|_{\wt P_i}\le C+m\,o(1)
\]
with $C$ independent of $m$. Fix $m$ large enough and then take
$i$ large. Lemma~\ref{correct} gives big integral Cartier classes
of uniformly bounded $\wt P_i^3$-degree. Proposition~\ref{compact}
moves the $\wt P_i$ into a bounded set by automorphisms of $X$.
Applying $h$ to the transformed nef inequalities contradicts
\eqref{lr:height}.

Finally, if $\rk R=1$ we now have $S\subset K$. Then $LS^3=0$
implies $S^4=0$ by rationality of the quartic, first fixing three
rational arguments. Choose $w\in S\setminus\R L$ by irrationality.
The nonzero future vector $u_w$ has strictly positive square in
rank one, contradicting Lemma~\ref{lr:middle}.
\end{proof}

\subsection{A direction for varying the Chern number}

When $S\subset K$ the equality case above gives a direction of
variation that may require flips. We record the precise identity
that makes these flips harmless.

\begin{lemma}\label{lr:jump}
Suppose on a small model $Z$ as above that $w\in S$ and $U\in V$
satisfy $w^2=-LU$ numerically on every integral surface.
For an $L$-trivial flip $Z\dashrightarrow Z^+$ with $U$ negative
on the contracted ray, the same identity holds on $Z^+$ and
$\beta_{Z^+}=\beta_Z$.
\end{lemma}
\begin{proof}
Let $T$ be the common contraction target. The ray functional $r$
is rational and kills $L$, hence also $w$. Every class in $\ker r$
descends to $T$ by \cite[Theorem~1.1(4)(iii)]{FujMMP} on a
Cartier basis, as in Proposition~\ref{tangent}. Write $L_T$ for
the class descending from $L$.

The image of the exceptional locus has dimension at most one.
Each curve $B$ in it is dominated by an exceptional surface $F$
on the contracting side, since the flip is an isomorphism wherever
the original contraction is. On $F$ we have $w^2 F=0$, because
$w$ descends. Thus $LUF=0$. But this intersection is $L_T B$
times the degree of $U$ on a general fiber of $F\to B$, which
is strictly negative. It follows that $L_T B=0$.

On a resolution of the graph the two pullbacks of $w$ agree.
For compatible representatives the two pullbacks of $U$ differ
by a real divisor $N$ supported over the changed locus. The common
pullback of $L$ restricts numerically trivially to each component
of $N$, since its image in $T$ is a point or a curve of degree
zero for $L_T$. For any integral surface on the graph resolution,
its intersection with each component is a cycle class supported
there, even when the surface is contained in that component.
Thus the product $LN$ has degree zero on every such surface.
Lift any surface on $Z^+$ to a generically finite multisection
and push to $Z$ to obtain the claimed identity on $Z^+$.

The Chern cycles of the two models have the same pushforward to
$T$ by localization, as in Lemma~\ref{pr:chern}. Thus the two
functionals $\beta$ agree on $\ker r$, and the values $C_Z(w,w)$
and $C_{Z^+}(w,w)$ agree. Pairing the surface identity on each
side with its Chern cycle now gives equality of the two values at
$U$. Since $r(U)<0$, this proves the lemma.
\end{proof}

\begin{lemma}\label{lr:affine}
For every $x$ with $\pi x\in\cC$ there is a small model $Y_x$
on which $L+t x$ is big and nef for all sufficiently small $t>0$.
If $S\subset K$ there is a class $U$ with nonzero future null
projection such that for $x=A+sU$, $s>0$, these models can be
chosen with $\beta_{Y_x}(x)=\beta_Y(A)$.
\end{lemma}
\begin{proof}
Choose $b$ with $J=x+bL$ big by Proposition~\ref{tangent}.
Apply Lemma~\ref{pre:perturb} with $P=L$ and scaling by $A$.

There are no divisorial steps by \eqref{lr:prime} and
Proposition~\ref{tangent}(i), so the resulting minimal model has
the required property. On each contracted ray $r$ we have
$r(x)<0$ and $r(A)>0$ by scaling.

Suppose $S\subset K$. For each $w\in S$ and all real $s$ the
class $A+sw$ has the projection of $A$ and is positive on all
$L$-trivial curves by rationality of their equations.
Corollary~\ref{future} gives nefness of $L+t(A+sw)$ for small
positive $t$. Since $C_Y(L,L)=0$ and $C_Y$ is nonnegative on
nef squares by Section~\ref{pre:norm}, we have
$\beta_Y(A+sw)\ge0$ for every $s$. Thus $\beta_Y$ vanishes on
$S$. Together with $LS^3=0$ from Corollary~\ref{future}, this gives
\[
              C_Y(S,S)=0,\qquad S^4=0.
\]
Indeed fix rational arguments in $S$ in all slots except the one
occupied by $L$ and use rationality of the tensors.

Choose $w\in S\setminus\R L$, possible by irrationality.
Lemma~\ref{lr:middle} gives a lift $U$ of the nonzero future
null vector $u_w$ such that $w^2=-LU$ on all integral surfaces
and $\beta_Y(U)=0$. For $x=A+sU$ with $s>0$ every step above
satisfies $r(U)<0$. Applying Lemma~\ref{lr:jump} successively
gives $\beta_{Y_x}(x)=\beta_Y(A)$.
\end{proof}

\subsection{Integral twists on the original model}

\begin{proposition}\label{lr:twists}
Put $P_t=tL+t^{-1}A$. There are constants $a_0,B$ such that for
every sufficiently large $t$ there is a numerically nonzero
integral Weil twist $M_t$ on $Y$ of order at most $a_0$ with
$P_t^3M_t\le B$. It may be chosen to be prime or to admit a
saturated section. For a fixed norm on $V$ these choices satisfy
\begin{equation}\label{lr:scales}
 \|M_t\|=O(t),\qquad
 \operatorname{dist}(M_t,\R L)=O(1),\qquad
 \|\pi M_t\|=O(t^{-1}).
\end{equation}
\end{proposition}
\begin{proof}
Suppose the boundedness assertion fails. Take $t_i\to\infty$
such that every numerically nonzero twist of order at most $i$
has $P_{t_i}^3$-degree greater than $i$. Fix any $x$ with
$\pi x\in\cC$ and choose a model $Y_x$ by Lemma~\ref{lr:affine}.
The class $P_t(x)=tL+t^{-1}x$ is big and nef there for $t$
large. Twists, including their orders, are identified under
strict transform since the section condition concerns reflexive
extensions from a common open set whose complements have codimension
at least two. All these twists are pseudoeffective by generic
semipositivity on a resolution as in Section~\ref{pre:norm}. For all $M\in\cP$ we claim that
\begin{equation}\label{lr:compare}
 \begin{split}
 P_t(x)^3M
 &=3tR(x,M)+3t^{-1}Lx^2M+t^{-3}x^3M\\
 &\asymp_x t z(M)+t^{-1}\|M\| .
 \end{split}
\end{equation}
Products on the first line are computed on $Y_x$. The first
coefficient is comparable to $z(M)$ since $\pi\cP$ is contained
in the closed future cone and $\pi x,\pi A$ are future timelike.
On the unit section of $\cP$ the only zero of $z$ is the normalized
vector $L/\|L\|$ by the assumption on $\cP\cap K$. At that point
$Lx^2M=R(x,x)/\|L\|>0$. Use its positive lower bound near this
point and the lower bound for $z$ off the neighborhood. The last
coefficient is bounded on the entire section. This proves
\eqref{lr:compare}, also for $x=A$ on $Y$.

Consequently the divergent infima for each fixed order pass to
$P_{t_i}(x)$ and persist after volume normalization. We have
\[
 P_t(x)^4\longrightarrow 6R(x,x),\qquad
 \frac{C_{Y_x}(P_t(x),P_t(x))}{\sqrt{P_t(x)^4}}
       \longrightarrow e(x):=\frac{2\beta_{Y_x}(x)}{\sqrt{6R(x,x)}} .
\]
Here the model used in defining $e(x)$ is part of the choice.
Each such model has standard restricted holonomy $\SU(4)$ by
Proposition~\ref{pr:exclude} and Lemma~\ref{lr:line}, and irregularity zero
by rational singularities and birational invariance.

The rank bound used here is already proved in
Lemma~\ref{lr:line}. Up to that lemma the only holonomy
conclusion required from Proposition~\ref{pr:exclude} was
irreducibility, which holds independently of the rank.
Moreover the hypotheses of Proposition~\ref{pr:exclude} persist
on $Y_x$. The further steps are small, the common future cone
keeps the projection of each prime nonzero, and the height
inequality concerns the unchanged pair $(X,D)$.

If there were a sequence $x_j$ and choices of models with
$e(x_j)\to0$ or $e(x_j)\to+\infty$, fix $j$ and then take $i(j)$
so large that the normalized Chern number is within $1/j$ of
$e(x_j)$ and the twist infima through order $j$ exceed $2j$.
The normalized cubic degree functional is strictly positive on
the compact unit section of $\cP$ by \eqref{lr:compare}. Thus a
rational ample approximation to the normalized big nef class
can preserve half this functional on the entire cone, while
giving fourth power within $1/j$ of one and a further absolute
Chern error below $1/j$. The resulting sequence contradicts
Theorem~\ref{lower}. This use of a diagonal sequence requires
no uniformity in the comparison constants in \eqref{lr:compare}.

If $S\not\subset K$, take $v\in S\setminus K$ and an ample
rational $A'$ with $\pi A'$ independent of $\pi v$, possible
since $\rk R\ge2$. For $x=A'+s v$ with $\pi x\in\cC$, the class
$x$ is positive on the $L$-trivial curves. Corollary~\ref{future}
allows us to use $Y_x=Y$. The plane spanned by $\pi A',\pi v$ is
Lorentzian. At a finite endpoint of the interval of such $s$,
$R(x,x)$ has a simple zero. The numerator of $e(x)$ is linear
in $s$ and nonnegative on this interval. Hence the quotient tends
either to zero or to positive infinity, both already excluded.

If $S\subset K$, take $x=A+sU$ and the models of
Lemma~\ref{lr:affine}. Then
\[
 e(x)=\frac{2\beta_Y(A)}
 {\sqrt{6(R(A,A)+2sR(A,U))}}\longrightarrow0 .
\]
This too is impossible and proves existence of bounded twists.

If the section has a divisorial zero, retain a prime component
as a twist of order zero. The residual twist is pseudoeffective,
so this only lowers the degree. Otherwise retain the given twist.
A saturated section of order zero would trivialize the twist on
the regular locus, contrary to numerical nontriviality. Apply
Lemma~\ref{log} to $P_t/(P_t^4)^{1/4}$.
Since $C_Y(P_t,P_t)=2\beta_Y(A)+O(t^{-2})$ and $P_t^4$ is bounded
above and away from zero, this bounds
\[
 2(P_t^3 M_t)^2/P_t^4-P_t^2M_t^2
\]
from above. Write $K=\R L\oplus W_0$ and $V=K\oplus T_0$ with
$A\in T_0$. In the coordinates $M=t yL+w+t^{-1}v$,
$w\in W_0$, $v\in T_0$, the limit of $P_t^2M^2$ is
\[
 R(A,A)y^2+4yR(A,v)+R(v,v)+2Q(w,w)
\]
by $LK^3=0$. Equivalently, this limiting quadratic form $B$ is
\[
 R(v+2yA,v+2yA)-3y^2 R(A,A)+2Q(w,w).
\]
It is nondegenerate Lorentzian since $Q|_{W_0}$ is negative
definite. The polarization corresponds to $p=(1,0,A)$ with
$B(p,p)=6R(A,A)>0$. Thus the limit of the displayed Hodge norm
squared is $2B(p,-)^2/B(p,p)-B(-,-)$, a positive definite
quadratic form. Its least eigenvalue in fixed coordinates is
positive, so for all large $t$ the coordinates $y,w,v$ of
$M_t$ are uniformly bounded. This gives \eqref{lr:scales}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lr:transverse}]
Choose $t_i\to\infty$ and twists as in Proposition~\ref{lr:twists}.
Since $[L]$ is irrational and $\cP\cap K=\R_{\ge0}L$, each
$z(M_{t_i})>0$. By \eqref{lr:scales} these numbers tend to zero,
so the norms of the twists tend to infinity by discreteness.
Their normalized directions converge to $L/\|L\|$.

The images of the twists in $V/S$ are bounded. Since $S$ is
rational these images lie in a lattice and take only finitely
many values. Each corresponding affine translate of $S$ projects
to a closed affine translate of $\pi S$. If it occurs infinitely
often the latter contains zero by \eqref{lr:scales}. Hence
\[
 0\ne\pi M_{t_i}\in\pi S\cap\overline{\cC}
 \qquad(i\gg1).
\]
If $\pi S$ contains a positive vector, Lemma~\ref{lr:line} gives
the required dimension. Otherwise all these projections belong
to the same null ray, since the sum of two nonproportional
nonzero future causal vectors is positive. The real span of the
tail is rational and contains $L$ by convergence of directions,
so contains $S$. Its projected span is a line, proving that
$\pi S$ is precisely that line.

In the latter case $L^2S^2=0$ and $z|_S\ne0$. Take a field
conjugate $E$ of $L$ with $z(E)\ne0$, using the spanning
argument of Lemma~\ref{lr:line}. Rationality gives
$E^2 S_\C^2=\bar E^2 S_\C^2=0$. Choose $J$ from the real and
imaginary parts of $E$, changing sign so that $z(J)>0$. Each
term of $LJ^3$ and $J^4$ contains at least two copies of $E$
or two of $\bar E$. Thus both products vanish, proving
\eqref{lr:null}.
\end{proof}

\section{Restriction and perturbation in a null direction}\label{fc:seccon}

\subsection{Descent from a reducible hyperplane section}

\begin{theorem}\label{fc:slice}
Retain the hypotheses of Section~\ref{fc:facesec}, with $d\ge4$. Suppose
that $\operatorname{Cl}(X)$ is countable and that
\begin{equation}\label{fc:tests}
 \begin{aligned}
 z(E)&>0 &&\text{for every prime divisor }E,\\
 z(N)&>0 &&\text{for every nonzero rational nef class }N.
 \end{aligned}
\end{equation}
For very general $Y\in|2A|$, $Y$ is normal and $\Q$-factorial with
countable class group, $\nu(L|_Y)=2$, and both assertions of
\eqref{fc:tests} hold for $z_Y=(L^2 A^{d-4})|_Y$.
\end{theorem}

\begin{proof}
For general $H\in |aA|$, $a=1,2$, normality follows by Bertini, and
the restriction $\operatorname{Cl}(X)\to\operatorname{Cl}(H)$
is an isomorphism by Ravindra--Srinivas, \emph{The Grothendieck--Lefschetz
theorem for normal projective varieties} \cite[Theorem~1]{SqRS}. In particular, every Weil class on $H$ has a positive
multiple coming from a Cartier divisor on $X$. This gives the
assertions on the class group and $\Q$-factoriality, and numerical
dimension follows by testing powers against $A|_H$.

Put $z_H=(L^2 A^{d-4})|_H$. Suppose that $N$ is a nonzero rational
nef class annihilated by $z_H$, or the class of a nonzero moving
effective Cartier divisor without fixed prime components annihilated
by $z_H$. Write $N=B|_H$ for a rational Cartier class $B$ on $X$.
In either case,
\[
    z(B)=0,\qquad Q(B,B)\ge0,\qquad
    h(B,B)\ge0,\qquad h(A,B)>0 .
\]
Indeed the products on $X$ are $1/a$ times the corresponding
intersections on $H$, where the two self-intersection inequalities
follow from nefness or from proper intersection of two general
members. As in Corollary~\ref{fc:nodrop}, $B\in W$ by the index
theorem and $B$ is in the closed positive component in $W$. Thus $B$
is nef, contradicting \eqref{fc:tests}. This proves the second assertion
of \eqref{fc:tests} for both systems. Moreover, for every Cartier
divisor $M$ on $X$ with $z(M)=0$,
\begin{equation}\label{fc:unique}
                     h^0(H,M|_H)\le1 .
\end{equation}
Otherwise remove the fixed part of the system. Since $z_H$ is
nonnegative on effective divisors, it vanishes on the moving part.
Taking a common Cartier multiple by $\Q$-factoriality gives the
excluded moving system.

If the first assertion fails for very general $Y\in|2A|$, a positive
multiple of a prime with $z_Y$-degree zero is linearly equivalent to
$M|_Y$ for a Cartier divisor $M$ with $z(M)=0$ and $A^{d-1}M>0$.
There are only countably many such line bundles. For each one the
condition $h^0(Y,M|_Y)\ge1$ is closed on the whole system, by flatness
of the universal Cartier divisor and semicontinuity. If all the
closed sets were proper their union could be avoided. Thus we may
fix $M$ for which this condition holds on every member, including
$H_1+H_2$ for a general pair in $|A|$.

Let $Z=H_1\cap H_2$, an integral complete intersection. On each $H_i$
we have
\[
                     H^0(H_i,(M-A)|_{H_i})=0
\]
by its strictly negative pairing with $z_{H_i}$. Restriction of
sections of $M|_{H_i}$ to $Z$ is therefore injective. A nonzero
section on $H_1+H_2$ gives two sections with equal restrictions to
$Z$ by the exact sequence for the union. Thus $M|_{H_i}$ has a
section unique up to scalar by \eqref{fc:unique}. On $Z$ the two
sections agree after rescaling and have nonzero restriction.

Choose $n$ sufficiently large and take $H_1,\ldots,H_n\in|A|$
successively general. Fix the section on $H_1$, and scale the
one on each $H_j$ to agree with it along $H_1\cap H_j$.
For $1<i<j$, the two sections on $H_i\cap H_j$ are proportional
by the argument for the pair $H_i,H_j$. Their restrictions
to $H_1\cap H_i\cap H_j$ coincide and are nonzero. Indeed, when
choosing $H_j$ we may ensure that it meets the nonvanishing
locus on each $H_1\cap H_i$, since these intersections are
integral of dimension $d-2\ge2$ and only finitely many occur.
Thus the sections agree on every pairwise intersection.

They glue by adding the members one at a time and using the
exact sequence for a union. On $H_j$ the restriction of
$\sum_{i<j}H_i$ is a generically reduced Cartier divisor with
distinct integral components. Since $H_j$ is normal, hence $S_2$,
this divisor is $S_1$ and therefore reduced. Pairwise agreement
therefore suffices at each step. Finally $H^1(X,M-nA)=0$ by Mumford's vanishing theorem
\cite[Theorem~5.9.7]{FujFound}, since $X$ is normal projective,
$d\ge4$ and $nA-M$ is ample. The section lifts to $X$,
contradicting $z(M)=0$ and $A^{d-1}M>0$ by \eqref{fc:tests}.
\end{proof}

\subsection{A null direction giving numerical dimension three}

\begin{theorem}\label{fc:direction}
Let $Y,L,A$ be as in Section~\ref{lr:sec}, with \eqref{fc:tests}
on $Y$. If $J$ is nonnegative on the $L$-trivial curves,
$z(J)>0$ and $R(J,J)=0$, then $LJ^3\le0$.
If $LJ^3=J^4=0$, the class $L+tJ$ is nef of numerical
dimension three for all sufficiently small $t>0$.
\end{theorem}
\begin{proof}
The class group of $Y$ is countable, by pushing down the Picard
group of a resolution, which has irregularity zero by rational
singularities and birational invariance. By Theorem~\ref{fc:slice}
there is a normal $H\in|2A|$ with $L^2T>0$ for every integral
surface $T\subset H$. We have $(L+tJ)^3H=6t\,z(J)+O(t^2)>0$.
Since $R(J,J)=0$, no $L+tJ$ is big by
Proposition~\ref{tangent}(ii)--(iii). Lemma~\ref{pre:sectiontest}
therefore gives, for small $t>0$,
\[
              0=\vol(L+tJ)\ge (L+tJ)^4=4t^3LJ^3+t^4J^4.
\]
This proves the sign assertion. If both coefficients vanish,
equality in the same lemma gives nefness, and positivity of the
cubic on $H$ gives the numerical dimension.
\end{proof}

\paperpart{The height argument for \texorpdfstring{$\nu(D)=2$}{\unichar{"03BD}(D)=2} and \texorpdfstring{$n(D)=4$}{n(D)=4}}{$\nu(D)=2$, $n(D)=4$ \quad The height argument}\label{part:rank}

\section{Contraction walls in rank at least three}\label{ranksec}

Our aim on the smooth model is to exclude a cohomological
equality that would result from a zero of the quartic.
The equality itself will force the limiting surfaces on
contraction walls to have small degree in an auxiliary direction.
We first give the intersection estimate suited to this situation.

\subsection{A mixed intersection on the blowup of the diagonal}

\begin{lemma}[A diagonal bound using one auxiliary map]\label{auxdiag}
Let $X$ be a smooth projective fourfold with $K_X\equiv0$,
$A$ very ample Cartier, and $V\subset X$ an integral surface.
If $N$ is a globally generated Cartier divisor with two sections whose restrictions to
$V$ are independent, put $d=A^2V$, $b=ANV$. Then
\[
 V^2\le c_2(X)V+6bd-4b+12d.
\]
\end{lemma}
\begin{proof}
Blow up the diagonal of $V\times V$, write $E$ for the
exceptional Cartier divisor and set $H=A_1+A_2$, $G=N_1+N_2$
for the pullbacks of the corresponding sums on the product.
The minors in homogeneous coordinates generate the ideal of
the diagonal with twist $H$, so $J=H-E$ is nef. The determinant
formed from the two sections in the hypothesis gives a nonzero
section of $G-E$, hence $(G-E)J^3\ge0$. This needs no
separation of points or tangent vectors by $N$ on $V$.

By the diagonal formula for refined intersections
\cite[Chapters~4 and~6 and \S8.1]{Ful}, with $\xi=-E|_E$,
\[
 V^2=c_2(X)V+\int_E\xi^3=c_2(X)V-E^4.
\]
Here the normal bundle of the ambient diagonal is $T_X$, the
leading Segre component is $[V]$, and the first Chern term has
degree zero. This computation allows $V$ singular. In particular
$GH^2E=H^3E=0$, $GHE^2=-4b$, $H^2E^2=-4d$ and $GH^3=6bd$.
Since $G,H,J$ are nef, one has
$(G+3H)EJ^2\ge0$. Thus
\[
\begin{aligned}
0&\le (G-E)(H-E)^3\\
 &=6bd+3(GH+H^2)E^2-(G+3H)E^3+E^4\\
 &\le 6bd+(GH-3H^2)E^2+E^4
 =6bd-4b+12d+E^4 .
\end{aligned}
\]
This proves the bound.
\end{proof}

\subsection{Excluding a square in the image of multiplication by the nef class}

\begin{theorem}\label{rank}
Let $X$ be a smooth projective fourfold with $K_X\sim0$,
$h^{2,0}(X)=0$, and $A$ a very ample Cartier divisor with
$c_2(X)A^2>0$. Let $D$ be nef with $\nu(D)=2$ and $n(D)=4$.
Set
\[
 V=N^1(X)_\R,\quad R(x,y)=D^2xy,\quad K=\ker R,\quad
 \pi:V\to V/K,\quad Q(x,y)=DAxy .
\]
Let $S$ be the smallest rational real subspace containing $D$.
Assume that $\pi S$ contains a vector of positive square and that
$\operatorname{rad}Q$ is spanned by the primes $Z$ with
$D|_Z\equiv0$. If $\rk R\ge3$, there do not exist $x\in K$
and $B\in V$ with
\begin{equation}\label{wall:identity}
       x^2=-DB\quad\text{in }H^4(X,\R),\qquad \pi B\ne0 .
\end{equation}
\end{theorem}
\begin{proof}
Suppose \eqref{wall:identity} holds. Proposition~\ref{tangent}
identifies the future timelike cone $\cC$ in $V$ with
$\operatorname{Big}(X)+\R D$. The quotient $V/K$ is Lorentzian
by mixed index. Every $D$-trivial curve annihilates $S$ because
its equation is rational. Consider the relatively open set
\[
 \mathcal U=\{J\in S+\Amp(X):R(J,J)=0,\ R(J,A)>0\}.
\]
It is nonempty. Subtract a multiple of a future timelike vector
in $S$ from an ample class of independent projection until its
square becomes zero. Each $J\in\mathcal U$ is positive on all
$D$-trivial curves. Since $\rk R\ge3$, every nonempty relatively
open subset of $\mathcal U$ is Zariski dense in the irreducible
null quadric. In particular we can impose
\begin{equation}\label{wall:nonzero}
                         R(J,B)\ne0 .
\end{equation}
Even if $\rk R=3$ and $\pi S$ is a plane, a single open arc of
available projective null directions suffices.

\smallskip\noindent\emph{Choice of directions.}
Require also
$DJW\ne0$ for every integral surface $W$ with $DAW>0$. There are
only countably many homology classes. Write $C(x,y)=c_2(X)xy$.
If $C(D,-)\ne0$ require $C(D,J)\ne0$, and otherwise require
$C(J,J)\ne0$. The latter polynomial cannot vanish identically on
the quadric, since then the nonzero rational form $C$ would be
proportional to $R$. Its kernel would be rational and contain $S$,
contradicting the existence of a positive vector in $\pi S$.

By the Baire theorem all of these conditions hold on a dense
subset of $\mathcal U$. In particular we can take arbitrarily
many such $J$ with pairwise nonproportional projections.
We first work with one of them.

\smallskip\noindent\emph{Big boundary points.}
Put
\[
 e(t)=\min\{s\ge0:D+t(J+sA)\text{ is nef}\},\qquad
 B_t=D+t(J+e(t)A).
\]
For fixed $\delta>0$ the class $J+\delta A+cD$ is big for large
$c$, by Proposition~\ref{tangent}. Since $J+\delta A$ is positive
on all $D$-trivial curves, Lemma~\ref{pre:bigdirection}
gives $e(t)\le\delta$ for small $t>0$. Thus $e(t)\to0$.

No $D+tJ$ is big by Proposition~\ref{tangent}.

If there is no sequence of big $B_t$ as $t\downarrow0$, their
fourth powers vanish on a whole interval. Dividing by $t^2$ gives
the equation for $s=e(t)$
\[
 6R(J+sA,J+sA)+4tD(J+sA)^3+t^2(J+sA)^4=0.
\]
Its $s$-derivative at the origin is $12R(J,A)>0$. Therefore $e(t)$
is analytic up to zero. Also $B_t^3 A=3tR(J,A)+O(t^2)>0$.
Except for countably many $t$ the class $B_t$ is strictly nef.
Indeed for each curve class of positive $D$-degree the analytic
degree is nonzero at zero, and actual $D$-trivial curves have
positive degree for all $t>0$. By Lemma~\ref{sq:mixed},
$C(D,D)=0$. The first nonzero term in $C(B_t,B_t)$ is either
$2tC(D,J)$ or $t^2 C(J,J)$ by the choice of $J$. Nonnegativity
on nef classes (Section~\ref{pre:norm}) makes the value positive
for small $t>0$.

For each of the strictly nef parameters under consideration,
$n(B_t)=4$ and $\nu(B_t)=3$ on the smooth fourfold with
$K_X\sim0$. No minimality for a height is needed here.
Proposition~\ref{defect} produces a covering family of surfaces
with $B_t^2W=0$ for each such parameter. Take a member through a
very general point of $X$. Then $DAW>0$, since otherwise $D|_W$
would be numerically trivial by nefness, contradicting $n(D)=4$.
The integral homology classes are countable. One recurs for an
uncountable set of parameters, which has an accumulation point
in the open interval. For this class $B_t^2W$ vanishes identically
and its derivative at zero gives $2DJW=0$, a contradiction.

\smallskip\noindent\emph{The limiting functional.}
Choose $t_i\downarrow0$ with $B_{t_i}$ big. Then $e(t_i)>0$ and
$B_{t_i}$ lies on the nef boundary. Since it is big, the nef
cone is locally rational polyhedral there
\cite[Theorem~1.9]{Kawamata}. Choose a local facet through
$B_{t_i}$ and normalize its supporting functional $\ell_i$ by
$\ell_i(A)=1$. This functional is nonnegative on the entire nef
cone by convexity. Any two nonnegative summands of $\ell_i$ vanish
on the facet, hence on its span $\ker\ell_i$. Thus $\ell_i$ spans
an extremal ray of $\overline{\mathrm{NE}}(X)$. As in the proof
of Lemma~\ref{pre:bigdirection}, write $B_{t_i}\equiv A'_i+G_i$
with $A'_i$ ample real and $G_i$ effective rational. Then
$\ell_i(G_i)=-\ell_i(A'_i)<0$.
The dual extremal ray is therefore generated by a rational
curve by \cite[Theorem~18.2]{FujMMP} applied to the klt pair
$(X,\eta G_i)$ for $0<\eta\ll1$. Then
\[
 0<\ell_i(D)=-t_i\big(\ell_i(J)+e(t_i)\big)\to0.
\]
The strict inequality uses positivity on $D$-trivial curves.
The slice of the closed curve cone is compact. Pass to distinct
rays with $\ell_i\to\ell$. Write $a_i=\lambda_i(A)$ for the
primitive integral functional $\lambda_i$ of each ray in
the dual of the numerical Cartier lattice. Thus
$\ell_i=\lambda_i/a_i$, and $a_i\to\infty$ by discreteness. For each fixed prime $G$ take
$\epsilon>0$ with $(X,\epsilon G)$ klt. If $\ell_i(G)<0$, the
length bound \cite[Theorem~18.2]{FujMMP} gives an integral curve of $-G$-degree at most
$8/\epsilon$ and $A$-degree at least $a_i$. Hence $\ell(G)\ge0$
for every prime $G$, so $\ell$ is nonnegative on the
pseudoeffective cone. By Proposition~\ref{tangent} and $\ell(D)=0$,
it is nonnegative on $\cC$ and kills $K$. The wall equation
gives $\ell(J)\le0$, hence $\ell(J)=0$ by continuity. Lorentz
self-duality and $\ell(A)=1$ give
\begin{equation}\label{lwall}
 \ell=R(J,-)/R(J,A).
\end{equation}

\smallskip\noindent\emph{A surface on each wall.}
Let $g:\PP^1\to X$ normalize a rational curve generating
the ray of $\ell_i$. By deformation theory
\cite[Section~4.5]{Deb},
\[
 \dim_{[g]}\operatorname{Mor}(\PP^1,X)
      \ge\chi(\PP^1,g^*T_X)=4 .
\]
The maps on a component through $g$ have constant numerical
curve class. Those with the original image only reparametrize
its normalization, by constancy of the $A$-degree, and have
dimension three. In the reduction of a component of local
dimension at least four, take an integral curve through $[g]$
whose general point lies outside this locus. The closure of the
image of its universal family is integral, has dimension at most
two, and cannot be a curve since the images vary. Denote the
resulting surface by $V_i$.

Set $d_i=A^2V_i$ and $T_i=[V_i]/d_i$. For each nef class $z$
on the chosen facet, $z|_{V_i}$ has degree zero on a covering
family of curves. Its pullback to a resolution is nef and
cannot be big, since an ample plus effective decomposition
would give positive degree on a general member of the lifted
family. Hence $T_i z^2=0$. This polynomial vanishes on a
nonempty relatively open subset of $\ker\ell_i$, so vanishes
on the whole hyperplane. We obtain
\begin{equation}\label{wall:factor}
 T_i z^2=\ell_i(z)m_i(z),\qquad m_i(A)=1,\qquad
 m_i\in\overline{\mathrm{NE}}(X).
\end{equation}
The last assertion follows by positivity of both $T_i z^2$
and $\ell_i(z)$ for ample $z$. Moreover $d_i\to\infty$.
Indeed choose a Cartier divisor $M_i$ on which the primitive
integral functional of the ray has value one. Then
$(A-a_i M_i)^2 V_i=0$, so $a_i$ divides $d_i$.

After passage to a subsequence let $m_i\to m$ and $T_i\to T_0$
in the normalized curve cone and in real cohomology, respectively.
The surface classes are bounded since the restriction of any fixed
smooth real four-form to complex two-planes is bounded in absolute
value by a constant times the square of a K\"ahler form in $A$.
Now \eqref{wall:identity} and \eqref{wall:factor} give
\[
 0=\ell(x)m(x)=T_0x^2=-T_0DB
   =-\tfrac12\ell(B)m(D).
\]
Here $\ell$ kills $K$, and $\ell(B)\ne0$ by
\eqref{lwall} and \eqref{wall:nonzero}. Hence $m(D)=0$.
In particular $T_0Dz=0$ for every $z\in V$.

\smallskip\noindent\emph{The auxiliary divisors.}
Fix a small closed simplex of future timelike vectors with
nonempty interior in $S$. At every vertex $U$, the class $U+cD$
is big for $c\gg1$ and $U$ vanishes on the $D$-trivial curves.
Lemma~\ref{pre:bigdirection} and convexity imply that $D+tU$
is big and nef for all sufficiently small $t>0$, uniformly on
the simplex.

Let $\Lambda_X$ be the numerical Cartier lattice. The real flow
$y\mapsto yD$ is dense in $S/(\Lambda_X\cap S)$ by the character
criterion for a torus, since no nonzero rational linear functional
on $S$ annihilates $D$. Every positive tail is dense by recurrence.
Thus, for $\epsilon_j\downarrow0$, there are Cartier divisors
$P_j$ with
\[
 P_j\equiv y_jD+\epsilon_j U_j,\qquad y_j\to\infty ,
\]
where $U_j$ belongs to the simplex. Indeed, hit the image of
its negative $\epsilon_j$-multiple in the torus. These divisors
are big and nef for large $j$. By effective base-point-freeness
\cite[Corollary~1.4(2) and Remark~1.5]{Fuj}, $N_j=cP_j$ is
globally generated with $c$ independent of $j$. We use the
smooth pair $(X,0)$ and parameter one, since $P_j-K_X$ is nef
and big.

For each fixed large $j$, we have
\[
 \lim_i \frac{AN_jV_i}{d_i}
   =\frac{\ell(N_j)+m(N_j)}2
   =\frac{c\epsilon_j}2\big(\ell(U_j)+m(U_j)\big)>0 .
\]
Indeed $\ell(U_j)>0$ by \eqref{lwall} and $m(N_j)\ge0$ by
nefness. Thus the map of $|N_j|$ is nonconstant on $V_i$ for
$i\gg_j1$. Apply Lemma~\ref{auxdiag} and divide by $d_i^2$.
As $c_2(X)T_i$ is bounded, we obtain
\[
                  T_0^2\le3c\epsilon_j(\ell(U_j)+m(U_j)).
\]
Letting $j\to\infty$ gives $T_0^2\le0$.

\smallskip\noindent\emph{Orthogonality for different directions.}
Choose primes $Z_j$ with $D|_{Z_j}\equiv0$ whose classes form
a basis of $\operatorname{rad}Q$. Then $DZ_j=0$ in cohomology
by restriction to a resolution. The curves sweeping $V_i$ have
positive $D$-degree, so $V_i$ is not contained in $Z_j$.
Consequently $\ell_i(Z_j)\ge0$ and $T_iAZ_j\ge0$.
Since $T_iDZ_j=0$, polarization in \eqref{wall:factor} gives
\[
  \ell_i(D)m_i(Z_j)=-\ell_i(Z_j)m_i(D)\le0,\qquad
  \ell_i(Z_j)+m_i(Z_j)=2T_iAZ_j\ge0 .
\]
Thus $-\ell_i(Z_j)\le m_i(Z_j)\le0$ since $\ell_i(D)>0$.
Both bounds tend to zero by \eqref{lwall}, hence $T_0AZ_j=0$.

The negative index on real $(2,2)$-classes is $\rho(X)-1$ by
Hodge--Riemann and $h^{2,0}(X)=0$. The span of the $AZ_j$ is
negative definite of dimension $h=\dim\ker Q$ by ample index,
since $A^2D^2>0$ and $A^2DZ_j=0$. It is orthogonal to $DV$.
Multiplication by $D$ has kernel $\ker Q$, since it kills the
$Z_j$ and its kernel is contained in $\ker Q$. On $DV$ the
negative index is $\rk R-1$ and the radical is $DK$, of
dimension $\dim K-h$. Splitting off hyperbolic pairs for that
radical uses all remaining negative directions, since
\[
             h+(\rk R-1)+(\dim K-h)=\rho(X)-1 .
\]
The orthogonal complement of $DV+\sum_j\R AZ_j$ is therefore
positive semidefinite with radical $DK$. It contains $T_0$,
so the inequality $T_0^2\le0$ gives $T_0=Dk$ with $k\in K$.

For each of our directions $J$ choose such a $k=k_J$.
The restriction of $Q$ to $K$ is negative semidefinite with
radical $\R D+\ker Q$. Indeed, $Q$ is Lorentzian modulo its
radical by mixed index, $K\subset D^{\perp_Q}$, $D$ is
isotropic and nonradical for $Q$, and $\ker Q\subset K$.
The image of $k_J$ in this negative definite quotient is nonzero.
Otherwise $T_0$ would be proportional to $D^2$, and
$T_0 z^2=\ell(z)m(z)$ with $T_0 A^2=1$ would factor a quadratic
form of rank at least three into two linear forms.

For every $v\in K$, polarization gives
\[
              Dk_Jv(-)=\tfrac12 m(v)\ell(-).
\]
For two nonproportional projected directions $J,J'$, symmetry
puts $Dk_Jk_{J'}(-)$ in two distinct lines by \eqref{lwall}.
It is zero. Evaluating on $A$ shows that the corresponding
nonzero vectors in the negative definite quotient are pairwise
orthogonal. Their number is bounded by its dimension, a
contradiction.
\end{proof}

\section{Strict positivity on the rational span}\label{case:middle}

Return to the setting of Section~\ref{lr:sec}, so $R,K,S,Q$
refer to $Y$. When $\rk R=2$, the Lorentzian form $R$ splits
into two real linear factors. In particular the factorization
\eqref{wall:factor} in the limit allows a multiple of $D^2$.
We use nearby singular points of the quartic to treat this case.

\subsection{A local calculation in rank two}

For $d\in V$ write $R_d=d^2(-)(-)$, and write $d^3=0$ for
vanishing as a covector on $V$. All ranks below are computed
on $V$, even when $d$ ranges over $S$. Define
\[
 \Sigma_2(S)=\{[d]\in\PP(S):d^3=0,\ \rk R_d=2\}.
\]
Use the polarization $u_{v,w}$ of the quadratic map
$w\mapsto u_w$ in Corollary~\ref{future}, so
$Lvwz=-R(u_{v,w},\pi z)$ for $v,w\in K$ and $z\in V$.

\begin{lemma}\label{two:local}
Assume $\rk R=\dim\pi S=2$ and that $[L]$ is a nonisolated
point of $\Sigma_2(S)$ in the real topology. If some
$x\in K\setminus\R L$ satisfies $x^4=0$, there exists $J\in S$
with nonzero future null projection such that $LJ^3=J^4=0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lr:middle}, $u_x$ is nonzero future null and
$x^2=-LU_x$ for a lift $U_x$ of $u_x$. In cohomological identities
we suppress pullbacks to a smooth resolution of $Y$. Normalize
by a linear form taking value one on $L$ and take representatives
$d\to L$, $d\ne L$, in the same affine chart.

\smallskip\noindent\emph{Comparing the two intersection forms.}
Lift a basis of the quotient to $S$ in the kernel of the
normalizing functional and denote the span of the lifts by $T$.
Write $d=L+k+v$ with $k\in K\cap S$, $v\in T$.
For $z\in T$ the equation $d^3z=0$ reads
\[
 3R(v,z)+3L(k+v)^2z+(k+v)^3z=0 .
\]
Since $R|_T$ is nondegenerate, $\|v\|=O(\|k\|^2)$ by absorption
and then $\pi v=u_k+O(\|k\|^3)$. In particular $k\ne0$.
Pass to a subsequence with $k/s\to w$, where $s=\|k\|$.
Then $w\notin\R L$ and $\pi v/s^2\to u_w$.

For $d$ close to $L$, the restriction $R_d|_T$ is nondegenerate.
As the whole form has rank two, for every $y\in V$ we have
\[
 R_d(y,y)=R_d(y,T)\,(R_d|_T)^{-1}R_d(T,y)
\]
in matrix notation, by vanishing of the Schur complement.
For $y\in K$, division by $s^2$ and passage
to the limit give
\begin{equation}\label{two:compare}
 w^2y^2-2R(u_w,u_y)=4R(u_{w,y},u_{w,y}).
\end{equation}
Indeed $R_d(y,T)/s$ tends to $-2R(u_{w,y},T)$, while
$R_d(y,y)=2Lvy^2+k^2y^2+o(s^2)$ by $LK^3=0$.

For $y=x$ the square identity gives $w^2x^2=R(u_w,u_x)$.
Since $R(u_x,u_{x+tw})\ge0$ for both signs of $t$ and its
constant term is zero, $R(u_x,u_{w,x})=0$. In signature $(1,1)$
this makes $u_{w,x}$ parallel to $u_x$. Equation~\eqref{two:compare}
therefore gives $R(u_w,u_x)=0$, so $u_w$ is
on the same null ray. Taking $y=w$ gives $w^4=0$. By
Lemma~\ref{lr:middle} there is then an identity
\[
 w^2=-L(U+\Delta),\quad \pi U=u_w,\quad U\in T,\quad \Delta\in K .
\]
Now for all $y\in K$, $u_{w,y}$ is parallel to $u_w$ and
$w^2y^2=R(u_w,u_y)$. The same comparison gives $R(u_w,u_y)=0$,
whence $LK^2U=0$.

\smallskip\noindent\emph{Products with the limiting direction.}
Set $P=K+\R U$. The two tests \eqref{fc:tests} hold on $Y$.
Indeed \eqref{lr:prime} gives the first. A nef class with $z=0$
belongs to $K$ by Proposition~\ref{tangent} and Lorentz duality,
so lies on the irrational ray of $L$ by Proposition~\ref{pr:face}.
This gives the second. Each $U+tw$ belongs to $S$, hence vanishes
on every $L$-trivial curve. Its projection is $u_w$, so
Theorem~\ref{fc:direction} gives $L(U+tw)^3\le0$ for all real $t$.
Since $LK^2U=LK^3=0$, this gives $LwU^2=0$, so $wU$ is
orthogonal to $LP$. We claim $wy\in LP$ for every
$y\in K$. Indeed, lift $u_{w,y}$ to $B_y\in P$. By
Lemma~\ref{pre:index} all products of two pullbacks lie in
the subspace used in Lemma~\ref{lr:middle}. For each $z\in V$,
$(wy+LB_y)Lz=0$ by the definition of $u_{w,y}$, and
$(wy+LB_y)^2=w^2y^2-R(u_{w,y},u_{w,y})=0$.
The radical of the orthogonal complement of $LV$ in that
subspace is $LK$. Hence $wy+LB_y\in LK$, proving the claim.
Consequently
\[
             0=(wU)(wy)=-L(U+\Delta)Uy=-LU^2y\qquad(y\in K).
\]

\smallskip\noindent\emph{Two scalar equations.}
Complete $U$ to a basis $(U,Z)$ of $T$ with $R(Z,Z)=0$ and
$R(U,Z)=1$. Write $v=aU+bZ$, so $a/s^2\to1$ and $b=o(a)$.
Set $c=LU^3$. On $P$ the cubic $L(-)^3$ has only the pure $U$ term.
Thus
\begin{equation}\label{two:first}
 0=d^3L=ca^3+b\bigl(6a+3Lk^2Z+o(a)\bigr)
        =ca^3+b\bigl(3a+o(a)\bigr).
\end{equation}
Indeed $Lk^2Z/a\to Lw^2Z=-1$, and the remaining terms
containing $b$ are $o(a)$ after that factor is removed. Thus
$b/a^2\to-c/3$.

Since $wK\subset LP$, we have $wK^3=wK^2U=0$ by
$LK^2P=LU^2K=0$. In $d^3w$ the terms independent of $b$
therefore reduce to $3a^2wkU^2+a^3wU^3$. The coefficient of
$b$ is $6LwkZ+O(a)$, since $R(w,Z)=0$ and
$\|k\|=O(\sqrt a)$. The higher coefficients are bounded.
As $b=O(a^2)$, this gives
\[
 \begin{aligned}
 0=d^3w &=6bLwkZ+3a^2wkU^2+O(a^3)\\
        &=-6b\sqrt a-3ca^{5/2}+o(a^{5/2}).
 \end{aligned}
\]
Here $k/\sqrt a\to w$ and $w^2U^2=-L(U+\Delta)U^2=-c$.
Hence $b/a^2\to-c/2$. It follows that $c=0$, and
\eqref{two:first} gives $b=0$ on a tail since $a>0$ there.
Now take $J=d$ for any such index. Its projection is $a u_w$
and $LJ^3=J^4=0$ by $d^3=0$.
\end{proof}

\subsection{Nonisolation and strict positivity}

\begin{proposition}\label{arithmetic}
Let $V$ be a real vector space with lattice $\Lambda$ and rational
symmetric quartic form $F$. For $0\ne L\in V$ set
$R=F(L,L,-,-)$, $K=\ker R$ and $\pi:V\to V/K$. Let $S$ be the
smallest rational subspace containing $L$. Suppose $\dim\pi S\ge2$
and a cone $\cP$ in $V$ satisfies $\cP\cap K=\R_{\ge0}L$.
If along some sequence $t\to\infty$ nonzero classes
$M_t\in\Lambda\cap\cP$ satisfy \eqref{lr:scales}, then $[L]$
is transcendental over $\Q$. In particular, if $\rk R=2$,
$[L]$ is nonisolated in $\Sigma_2(S)$ for this quartic.
\end{proposition}
\begin{proof}
We have $L\in K$, so $\dim\pi S\ge2$ implies that the ray of $L$
is irrational. By discreteness the $M_t$ must tend to infinity in
norm. Otherwise a fixed nonzero lattice point would recur and
belong to $\cP\cap K$ since $\pi M_t\to0$. Thus the bounded distance
to $\R L$ gives $[M_t]\to[L]$.

If $[L]$ is algebraic, work in a rational subspace $W$ of minimal
dimension containing infinitely many of these points along a sequence
$t\to\infty$. It contains $L$ and hence $S$. Choose algebraic
linear coordinates on $W$ adapted to
$\R L\subset K\cap W\subset W$. This is possible since the quartic
form is rational. With $p=\dim\pi W\ge2$, the product of the
absolute values of the coordinates is $O(t^{1-p})$. In an integral
basis of $W\cap\Lambda$ this is at most $\|M_t\|^{-1/2}$ on a tail.
Schmidt's subspace theorem \cite{Sch} puts the points in a finite
union of proper rational subspaces of $W$, contrary to minimality.

If $\rk R=2$, choose a rational affine chart about $[L]$ in
$\PP(S)$. The equations $d^3=0$ are tested on a rational basis
of $V$, and rank two is expressed by vanishing of the order-three
minors and nonvanishing of some order-two minor. Hence
$\Sigma_2(S)$ is semialgebraic over $\Q$ in this chart.
By the transfer principle for real closed fields
\cite[Theorem~2.80]{BPR}, every rational open box containing
$[L]$ contains a point of $\Sigma_2(S)$ with real algebraic
coordinates. Since $[L]$ is transcendental, it cannot be isolated.
\end{proof}

\begin{proposition}\label{strict}
In the setting of Section~\ref{lr:sec}, suppose $\dim\pi S\ge2$
and $\pi S$ contains a positive vector. On $X$ assume that for a
very ample Cartier divisor $A_X$ we have $c_2(X)A_X^2>0$ and
$\operatorname{rad}(DA_X(-)(-))$ is spanned by the primes $Z$
with $D|_Z\equiv0$. On $Y$ assume
\begin{equation}\label{strict:nohigher}
 (LJ^3,J^4)\ne(0,0)
 \quad\text{if } J\in S,\quad z(J)>0,\quad R(J,J)=0 .
\end{equation}
Then
\[
                 x^4>0\qquad(x\in (K\cap S)\setminus\R L).
\]
\end{proposition}
\begin{proof}
If $\rk R=2$, Proposition~\ref{arithmetic} applies to the classes
of Proposition~\ref{lr:twists} by \eqref{lr:scales},
Section~\ref{pre:norm} and Proposition~\ref{pr:face}. Thus
$[L]$ is nonisolated in $\Sigma_2(S)$. Lemma~\ref{two:local}
and \eqref{strict:nohigher} exclude any nontrivial zero on
$K/\R L$, and Lemma~\ref{lr:middle} gives the required positivity.

Suppose now that $\rk R\ge3$. If the assertion fails, Lemma~\ref{lr:middle} gives a class
$x\in(K\cap S)\setminus\R L$ with $x^4=0$, a nonzero future
null vector $u_x$, and an identity
\[
                 q^*x^2=-q^*L\,q^*U_x,\qquad \pi U_x=u_x
\]
in real cohomology on a smooth common resolution
$X\xleftarrow{p}W\xrightarrow{q}Y$.

Let $S_D$ be the rational span on $X$. An injective rational
linear map carries the smallest rational span of a vector to
that of its image, by taking preimages of rational subspaces.
Thus $p^*D=q^*L$ gives $p^*S_D=q^*S$. In particular
$q^*x=p^*x_X$ for a unique $x_X\in S_D$. These equalities of divisor
classes also hold in real cohomology on $W$. Let $\phi=q_*p^*$
denote divisor pushforward. Since no step extracts a divisor,
every $p$-exceptional prime is $q$-exceptional. The difference
$p^*p_*q^*v-q^*v$ is $p$-exceptional for $v\in V$, so
$\phi p_*q^*v=v$. Also $\phi(S_D)=S$.
Proposition~\ref{tangent}(iii) gives
$R_X=\phi^*R$ for $R_X=D^2(-)(-)$. Hence $R_X$ has the same
rank, $x_X\in\ker R_X$, and $S_D$ contains a vector of positive
$R_X$-square. Pushing the cohomological identity to $X$ gives
\[
          x_X^2=-DB,\qquad B=p_*q^*U_x,\qquad
          \pi\phi(B)=u_x\ne0 .
\]
This contradicts Theorem~\ref{rank}.
This is where the restriction to $x\in S$ enters. A general
class of $K$ need not have a common pullback from $X$.
\end{proof}

\section{The height obstruction in arbitrary rank}\label{case:obstruction}

Recall the function $b_X$ from Section~\ref{compactsec}. If the
orbit of a nonzero nef $D$ has positive height infimum,
Proposition~\ref{compact} forces $b_X(H_i)\to\infty$ whenever
the ample classes $H_i$ have volume one and satisfy
$H_i\ge_{\rm nef}a_iD$ with $a_i\to\infty$. Theorem~\ref{main}
will contradict this divergence in the following setting.

\subsection{Geometric setting}
All varieties are complex and projective. Let $X$ be a smooth fourfold
with $K_X\sim0$ and $h^1(\OO_X)=h^{2,0}(X)=0$. Let $Y$ be a
$\Q$-factorial canonical fourfold with $K_Y\sim0$, birational to $X$
by a map extracting no divisors. Use a smooth common resolution
$p:W\to X$, $q:W\to Y$. Suppose
\[
 p^*D=q^*L,\qquad D,L\text{ nef},\qquad \nu(L)=2,\qquad
 c_2(X)D^2=\widehat c_2(Y)L^2=0 .
\]
We use numerical pullbacks, and the hat denotes the orbifold Chern
class in codimension two. Assume $L$ has positive degree on every
curve through a very general point. Set $V=N^1(Y)_\R$, and write
$\Lambda$ for the numerical lattice of integral Weil divisors.
This is a lattice since $\operatorname{Pic}(X)$ is finitely generated
and maps onto $\operatorname{Cl}(Y)$. Since $Y$ is $\Q$-factorial, a common positive multiple of a
finite set of generators is Cartier. Consequently there is a
single $d>0$ with $d\Lambda$ contained in the Cartier lattice.
The quartic values on $\Lambda$ and the intersection numbers
of its elements with all integral curves therefore have bounded
denominators. We use no such uniformity on the varying targets.

Fix a very ample $A$ on $Y$. Let $S$ be the smallest rational real subspace containing $L$ and set
\[
 R(x,y)=L^2xy,\quad K=\ker R,\quad Q(x,y)=LAxy .
\]
Write $\pi:V\to V/K$. We use the same letter $R$ on the quotient.
Here are the precise hypotheses. Only strict positivity on the
rational span enters the argument. The rank will stay arbitrary
from this point through Section~\ref{case:fixedpart}.
\begin{enumerate}[label=(\Roman*),ref=\Roman*]
\item\label{h:one} The form $R$ has signature $(1,r-1)$ on $V/K$,
where $r=\rk R\ge2$. The space $\pi S$ contains a positive
vector and has dimension at least two. Assume
\[
                x^4>0\quad (x\in(K\cap S)\setminus\R L).
\]

Assume also that $Q$ is nondegenerate. Thus $-Q$ induces a
positive definite form on $K/\R L$, since $Q$ is Lorentzian by mixed
index, $Q(L,L)=0$ and $K\subset L^{\perp_Q}$. Put
$\cC=\{z:R(z,z)>0,\ R(z,\pi A)>0\}$ in the quotient. With
$\cP=\overline{\Eff}(Y)$ assume
\[
 \pi\cP\subset\overline{\cC},\qquad
 \cP\cap K=\R_{\ge0}L,\qquad LK^3=0 .
\]
The last equality is polarized. For $k,x\in K$ define $u_{k,x}$ by
$Lkxv=-R(u_{k,x},\pi v)$ for all $v$. Assume $u_k=u_{k,k}$ is in
$\overline{\cC}$. In particular $R(A,u_k)=-Q(k,k)>0$
for $k\in K\setminus\R L$.
\item\label{h:two} If $J\in S$ and $\pi J\in\cC$, then $L+\delta J$
is big and nef for all sufficiently small $\delta>0$. If $J\in S$ has nonzero future null projection, then for
every fixed $s\ge0$ the class $L+\delta(A/2+sJ)$ is nef for
all sufficiently small $\delta>0$.

\item\label{h:three} Divisor pushforward $\phi:N^1(X)_\R\to V$
satisfies $D^2xy=R(\phi x,\phi y)$. For every sufficiently large
$t$ there is a nonzero class $M_t\in\Lambda\cap\cP$ with
$(tL+t^{-1}A)^3 M_t=O(1)$.
\end{enumerate}
We will use the classes from Proposition~\ref{lr:twists} for
(\ref{h:three}). Their degree bound ensures that the list of
primes in Lemma~\ref{low} is nonempty.

\begin{theorem}\label{main}
In this setting there are volume-one ample real classes $H_i$ on
$X$, positive numbers $a_i\to\infty$ and big integral Cartier divisors
$B_i$ on $X$ such that
\[
 H_i\ge_{\rm nef} a_iD,\qquad \sup_i H_i^3 B_i<\infty .
\]
\end{theorem}
The proof uses the fixed fourfold $Y$ for both lattice estimates and
intersection numbers. Auxiliary contractions may vary. We will show
that either a subspace generated by short integral vectors approximates
an ample class, or a sequence of scales forces a contradiction with the
pseudoeffective threshold of a single listed prime.

\subsection{A preliminary observation about height}
By Proposition~\ref{compact}, for every $B<\infty$ the volume-one ample classes $H$
with $b_X(H)\le B$ lie in translates of a bounded set by $\Gamma$.
Then the conclusion of Theorem~\ref{main} excludes
$\inf_{\gamma\in\Gamma}h(\gamma D)>0$ for any linear $h$ positive
on $C\setminus\{0\}$. Indeed, move $H_i$ into that bounded set and
apply $h$ to the nef inequalities. This explains precisely where the
compactness assertion enters.

\section{Lattice estimates and the choice of scales}\label{case:scales}

Choose $K=\R L\oplus W_0$. Lift a basis of $\pi S$ to $S$,
then complete to lifts of a basis of $V/K$. Their span $Z_0$
satisfies
\[
 V=\R L\oplus W_0\oplus Z_0,\qquad
 S=\R L\oplus (W_0\cap S)\oplus (Z_0\cap S).
\]
Identify $Z_0$ with $V/K$ by $\pi$.

Choose a Euclidean norm making the three coordinate summands
orthogonal and set
\[
 g_t(y,k,v)=tyL+k+t^{-1}v,\quad
 \Lambda_t=g_t^{-1}\Lambda,\quad P_t=tL+t^{-1}A .
\]
For fixed $y_0>0$ and $J$ of future timelike projection, put
$P=y_0tL+t^{-1}J$ when this is ample. Direct expansion gives
\begin{align}
 (g_t(y,k,v))^4&\longrightarrow
 6y^2R(v,v)-12yR(u_k,v)+k^4,\label{limit}\\
 P_t^2(g_t(y,k,v))^2&\longrightarrow
 R(A,A)y^2+4yR(A,v)+R(v,v)+2Q(k,k).\label{norm}
\end{align}
Here and below $R$ ignores lifts. Convergence holds coefficientwise.
The second limit is Lorentzian and nondegenerate, by completing the
square in $v$ and using $-Q$ on $W_0$. For $P$ the same computation
replaces the cross term by $4y_0yR(J,v)$, the $v$ term by
$y_0^2R(v,v)$ and the last term by $-2y_0R(J,u_k)$, while the
first becomes $R(J,J)y^2$.
In these coordinates $g_t^{-1}P\to(y_0,0,\pi J)$, a positive
vector for this limiting form. Completing the square replaces
$v$ by $v+2y\pi J/y_0$ and leaves the longitudinal term
$-3R(J,J)y^2$. For $k\ne0$ in $W_0$ the nonzero future vector
$u_k$ pairs positively with $\pi J$. Thus the normalized Hodge norms are
uniformly equivalent to the scaled Euclidean norm for each fixed
choice. In particular for primes
\begin{equation}\label{length}
 \|g_t^{-1}F\|\le C_J(1+P^3F)
\end{equation}
by Lemma~\ref{log}, since $P^4\to6y_0^2R(J,J)>0$ and
$\widehat c_2(Y)P^2$ stays bounded. The same holds for saturated
twists of bounded order.

We record a consequence of rationality that allows the transverse
space to be larger than $\pi S$. Let $t_i\to\infty$, and consider
any finite list of lattice vectors
$b_{ij}=g_{t_i}(y_{ij},k_{ij},v_{ij})$ of bounded scaled length.
Their images in $V/S$ are bounded. After passing to a subsequence
they are constant, say $\eta_j$, by discreteness. Their images in
$(V/K)/\pi S$ tend to zero, hence are identically zero on this
subsequence. Thus $v_{ij}\in Z_0\cap S$ and $k_{ij}\bmod S=\eta_j$.
In particular, for fixed real coefficients $c_j$,
\begin{equation}\label{sc:coset}
 \sum_j c_j k_{ij}\longrightarrow0
 \quad\Longrightarrow\quad
 \sum_j c_j b_{ij}\in S\quad\text{for every }i,
\end{equation}
since $\sum c_j\eta_j=0$. In the special case of a sequence of
lattice vectors tending to zero in scaled coordinates, membership
in $S$ holds on a tail even without extraction.

From this point through the completion of the proof in
Section~\ref{case:fixedpart} we suppose, for a contradiction, that the
conclusion of Theorem~\ref{main} fails. The coordinate expansions
\eqref{limit} and \eqref{norm} above are independent of this supposition.
\begin{lemma}\label{plane}
Let $t_i\to\infty$ and let $U_i$ be generated by a fixed number of
independent vectors of $\Lambda$ of bounded scaled length.
Every Grassmann limit in the original coordinates lies in $K$.
If the first minima of $\Lambda_{t_i}$ are bounded below, no limit
of $g_{t_i}^{-1}U_i$ contains both the longitudinal line and a nonzero
pure transverse vector.
\end{lemma}
\begin{proof}
Take the exterior product of the chosen columns in the original
lattice. Components with two transverse factors, or one transverse
factor and no longitudinal factor, tend to zero. Components with
both a longitudinal and one transverse factor are bounded.
If the exterior products are unbounded, pass to a subsequence on
which their norms diverge and normalize. Only components in
$\bigwedge K$ remain. If bounded, the exterior product is constant
on a subsequence. Its subspace has transverse rank at most one. In
rank one the product is divisible by the longitudinal vector, since
wedging the transverse component with $L$ gives zero and the
remaining vectors are in $K$. More explicitly, in a basis with a
single transverse lift, the wedge of the other basis vectors in $K$
must be divisible by $L$. Thus the rational subspace contains $L$ and hence $S$,
contrary to $\dim\pi S\ge2$. This proves the first assertion.

Under the lower bound on first minima, the scaled columns remain
independent in the limit. Indeed the covolume of the lattice they
generate in their span is bounded below by packing balls of a fixed
radius. Pass to convergent columns. Each polarized quartic coefficient
on these columns is eventually equal to its limit by discreteness.
Suppose the limit span contains the longitudinal vector and a pure
transverse vector $v\ne0$. Use fixed coefficients in the limiting
columns to express each vector, and apply the same coefficients to
the original columns. By \eqref{sc:coset} both resulting classes lie
in $S$ and $v$ itself belongs to $Z_0\cap S$. The original
planes so obtained are two-dimensional and lie in $U_i\cap S$.
Pass to a subsequence on which both these planes and $U_i$
converge. The limit plane lies in $K\cap S$ by the first assertion. If $R(v,v)\le0$, \eqref{limit} and the
eventual equality of all polarized quartic coefficients show that
the original quartic is nonpositive on every such plane on a tail.
This contradicts strict positivity on $(K\cap S)\setminus\R L$
in (\ref{h:one}) upon passing to a limit plane.

Otherwise, changing sign if necessary, take $v$ future timelike.
The map $\phi=q_*p^*$ is surjective because $X\dashrightarrow Y$
extracts no divisors. The rational subspace
$p^*N^1(X)_\R\cap q^*N^1(Y)_\R$ contains $q^*L$ and hence $q^*S$.
For $x\in S$ define $\sigma x$ by $p^*\sigma x=q^*x$.
This is rational and is a right inverse of $\phi$ there. Extend
it to a rational right inverse on all of $V$, and fix an integer
$d'>0$ such that $d'\sigma(\Lambda)$ is integral Cartier. By (\ref{h:two}),
$B_i=t_iD+t_i^{-1}\sigma(v)$ is big and nef and dominates $t_iD/2$.
Its volume is bounded above and below away from zero, and $c_2(X)B_i^2$
is bounded. The two expressions
\[
 B_i^3\sigma(g_{t_i}\cdot),\qquad
 B_i^2\sigma(g_{t_i}\cdot)^2
\]
have bounded coefficients. Indeed, by (\ref{h:three}), $D^3=0$ and
$D^2\sigma(k)\sigma(x)=R(k,x)=0$ for $k\in K$, $x\in V$,
eliminating all positive powers of $t_i$. Write $b_{ij}$ for
the original generators. For fixed coefficients $c_j$ such
that $\sum_j c_jg_{t_i}^{-1}b_{ij}\to(1,0,v)$, the difference
$B_i-\sum_j c_j\sigma(b_{ij})$ thus has seminorm tending to zero
for the volume normalization of $B_i$. This remains true after
dividing both terms by $(B_i^4)^{1/4}$, and the generators
$d'\sigma(b_{ij})$ have bounded seminorm. Approximate each $B_i$ by adding a sufficiently
small ample class and renormalizing. All assertions persist with
a true norm, including the lower bound by a fixed multiple of $t_iD$.
In a sufficiently large fixed multiple of the resulting polarization,
approximate by a vector in the span and round coefficients to integers.
The rounding error is bounded by half the sum of the generator lengths.
More explicitly, let $P_i'$ denote the perturbed, normalized class and
let $C_0$ bound half the sum of the lifted generator lengths. Choose
a fixed integer $m$ with $C_0<\delta m/2$. The distance of $mP_i'$
to the lifted span is then less than $\delta m/2$ on a tail. Rounding
gives an integral Cartier class within $\delta m$ of $mP_i'$.
The integral assertion of Lemma~\ref{correct} applies on the smooth
$X$, where $c_2(X)(P_i')^2$ is bounded. It gives a big integral
Cartier class of bounded degree as required.
\end{proof}

\begin{proposition}\label{pure}
There are $t_i\to\infty$ and $c>0$ such that
\begin{equation}\label{pureeq}
 \lambda_1(\Lambda_{t_i})\ge c,\qquad
 \text{every bounded sequence in }\Lambda_{t_i}
 \text{ has all its limit points in } W_0.
\end{equation}
From any sequence with the first bound we can obtain this conclusion
by subselection and diagonal changes of scale by fixed factors.
\end{proposition}
\begin{proof}
The second successive minimum is bounded below on a tail. Otherwise
two independent vectors tend to zero in scaled coordinates.
Both classes then belong to $S$ by \eqref{sc:coset}. By
\eqref{limit} and integrality the quartic eventually vanishes
identically on their original plane. A limiting plane lies in $K\cap S$ by Lemma~\ref{plane},
contradicting (\ref{h:one}). Hence the first
minimum cannot tend to zero on the entire tail. If it did, the
shortest line in the original lattice would be locally constant
by the gap, hence constant. A fixed primitive generator tending to
zero in scaled coordinates would lie on $\R L$, impossible.

Pass to a sequence with the first bound. By Chabauty compactness
\cite[Proposition~2(iii), (iv), (vi)]{dLH} the scaled lattices in Euclidean space
converge locally after extraction to a closed subgroup $\Delta$.
The uniform lower bound makes $\Delta$ discrete. Apply
Lemma~\ref{plane} to lifts of elements of $\Delta$ forming a basis of its real span.
If its span misses the longitudinal line, increase $t$ by a fixed
factor $M$, which acts by $(y,k,v)\mapsto(y/M,k,Mv)$ on the
limit group. The old norm of any vector with new norm at most $B$
is $O(B)$ independently of $M\ge1$, by injectivity of projection
onto $(k,v)$ on this span. Only finitely many vectors qualify.
As $M\to\infty$ they must have $v=0$ and their limits are middle
vectors. Nonzero survivors have a uniform positive lower norm by
the same projection bound. If the span contains the longitudinal
line it misses the entire pure transverse space except zero.
Decrease $t$ by $M$ and use projection onto $(y,k)$ instead.
Write $c_0>0$ for the original lower bound on the first minimum.
After either change of scale, for fixed $M$ the first minimum
is at least $c_0/M$. Let $\eta>0$ be a uniform lower bound on
the lengths of nonzero vectors in the rescaled limit groups,
as obtained from the projection bound. For each fixed $M$ the
compact annulus $c_0/M\le\|w\|\le\eta/2$ is therefore eventually
disjoint from the rescaled lattices. Take $M\to\infty$ diagonally,
keeping the new parameters tending to infinity and approximating
every lattice vector of norm at most $M$ by a point of the
corresponding limit group within $1/M$. This gives \eqref{pureeq}
with $c=\eta/2$.
\end{proof}

\section{Primes of low degree and their contractions}\label{case:low}

Fix any sequence as in \eqref{pureeq}. Choose two nonproportional
nonzero future null vectors in $\pi S$,
which exist since $\pi S$ contains a positive vector and has
dimension at least two. For either of them take a lift $J_0\in S$. Write
\[
 J_s=A+sJ_0,\quad y_s=\sqrt{R(A,A)/R(J_s,J_s)},\quad
 P_i(s)=y_st_iL+t_i^{-1}J_s .
\]
For each fixed $s\ge0$ these are eventually ample and comparable
in nef order to $P_{t_i}$. For the upper comparison take $c>y_s$
with $cA-J_s$ ample. For the lower comparison use $J_s-A/2$ in
(\ref{h:two}) and retain $y_s/2$ of the longitudinal coefficient.
Their fourth powers tend to $6R(A,A)$. We may make general rational
ample approximations of relative nef error tending to zero,
so close that the scaled polynomial coefficients change by $o(1)$.
Write $P$ for such an approximation normalized by a rational factor
to volume tending to one.

We choose the rational approximations separately for each fixed
parameter and lift. In addition to the relative nef error we require
the error in the normalized Chern intersection to be $o(1)$, which is
possible by continuity on the fixed model. The subsequence and the
list in the following lemma are selected using $P_{t_i}$ alone.
Consequently they work for every fixed choice of the lift and
parameter, with a tail that may depend on that choice.

Polarizing \eqref{limit} gives the coefficientwise limit
\[
 P_i(s)^3 g_{t_i}(y,k,v)\ \longrightarrow\
 3y_s y R(J_s,J_s)+3y_s^2 R(J_s,v).
\]
The normalizing factors tend to $(6R(A,A))^{-1/4}$. By
\eqref{pureeq}, every bounded sequence of scaled lattice vectors
has all its limit points in $W_0$, where the displayed linear
form vanishes. Hence $P^3$ evaluated on the original vectors
tends to zero.

\begin{lemma}\label{low}
After extraction there are a fixed number $m\ge1$ of primes $E_{ij}$,
$1\le j\le m$, with $g_{t_i}^{-1}E_{ij}\to(0,k_j,0)$, the $k_j$
independent, and $P^3E_{ij}\to0$. All other primes have degrees
tending uniformly to infinity. Write $\cP_i'$ for the closed cone
generated by these other primes. Then
\begin{equation}\label{ag:residual}
 \cP=\sum_j\R_{\ge0}E_{ij}+\cP_i',\qquad
 \|g_{t_i}^{-1}z\|\le C P^3z\quad(z\in\cP_i').
\end{equation}
If $M_i=\sum_j b_{ij}E_{ij}+z_i$ is integral, $b_{ij}\ge0$,
$z_i\in\cP_i'$ and $P^3z_i=O(1)$, then $z_i=0$ for large $i$.
In particular this applies if $P^3M_i=O(1)$. Both conclusions
also hold along every subsequence.
\end{lemma}
\begin{proof}
List all primes of $P_{t_i}^3$-degree at most one. By \eqref{length}
and packing there are boundedly many possible classes. Any sequence
of such primes has a subsequence with nonzero middle limit by
\eqref{pureeq}. Its degree tends to zero by polarizing \eqref{limit},
and its square against $P_{t_i}^2$ has strictly negative limit by
\eqref{norm}. Thus distinct primes cannot have the same class.
The same argument excludes bounded degrees among unlisted primes.
Fix the number and the limits by extraction.

For distinct indices $j,h$ the intersection $P_{t_i}^2E_{ij}E_{ih}$
is nonnegative. Thus $-Q(k_j,k_h)\le0$. Every nonzero element
of the group $\sum_j\Z k_j$ has norm at least $c$ by applying
\eqref{pureeq} to the corresponding fixed integral combination
of the $E_{ij}$. Since a discrete subgroup of a Euclidean space
is a lattice in its real span, a real dependence would give an
integer dependence. Splitting the signs gives two sums with
nonnegative coefficients representing the same vector. Their
inner product for $-Q$ is nonpositive, so both sums vanish.
This gives a nontrivial nonnegative integral relation, which
would make a nonzero effective integral combination of the $E_{ij}$
tend to zero in scaled coordinates, contradicting \eqref{pureeq}.

The estimate in \eqref{ag:residual} follows from \eqref{length}
and divergence of unlisted degrees. The decomposition follows by
approximating by effective classes at fixed $i$, since the degree
bounds the coefficients of all listed primes.

For the last assertion subtract $\sum_j\lfloor b_{ij}\rfloor E_{ij}$
from $M_i$. The remaining lattice vector has bounded scaled norm,
so its degree tends to zero by \eqref{pureeq}. This degree dominates
$P^3z_i$, hence $\|g_{t_i}^{-1}z_i\|\to0$. For every fixed $N$, the integral vectors
\[
 nM_i-\sum_j\lfloor n b_{ij}\rfloor E_{ij},
             \qquad 0\le n\le N,
\]
have scaled length at most $1+\sum_j\|g_{t_i}^{-1}E_{ij}\|$
for $i\gg_N1$. The number of distinct vectors in this ball is
bounded independently of $N$ by packing and \eqref{pureeq}.
Fix $N$ larger than this bound. Two vectors must coincide, so
$M_i$ and hence $z_i$ belong to the span of the listed primes.
On this span $|P^3z|\le o(1)\|g_{t_i}^{-1}z\|$
by independence of their limits. Now \eqref{ag:residual} gives
$z_i=0$.

Finally the nonzero integral classes $M_{t_i}$ of (\ref{h:three})
have bounded $P^3$-degree by nef comparison and pseudoeffectivity.
They belong to the cone of the listed primes on a tail, so $m\ge1$.
\end{proof}

\begin{proposition}\label{contract}
For each fixed parameter there are birational contractions
$\Phi_i:Y\dashrightarrow Z_i$ extracting no divisors and contracting
exactly the listed primes, where $Z_i$ is $\Q$-factorial canonical,
$K_{Z_i}\sim0$ and $H_i=\Phi_{i*}P$ is ample. They satisfy
$H_i^4=P^4+o(1)$ and the minimum $H_i^3$-degree of numerically
nonzero integral pseudoeffective Weil divisors tends to infinity.
In particular \eqref{gap} holds. At a very general point every
curve $C$ through it satisfies
\begin{equation}\label{compare}
 PC\le H_i C'\le2PC
\end{equation}
for its strict transform $C'$.
\end{proposition}
\begin{proof}
Omit $i$ and set $h_j=P^3E_j$. By \eqref{norm} and its
variant, the independent middle limits span a negative definite
space for the limiting intersection form. Hence for fixed
parameter there is $c>0$ such that, for all large $i$,
\[
       -P^2T^2\ge c\sum_j u_j^2,\qquad T=\sum_j u_j E_j .
\]

Apply \cite[Proposition~4.11]{GLSW} to the projective
$\Q$-factorial klt Calabi--Yau pair $(Y,0)$. We use only the
inclusion for big classes and disjointness of chamber interiors.
The big class $P+\sum_j E_j$ belongs to a full-dimensional Mori
chamber. Since the list was fixed independently of the ample
approximation, we may choose $P$ rational ample within the
prescribed open tolerances so that the sum is in the interior of
this chamber. Indeed a full-dimensional convex cone is contained
in the closure of its interior.

Represent $P$ by an effective $\Q$-divisor and put $B=P+\sum_j E_j$.
For small rational $\epsilon>0$ the pair $(Y,\epsilon B)$ is klt
with big log canonical divisor. Take a log terminal model
$\Phi:Y\dashrightarrow Z$ by \cite[Theorem~1.2(1)]{BCHM}.
By \cite[Lemma~4.4]{GLSW}, its chamber contains $\epsilon B$,
hence $B$. Its interior thus meets the chosen chamber's interior,
so the two chambers coincide. Consequently $H:=\Phi_*B$ is ample
by the description of the interior in the proof of
\cite[Lemma~4.2]{GLSW}.
Fix a rational volume form giving $K_Y=0$. Since $\Phi$ extracts
no divisor, the same form gives $K_Z=0$. On a smooth resolution of
the graph with maps $p',q'$ to source and target, negativity
of the log terminal model for $\epsilon B$ gives
\[
 p'^*(P+\textstyle\sum E_j)=q'^*H+F
\]
with $F$ effective and $q'$-exceptional. We claim that
$F\le p'^*\sum E_j$. For sufficiently divisible $m$ we have $q'_*\OO(mF)=\OO_Z$
by normality and exceptionality. Since $mH$ is free, the fixed
part upstairs is exactly $mF$. Comparing with the subsystem
given by $|mP|+m\sum_jE_j$ gives the indicated upper bound,
as $mP$ is free.
Put $G=q'^*H-p'^*P\ge0$ and $T=p'_*G=\sum_j u_jE_j$.
The movable class $P+T$ pairs nonnegatively with $P^2E_j$ for
each $j$. Multiplying by $u_j\ge0$ and summing gives
\[
       c\sum_j u_j^2\le -P^2T^2\le P^3T=\sum_j h_j u_j .
\]
Since $h_j\to0$ for each $j$, all $u_j$ tend to zero.
Thus on the source the fixed part contains precisely the listed
primes, all contracted since $F$ is exceptional over $Z$.
Conversely, strict negativity of the log terminal model for
$K_Y+\epsilon B\sim_{\Q}\epsilon B$ puts the strict transform of
every contracted prime in $F$. Thus $\Phi$ contracts exactly the
listed primes and $H=\Phi_*P$. The divisor of our volume form on the graph is effective by
canonicity of $Y$, so $Z$ is canonical.

Negativity over the source gives $0\le G\le p'^*T$.
By monotonicity and Khovanskii--Teissier,
\[
 P^4\le H^4,\qquad (P^4)^{3/4}(H^4)^{1/4}
 \le P^4+P^3T=P^4+o(1).
\]
For every unlisted prime $F_0$, its strict transform on the graph
is outside the support of $G$, so
\begin{equation}\label{primecompare}
 P^3F_0\le H^3\Phi_*F_0 .
\end{equation}
For $0\le s\le1$, movability of $P+T$ gives
$P^2(P-sT)E_j\le (1+s)h_j$. Lemma~\ref{subtract} gives
$\vol(P-T)\ge P^4-15P^3T>0$. Away from the support of one effective
representative of $P-T$ and the exceptional loci, the graph comparison
gives \eqref{compare} including for curves meeting the exceptional
locus away from the marked point.

For either graph morphism $a$ the divisor pushforward is
well defined on numerical classes. Indeed if $B_0\equiv0$ on
the graph, $B_0-a^*a_*B_0$ is exceptional and numerically trivial
over the base. Negativity with both signs gives zero. Here
$\Q$-factoriality makes the pullback well defined. Consequently
\eqref{primecompare} extends by linearity and closure to
$\cP_i'$ on each fixed model.
Finally let $D_i$ be any integral pseudoeffective Weil divisor on
$Z_i$ with $H_i^3D_i=O(1)$. The divisor $p'_*q'^*D_i$ is
pseudoeffective, by continuity of pullback and pushforward on
effective limits. It has integral coefficients away from the
listed primes, since $\Phi_i$ extracts no divisors. Round up its
coefficients along the listed primes to obtain an integral pseudoeffective lift
$M_i$ with $\Phi_{i*}M_i=D_i$. Write
$M_i=\sum_j b_{ij}E_{ij}+z_i$ as in \eqref{ag:residual}.
By \eqref{primecompare} and continuity,
\[
            P^3z_i\le H_i^3\Phi_{i*}z_i=H_i^3D_i=O(1).
\]
Lemma~\ref{low} gives $z_i=0$ for large $i$, hence $D_i\equiv0$.
This proves \eqref{gap} in every order at once, since every twist
is pseudoeffective by Section~\ref{pre:norm}.
\end{proof}

The targets $Z_i$, as well as $Y$, have $h^1(\OO)=0$ by rational
singularities and birational invariance on resolutions. The ample
transforms are rational since $Z_i$ is $\Q$-factorial. Together with
the volume estimate this verifies the standing assumptions of
Section~\ref{jetsec} on the targets.

\section{Product covers of the contracted models}\label{case:products}

The varieties $Z$ of Proposition~\ref{contract} have no reflexive
one- or two-forms, by extension to a resolution \cite[Theorem~1.4]{GKKP} and
birational invariance. In particular $h^1(\OO_Z)=0$.
By singular Beauville--Bogomolov decomposition \cite[Theorem~1.5]{HP} and \cite[Proposition~12.10]{GGK},
besides the transitive holonomy cases we must consider torus covers,
two surface factors, and an elliptic curve times a threefold of
restricted holonomy $\SU(3)$. All covers in this section are
quasi-\'etale. We exclude the first two possibilities using the
degree bound of Proposition~\ref{contract}.
We use the Galois product presentations of Section~\ref{pre:galois}.

\subsection{The torus case}
Write $q:T\to Z=T/G$, first dividing out pure translations.
There are only finitely many conjugacy classes of finite subgroups
of $\mathrm{GL}_8(\Z)$ by \cite[Theorem~9.1]{Bridson}. After
extraction we may therefore mark $H^1(T,\Z)$ so that the image of $G$ and the
orientation are fixed. The action is faithful, so $\deg q$ is fixed.
Put $M=(\bigwedge^2\Z^8)^G$ and $M_\R=M\otimes_\Z\R$. The absence of invariant holomorphic
two-forms makes $M$ entirely of type $(1,1)$, whence
$q^*N^1(Z)_\R=M_\R$ by Lefschetz and averaging. In particular $M$ consists of integral divisor classes on every marked torus.
The pulled-back ample cone is a component of
$\{x\in M_\R:x^4>0\}$, since the signature of a nondegenerate
Hermitian form is locally constant. This semialgebraic set has
finitely many components, so we may fix the component as well.

Choose a reference quotient in this subsequence. By
Proposition~\ref{ds:finite} it has a rational polyhedral cone
whose automorphism translates cover its ample cone. Identify the
divisor spaces by the markings above. We use the automorphisms
only on the reference quotient. Their linear action on $M_\R$
preserves the common ample cone, the
quartic and the pulled-back Cartier lattice of the reference quotient.
Thus for each current class we can write $q^*H=\sum_j a_jv_j$ with
$a_j\ge0$, where the $v_j$ are simultaneous translates of fixed
nonzero generators in that lattice. Each $v_j$ is integral in $M$
and nef on the current torus by closure of the common ample cone.
We need no Cartier descent to the current quotient, since we use
only the Weil divisor obtained by pushforward.
Some coefficient is bounded below uniformly,
since the quartic on these combinations is fixed and $(q^*H)^4$ is
bounded below. The terms $a_j(q^*H)^3v_j$ are nonnegative and have
bounded sum. For an index $j$ with $a_j$ bounded below, the pushforward $q_*v_j$ is
therefore an integral pseudoeffective Weil class of positive bounded
degree, contradicting Proposition~\ref{contract}.

\subsection{Two surfaces}
After quotienting by pure translations acting trivially on the
other factor, the group order is bounded. Indeed automorphisms of
a singular K3 lift to its K3 resolution and act faithfully on its
integral second cohomology \cite[Chapter~15, Proposition~2.1]{HuyK3}. For an abelian surface take
the action on first cohomology modulo translations. Allow also the
permutation of the two factors. The bound now follows by reduction
modulo three \cite[Lecture~I, Lemma~1]{SerreBounds}.
The pullback polarization is
$H_1+H_2$, since at least one irregularity vanishes \cite[Chapter~III, Exercise~12.6(b)]{Hartshorne}, and
$H_1^2H_2^2$ is bounded above and below.

Choose the factor with $H_1^2$ bounded below. Its stabilizer has
no invariant holomorphic two-form, since summing the translates
over the orbit would otherwise give one downstairs. Take the
invariant integral second cohomology lattice on the smooth surface
or K3 resolution. It is entirely of type $(1,1)$, contains a
positive real class and has Lorentz signature.
Only finitely many such invariant lattices occur up to isometry,
by \cite[Theorem~9.1]{Bridson} applied to the orthogonal groups
of the fixed K3 and abelian surface lattices. For each such lattice,
\cite[Proposition~4.2 and Example~4.8]{Loo} cover its positive
cone by integral isometric translates of a rational polyhedral
cone. Write a unit positive $h$ as a nonnegative combination of
the corresponding translates of fixed nonzero integral generators.
Since $h^2=1$, some coefficient is uniformly bounded below.
Pairing with $h$ shows that the corresponding generator $x$
satisfies $x^2\ge0$ and $0<hx\le C$.
Apply this to $h=H_1/\sqrt{H_1^2}$. On a K3, Riemann--Roch and
positive pairing with the nef $h$ give an effective representative.
It survives pushforward from the resolution by positive pairing.
On an abelian surface the forward nonnegative cone consists of
semipositive forms, hence $x$ is nef. In both cases pull the
integral class back to the product and push it down to $Z$.
This gives an integral pseudoeffective Weil class of positive
degree $3(H_1x)H_2^2=O(1)$, contradicting Proposition~\ref{contract}.

\subsection{The elliptic factor}
Write $Z=(E\times T)/G$ with $\dim T=3$. First divide out the
two subgroups acting trivially on one factor. They form a direct
product and preserve the volume forms on the respective other
factors since $K_Z\sim0$. The subgroup acting only on $E$ consists
of translations. All intermediate covers are quasi-\'etale by
multiplicativity of ramification indices. Thus the new threefold
is klt with trivial canonical class and still has restricted
holonomy $\SU(3)$ \cite[Corollary~4.8]{GGK}. Keep the notation
$E,T,G$ for the new factors and residual group. The residual
action on each factor is faithful, since an automorphism over
the corresponding finite quotient belongs to its deck group.
General stabilizers are therefore trivial. The two projections
to $E/G$ and $T/G$ have general fibers $T$ and $E$, respectively.
Moreover $E/G\simeq\PP^1$, since a nonzero one-form on this curve
would pull back to a nonzero reflexive one-form on $Z$. Write
$w$ for the $H$-degree of a general elliptic leaf. No bound
on $\lvert G\rvert$ is assumed. Over a big smooth open set
the tangent bundle splits into a line $L_e$ and a rank-three
summand $F$.

The projectors onto the two factors descend on the open set where
the cover is \'etale. They extend to $Z_{\reg}$ since its omitted
subset has codimension at least two. Their idempotent identities
persist, and the projectors are parallel by
\cite[Theorem~8.2]{GGK}. In particular $F$ is a parallel summand as
required in Lemma~\ref{directions}. The pulled-back polarization splits by
\cite[Chapter~III, Exercise~12.6(b)]{Hartshorne} since
$h^1(T,\OO_T)=0$. After clearing denominators the Ricci-flat
metric pulls back to the product metric by
\cite[Propositions~3.5 and~3.7]{GGK}. Hence by
\cite[Corollary~4.8]{GGK} the restricted holonomy acts trivially
on $L_e$ and as $\SU(3)$ on $F$.

\begin{lemma}\label{ell}
On a sequence of such quotients satisfying \eqref{gap}, covering
families of integral curves of degree tending to zero eventually
consist generically of elliptic leaves. If $w$ is bounded below by
a positive constant, the very general Seshadri constants have
positive lower limit.
\end{lemma}
\begin{proof}
First consider curves in fibers of $f:Z\to E/G\simeq\PP^1$.
The Cartier divisor $R_f=(f\times f)^*\Delta_{\PP^1}$ is prime.
Indeed every fiber of $f$ has dimension three, so no component
of this divisor can lie over a point. The geometric generic fiber
of $f$ is integral and $f$ is smooth at its generic point.
Set $a=\ord_{R_f}\sigma$ for the diagonal equation of
Section~\ref{jetsec}. Fixing a general first variable gives
$aH^3G_0\le kH^4$ for a general fiber $G_0$. Since $G_0$ is
a nonzero effective Cartier divisor, \eqref{gap} gives $a/k\to0$.
Divide out this power and multiply by the pullback of a section
of $\OO(a,a)$ nonzero at the generic point of the base diagonal.
The resulting equation has the same bundle and restricts
nontrivially to $R_f$. Its order on the relative diagonal is
finite and at least $\tau k/2$, since the equation of $R_f$ has
order one along the diagonal at a general smooth point.

Over the submersion locus take the first nonvanishing relative
symbol, of degree $N\ge\tau k/2$. It is a section of
$\Sym^N F^\vee(2kH)$. At the generic point of each multiple
fiber take a free product chart with coordinates $(z,v)$ and
base coordinate $z^d$. Restrict the adjusted equation to
$z_1=z_2$ and expand in $v_2-v_1$. All terms below $N$ vanish
on a dense open set, hence identically. The term of degree $N$
extends the symbol regularly without dividing by $df$.
This gives a section on $Z_{\reg}$ by extension in codimension
two. Lemma~\ref{directions} with $\alpha=1/2$ and transitivity of
$\SL_3$ on relative directions give
\begin{equation}\label{fiber}
 HC\ge(\tau/4)\mult_x C
\end{equation}
for every fiber curve through a general point $x$. Indeed,
restrict to the product of the fiber with itself before applying
the first-variable derivative argument. A derivative of order
less than $N/2$ is nonzero on a chosen branch and its section
vanishes at $x$ to order at least $N/2$.

For the original equation with order $N$, directions of order
at least $\alpha N$ for fixed $\alpha>0$ are contained in
$\PP(L_e)\cup\PP(F)$ by Lemma~\ref{directions}, since mixed
directions form one dense orbit. At a general smooth point of
a general curve of degree tending to zero its tangent must be in
this union, by the derivative argument with $\alpha=1/2$.
Irreducibility and the two projections put the entire curve in
one leaf. Equation~\eqref{fiber} leaves only elliptic curves.

For the assertion about Seshadri constants put
$\epsilon=\eps(H;x_{\rm vg})$ and suppose $\epsilon\to0$ along
a subsequence. By \cite[Theorem~3.1]{EKL} there is a covering
family of integral subvarieties $V$ of some dimension $j\ge1$
with
\[
                     H^jV\le (2j\epsilon)^j .
\]
Indeed, apply the theorem to a Cartier multiple of $H$ and rescale,
taking the exceptional set to contain the images of all
nondominating families in the countably many Hilbert schemes.
Without such a family the theorem would give a very general
constant at least $2\epsilon$. We include $Z$ itself among the
possible $V$.

Take $V$ very general in this family. At a very general smooth
point $x\in V$, also very general in $Z$, any section of $kH$
nonzero on $V$ has order on $V$ at most
\[
            kH^jV/\epsilon^{j-1}\le (2j)^j k\epsilon .
\]
For $j\ge2$ write the zero divisor on $V$ as
$\sum_\alpha n_\alpha W_\alpha$. Clearing Cartier denominators,
\cite[Proposition~5.1.9]{LazI} gives
$\epsilon^{j-1}\operatorname{mult}_x W_\alpha\le H^{j-1}W_\alpha$
for each component through $x$. Summing with multiplicities gives
the bound since $V$ is smooth at $x$. For $j=1$ use the degree directly.

If $T_x V$ contains a direction with both components nonzero,
Lemma~\ref{directions} with $\alpha=1/2$ and the transitive
action on mixed projective directions give a derivative in the
first variable of the original diagonal equation, of order less than
$N/2$, whose initial form in the second variable is nonzero on
that direction. Its restriction to $V$ is nonzero and has order
at least $\tau k/2$, a contradiction. Thus at general points of
$V$ its tangent space is contained in $L_e$ or $F$. Irreducibility
and generic smoothness in characteristic zero put $V$ in a fiber
of one of the two projections. Inside a fiber of $f$, inequality
\eqref{fiber} gives $\eps(H|_V;x)\ge\tau/4$, hence
$H^jV\ge(\tau/4)^j$. The remaining alternative is a general elliptic
leaf of degree $w\le2\epsilon$, impossible if $w$ is bounded below.
\end{proof}

\section{Uniformity in the transverse direction}\label{case:uniform}

We next compare scales on the same fixed $Y$. In this section
write $P=y t_i L+J/t_i$ before normalization, with $y=y_s$ and
$J=J_s$. For the estimates involving $H_i$ use a rational approximation
of this unnormalized class, so $H_i^4/P^4\to1$. Condition \eqref{gap}
is unaffected by bounded rescalings away from zero.

Whenever we use Section~\ref{jetsec} or Lemma~\ref{ell}, rescale the
source and target simultaneously by positive rational numbers tending
to $(6R(A,A))^{-1/4}$. Both fourth powers then tend to one. The
limiting factor is independent of the fixed parameter. This preserves
\eqref{compare} and the alternatives of tending to zero or having
positive lower limit for the degrees and Seshadri constants.
For each fixed parameter write $\widehat P_i$ for a rational
approximation before normalization, chosen as in
Proposition~\ref{contract}. Thus
$(1-o(1))P\le_{\rm nef}\widehat P_i\le_{\rm nef}(1+o(1))P$,
and in the unnormalized comparisons $H_i=\Phi_{i*}\widehat P_i$.
In particular the relative error on any nonzero effective curve
is $o(1)$ even when its degree tends to zero.

\begin{lemma}\label{bias}
Suppose the contracted model has the elliptic product cover, and
let $C_i$ on $Y$ correspond to a general elliptic leaf. Then
\[
 \frac{t_i LC_i}{PC_i}\longrightarrow0,\qquad
 \|C_i\circ g_{t_i}\|\le C_{y,J} PC_i .
\]
\end{lemma}
\begin{proof}
The image of the nonisomorphism locus on the target has dimension
at most two. Its projection to the three-dimensional base misses
a general point. Thus the leaf avoids it entirely and intersection
with the leaf is computed by pushforward of any divisor. In particular
$E_{ij}C_i=0$. Normalize $P$ to volume one for Lemma~\ref{correct}.
Its Chern number is bounded for fixed $y,J$, and the norm of every
scaled unit vector is bounded by \eqref{norm} and its variant.
Adding and subtracting such a vector from a large fixed multiple of
the normalized polarization, we may make both classes big by adding
only listed primes, by Lemma~\ref{low}. Pair with the covering
curves to obtain the second estimate.

Suppose $\ell_i=(C_i\circ g_{t_i})/(PC_i)\to\ell$ with
$\ell(1,0,0)=\lambda>0$. Denote the corresponding value before
passage to the limit by $\lambda_i$. Since $J+cL$ is nef for
some fixed $c$, we have $y\lambda\le1$. Let $U_i$ be the elliptic
component of $H_i$. On the product the two projections of the
polarization descend numerically by finite averaging. Then
\[
 H_i^3U_i=H_i^4/4,\qquad U_i C_i'=H_i C_i'.
\]
Both $U_i$ and $\Phi_{i*}(t_iL)-\lambda_i' U_i$ are movable, where
$\lambda_i'=t_iLC_i/(H_i C_i')=\lambda_i+o(1)$.
Indeed, the pushforward of an ample class under a birational
contraction extracting no divisors is movable, by pushing forward
general members of free systems. Hence $\Phi_{i*}(t_iL)$ is
movable by approximation. On $E\times T$ the elliptic component
is determined by the degree on a general elliptic leaf, so
subtraction of $\lambda_i' U_i$ leaves exactly the threefold
component. To see that this component is movable, first pull back a
movable system and restrict it to a general $T$-slice. The base
locus still has codimension at least two. Pull the resulting
system back to the product. Taking norms to the quotient preserves
movability, since a general member avoids containing any of the
finitely many primes over a prescribed prime. Division by the
cover degree and passage to limits give the asserted numerical
component, which is invariant under the group. Both degrees
against $H_i^3$ are bounded, since
$\widehat P_i-(y/3)t_iL$ is nef on a tail and its pushforward
is pseudoeffective.

For a movable system on the target, strict transforms of general
members on $Y$ have the same class and no fixed prime. Indeed
orders at the finitely many exceptional valuations are constant
for general members, and no contracted prime occurs in a strict
transform. All components are therefore unlisted. Apply
\eqref{primecompare} and \eqref{ag:residual} before passing to
limits of such movable classes. We obtain movable lifts of both
components with bounded scaled coordinates. They still have the
prescribed degrees on $C_i$, which misses the exceptional locus.
Pass to a subsequence on which both scaled lifts converge. Write
$(a,k,z)$ for the first limit. Then $a\ge0$ by pairing with
$A^3$ and dividing by $t_i$, and $z\in\overline{\cC}$ by
(\ref{h:one}). Finally $\ell(a,k,z)=1$ since
$U_iC_i'=H_iC_i'=\widehat P_i C_i$.
Writing $\wt U_i,\wt V_i$ for the two lifts, we have
\[
 \wt V_i-(t_iL-\lambda_i'\wt U_i)\in\sum_j\R E_{ij}.
\]
This follows from the kernel of pushforward, or by using a graph
and $\Q$-factoriality. The coefficients are bounded by independence.
As these primes have pure middle limits, the second transverse
limit is $-\lambda z\in\overline{\cC}$. Hence $z=0$.
The movable square of the first lift paired with $L,A$ is
nonnegative, by taking two general members. In the limit this says
$2aR(A,z)+Q(k,k)\ge0$, so $k=0$. Now $a=1/\lambda\ge y$.
Polarizing \eqref{limit} and applying \eqref{primecompare} to the
first lift $\wt U_i$ gives
\[
 \frac12\le\frac{a}{2y}
 =\lim_i\frac{P^3\wt U_i}{P^4}
 \le\lim_i\frac{H_i^3U_i}{P^4}=\frac14 ,
\]
a contradiction.
\end{proof}

\begin{proposition}\label{ordinary}
Along any sequence satisfying \eqref{pureeq} there is no sequence
of covering families of integral curves with $P_{t_i}C_i\to0$.
\end{proposition}
\begin{proof}
Suppose otherwise. Pass to a subsequence as in Lemma~\ref{low}.
By \eqref{compare}, Section~\ref{case:products} and Lemma~\ref{ell}, the curves are
generically the elliptic leaves on the contracted models.
Write $t=t_i$, $a=AC_i$, $b=LC_i>0$ and $\delta=\sqrt{ab}$.
The positivity of $b$ uses the very general point hypothesis.
Lemma~\ref{bias} gives
\[
 a/t+tb\to0,\quad t^2 b/a\to0,\quad
 \|C_i|_{W_0}\|\to0,\quad \delta\to0 .
\]
At $r=\sqrt{a/b}$ the norm of $C_i\circ g_r$ is $o(1)$ since its
transverse part is $O(a/r)$ by ampleness of $A$. Consequently
every vector of bounded scaled length in the fixed Weil lattice
pairs to zero with $C_i$, by the fixed denominator bound.
In particular all correcting primes of Lemma~\ref{correct}
at $P_r$ do, by \eqref{length}. Apply the correction to both
signs of every scaled unit vector as in Lemma~\ref{bias}. We find
\begin{equation}\label{dual}
 \|C_i|_{W_0}\|\le C\delta .
\end{equation}
Indeed the normalized class at $r$ has bounded Chern number by
$\widehat c_2(Y)L^2=0$. Its pairing with $C_i$ is $O(\delta)$
because $rb+a/r=2\delta$, and the correcting primes have zero
pairing by the preceding argument. The two signs give the asserted
bound with a constant independent of $i$.
The scale $r$ need not satisfy \eqref{pureeq}.

Set $s=\sqrt{a/t}/b$. Then $s/r=1/\sqrt{tb}\to\infty$,
$sb\to0$ and $s/t\to\infty$. We claim the lattice at $s$ has
first minimum bounded below. Otherwise, on a subsequence, a nonzero
lattice vector $x=uL+k+z$ satisfies $|u|=o(s)$, $k=o(1)$,
$\|z\|=o(1/s)$. Thus $|u|\to\infty$ by discreteness and irrationality,
and $x^4=0$ by \eqref{limit} and bounded denominators.
By \eqref{sc:coset}, $x$ belongs to $S$ on a tail, so
$k\in W_0\cap S$. On this fixed subspace $k^4\ge c\|k\|^4$
for some $c>0$ by (\ref{h:one}) and compactness.
Expanding the quartic gives
\[
 c\|k\|^4\le C\big(u^2\|z\|^2+
 |u|\|z\|(\|k\|+\|z\|)^2+\|z\|(\|k\|+\|z\|)^3\big).
\]
Hence $\|k\|^2\ll |u|\|z\|$, by absorption or division by
$\|k\|^4$ if the ratio were unbounded. By \eqref{dual},
$\|C_i\circ g_s\|=o(1)$, so $C_i x=0$ exactly. It follows that
\[
 |u|b\ll\sqrt{ab}\sqrt{|u|/s}+a/s,\qquad
 |u|/t\ll a/(bst)=\sqrt{a/t}\to0.
\]
In the last inequality we absorbed the square-root term by
$2\sqrt{xy}\le\eta x+\eta^{-1}y$ for small fixed $\eta>0$,
with $x=|u|b$ and $y=a/s$. Thus $u/t\to0$, $k\to0$ and
$t z\to0$, contradicting the first bound of \eqref{pureeq} at $t$.

Apply Proposition~\ref{pure} to the scales $s$. In its diagonal
choice, at each fixed multiplier $M$ choose the index so late
that $s/r>M^2$ and $sb<M^{-2}$. For either $s'=Ms$ or $s'=s/M$
this retains $s'/r\to\infty$ and $s'b\to0$. We have
$P_{s'}C_i\to0$ but $(s')^2b/a\to\infty$. Applying only the
initial reduction to elliptic leaves and Lemma~\ref{bias} at
the new scales forces this ratio to tend to zero, a contradiction.
\end{proof}

\begin{corollary}\label{uniform}
There exists $c_0>0$ such that for either lift and each fixed
$s\ge0$, the volume-one normalization of $P_i(s)$ has Seshadri
constant at least $2c_0$ at a very general point for $i\gg_s1$.
Every chosen sequence of normalized rational approximations as in
Section~\ref{case:low} then has very general Seshadri constant at
least $c_0$ on a tail.
\end{corollary}
\begin{proof}
Fix for each parameter one sequence of approximations and
contractions given by Proposition~\ref{contract}. For a general
elliptic leaf the degree on the normalized target is
$(\kappa+o(1))P_i(s)C_i$, with
$\kappa=(6R(A,A))^{-1/4}$ independent of $s$.
For each fixed $s$ the elliptic leaves, whenever present, satisfy
$t_iLC_i/(P_i(s)C_i)\to0$ by Lemma~\ref{bias}. Also
$P_i(s)C_i\ge AC_i/(2t_i)$ on a tail by (\ref{h:two}).
If no common positive lower bound for their degrees existed, choose
parameters $s_j$ and indices sufficiently late for each, so the
first ratio is at most one and the degrees tend to zero.
Require also that the indices increase and that the degree
comparison above holds with lower factor $\kappa/2$. Then
$P_{t_i}C_i\le3P_i(s_j)C_i\to0$ along the selected indices.
The strict transforms of general leaves cover $Y$, contradicting
Proposition~\ref{ordinary}.
In particular the elliptic lower bound is uniform in the required
order of quantifiers.

If no common bound held for the exact volume-one classes, we
could choose parameters $s_j$ and arbitrarily late increasing
indices for which their very general Seshadri constants tend to
zero. For each such parameter choose the index late enough that
the fixed rational approximation has relative nef error below
$1/j$, the target volume differs from one by less than $1/j$,
and the minimum positive degree of integral pseudoeffective Weil
classes on the target exceeds $j$, by Proposition~\ref{contract}.
Preserve also the elliptic lower bound just proved. This gives
\eqref{gap}. The rational approximations still have very general
Seshadri constants tending to zero by nef comparison. At
corresponding very general points multiplicities of corresponding
curves agree, so \eqref{compare} gives the same vanishing on the
targets. Section~\ref{jetsec}, Section~\ref{case:products} and
Lemma~\ref{ell} exclude all possible subsequences. The bound
for any other chosen sequence follows by relative nef comparison.
\end{proof}

\section{The pseudoeffective threshold of one prime}\label{case:fixedpart}

For a prime $E$ write
\[
 \mu(P,E)=\sup\{a\ge0:P-aE\in\cP\}.
\]
We shall use the following consequence of Lemma~\ref{det}. If $P$
is rational ample, $\eps(P;x)>t>0$ at some smooth point for
rational $t$, and $P^3E<(t/2)^3$, then
\begin{equation}\label{ag:threshold}
                        \mu(P,E)\ge ct
\end{equation}
for an absolute $c>0$. Indeed, at a general point $y$ of $E$
smooth on both $Y$ and $E$, we have $\operatorname{mult}_y E=1$.
Applying \cite[Proposition~5.1.9]{LazI} to a Cartier multiple
and rescaling gives $\eps(P;y)^3\le P^3E$.
Choose one nonzero determinant from Lemma~\ref{det} using $x$
and a sufficiently divisible $m$. The same determinant has order
at least $ctmR_{tm}$ at every such $y$. At a general point of
$E$ this order is its coefficient along $E$. Subtract that
multiple of $E$ and divide by $mR_{tm}$ to obtain
\eqref{ag:threshold}.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Fix the first listed prime $E_{i1}$ and choose $w\in W_0$ with
$-Q(k_j,w)=\delta_{j1}$, possible by independence. We claim
\begin{equation}\label{ag:dual}
 u_{k_j,w}=\delta_{j1}v,\qquad
 v=u_{k_1}/R(A,u_{k_1}).
\end{equation}
Fix $j$ and write $E_{ij}=l_i L+x_i+z_i$ in our splitting, with
$x_i\to k_j$, $l_i=o(t_i)$ and $z_i=o(1/t_i)$.
The ray of $L$ is irrational since $\dim\pi S\ge2$. By
(\ref{h:one}), the nonzero integral class $E_{ij}$ cannot belong
to $\cP\cap K$. Thus $z_i$ is nonzero and future causal.
After extraction $z_i/\|z_i\|\to z$ with $R(A,z)>0$.
The form $LE_{ij}(-)(-)$
has at most one positive direction by mixed index on a resolution
of $E_{ij}$, and $L$ is isotropic and nonradical since
$L^2 E_{ij}A>0$. For $b\in Z_0$ with $R(z,b)=0$, choose
$b_i\to b$ with $R(z_i,b_i)=0$. The orthogonal space of $L$ is
negative semidefinite and contains $b_i$ and every $x\in K$.
Consequently
\[
 |LE_{ij}x b_i|^2
 \le |R(u_x,z_i)|\,|l_iR(b_i,b_i)+L(x_i+z_i)b_i^2|=o(1).
\]
In the left side $l_iL^2xb_i=0$. Passing to the limit therefore
gives $R(u_{k_j,x},b)=0$ for every $b\in z^{\perp_R}$.
As $R$ on $Z_0$ is nondegenerate, this gives
\[
  u_{k_j,x}=\frac{-Q(k_j,x)}{R(A,z)}z .
\]
For $x=w$ this vanishes if $j\ne1$. If $j=1$, taking also
$x=k_1$ identifies $z/R(A,z)$ with $v$. This proves
\eqref{ag:dual} independently of the subsequence.

At least one of the two chosen null lifts $J_0$ satisfies
$R(J_0,v)>0$, since $v$ is nonzero future causal and the sum
of the two projected lifts is future timelike.
Fix $s\ge0$ and let $\widetilde P_i$ be the rational ample
approximations from Section~\ref{case:low} for this lift.
Set $\rho_i=(\widetilde P_i^4)^{-1/4}\to1$ and use
$P=\rho_i\widetilde P_i$ below. In particular $P^4=1$.
All $o(1)$ terms here are for fixed $s$ as $i\to\infty$.
By \eqref{norm} and its variant,
\begin{align*}
  P^3w&=o(1),\qquad
  |w|_P^2\longrightarrow
     d_s=\frac{2R(J_s,u_w)}{\sqrt{6R(J_s,J_s)}},\\
  -P^2E_{ij}w&\longrightarrow
     \delta_{j1}a_s,\qquad
  a_s=\frac{2R(J_s,v)}{\sqrt{6R(J_s,J_s)}}.
\end{align*}
On the closed cone generated by unlisted primes we have
\[
                |N|_P\le(\sqrt3+o(1))P^3N .
\]
Indeed Lemma~\ref{log} gives $|F|_P^2\le3(P^3F)^2+2e_P$
for primes, $e_P$ is bounded for fixed $s$, and unlisted degrees
diverge uniformly. Use the triangle inequality and closure.

Write $P=\sum_j b_jE_{ij}+N$ with $b_j\ge0$ and $N$ in this
closed cone. Then $P^3N\le1$, so $|N|_P\le\sqrt3+o(1)$.
For fixed $s$, we have $|\sum_j b_jE_{ij}|_P\le 1+\sqrt3+o(1)$.
In scaled coordinates the columns of this sum tend to the
independent vectors $(0,k_j,0)$. Their least singular value
is therefore bounded away from zero. Scaled norm equivalence
bounds all $b_j$ independently of the decomposition, so the
errors in pairing with $w$ are uniform. This gives
\[
   b_1a_s=P^2Nw+o(1)
             \le |N|_P|w|_P+o(1)
             \le\sqrt{3d_s}+o(1).
\]
Here we use the Hodge norm, in which $P^2(-)(-)$
has operator norm one. Decomposing $P-aE_{i1}\in\cP$ by
\eqref{ag:residual} gives such a decomposition with $b_1\ge a$.
Consequently
\begin{equation}\label{bound}
 \limsup_{i\to\infty}\mu(P,E_{i1})
       \le \frac{\sqrt{3d_s}}{a_s}=O(s^{-1/4})\qquad(s\to\infty),
\end{equation}
since $a_s\asymp\sqrt s$ and $d_s=O(\sqrt s)$.

Choose a positive rational $t$ strictly below the common lower
bound of Corollary~\ref{uniform}. For each fixed $s$ and all
sufficiently large $i$ depending on $s$, one has
$\eps(\widetilde P_i;x)>t$ at a very general point and
$\widetilde P_i^3 E_{i1}<(t/2)^3$. Hence
\[
 \liminf_{i\to\infty}\mu(P,E_{i1})
 =\liminf_{i\to\infty}\rho_i\mu(\widetilde P_i,E_{i1})\ge ct
\]
by \eqref{ag:threshold}. Choose a single $s$ large enough that
the explicit upper bound in \eqref{bound} is less than $ct$. The two
bounds at this fixed $s$ contradict each other.
\end{proof}

\begin{corollary}\label{exclusion}
Under the hypotheses of Theorem~\ref{main}, for every height $h$
strictly positive on the nonzero nef cone,
$\inf_{\gamma\in\Gamma}h(\gamma D)=0$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{compact} to the sequence in Theorem~\ref{main}
and use the nef inequalities as in Section~\ref{case:obstruction}.
\end{proof}

\section{Vanishing of the height infimum in arbitrary rank}\label{jointsec}

We now apply the height obstruction. Only the positivity on the
rational span established in Proposition~\ref{strict} is needed.

\begin{corollary}\label{combined}
Let $X$ be a smooth fourfold with $K_X\sim0$,
$h^1(\OO_X)=h^{2,0}(X)=0$ and $c_2(X)A_X^2>0$ for a very
ample $A_X$. Suppose $D$ is nef and has
numerical dimension two and maximal nef dimension, and a finite
sequence of steps as in Proposition~\ref{tangent}(iii) leads to
$Y,L$ with $L^2AF>0$ for every prime divisor $F$ and a fixed
very ample $A$ on $Y$. Use the notation of Section~\ref{lr:sec}.
Assume also that
\begin{enumerate}[label=(\roman*)]
\item the radical of $DA_X(-)(-)$ is spanned by the prime
divisors $Z$ on $X$ with $D|_Z\equiv0$,

\item for every $J\in S$ with nonzero future null projection,
we have $(LJ^3,J^4)\ne(0,0)$.
\end{enumerate}
Then $\inf_{\gamma\in\Gamma} h(\gamma D)=0$ for every strictly
positive linear height on the nef cone.
\end{corollary}
\begin{proof}
Suppose instead that a height has positive infimum. This gives
\eqref{lr:height}, and our assumption on primes gives \eqref{lr:prime}.
As in the proof of Proposition~\ref{tangent}(iii), every
intermediate model is canonical with trivial canonical class and
the two transforms have equal pullbacks on a common resolution.
Proposition~\ref{pr:face} gives nondegeneracy of $Q$ and
$\cP\cap K=\R_{\ge0}L$. By (ii) the alternative \eqref{lr:null}
is impossible, so Proposition~\ref{lr:transverse} gives
$\dim\pi S\ge2$ and a positive vector in $\pi S$.
Take the classes $M_t$ of Proposition~\ref{lr:twists}, already
used in the proof of Proposition~\ref{lr:transverse}. These are
nonzero integral pseudoeffective classes by Section~\ref{pre:norm}.
Their degree bound will supply (\ref{h:three}).

By (i), (ii) and the two properties of $\pi S$ just established,
Proposition~\ref{strict} applies. In particular it supplies
strict positivity in (\ref{h:one}) regardless of the rank of
$R$. By Proposition~\ref{tangent}(iii) the intersection form
on $X$ equals $\phi^*R$ under divisor pushforward $\phi$.

Proposition~\ref{tangent}(i) places all prime classes in the
closed future cone after projection, and hence the same holds
for $\cP$. We check the hypotheses of
Section~\ref{case:obstruction} in order. Lemma~\ref{sq:mixed}
and Lemma~\ref{pr:chern} give Chern vanishing on $X$ and $Y$.
The equality of pullbacks preserves maximal nef dimension.
For (\ref{h:one}), the mixed index theorem and $R(A,A)>0$
give signature $(1,\rk R-1)$ on the quotient. We have
already checked the assertions on $Q$ and $\cP\cap K$.
Corollary~\ref{future} gives $LK^3=0$ and the assertion about
$u_k$.

For (\ref{h:two}), every vector of $S$ vanishes on the
$L$-trivial curves since their equations are rational. Thus
Corollary~\ref{future} applies to any $J\in S$ of future timelike
projection. If $\pi J$ is nonzero future null and $s\ge0$ is
fixed, the same corollary applies to $A/2+sJ$ since its
projection is future timelike and it is positive on those curves. Finally $D^2(-)(-)=\phi^*R$ and
$(tL+t^{-1}A)^3M_t=O(1)$ give (\ref{h:three}). Thus
Corollary~\ref{exclusion} contradicts the positive height infimum.
\end{proof}

\section{Excluding \texorpdfstring{$(\nu(D),n(D))=(2,4)$}{(\unichar{"03BD}(D),n(D))=(2,4)}}\label{case:two}

It remains to verify the hypotheses of Corollary~\ref{combined}.
The single contraction of Theorem~\ref{ct:contraction} suffices
both to identify the minimal nef face on $X$ and to study null
perturbations on the resulting model. We will use
Proposition~\ref{fin:three} on $X$ to exclude such a perturbation
of numerical dimension three.

\begin{proposition}\label{fin:two}
Suppose $X$ and $D$ satisfy the assumptions of
Proposition~\ref{fin:three} and $c_2(X)A_X^2>0$ for a very ample
$A_X$. Then $\nu(D)\ne2$.
\end{proposition}
\begin{proof}
Assume otherwise. No covering family of prime divisors has
$D^2 A_X$-degree zero, by Theorem~\ref{fb:family} and
Lemma~\ref{fin:dominate}. Apply Theorem~\ref{ct:contraction}
to obtain $X\dashrightarrow Y$ preserving $p^*D=q^*L$ and
leaving no prime $F$ with $L^2AF=0$.
Use the notation $S,R,\pi,K,Q,z$ for this model. Each step is
taken for the klt pair with the transformed boundary, so
Proposition~\ref{tangent}(iii) applies. Positivity on primes and
$h(g^*D)\ge h(D)>0$ for every automorphism $g$ give
\eqref{pr:conditions}. Lemma~\ref{pr:chern} gives
$\widehat c_2(Y)L^2=0$, and Proposition~\ref{pr:face} gives
both $\mathcal F_D=\R_{\ge0}D$ on $X$ and
$\overline{\Eff}(Y)\cap z^\perp=\R_{\ge0}L$ on $Y$, with
$[L]$ irrational.

Theorem~\ref{ct:contraction} gives the first condition of
\eqref{fc:tests}. The second follows since $\Nef(Y)\subset\cP$ and
the ray just found contains no nonzero rational class.

For every $J\in S$ each $L$-trivial curve has $J$-degree zero,
since the equation on divisor classes is rational. Suppose
$z(J)>0$ and $R(J,J)=0$. If $LJ^3=J^4=0$, then by
Theorem~\ref{fc:direction} the class $L+tJ$ is nef of numerical
dimension three for every sufficiently small $t>0$. Taking $2t$
in the same interval gives $L+tJ\ge_{\rm nef} L/2$.
The subspace of $V$ whose pullback by $q$ lies in the image of
$p^*$ is rational and contains $L$. It contains $J$, so write
$q^*J=p^*J_X$. For $B=D+tJ_X$ we obtain
\[
 p^*B=q^*(L+tJ),\qquad
 p^*(B-D/2)=\tfrac12 q^*(L+2tJ).
\]
Thus $B$ is nef of numerical dimension three and
$B\ge_{\rm nef}D/2$, by surjective pullback. This contradicts
Proposition~\ref{fin:three}, excludes \eqref{lr:null} and
proves the second condition of Corollary~\ref{combined}.

Finally apply Lemma~\ref{fc:projection} and Theorem~\ref{fc:face}
on $X$. Since the face of $D$ is a ray, they give
\[
 \R D+\operatorname{rad}\big(DA_X(-)(-)\big)
       =\R D\oplus\bigoplus_{D|_{Z_i}\equiv0}\R Z_i .
\]
Every prime $Z_i$ on the right belongs to the radical, whereas
$D$ does not, since $D^2 A_X^2>0$. Thus the radical is exactly
the span of the indicated primes. This verifies (i) of
Corollary~\ref{combined} entirely on $X$. The corollary now shows
that the height infimum
vanishes, contrary to $h(D)>0$ and reduction.
\end{proof}

\clearpage
\renewcommand{\partlink}{}
\phantomsection
\addcontentsline{toc}{part}{Conclusion}

\section{Proof of the fourfold theorem}\label{fin:section}

\subsection{The height criterion}
We first record the implication of Corollary~\ref{combined} for a
fourfold on which the other cases have been excluded. Fix a
strictly positive integral height $h$ as in Proposition~\ref{height}.
Recall that a nonzero nef class $D$ is reduced for $h$ if $D\in R_h$.

\begin{corollary}\label{criterion}
Let $X$ be a smooth projective fourfold with $K_X\sim0$,
$h^1(\OO_X)=h^{2,0}(X)=0$ and $c_2(X)A_X^2>0$ for a very ample $A_X$.
Suppose the projected coverings of Proposition~\ref{height} hold.
Suppose further that the following two assertions hold for every
nonzero reduced class whose minimal face in the closed nef cone
contains no nonzero rational point.
\begin{enumerate}[label=(\roman*)]
\item It has maximal nef dimension and numerical dimension two.
\item It admits the sequence of birational steps and satisfies the
geometric hypotheses in Corollary~\ref{combined}.
\end{enumerate}
Then $\Gamma$ has a rational polyhedral fundamental domain on $C^+$.
If, in addition, every rational nef class has an effective numerical
representative, the same conclusion holds on the effective nef cone.
\end{corollary}
\begin{proof}
Otherwise Proposition~\ref{height} provides a reduced $D$ with
$h(D)=1$ to which (i) and (ii) apply. Corollary~\ref{combined}
gives height infimum zero, contrary to reduction. For the last
assertion, $\Nef(X)\cap\Eff(X)\subseteq C^+$ by
\cite[Theorem~2.15]{LOP}, with the reverse inclusion given
by the additional hypothesis.
\end{proof}

\subsection{Completion of the argument}
\begin{proof}[Proof of Theorem~\ref{fin:main}]
Corollary~\ref{cv:fourfold} identifies $C^+$ with
$C\cap\Eff(X)$ for smooth varieties with $K_X\equiv0$ in
every dimension at most four. Suppose that the covering property
of Section~\ref{pre:hol} fails. By Corollary~\ref{ds:bb} we may
take a simply connected counterexample of least dimension with
holonomy $\SU(n)$. Dimension three is excluded by
\cite[Theorem~A]{Li} with zero boundary and the preceding equality.
Thus $n=4$,
$K_X\sim0$ and $h^1(\OO_X)=h^{2,0}(X)=0$. The number
$c_2(X)A_X^2$ is nonnegative for a very ample $A_X$ by
Section~\ref{pre:norm}. It is positive, since equality
would imply a quasi-\'etale abelian cover by the flatness criterion
of Lu--Taji \cite[Theorem~1.2]{NbLT}, impossible by purity and
simple connectedness.

Choose the integral height $h=A_X^3(-)$. Corollary~\ref{cv:fourfold}
supplies the projected coverings. Proposition~\ref{height} yields
$D\in R_h\setminus C^+$ of height one. Since $D\ne0$ and
$\nu(D)\le n(D)$, Corollary~\ref{nb:equal} leaves only
$1\le\nu(D)<n(D)\le4$. The minimal nef face of $D$ has no
nonzero rational class.

The ray of $D$ is irrational. If $\nu(D)=1$, the last assertion
of Theorem~\ref{sq:base} contradicts this. If $\nu(D)=2$ and
$n(D)=3$, Theorem~\ref{fb:family} rules out a moving system of
$D^2 A_X$-degree zero. Thus \eqref{nb:nomover} holds and the last
assertion of Theorem~\ref{nb:three} puts $D$ in $C^+$.
It follows that $n(D)=4$. Proposition~\ref{fin:three} with $B=D$
excludes $\nu(D)=3$, and Proposition~\ref{fin:two} excludes
$\nu(D)=2$. This exhausts the possibilities. Consequently the
covering property holds. The fundamental-domain criterion of
\cite[Proposition--Definition~4.1 and Application~4.14]{Loo} and
Corollary~\ref{cv:fourfold} give both conclusions on the original
fourfold.
\end{proof}

\clearpage
\frontlevels
\phantomsection\markright{References}\label{nav:references}

\phantomsection\label{nav:last}
\end{document}